\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newcommand{\versiondate}{December 31, 2026}
\hypersetup{
  pdftitle={A Visibility Calculus for Polygons},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 6, \versiondate}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\area}[1]{\lvert #1\rvert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\defeq}{\coloneqq}
\newcommand{\eps}{\varepsilon}
\newcommand{\Dop}{\mathcal D}
\newcommand{\Vf}{\mathcal V}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\Eq}{\mathcal E}
\newcommand{\dstar}{d^{*}}
\newcommand{\Mfib}{\mathcal M}
\newcommand{\Lfib}{\mathcal L}
\newcommand{\Hn}{\mathsf H}
\newcommand{\Oo}{\mathcal O}

\newcommand{\bP}{\mathbf P}
\newcommand{\sfb}{\mathsf b}
\newcommand{\aff}{\operatorname{aff}}

\title{\bfseries A Visibility Calculus for Polygons}
\author{Dakota Charles Baker\\
  \href{mailto:dcb@dakotacharlesbaker.com}{\texttt{dcb@dakotacharlesbaker.com}}}
\date{Version 6, \versiondate}

\begin{document}

\maketitle

\begin{abstract}
For a convex body $K\subset\R^d$, a compact set $F\supseteq K$ is a \emph{$K$-ideal} if every point of $K$
sees every point of $F$.  We prove that every compact $K$-ideal $F$ in $\R^d$, $d\ge2$, with convex hull
$C$ satisfies $2\area K\,V(K[d-2],C[2])\le\area F(\area F+\area K)$, which for $d=2$ is the planar kernel--hull inequality with a prescribed guard, by the Hodge index
theorem on a surface cut out of a toric variety and a linear program on its intersection matrix.  Equality
holds for some $K$ and $F$ at every value of $\area F/\area K\ge1$.  We bound the defect $\area F(\area F+\area K)-2\area K\,V(K[d-2],C[2])$ from below by
$(\area F-V(K[d-1],C))^2$ and determine the cases of equality and the region of all triples
$(\area F,V(K[d-1],C),V(K[d-2],C[2]))/\area K$.  In $\R^3$, with $f,k,c$ the volumes of $F$, $K$ and $C$,
we prove $6k^2c\le f(f+k)(f+2k)$ for every convex body $K$ in a tetrahedron $C$ and every $K$-ideal with
hull $C$, by a computer-assisted proof in exact integer arithmetic; and, with a stability term, for every
convex body $K$ close to a strictly compatible box over a simplicial hull containing the origin in its
interior.  A full-dimensional guard that locally minimizes a deficit of the cubic inequality over a fixed polytopal hull has every exterior
cap as a positive Minkowski summand.  For the deleted moments of independent exponential variables, a narrow cut on
$q\ge2$ coordinates loses to the maximum coordinate in dimension $q+1$ at every order $0<r\le1$, and beats
it in dimension $q+2$ at every order $r>0$.

Earlier versions built a calculus of visibility ideals on the deletion of one generator; proved with it the
planar kernel--hull inequality, its equality polygons and its sharp stability; solved low-rank
deleted-moment problems of exponential variables; and proved
mixed-volume bounds for visibility ideals, a non-archimedean analogue, the failure of the rising-factorial
inequality in every dimension at least four, and the cubic inequality for several families in $\R^3$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $F\subset\R^2$ be a simple polygonal region, that is, the compact region
bounded by a simple closed polygon, which we orient counterclockwise.  Its
\emph{kernel} is
\[
  K(F)=\{p\in F:[p,x]\subseteq F\text{ for every }x\in F\},
\]
the set of points that see all of $F$.  Write
\[
  f=\area{F},\qquad k=\area{K(F)},\qquad c=\area{\conv F},\qquad
  D=f^2+kf-2kc .
\]
The inequality $D\ge0$, or equivalently
\begin{equation}
  f(f-k)\;\ge\;2k(c-f),
  \tag{C1}\label{eq:C1}
\end{equation}
was proved in~\cite[Theorem~1.1]{BakerC1}, where it is shown to strengthen Nakano's
inequality between Sibley's guard-point and exterior ratios~\cite{Nakano,Sibley}
by the optimal factor two~\cite[Proposition~6.1]{BakerC1}.  The proof there passes
through a cap-union inequality~\cite[Theorem~1.2]{BakerC1} and a rearrangement
theorem for the boundary edges~\cite[Lemma~3.2]{BakerC1}.

This paper has two purposes.  The first is to set up a calculus for the
geometry behind \eqref{eq:C1}.  The basic objects are \emph{visibility ideals}:
for a compact convex body $K\subset\R^d$ with $0\in\intr K$, a $K$-ideal is a
compact set $F\supseteq K$ containing every segment from a point of $K$ to a
point of $F$.  Everything in the calculus is generated by one operation, the
deletion of an available generator, read in three ways:
\begin{itemize}[leftmargin=2em]
  \item as a \emph{cut} of the polar body $P=K^\circ$: the ideals form a
        lattice of lower families of polar cuts (\Cref{thm:cut});
  \item as the deletion of a nonnegative coordinate in a \emph{free
        coefficient cone} over a list of generators, which computes the gauge
        of a finite cap union exactly (\Cref{thm:free});
  \item as a change of two \emph{traces}: the volume is the exponential trace
        of the gauge, and the boundary measure is the Euler characteristic
        trace of line sections (\Cref{thm:traces}).
\end{itemize}
In the plane the boundary trace of a polygonal ideal has a canonical convex
realization $S(F)$, placed by an interior guard and independent of the guard
(\Cref{thm:euler}).  The planar mixed-area form is Lorentzian on support
functions modulo translations (\Cref{prop:lorentz}), and together with a
direct proof that the pockets of $F$, reversed, lie inside $S(F)$, it gives
the exact identity
\begin{equation}
  D=(f-L)(f+L)+k\bigl(-\Vf(r,r)\bigr)
     +\frac k2\sum_e\ell_e\bigl(h_{S}(n_e)-n_e\cdot x_e^{r}\bigr),
  \label{eq:intro-three}
\end{equation}
in which every term is nonnegative (\Cref{thm:three-defect}).  This proves
\eqref{eq:C1} with no rearrangement theorem, and it identifies the equality
polygons as explicit fans (\Cref{prop:fans}).  In every dimension the same
deletion computes the slope at $t=1$ of the largest hull-to-guard volume ratio
of a $K$-ideal of volume $t\area K$; it is $(1-R_{d,1})^{-1}$ for an explicit
first deleted moment $R_{d,1}$ of exponential variables, and equals $3/2$ in
the plane and $11/6$ in space (\Cref{thm:local}).

The second purpose is the stability of \eqref{eq:C1}.  To state it, put, for a
simple polygonal region with $c>f$ or $c=f$,
\[
  z=\frac{f}{2c-f},\qquad a=1-z,\qquad e=\frac{\sqrt D}{f},
\]
so that $z\in(0,1]$ and, by \eqref{eq:C1}, $e\in[0,1]$.  For $a>0$ put
\[
  Q(a,e)=\max\bigl\{\sqrt a,\ \min\bigl(1,(e/a)^{1/3}\bigr)\bigr\},
  \qquad
  \Phi(f,k,c)=f\min\Bigl\{a,\ \frac{e+e^2/z}{Q(a,e)}\Bigr\},
\]
and set $\Phi=0$ at $a=0$.  A \emph{C1-equality polygon} is a simple polygonal
region with $D=0$; we write $\Eq$ for the set of all of them, with no bound on
the number of vertices, and
\[
  \dstar(F)=\inf_{E\in\Eq}\area{F\triangle E}.
\]
Define the absolute constants
\[
  B_0=10^{100},\qquad B_{j+1}=B_j^{10000},\qquad
  C_*=B_{260},\qquad c_*=C_*^{-1}.
\]
The constants are not optimized; see the first paragraph of
\Cref{sec:assembly}.

\begin{maintheorem}[Sharp stability of the kernel--hull inequality]
\label{thm:A}
\leavevmode
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=2.6em]
  \item \emph{Upper bound.}  For every simple polygonal region $F$ there is a
        C1-equality polygon $E$ such that, with $d=\area{F\triangle E}$,
        \[
          d\le C_*\Phi(f,k,c),\qquad d\le f,\qquad d\le c-f,
        \]
        and, when $k>0$, also $d\le f-k$.  For the same $E$,
        \begin{equation}
          k(f-k)\,d^2\le B_{261}\,f^2D,\qquad
          k^2d^5\le B_{261}\,f^3D^2 .
          \label{eq:A-powers}
        \end{equation}
  \item \emph{The bound is attained on every fibre.}  For every real triple
        $(f,k,c)$ with
        \begin{equation}
          f>0,\ c=f,\ k=f,
          \qquad\text{or}\qquad
          f>0,\ c>f,\ 0\le k\le \frac{f^2}{2c-f},
          \label{eq:A-fibres}
        \end{equation}
        there is a simple polygonal region $F$ with exactly these three areas
        such that every $E\in\Eq$ satisfies
        $\area{F\triangle E}\ge c_*\Phi(f,k,c)$.  Consequently, if
        $\Mfib(f,k,c)$ and $\Lfib(f,k,c)$ denote the supremum and the infimum
        of $\dstar(F)$ over simple polygonal regions with these three areas,
        \[
          c_*\Phi\le\Mfib(f,k,c)\le C_*\Phi,\qquad \Lfib(f,k,c)=0 .
        \]
  \item \emph{The sharp exponents.}
        \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
          \item For $0<\delta<1$ let
                $A_{\rm opt}(\delta)=\sup\{k\,\dstar(F)^2/(fD):
                0<k\le(1-\delta)f,\ D>0\}$.  Then
                $(B_{262}\delta)^{-1}\le A_{\rm opt}(\delta)\le B_{262}/\delta$.
          \item For $0<\kappa\le1$ and every $F$ with $k\ge\kappa f$,
                $\dstar(F)/f\le(B_{261}/\kappa^2)^{1/5}(D/f^2)^{2/5}$.  For
                every $0<a\le B_{40}^{-2}$ there is a simple polygonal region
                with
                \[
                  f=1,\qquad c=\frac{2-a}{2(1-a)},\qquad
                  k=(1-a)(1-a^5),\qquad D=a^5,
                \]
                and $\dstar(F)\ge c_*a^2$.  Hence no exponent larger than
                $2/5$ of $D/f^2$ bounds $\dstar(F)/f$ uniformly near the convex
                corner, even at $f=1$ and $k/f\to1$.
          \item At the corner there are three regimes: for $z\ge1/2$,
                $\Phi/f$ agrees within a factor $3$ with $e/\sqrt a$ for
                $e\le a^{5/2}$, with $e^{2/3}a^{1/3}$ for
                $a^{5/2}\le e\le a$, and with $a$ for $e\ge a$.  For
                $z\le1/2$ it agrees within a factor $4$ with
                $\min\{1,e+e^2/z\}$.
        \end{enumerate}
\end{enumerate}
\end{maintheorem}

The two singular limits of the problem are different.  The thin transition
happens at $e\sim z$, with saturation at $e\sim\sqrt z$; the corner transition
happens at $e\sim a^{5/2}$.  A pointwise two-sided bound for $\dstar(F)$ in
terms of $(f,k,c)$ is impossible, since $\Lfib=0$: the worst case over a fibre
is the right form of the statement.

Theorem~\ref{thm:A} is proved entirely inside the calculus
(\Cref{sec:stab-statement,sec:lower,sec:upper,sec:thin,sec:assembly}).  Its
inputs are the planar trace, the equality fans and the Lorentzian form; a
direct proof by other means, together with a classification of the degenerate
limits of equality polygons, is given in the companion
paper~\cite{Companion}.  The argument also gives the following resolution law,
in which the input polygon has at most $N$ boundary steps while the comparison
polygons remain unrestricted.

\begin{maintheorem}[Uniform visibility resolution]
\label{thm:B}
There is an absolute constant $C$ such that for every integer $N\ge14$ and
every triple \eqref{eq:A-fibres} with $z\ge1/2$,
\[
  C^{-1}f\,\mathcal W_N(a,e)\le\Mfib_N(f,k,c)\le C f\,\mathcal W_N(a,e),
  \qquad
  \mathcal W_N(a,e)=\min\bigl\{a,\ Ne,\ e/\sqrt a,\ (ae^2)^{1/3}\bigr\},
\]
where $\Mfib_N$ is the supremum of $\dstar(F)$ over polygons with these areas
and at most $N$ boundary steps, and $\mathcal W_N=0$ at $a=0$.
\end{maintheorem}

Here the boundary of a polygon may carry straight subdivision points, and a
\emph{boundary step} is a segment between consecutive points of its boundary
circuit, vertices and subdivision points alike.  Since subdivision points can be
removed, a simple polygonal region can be written with at most $N$ boundary steps
exactly when it has at most $N$ vertices; so $\Mfib_N$ is also the supremum of
$\dstar(F)$ over simple polygonal regions with these areas and at most $N$
vertices.

The local constants of \Cref{thm:local} lead to a family of extremal problems
for convex homogeneous functions on an orthant under deletion of one
coordinate, one for each moment $r>0$.  Only the first moment $r=1$ enters the
local law; the other moments are studied here for their own sake.  In \Cref{sec:rank3,sec:rank4} we solve the rank-three problem for
every moment $r>0$ and treat the high moments in rank four.

\begin{maintheorem}[The rank-three deleted moment]
\label{thm:C}
For nonzero continuous, convex, positively homogeneous, nonnegative $h$ on the
closed positive orthant of $\R^3$ and independent standard exponential variables
$X=(X_1,X_2,X_3)$, let
$R_3(r)=\sup_h\E(\Dop h(X))^r/\E h(X)^r$.  Let $r^*\approx1.46102604779$ be the
root of $3(3/4)^{r+1}-3(1/2)^{r+1}+(1/3)^{r+1}=1$.  For $0<r\le r^*$ the
supremum is attained by $h=\max_ix_i$; for $r>r^*$ it is attained by
$h_r=\max\{x_{(1)},(x_{(1)}+x_{(2)})/(1+s_r)\}$ for a unique $s_r\in(0,1)$,
where $x_{(1)}\ge x_{(2)}$ are the two largest coordinates; in both ranges the
optimizer is unique up to a positive factor.  At $r=2$ the parameter is
$s_2=(1-x)/(1+x)$, where $x\approx0.2130852769$ is the unique root in $(0,1)$ of
\[
  16x^7+64x^6-887x^5+1177x^4+3766x^3+118x^2+15633x-3375=0,
\]
and $19/85<R_3(2)<9/40$.
\end{maintheorem}

The precise statements, including the closed form of $R_3(2)$ and the
rank-four results, are \Cref{thm:rank3}, \Cref{cor:rank3-quadratic},
\Cref{thm:rank4-box} and \Cref{thm:rank4-high}; the rank-four first moment is
\Cref{thm:R4one}.

\paragraph{Results beyond the plane.}
For $d\ge2$ write $\Hn_d=\sum_{k=1}^d1/k$.  \Cref{thm:highdim-bound} gives the
bound $\Lambda_d\le(d-2+\Hn_d/d)/(\Hn_d-1)$ on the local constant of
\Cref{thm:local} in every dimension, and with the lower bound of
\Cref{lem:kyfan} the asymptotic $\Lambda_d=(1+o(1))\,d/\log d$.
\Cref{thm:R4one} determines the rank-four first deleted moment $R_4(1)$ over all
nonzero continuous, convex, positively homogeneous, nonnegative $h$ on
$\R^4_{\ge0}$: the optimizer is unique up to a positive factor, it is
$\max\{(1+s_1)x_{(1)},x_{(1)}+x_{(2)}\}$ for the positive root $s_1$ of an
explicit irreducible quintic, and $\Lambda_4=2.1134\ldots$; the proof is
computer-assisted, by exact rational arithmetic.  \Cref{thm:mixed-one} shows
$V(K[d-1],\conv F)\le\area F$ for every nonempty compact convex $K\subset\R^d$
and every compact $K$-ideal $F$, and \Cref{cor:mixed-hierarchy} deduces
$\area K^{d-1}\area{\conv F}\le\area F^d$.  \Cref{thm:padic} and
\Cref{prop:padic-invariant} give a kernel--hull inequality for compact sets
stable under a lattice over a non-archimedean local field, a step-function bound
that is attained at every jump of the step function.
\Cref{sec:higher} treats the higher-dimensional analogues of \eqref{eq:C1}, with
$f$, $k$ and $c$ the volumes of a compact set, of its kernel and of its convex
hull.  \Cref{thm:RF} shows that $d!\,k^{d-1}c\le f(f+k)\cdots(f+(d-1)k)$ fails in
every dimension $d\ge4$, for explicit finite unions of polytopes whose kernel is
the convex core they are built from, and \Cref{thm:cubic} proves
$6k^2c\le f(f+k)(f+2k)$ for the union of the caps of the core
$\{x\in\R^3_{\ge0}:\sum_ix_i+h(x)\le1\}$ from the four vertices of the simplex
$\{x\in\R^3_{\ge0}:\sum_ix_i\le1\}$, for every
continuous, symmetric, convex, positively homogeneous $h\ge0$, both with $k$ the
volume of the core and with $k$ the volume of the kernel.

\paragraph{Further results.}
\Cref{sec:dm} returns to the deleted moments.  \Cref{thm:box-all} decides, for every
dimension, every number of deletions and every moment, exactly when the maximum
coordinate is optimal, over all nonzero continuous, nonnegative, positively homogeneous
$h$; for one deletion it agrees with the box ranges of \Cref{thm:rank3} and of
\Cref{thm:rank4-box} (\Cref{rem:box-calib}).  \Cref{thm:pair-widths} computes the second
variation of the deleted moments in the widths of the pair facets.
\Cref{thm:lambda-asym} gives $\Lambda_d=\Lambda^{\rm KF}_d(1+O(d^{-1/2}))$, with
$\Lambda^{\rm KF}_d$ the best bound of \Cref{lem:kyfan}, and the expansion of $\Lambda_d/d$ in
powers of $1/(\log d+\gamma)$ to every order; \Cref{thm:lambda-gain} shows
$\liminf(\log d+\gamma)^2(\Lambda_d-\Lambda^{\rm KF}_d)\ge\frac18$; \Cref{thm:R5one} determines
$\Lambda_5$; and \Cref{thm:terminal,thm:terminal-scale} give a criterion for the last Ky Fan
sum $S_{d-1}$ to be used by an optimizer and show that, for large $d$, $R_{d,r}$ crosses the threshold $E_*$ of that criterion, among the moments $r\ge1$, only at $r=(\log(e-1)+o(1))\,d/\log d$.  \Cref{sec:higher2} returns to the
kernel--hull inequalities in higher dimensions: \Cref{thm:RF-pair} refines \Cref{thm:RF};
\Cref{thm:three-groups,thm:three-tips} prove the cubic inequality for three groups of caps with arbitrary overlaps, every segment joining two distinct points of one group meeting $K$, when $f/k\ge\frac92$, with its equality cases, and, for three single
tips and $f/k\ge12$, its stability, with the exponent $\frac12$ sharp at every fixed $f/k>12$.  For three single tips at the vertices of the
simplex outside the guard, \Cref{thm:three-groups} contains the setting of \Cref{thm:cubic}
without its symmetry hypothesis, for $f/k\ge\frac92$.
\Cref{thm:tet,thm:transverse,thm:common-level,thm:seven88} treat tetrahedral hulls,
transverse cuts and charts with a common level.

\paragraph{Results of Version 6.}
\Cref{sec:mixjoin} proves, for every convex body $K\subset\R^d$, $d\ge2$, and every compact $K$-ideal $F$
with hull $C$, the inequality $2\area K\,V(K[d-2],C[2])\le\area F(\area F+\area K)$
(\Cref{thm:mixjoin}), which for $d=2$ is \eqref{eq:C1} for a prescribed guard; it also holds with the kernel
of $F$ as the guard, for every compact $F$ with nonempty kernel.  With $t=\area F/\area K$, $a=V(K[d-1],C)/\area K$ and $z=V(K[d-2],C[2])/\area K$,
\Cref{thm:mixjoin-defect} bounds $t(t+1)-2z$ from below by $(t-a)^2$, and by $2t(t-a)^2/(t-1)$ when
$t>1$ and $t-a\le\frac12(t-1)$, together with a sharper bound involving $a^2-z$; \Cref{thm:mixjoin-diagram} determines
the set of all triples $(t,a,z)$, so that $M_{d,2}(t)=\frac12t(t+1)$; and \Cref{thm:mixjoin-equality} describes
the equality cases.  \Cref{sec:near-box} proves the cubic inequality in $\R^3$ for every convex guard close
to a strictly compatible box over a simplicial hull with the origin in its interior, with a stability term
(\Cref{thm:near-box}, using the outer comparison of \Cref{lem:outer}), and shows that a full-dimensional guard
locally minimizing the cubic deficit over a fixed polytopal hull satisfies a uniform contact condition at
every exterior vertex and has every exterior cap as a positive Minkowski summand (\Cref{thm:contact}).  \Cref{sec:qset}
compares narrow cuts on $q$ coordinates with the maximum coordinate in the deleted moments
(\Cref{thm:qset}).  \Cref{sec:tet-all} proves the cubic inequality for every convex guard in a tetrahedron
and every compact ideal with that hull (\Cref{thm:tet-all}), which removes the hypotheses of \Cref{thm:tet}.

\paragraph{Organization.}
\Cref{sec:ideals} introduces visibility ideals, the cut lattice and the free
deletion cone.  \Cref{sec:traces} treats the two traces and the Lorentzian
form.  \Cref{sec:C1} proves \eqref{eq:C1} through the trace and describes the
equality fans.  \Cref{sec:local} proves the local law.
\Cref{sec:stab-statement,sec:lower,sec:upper,sec:thin,sec:assembly} prove
Theorems~\ref{thm:A} and~\ref{thm:B}.  \Cref{sec:rank3,sec:rank4} treat the
deleted-moment problems.  \Cref{sec:highdim,sec:R4one,sec:mixed,sec:padic} contain the results
described in the paragraph ``Results beyond the plane'' above, \Cref{sec:higher} the
kernel--hull inequalities in higher dimensions, \Cref{sec:dm,sec:higher2} the
results described in the paragraph ``Further results'', and \Cref{sec:mixjoin,sec:near-box,sec:qset,sec:tet-all} those described in the paragraph ``Results of Version~6''.

Version~3 of this paper appeared on December 22, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25553710}{10.5281/\allowbreak zenodo.25553710}).
Version~4 adds \Cref{sec:highdim,sec:R4one,sec:mixed,sec:padic} and
\Cref{sec:higher}: the bound on $\Lambda_d$ in every dimension and its
asymptotics, the exact rank-four first deleted moment and $\Lambda_4$, the
mixed-volume bound for $K$-ideals in every dimension, and the kernel--hull
inequality over non-archimedean local fields, together with the
failure of the rising-factorial inequality in every dimension $d\ge4$ and the
cubic inequality for the unions of the vertex caps of a family of cores in a
simplex in $\R^3$.  The computations in
the proof of \Cref{thm:R4one} are done in exact rational arithmetic by the
ancillary script \texttt{rank4\_first\_moment.py}, and those of
\Cref{sec:higher} by the ancillary scripts \texttt{rf\_counterexample.py} and
\texttt{cubic\_chart\_identities.py}, deposited with this version.  The
abstract and this part of the introduction describe the sections added in
Version~4, and the abstract now also states the range $a\le1/2$ of
Theorem~\ref{thm:B} and the class of functions in the rank-three problem.  No
statement of Version~3 is changed, and no section, statement or displayed
equation of Version~3 is renumbered.

Version~4 appeared on December 30, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25787663}{10.5281/\allowbreak zenodo.25787663}).
Version~5 adds \Cref{sec:dm} and \Cref{sec:higher2}: the box phase of the deleted moments in
every dimension and for every number of deletions, the second variation in the pair widths,
the asymptotics of $\Lambda_d$ up to relative error $d^{-1/2}$ and a lower bound at the next
scale, the exact value of $\Lambda_5$, the last Ky Fan term, the failure of the rising
factorial for a perturbation on one pair, and the cubic inequality for three groups of caps, every segment joining two distinct points of one group meeting $K$, and for tetrahedral hulls in which $K$ meets an edge or contains a point dividing the hull into four cells in the proportions of $K$, both when $f/k\ge\frac92$, for transverse cuts and for charts with a
common level, with the equality cases for $f/k\ge\frac92$ and, for three single tips,
stability for $f/k\ge12$.  The computations in the proof of \Cref{thm:R5one} are done by the
ancillary script \texttt{rank5\_first\_moment.py}, those of the finite comparison in the
proof of \Cref{thm:three-groups} by \texttt{vd3\_certificate.py} and
\texttt{vd3\_certificate\_check.py}, with the record \texttt{vd3\_certificate\_leaves.json},
and the identities of \Cref{thm:common-level} and \Cref{thm:seven88} by
\texttt{struct\_identities.py}, deposited with this version.  The abstract and the paragraph
``Further results'' describe the sections added in Version~5.  No statement of Version~4 is
changed, and no section, statement or displayed equation of Version~4 is renumbered; the
bibliography adds one reference, so later reference numbers shift by one.

Version~5 appeared on December 30, 2026 (DOI
\href{https://doi.org/10.5281/zenodo.25802438}{10.5281/\allowbreak zenodo.25802438}).
Version~6 adds \Cref{sec:mixjoin,sec:near-box,sec:qset,sec:tet-all}: the inequality for the second mixed volume
of a visibility ideal in every dimension, with its quadratic defect, its diagram and its equality cases; the
cubic inequality near a strictly compatible box, with a stability term, and the contact theorem for a
minimizing guard; the comparison of narrow cuts on $q$ coordinates with the maximum coordinate at the
moments $0<r\le1$ in dimension $q+1$ and at every moment $r>0$ in dimension $q+2$; and the cubic inequality on every tetrahedral hull with an arbitrary convex guard, which
removes the hypotheses of \Cref{thm:tet}.  The exact values in \Cref{rem:mj-false} and in the proof of
\Cref{thm:mixjoin-diagram} are checked by the ancillary script \texttt{mixjoin\_witnesses.py}, those of
\Cref{rem:strict-compat,rem:dim-three} by \texttt{structure\_checks.py}, and the comparisons in the proof of
\Cref{thm:qset} and the values of \Cref{rem:qset-ranges} by \texttt{qset\_cuts.py}; the finite comparison in
the proof of \Cref{thm:tet-all} is the file \texttt{tet\_certificate.js}, with the independent exact replay
\texttt{tet\_certificate\_replay.py} and their outputs; all are deposited with this version.  The abstract is
shortened: it describes the results of Version~6 with their hypotheses and summarizes the earlier versions in
one paragraph; their detailed statements are in this introduction.  A paragraph after
\Cref{cor:mixed-hierarchy} and a sentence after \Cref{thm:tet} now refer to the results of Version~6.  No statement of
Version~5 is changed, and no section, statement or displayed equation of Version~5 is renumbered; the
bibliography adds sixteen references, so later reference numbers shift.

\paragraph{Conventions.}
All regions are closed.  $\area{\cdot}$ is Lebesgue measure.  For vectors
$v,w\in\R^2$, $[v,w]$ is the determinant, and $[v,w]_p=[v-p,w-p]$.  For a
compact convex set $A$, $h_A(x)=\max_{a\in A}a\cdot x$ is its support function;
for a compact set $F$ that is star-shaped about the origin with $0$ in its
interior, $g_F(x)=\inf\{s>0:x\in sF\}$ is its gauge.  We write
$U(K,X)=\bigcup_{v\in X}\conv(K\cup\{v\})$ for the union of the caps of $K$
from a set $X$ of points, and $\sigma(\lambda)=\sum_i\lambda_i$.

\section{Visibility ideals, the cut lattice and free deletion}
\label{sec:ideals}

Throughout this section $K\subset\R^d$, $d\ge2$, is a convex body with
$0\in\intr K$, and $P=K^\circ=\{p:p\cdot x\le1\text{ for all }x\in K\}$ is its
polar body.  Recall $h_P=g_K$ and $g_{K}=h_{K^\circ}$.

\begin{definition}
A \emph{$K$-ideal} is a compact set $F\supseteq K$ such that $[p,x]\subseteq F$
for every $p\in K$ and $x\in F$.
\end{definition}

A $K$-ideal is star-shaped about every point of $K$; in particular its gauge
$g_F$ is defined, positively homogeneous, positive off the origin, and
$F=\{g_F\le1\}$.  Finite unions and intersections of $K$-ideals are $K$-ideals,
and $U(K,X)$ is the smallest $K$-ideal containing $X$.

\subsection{The cut lattice}

For $x\in\R^d$ define the \emph{polar cut}
\[
  J_x=\{p\in\partial P:\ p\cdot x>1\}.
\]

\begin{theorem}[Cut lattice]
\label{thm:cut}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For $x,y\in\R^d$,
        \begin{equation}
          y\in\conv(K\cup\{x\})\iff J_y\subseteq J_x .
          \label{eq:CT1}
        \end{equation}
        Thus the $K$-ideals form a lattice of lower families of polar cuts.
  \item A positively homogeneous function $g:\R^d\to[0,\infty)$ with $g(x)>0$
        for $x\ne0$ is the gauge of a $K$-ideal if and only if
        \begin{equation}
          g(x+y)\le g(x)+h_P(y)\qquad(x,y\in\R^d).
          \label{eq:CT2}
        \end{equation}
        For such $g=g_F$, the gauge of $\conv F$ is the greatest sublinear
        minorant of $g$, and the polar of the kernel of $F$ is the closed convex
        hull of the essential range of $\nabla g$.
  \item For a compact nonempty set $X$,
        \begin{equation}
          g_{U(K,X)}(z)=\min_{v\in X}h_{P\cap\{p:\,p\cdot v\le1\}}(z)
          =\min_{v\in X,\ s\ge0}\bigl\{s+g_K(z-sv)\bigr\}.
          \label{eq:CT3}
        \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) The polar of $\conv(K\cup\{x\})$ is $P_x=P\cap\{p:p\cdot x\le1\}$.  Every
extreme point of $P_x$ lies on $\partial P$: a point of the cutting hyperplane
in $\intr P$ has a relative neighbourhood in that hyperplane inside $P_x$, which
has dimension $d-1\ge1$, so it is not extreme.  Hence $P_x\subseteq
\{p:p\cdot y\le1\}$ if and only if $p\cdot y\le1$ for every $p\in\partial P$
with $p\cdot x\le1$, that is, if and only if $J_y\subseteq J_x$.  By the
bipolar theorem, $P_x\subseteq\{p:p\cdot y\le1\}$ means
$y\in\conv(K\cup\{x\})$.

(b) If $F$ is a $K$-ideal, $x\in\alpha F$ and $y\in\beta K$ with $\alpha,\beta>0$,
then $x+y=(\alpha+\beta)\bigl(\tfrac{\alpha}{\alpha+\beta}\tfrac x\alpha
+\tfrac{\beta}{\alpha+\beta}\tfrac y\beta\bigr)\in(\alpha+\beta)F$, since the
segment from $y/\beta\in K$ to $x/\alpha\in F$ lies in $F$.  Taking infima gives
\eqref{eq:CT2}, because $h_P=g_K$.  Conversely, if $g$ satisfies \eqref{eq:CT2},
put $F=\{g\le1\}$.  By \eqref{eq:CT2},
$\lvert g(x)-g(x')\rvert\le\max\{g_K(x-x'),g_K(x'-x)\}\le\lvert x-x'\rvert/\rho$
when $B(0,\rho)\subseteq K$, so $g$ is continuous; it is positive on the unit
sphere, hence bounded below there, and $F$ is compact.  With $x=sv$,
$y=(1-s)u$, $v\in F$, $u\in K$, $0\le s\le1$, \eqref{eq:CT2} gives
$g(sv+(1-s)u)\le s+(1-s)=1$, which is the segment condition.

The gauge of $\conv F$ is sublinear and at most $g$.  If $m\le g$ is sublinear,
then $\{m\le1\}$ is a closed convex set containing $F$, hence $\conv F$, so
$m\le g_{\conv F}$.  For the last assertion, a convex body $K'$ with $0$ in its
interior is a set of guards of $F$ if and only if $g(x+y)\le g(x)+g_{K'}(y)$
for all $x,y$, by the first part with $K'$ in place of $K$.  Since $g$ is
Lipschitz it is differentiable almost everywhere, and at a point of
differentiability this inequality gives $\nabla g\cdot y\le
g_{K'}(y)=h_{K'^\circ}(y)$ for all $y$, that is, $\nabla g\in K'^\circ$.  Let
$Q$ be the closed convex hull of the essential range of $\nabla g$; it is
bounded, and taking $K'=K(F)$ gives $Q\subseteq K(F)^\circ$.  Mollifications
$g_\eps$ of $g$ have gradients in $Q$, so $g_\eps(x+y)-g_\eps(x)\le h_Q(y)$, and
letting $\eps\to0$ gives $g(x+y)\le g(x)+h_Q(y)$.  If $0\notin Q$, some $y$ has
$q\cdot y<-\eta<0$ for all $q\in Q$, and then $g(ty)\le g(0)-\eta t<0$ for large
$t$, which is absurd; so $0\in Q$, $h_Q=g_{Q^\circ}$, and $Q^\circ$ is a closed
convex set with $0$ in its interior.  Taking $x=0$ shows $Q^\circ\subseteq F$, so
$Q^\circ$ is a convex body, and the inequality shows that $Q^\circ$ is a set of guards.  Hence $Q^\circ\subseteq
K(F)$, so $K(F)^\circ\subseteq Q$, and $K(F)^\circ=Q$.

(c) A point $z$ lies in $\mu\conv(K\cup\{v\})$ if and only if
$z=\mu(1-\theta)u+\mu\theta v$ with $u\in K$ and $\theta\in[0,1]$, that is,
$z-sv\in(\mu-s)K$ for some $s\in[0,\mu]$.  Hence the gauge of the cap is
$\min_{s\ge0}\{s+g_K(z-sv)\}$; it equals the support function of its polar
$P\cap\{p\cdot v\le1\}$.  The gauge of a union of sets that are star-shaped
about $0$ is the minimum of the gauges.
\end{proof}

\begin{remark}
In \eqref{eq:CT1} the order structure is visible: the relation
$J_y\subseteq J_x$ is transitive, every point of $K$ has empty cut and is a
bottom element, and by (a) the cap union $U(K,X)$ is the set of points whose
cut is contained in the cut of some generator.
\end{remark}

\subsection{The free resolution and deletion}

Let $X=(v_1,\ldots,v_N)$ be a finite list with $K\subseteq\conv X$, and write
$V\lambda=\sum_i\lambda_iv_i$ for $\lambda\in\R^N_{\ge0}$.  Define on the
coefficient cone
\[
  b(\lambda)=\bigl(g_K(V\lambda)-\sigma(\lambda)\bigr)_+,\qquad
  (\Dop b)(\lambda)=\min_{1\le i\le N}\ \inf_{0\le s\le\lambda_i}
  b(\lambda-se_i).
\]
The operator $\Dop$ is the \emph{deletion} of one available coordinate: the
selected coordinate may be decreased to any smaller nonnegative value.

\begin{theorem}[Free resolution]
\label{thm:free}
For every $z\in\R^d$,
\begin{equation}
  g_K(z)=\inf_{\substack{V\lambda=z\\ \lambda\ge0}}
           \bigl(\sigma(\lambda)+b(\lambda)\bigr),\qquad
  g_{U(K,X)}(z)=\inf_{\substack{V\lambda=z\\ \lambda\ge0}}
           \bigl(\sigma(\lambda)+\Dop b(\lambda)\bigr).
  \label{eq:CT5}
\end{equation}
If $\Dop$ is replaced by the deletion of at most $j$ coordinates, the second
formula gives the gauge of $\bigcup_{\lvert S\rvert\le j}\conv(K\cup\{v_i:i\in
S\})$.  If moreover the convex hull $C=\conv X$ is triangulated by simplicial
cones from the origin and $V_0$ is the vertex matrix of one chart, then
$g_K(V_0\lambda)=\sigma(\lambda)+b_0(\lambda)$ with $b_0\ge0$ convex and
positively homogeneous on $\R^d_{\ge0}$, and every $K$-ideal $F$ with
$\conv F=C$ satisfies
\begin{equation}
  \sigma\le g_F\circ V_0\le\sigma+\Dop b_0\qquad\text{on }\R^d_{\ge0},
  \label{eq:CT6}
\end{equation}
where $\Dop$ deletes the $d$ coordinates of the chart.
\end{theorem}

\begin{proof}
For $\lambda\ge0$, $\sigma(\lambda)+b(\lambda)=\max\{\sigma(\lambda),
g_K(V\lambda)\}\ge g_K(V\lambda)$.  Conversely $z\in g_K(z)K\subseteq
g_K(z)\conv X$, so $z=V\lambda$ with $\lambda\ge0$ and $\sigma(\lambda)=g_K(z)$,
and then $b(\lambda)=0$.  This proves the first identity.

For the second, if $0\le s\le\lambda_i$ then
\[
  \sigma(\lambda)+b(\lambda-se_i)
   =\max\{\sigma(\lambda),\ s+g_K(z-sv_i)\}\ge s+g_K(z-sv_i)\ge g_{U(K,X)}(z)
\]
by \eqref{eq:CT3}.  Conversely, for $s\ge0$ represent $z-sv_i=V\mu$ with
$\sigma(\mu)=g_K(z-sv_i)$, as above, and put $\lambda=\mu+se_i$.  Then
$V\lambda=z$, $\Dop b(\lambda)\le b(\mu)=0$, and
$\sigma(\lambda)+\Dop b(\lambda)\le s+g_K(z-sv_i)$.  Taking the minimum over
$i$ and $s$ and using \eqref{eq:CT3} proves the second identity.  The version
with at most $j$ deletions is the same computation, using that the gauge of
$\conv(K\cup\{v_i:i\in S\})$ is $\min\{\sum_{i\in S}s_i+g_K(z-\sum_{i\in
S}s_iv_i):s\in\R^S_{\ge0}\}$, which is proved like \eqref{eq:CT3}.

On a chart, $g_C\circ V_0=\sigma$ because the chart vertices lie on one facet
of $C$; $b_0=g_K\circ V_0-\sigma$ is convex and homogeneous, and nonnegative
since $K\subseteq C$.  If $F$ is a $K$-ideal with $\conv F=C$ then $F\subseteq
C$ gives the lower bound in \eqref{eq:CT6}.  The vertices of $C$ belong to $F$,
so $F$ contains their caps; for $z=V_0\lambda$, $0\le s\le\lambda_i$, and $v_i$
the $i$-th chart vertex,
\[
  g_F(z)\le s+g_K(z-sv_i)=s+\sigma(\lambda-se_i)+b_0(\lambda-se_i)
  =\sigma(\lambda)+b_0(\lambda-se_i),
\]
which gives the upper bound.  Restricting the available deletions to the
chart coordinates can only increase the infimum, so \eqref{eq:CT6} holds in the
stated direction; a single chart does not compute the global quotient.
\end{proof}

\section{The two traces and the Lorentzian form}
\label{sec:traces}

\subsection{Volume and boundary traces}

\begin{theorem}[Traces]
\label{thm:traces}
Let $F\subset\R^d$ be compact and star-shaped about $0$, with $0$ in its
interior and continuous gauge.  Then
\begin{equation}
  \area F=\frac1{d!}\int_{\R^d}e^{-g_F(x)}\,dx .
  \label{eq:CT7}
\end{equation}
If $F$ is a polyhedral region and $v$ is a unit vector, then
\begin{equation}
  \frac12\int_{\partial F}\lvert n\cdot v\rvert\,d\mathcal H^{d-1}
  =\int_{v^\perp}\chi\bigl(F\cap(y+\R v)\bigr)\,dy ,
  \label{eq:CT8}
\end{equation}
where $n$ is the outer unit normal and $\chi$ is the Euler characteristic.
\end{theorem}

\begin{proof}
Since $\{g_F\le s\}=sF$ has volume $s^d\area F$, the layer-cake formula gives
$\int e^{-g_F}=\int_0^\infty e^{-s}\area{\{g_F<s\}}\,ds
=\area F\int_0^\infty s^de^{-s}\,ds=d!\area F$.  For \eqref{eq:CT8}, the
projection formula on each facet shows that the left side is half the integral
over $y\in v^\perp$ of the number of transverse boundary crossings of the line
$y+\R v$.  Almost every line meets $F$ in a finite disjoint union of closed
intervals, each contributing two crossings, and the Euler characteristic of
such a union is the number of intervals.
\end{proof}

We now specialize to the plane.  Let $F$ be a simple polygonal region whose
kernel has nonempty interior; more generally, let $F$ be a polygonal
$K$-ideal for a convex polygon $K$ with nonempty interior.  For a unit vector
$n$ and $t\in\R$ let $N_n(t)$ be the number of components of
$F\cap\{x:n\cdot x=t\}$.  Each line meeting $\intr K$ meets $F$ in a single
interval, since a guard on the line sees the whole section.

\begin{theorem}[The Euler companion]
\label{thm:euler}
For $o\in\intr K$ the function
\begin{equation}
  h(n)=n\cdot o+\int_{n\cdot o}^{\infty}N_n(t)\,dt
  \label{eq:CT9}
\end{equation}
does not depend on $o$, and it is the support function of a convex polygon
$S(F)$ whose edges are the boundary edges of $F$ in increasing order of their
outer normals.  That is, $S(F)$ is the convex polygon with the directed edge
length measure of $\partial F$, placed by \eqref{eq:CT9}.  Moreover
$\conv F\subseteq S(F)$, and for polygonal $K$-ideals $F,G$
\[
  S(F\cup G)+S(F\cap G)=S(F)+S(G)\qquad\text{(Minkowski sum)}.
\]
\end{theorem}

\begin{proof}
Independence of $o$: if $o,o'\in\intr K$, every level between $n\cdot o$ and
$n\cdot o'$ meets the segment $[o,o']\subseteq K$, so $N_n=1$ there.  Take
$o=0$.  Fix a generic unit $n$, with no edge perpendicular to $n$ and distinct
vertex heights.  The height $\phi=n\cdot x$ restricted to the boundary is
piecewise linear and its critical points are vertices.  Passing downward
through the height of a boundary local maximum increases $N_n$ by one (a new
interval is born at a convex local maximum, an interval splits at a reflex
one), and passing downward through a local minimum decreases $N_n$ by one.
Since $N_n(t)=0$ for large $t$,
\begin{equation}
  \int_0^\infty N_n(t)\,dt=\sum_{\substack{v\ \text{local max}\\ n\cdot v>0}}
  n\cdot v-\sum_{\substack{v\ \text{local min}\\ n\cdot v>0}}n\cdot v .
  \label{eq:maxmin}
\end{equation}
No boundary local extremum $v$ has height $0$.  Lines at levels near $0$ meet
$\intr K$, so their sections are single intervals.  If $v$ is a convex local
extremum (the polygon near $v$ is the sector between its two edges), then
$F$ meets the level line of $v$ near $v$ only at $v$, which contradicts
$[0,v]\subseteq F$; if $v$ is reflex, the excluded sector at $v$ splits the
sections at nearby levels on its side into two intervals near $v$.  As $n$
rotates through an open arc
containing no edge normal $\pm n_e$, the sets of local maxima and minima and the
signs of their heights do not change, so \eqref{eq:maxmin} is the restriction
of a linear function on that arc.

At $n=n_e$, the outer unit normal of an edge $e=[P,Q]$ traversed from $P$ to
$Q$, we have $Q-P=\ell_e t_e$ with $t_e$ the unit tangent obtained by rotating
$n_e$ by $+\pi/2$, and $n_e\cdot P=n_e\cdot Q>0$ because $0\in\intr K$ and $K$
lies in the inner half-plane of $e$.  For $n=n_\theta$ near $n_e=n_{\theta_e}$,
only $P$ and $Q$ can change type, all heights involved are close to
$n_e\cdot P>0$, and $n\cdot(Q-P)$ has the sign of $\theta-\theta_e$, because
its angular derivative at $\theta_e$ is $t_e\cdot(Q-P)=\ell_e>0$.  (Merge
collinear consecutive edges first, so that the vertices before $P$ and after $Q$
have heights different from that of $P$ at $n_e$; codirected non-adjacent edges
contribute independently.)  Say that the boundary \emph{rises into} $P$ if the vertex before $P$ is lower than $P$ at
$n_e$, and \emph{rises out of} $Q$ if the vertex after $Q$ is higher than $Q$;
otherwise it falls.  The contribution of $\{P,Q\}$ to the right side of
\eqref{eq:maxmin}, before and after $n$ crosses $n_e$ in the positive
direction, is as follows.  Rising into $P$ and falling out of $Q$ (a ridge):
$n\cdot P$ (a maximum at $P$), then $n\cdot Q$.  Falling into $P$ and rising out
of $Q$ (a valley floor): $-n\cdot Q$ (a minimum at $Q$), then $-n\cdot P$.
Rising into $P$ and rising out of $Q$: $n\cdot P-n\cdot Q$, then $0$.  Falling
into $P$ and falling out of $Q$: $0$, then $n\cdot Q-n\cdot P$.  In each case
the right side of \eqref{eq:maxmin} changes by the linear function
$n\cdot(Q-P)$, whose angular derivative at $n_e$ is $\ell_e>0$.  At $n=-n_e$ the edge has negative height and does
not enter \eqref{eq:maxmin}.  Hence $h''+h=\sum_e\ell_e\delta_{n_e}$ in the
sense of measures on the circle, so $h$ is the support function of the convex
polygon with outer normals $n_e$ and edge lengths $\ell_e$ (codirected edges
merged), placed as \eqref{eq:CT9} prescribes.  Since every level up to
$h_{\conv F}(n)$ meets $F$, $h\ge h_{\conv F}$.  Finally, for sections of
$K$-ideals, $\chi(A\cup B)+\chi(A\cap B)=\chi(A)+\chi(B)$, and integration gives
the valuation identity of support functions.
\end{proof}

Up to translation, $S(F)$ is the convex polygon with the same edge vectors as
$\partial F$, the polygon that appears in the rearrangement theorems
of~\cite{BBMP,CharonPierron} recalled after \Cref{lem:reversal}; the content of
\Cref{thm:euler} is its placement \eqref{eq:CT9}, the inclusion
$\conv F\subseteq S(F)$ and the valuation identity.

\begin{remark}
The function $\int_{h_K(n)}^{h_{\conv F}(n)}(N_n(t)-1)\,dt$ equals
$h_{S(F)}(n)-h_{\conv F}(n)$; it is the excess number of section components in
the outer wing in direction $n$.
\end{remark}

\subsection{A positive calibration on cap unions}

Let $K$ be a convex polygon with nonempty interior.  For $x\notin K$ let
$\alpha<\beta$, $\beta-\alpha<\pi$, be the angles of the two tangent normals from
$x$ to $K$, so that $(\alpha,\beta)$ is the set of unit directions $u$ with
$u\cdot x>h_K(u)$; write $n_\theta=(\cos\theta,\sin\theta)$,
$t_\theta=(-\sin\theta,\cos\theta)$, $h_K(\theta)=h_K(n_\theta)$, and
$r_\alpha=t_\alpha\cdot x-h_K'(\alpha)$, $r_\beta=h_K'(\beta)-t_\beta\cdot x$,
the two positive tangent distances.  For $\alpha<\theta<\beta$ put
\begin{equation}
  w_{K,\theta}(x)=\frac{\sin(\beta-\theta)}{\sin(\beta-\alpha)\,r_\alpha}
  +\frac{\sin(\theta-\alpha)}{\sin(\beta-\alpha)\,r_\beta},
  \label{eq:calibration}
\end{equation}
and $w_{K,\theta}(x)=0$ otherwise.

\begin{proposition}[Calibration]
\label{prop:calibration}
For every $v\notin K$ and every $\theta$,
$\int_{\conv(K\cup\{v\})\setminus K}w_{K,\theta}\,dx=(n_\theta\cdot
v-h_K(\theta))_+$.  For every finite set $X$,
\[
  h_{S(U(K,X))}(n_\theta)=h_K(\theta)+\int_{U(K,X)\setminus K}w_{K,\theta}\,dx .
\]
In particular the Euler companion is monotone on finite cap unions over a common
$K$, and the support difference of the companions of two nested finite cap unions
is the integral of the calibration over their difference.
\end{proposition}

\begin{proof}
Let $x(\alpha,\beta)$ be the intersection of the supporting lines of $K$ with
normals $n_\alpha,n_\beta$, and $G(\alpha,\beta)=n_\theta\cdot
x(\alpha,\beta)-h_K(\theta)$.  Differentiating $n_\alpha\cdot x=h_K(\alpha)$ and
$n_\beta\cdot x=h_K(\beta)$ gives $x_\alpha=r_\alpha t_\beta/\sin(\beta-\alpha)$
and $x_\beta=r_\beta t_\alpha/\sin(\beta-\alpha)$, so the map has Jacobian
$r_\alpha r_\beta/\sin(\beta-\alpha)$ and
\[
  -\partial_\alpha\partial_\beta G=\frac{r_\beta\sin(\beta-\theta)
  +r_\alpha\sin(\theta-\alpha)}{\sin^2(\beta-\alpha)}\ge0,
\]
which is \eqref{eq:calibration} times the Jacobian (split the angles at the
normals of $K$).  By \eqref{eq:CT1}, $x\mapsto(\alpha,\beta)$ maps
$\conv(K\cup\{v\})\setminus K$ onto the pairs with $\alpha_v\le\alpha<\beta\le
\beta_v$, up to null sets.  Integrating over the rectangle
$[\alpha_v,\theta]\times[\theta,\beta_v]$ and using $G=0$ when $\alpha=\theta$ or
$\beta=\theta$ gives $G(\alpha_v,\beta_v)=n_\theta\cdot v-h_K(\theta)$ for
$\theta\in(\alpha_v,\beta_v)$, and $0$ otherwise.  A cap is convex, so its
companion is itself, with support $h_K+(n\cdot v-h_K)_+$.  Two cuts of length less
than $\pi$ meet in one arc, so an intersection of caps is a cap or $K$; both
sides of the second identity are valuations on finite cap unions
(\Cref{thm:euler}), and inclusion--exclusion proves it.
\end{proof}

\subsection{The Lorentzian mixed-area form}

For $2\pi$-periodic absolutely continuous functions $b,c$ with square-integrable
derivatives put
\[
  \Vf(b,c)=\frac12\int_0^{2\pi}\bigl(bc-b'c'\bigr)\,d\theta .
\]
For support functions of planar convex bodies $A,B$ (as functions of the angle
of $n=(\cos\theta,\sin\theta)$), $\Vf(h_A,h_B)=V(A,B)$ is the mixed area, with
$V(A,A)=\area A$; see~\cite[Theorem~5.1.7]{Schneider}.  We recall the proof.
For a convex polygon $B$ with nonempty interior, edge lengths $\ell_e$ and outer
normals $n_e=n_{\theta_e}$, and any planar convex body $A$,
\begin{equation}
  2V(A,B)=\sum_e\ell_e\,h_A(n_e)
  \label{eq:support-formula}
\end{equation}
by~\cite[Lemma~2.1, eq.~(7), p.~3]{BakerC1}.  On each arc between consecutive
normal angles of $B$, $h_B(\theta)=v\cdot n_\theta$ for a vertex $v$, so
$h_B''+h_B=0$ there; at $\theta_e$, for the edge $e=[v^-,v^+]$ traversed
counterclockwise, $h_B'$ jumps by $(v^+-v^-)\cdot t_{\theta_e}=\ell_e$, where
$t_\theta=(-\sin\theta,\cos\theta)$.  Hence $h_B\,d\theta+d(h_B')=
\sum_e\ell_e\delta_{\theta_e}$ as measures.  Since $h_A$ is Lipschitz and $h_B'$
has bounded variation, one integration by parts on the circle gives
$\Vf(h_A,h_B)=\frac12\int h_A\,(h_B\,d\theta+d(h_B'))=\frac12\sum_e\ell_e
h_A(n_e)=V(A,B)$.  For general $A,B$ take convex polygons $A_n\to A$ and
$B_n\to B$ with nonempty interiors in the Hausdorff metric.  Then
$V(A_n,B_n)\to V(A,B)$, since $2V(A,B)=\area{A+B}-\area A-\area B$; $h_{A_n}\to
h_A$ uniformly; and $h_{A_n}'(\theta)=x_n(\theta)\cdot t_\theta$, with
$x_n(\theta)$ a support point of $A_n$ in the direction $n_\theta$, converges to
$h_A'(\theta)$ at every $\theta$ at which $A$ has a unique support point, which
is all but countably many $\theta$.  These derivatives are uniformly bounded, so
$h_{A_n}'\to h_A'$ in $L^2$, likewise for $B$, and
$\Vf(h_{A_n},h_{B_n})\to\Vf(h_A,h_B)$.

\begin{proposition}[Lorentzian signature]
\label{prop:lorentz}
In Fourier coordinates $b=b_0+\sum_{j\ge1}(b_j\cos j\theta+\tilde b_j\sin
j\theta)$,
\begin{equation}
  \Vf(b,b)=\pi b_0^2-\frac\pi2\sum_{j\ge2}(j^2-1)\bigl(b_j^2+\tilde b_j^2\bigr).
  \label{eq:fourier}
\end{equation}
The first harmonics, which are the support functions of points, span the
kernel of $\Vf$.  If $\Vf(u,u)>0$ and $\Vf(r,u)=0$ then $\Vf(r,r)\le0$, with
equality if and only if $r$ is a first harmonic.  In particular
$V(A,B)^2\ge\area A\area B$ for planar convex bodies, with equality for
$\area A>0$ if and only if $B$ is homothetic to $A$ or a point.
\end{proposition}

\begin{proof}
\eqref{eq:fourier} is Parseval's identity applied to $b$ and $b'$: the constant
contributes $\frac12\cdot2\pi b_0^2$, and the $j$-th harmonic contributes
$\frac12\pi(1-j^2)(b_j^2+\tilde b_j^2)$.  Write $N(b)=\frac12\sum_{j\ge2}
(j^2-1)(b_j^2+\tilde b_j^2)$ and let $\inner\cdot\cdot_N$ be the associated
semi-inner product, so that $\Vf(b,c)=\pi(b_0c_0-\inner bc_N)$.  If
$\Vf(u,u)>0$ then $u_0^2>N(u)\ge0$.  If $\Vf(r,u)=0$, then $r_0u_0=\inner
ru_N\le\sqrt{N(r)N(u)}$.  When $N(r)=0$ this forces $r_0=0$ and $r$ is a first
harmonic.  Otherwise $r_0^2\le N(r)N(u)/u_0^2<N(r)$ and $\Vf(r,r)<0$.  For the
mixed-area inequality take $u=h_A$ and $r=h_B-(V(A,B)/\area A)h_A$; then
$\Vf(r,u)=0$ and $0\ge\Vf(r,r)=\area B-V(A,B)^2/\area A$, with equality exactly
when $r$ is linear.
\end{proof}

\section{The kernel--hull inequality and its equality fans}
\label{sec:C1}

Throughout this section $F$ is a simple polygonal region and $K\subseteq
K(F)$ is a convex polygon with nonempty interior (a \emph{prescribed guard});
$o\in\intr K$ is placed at the origin.  We use the hull $C=\conv F$ and write
$S=S(F)$.  If $C$ has vertices $A_1,\ldots,A_m$ in counterclockwise order, they
occur in this order on $\partial F$; the boundary arc of $F$ from $A_i$ to
$A_{i+1}$ is a \emph{pocket} (possibly a single edge).

\begin{lemma}[Half-plane description of the kernel]
\label{lem:halfplanes}
For a simple polygonal region $F$, the kernel $K(F)$ is the intersection of the
closed inner half-planes $H_e$ of the boundary edges $e$.
\end{lemma}

\begin{proof}
If $p\in K(F)$ and $n_e\cdot(p-x)>0$ for a point $x$ in the relative interior of
an edge $e$ with outer normal $n_e$, the points of $[p,x]$ near $x$ lie outside
$F$; so $p\in H_e$.  Conversely let $p\in\bigcap_eH_e$, and let $x\in\intr F$
be such that $[x,p)$ contains no vertex and $[x,p]$ lies on no edge line; such $x$ are
dense in $F$.  If $[x,p]\not\subseteq F$, let $y$ be the first point of the
segment from $x$ towards $p$ outside $\intr F$.  It lies in the relative interior
of an edge $e$ and the segment crosses $e$ from inside to outside, so
$n_e\cdot(p-x)>0$ and $n_e\cdot p>n_e\cdot y$, that is, $p\notin H_e$.  Hence
$[x,p]\subseteq F$ for a dense set of $x\in F$, and by closedness for all $x\in
F$; in particular $p\in F$ and $p\in K(F)$.
\end{proof}

\begin{lemma}[Reversal]
\label{lem:reversal}
Reverse the order of the edge vectors in every pocket, keeping the initial
point $A_i$.  The resulting closed walk $W$ lies in $S$ and has signed area
$2c-f$.  With $\ell_e$, $n_e$ the lengths and outer unit normals of the edges
of $F$ and $x_e^r$ any point of the corresponding edge of $W$,
\begin{equation}
  \area S-(2c-f)=\frac12\sum_e\ell_e\,g_e,\qquad
  g_e=h_S(n_e)-n_e\cdot x^r_e\ \ge0 .
  \label{eq:reversal}
\end{equation}
\end{lemma}

\begin{proof}
The point of $W$ corresponding to a point $x$ of the pocket from $A$ to $B$ is
$y=A+B-x$.  Fix a unit $n$.  If $n\cdot y\le\max(n\cdot A,n\cdot B)$ then
$n\cdot y\le h_C(n)\le h_S(n)$.  Otherwise $\min(n\cdot A,n\cdot B)>s\defeq
n\cdot x$.  The pocket lies in the triangle $\conv\{0,A,B\}$, since the
boundary of $F$ is radial about the guard $0$; hence $s\ge\min(0,n\cdot A,
n\cdot B)$, and therefore $s\ge0$.  The complementary boundary arc contains a
point of negative height.  So for every regular level $t\in(s,\min(n\cdot
A,n\cdot B))$ the pocket crosses the level at least twice and the complementary
arc at least twice, and $N_n(t)\ge2$; while $N_n(t)\ge1$ for $0\le t<
\max(n\cdot A,n\cdot B)$.  By \eqref{eq:CT9} with $o=0$,
\[
  h_S(n)\ge\max(n\cdot A,n\cdot B)+\min(n\cdot A,n\cdot B)-s=n\cdot y .
\]
Thus $W\subseteq S$.  The point reflection $x\mapsto A+B-x$ turns the pocket,
which lies inside the chord $[A,B]$ and cuts off area $p_i$ from $C$, into an
arc outside the chord enclosing signed area $p_i$; hence the signed area of $W$
is $c+\sum_ip_i=c+(c-f)$.  The edges of $W$ have the same direction vectors as
those of $F$, so the shoelace formula gives signed area
$\frac12\sum_e\ell_en_e\cdot x_e^r$, while $\area
S=\frac12\sum_e\ell_eh_S(n_e)$ because $S$ has the same edge vectors.  This
proves \eqref{eq:reversal}, and $g_e\ge0$ because $W\subseteq S$.
\end{proof}

No search over edge permutations and no equality theorem for maximizing
permutations is used here.  The rearrangement theorems of
B\"or\"oczky--B\'ar\'any--Makai--Pach~\cite[Theorem~2$''$]{BBMP} and
Charon--Pierron~\cite[Lemma~4.3 and Theorem~4.4]{CharonPierron}, which bound the
signed area of a closed polygonal walk by the area of the convex polygon with the
same edge vectors, applied to the walk $W$ of \Cref{lem:reversal}, give other
routes to the inequality $\area S\ge2c-f$; the trace supplies the
placement of $S$ as well.

\begin{theorem}[Three-defect identity]
\label{thm:three-defect}
Let $k=\area K>0$, $L=V(K,S)$ and $r=h_S-(L/k)h_K$.  Then $L\le f$,
$\Vf(r,h_K)=0$, $\Vf(r,r)\le0$, and
\begin{equation}
  f^2+kf-2kc=(f-L)(f+L)+k\bigl(-\Vf(r,r)\bigr)+\frac k2\sum_e\ell_e g_e .
  \label{eq:three-defect}
\end{equation}
In particular \eqref{eq:C1} holds for every simple polygonal region, and more
generally $f^2+\area Kf-2\area Kc\ge0$ for every convex $K\subseteq K(F)$.
\end{theorem}

\begin{proof}
By \eqref{eq:reversal}, $2c=\area S+f-T$ with $T=\frac12\sum\ell_eg_e$, so
$f^2+kf-2kc=f^2-k\area S+kT$.  Expanding $\area S=\Vf(h_S,h_S)$ with
$h_S=r+(L/k)h_K$ and $\Vf(r,h_K)=L-(L/k)k=0$ gives $\area S=\Vf(r,r)+L^2/k$,
whence \eqref{eq:three-defect}.  By \Cref{prop:lorentz}, $\Vf(r,r)\le0$.  For
$L\le f$: the mixed-area support formula~\cite[Lemma~2.1]{BakerC1}, in the
form \eqref{eq:support-formula}, gives $2V(K,S)=\sum_e\ell_eh_K(n_e)$, since
$S$ has the edge vectors of $F$,
and the shoelace formula gives $2f=\sum_e\ell_en_e\cdot x_e$ for points $x_e$
of the edges of $F$.  By \Cref{lem:halfplanes}, $K\subseteq K(F)\subseteq H_e$,
so $h_K(n_e)\le n_e\cdot x_e$ and $L\le f$.  If $k=0$, \eqref{eq:C1} reads
$f^2\ge0$.  The prescribed-guard form follows from the same identity applied to
$K$, or from the actual-kernel form, since $f^2+kf-2kc$ decreases in $k$.
\end{proof}

The three terms measure three different failures: of the original boundary to be
tangent to the guard, of $S$ to be homothetic to $K$ (a squared distance in the
negative part of the Lorentzian form), and of the reversed boundary to use the
supporting lines of $S$.

\subsection{Equality fans}

\begin{lemma}[Two-coordinate deletion]
\label{lem:two-coord}
Let $h\ge0$ be convex and positively homogeneous on $\R^2_{\ge0}$, and put
$c_1=\inf_{v\ge0}h(1,v)$, $c_2=\inf_{v\ge0}h(v,1)$.  Then
$\Dop h(x,y)=\min\{c_1x,c_2y\}$.
\end{lemma}

\begin{proof}
Deleting the second coordinate gives
$\inf_{0\le y'\le y}h(x,y')\ge c_1x$, since $h(x,y')=xh(1,y'/x)$ for $x>0$; and
deleting the first gives at least $c_2y$.  So $\Dop h\ge\min\{c_1x,c_2y\}$.  If
$x=0$ or $y=0$, deleting the other coordinate to $0$ gives $\Dop h(x,y)\le
h(0,0)=0$.  Let $x,y>0$.

Suppose first $c_2>0$ and $c_1x\le c_2y$.  Put $\phi(v)=h(1,v)$; it is convex and
finite on $[0,\infty)$, hence continuous on $(0,\infty)$, and $\phi(v)=
vh(1/v,1)\ge c_2v$ for $v>0$.  For $0\le v\le y/x$ the deletion of the second
coordinate to $vx$ is available, so $\Dop h(x,y)\le x\phi(v)$, and it suffices
that $\inf_{[0,y/x]}\phi=c_1$.  Take $v_k\ge0$ with $\phi(v_k)\to c_1$.  If
$v_k>y/x$ for infinitely many $k$, then along them $c_2v_k\le\phi(v_k)\to c_1\le
c_2y/x$, so $v_k\to y/x$, and continuity at $y/x>0$ gives $\phi(y/x)=c_1$;
otherwise infinitely many $v_k$ lie in $[0,y/x]$.  Either way $\Dop h(x,y)\le
c_1x$.  The case $c_1>0$, $c_2y\le c_1x$ is symmetric.

In general put $h_\eps=h+\eps(x+y)$ with $\eps>0$.  Its constants satisfy
$c_i(h_\eps)\ge\eps>0$ and $c_i(h_\eps)\to c_i(h)$ as $\eps\to0$, since
$c_1(h)\le c_1(h_\eps)\le h(1,v)+\eps(1+v)$ for every $v$, and likewise for
$c_2$.  By the case just proved and $h\le h_\eps$,
$\Dop h(x,y)\le\Dop h_\eps(x,y)=\min\{c_1(h_\eps)x,c_2(h_\eps)y\}$, and letting
$\eps\to0$ gives $\Dop h\le\min\{c_1x,c_2y\}$.
\end{proof}

\begin{proposition}[Equality fans]
\label{prop:fans}
A simple polygonal region $E$ satisfies $D=0$ if and only if it is convex, or
there are a convex polygon $C'$ with vertices $A_1,\ldots,A_m$ in
counterclockwise order, a point $P'\in C'$ and a ratio $0<R'<1$ such that:
every gap $[A_i,A_{i+1}]$ with $[A_i,A_{i+1}]_{P'}>0$ is replaced by the two legs
through the notch
\begin{equation}
  M_i=P'+\frac{R'}{1+R'}\bigl(A_i+A_{i+1}-2P'\bigr),
  \label{eq:notch}
\end{equation}
the remaining (radial) gaps are kept straight, and at every vertex $Y=A_i$ whose
two incident determinants $d=[A_{i-1},Y]_{P'}$, $g=[Y,A_{i+1}]_{P'}$ are positive,
\begin{equation}
  [A_{i-1},A_{i+1}]_{P'}\le R'\bigl([A_{i-1},Y]_{P'}+[Y,A_{i+1}]_{P'}\bigr).
  \label{eq:wall}
\end{equation}
In that case the reflected polygon $Y'$, obtained by replacing each notch
$M_i$ by $T_i=P'+(A_i+A_{i+1}-2P')/(1+R')$, is convex, and
\begin{equation}
  K(E)=P'+R'(Y'-P'),\qquad \area{Y'}=\frac{2\area{C'}}{1+R'},\qquad
  \area E=\frac{2R'}{1+R'}\area{C'},\qquad \area{K(E)}=R'\area E .
  \label{eq:fan-areas}
\end{equation}
The wall \eqref{eq:wall} at $Y$ holds if and only if there is a linear form $n$
with $n\cdot(Y-P')=1$ and $n\cdot(V-P')\le R'$ for both neighbours $V$ of $Y$;
on a convex list this is equivalent to
\begin{equation}
  n\cdot(Y-P')=1,\qquad n\cdot(V-P')\le R'\quad\text{for every other vertex }V,
  \label{eq:certificate}
\end{equation}
so the certificate survives the omission of other vertices.
\end{proposition}

\begin{proof}
Suppose $D=0$.  Then $k>0$.  The union $U$ of the caps of $K(E)$ from the
vertices of $C_E=\conv E$ is a polygonal region contained in $E$ with the same
hull and with $K(E)$ as a prescribed guard.  By the prescribed-guard form of
\Cref{thm:three-defect}, $\area U^2+k\area U-2kc\ge0$, and since
$t\mapsto t^2+kt-2kc$ is strictly increasing on $t\ge0$, $\area U\ge\area E$.
Both regions are regular closed and $U\subseteq E$, so $U=E$.

We determine $U$ in the sector of a gap.  Write $K_E=K(E)$; it is a convex
polygon by \Cref{lem:halfplanes}.  Let $A=A_i$ and $D=A_{i+1}$ be consecutive
hull vertices, take a point of $\intr K_E$ as the origin, and let
$\Sigma=\{xA+yD:x,y\ge0\}$ be the closed sector.  Then $[A,D]>0$, the chord
line $\{x+y=1\}$ supports $C_E$, and so $C_E\cap\Sigma$ is the triangle
$T=\conv\{0,A,D\}$ and $C_E\cap\partial\Sigma=[0,A]\cup[0,D]$.  Write
$\mathrm{cap}(v)=\conv(K_E\cup\{v\})$.

\emph{Only the caps of $A$ and $D$ meet $\Sigma$.}  Let $v$ be another hull
vertex and $z\in\Sigma\cap\mathrm{cap}(v)$, so $z\in[v,u]$ for some $u\in K_E$.
The point $v$ is not in $\Sigma$: $C_E\cap\Sigma=T$, and the only vertices of
$C_E$ in $T$ are $A$ and $D$, since $0\in\intr C_E$.  Hence the segment
$[v,z]$ meets $\partial\Sigma$ at a point $q$, and $q\in C_E$ lies in $[0,A]$
or in $[0,D]$, say in $[0,A]$.  Since $q\in[v,z]$ and
$z\in[v,u]$, we have $z\in[q,u]$.  Both $q\in[0,A]$ and $u$ lie in the convex
set $\mathrm{cap}(A)$, because $0\in K_E$.  So $z\in\mathrm{cap}(A)$, and
$U\cap\Sigma=(\mathrm{cap}(A)\cup\mathrm{cap}(D))\cap\Sigma$.

\emph{The two legs.}  The boundary of the convex polygon $\mathrm{cap}(A)$,
traversed counterclockwise about $0$ from $A$, begins with an edge $[A,t_A]$,
$t_A\in K_E$; let $\ell_A$ be its line.  Likewise let $[t_D,D]$,
$t_D\in K_E$, be the edge of $\mathrm{cap}(D)$ that ends at $D$, with line
$\ell_D$.  Both lines support the caps, hence $K_E$, and $0$ lies strictly on
their inner sides.  If $\ell_A$ passes through $D$, it is the chord line, $t_A$
lies on the chord, and $[t_A,D]$ lies in $\mathrm{cap}(D)$; then
$T=\conv\{0,A,t_A\}\cup\conv\{0,t_A,D\}\subseteq U$, and the gap is the straight
chord.  Otherwise $t_A$ has a positive $D$-coordinate and, by
$x+y\le1$ on $C_E$, an $A$-coordinate less than $1$, so $\ell_A$ meets the
segment $[0,D]$ at a point $q_A\ne0,D$; likewise $\ell_D$ meets $[0,A]$ at a
point $q_D\ne0,A$.  The segments $[A,q_A]$ and $[D,q_D]$ join two vertices of
$T$ to interior points of the opposite sides, so they cross at a point $M$ in
the interior of $T$, and $M=\ell_A\cap\ell_D$.  The point $A$ lies on the
closed outer side of $\ell_D$ (beyond $q_D$ on the ray through $A$), and
$t_A\in K_E$ lies on its inner side; so $M\in[A,t_A]\subseteq\mathrm{cap}(A)$.
In the same way $M\in[t_D,D]\subseteq\mathrm{cap}(D)$.  By convexity of the
caps,
\[
  \conv\{0,A,M\}\subseteq\mathrm{cap}(A),\qquad
  \conv\{0,M,D\}\subseteq\mathrm{cap}(D).
\]
Conversely $\mathrm{cap}(A)$ lies on the inner side of $\ell_A$, so
\[
  \mathrm{cap}(A)\cap\Sigma\subseteq T\cap\{\text{inner side of }\ell_A\}
  =\conv\{0,A,q_A\}=\conv\{0,A,M\}\cup\conv\{0,M,q_A\},
\]
and
$\conv\{0,M,q_A\}\subseteq\conv\{0,M,D\}$ because $q_A\in[0,D]$; similarly
$\mathrm{cap}(D)\cap\Sigma\subseteq\conv\{0,A,M\}\cup\conv\{0,M,D\}$.  Hence
\[
  U\cap\Sigma=\conv\{0,A,M\}\cup\conv\{0,M,D\}.
\]
So the gap boundary of $U$ is either the straight chord $[A,D]$, when $K_E$
meets it, or the two legs $[A,M]$ and $[M,D]$, which meet at one notch $M$ and
lie on supporting lines of $K_E$.  (The one-chart bound \eqref{eq:CT6} gives
only the inclusion of $\{x+y+\Dop h\le1\}$ in $U$ when the guard gauge is
written $x+y+h$ on $\Sigma$; the cap of $A$ may reach points of $\Sigma$ through
points of $K_E$ outside $\Sigma$, so the argument above works with the caps
themselves.)

Equality in \eqref{eq:three-defect} forces $L=f$, $\Vf(r,r)=0$ and $g_e=0$ for
every edge.  By \Cref{prop:lorentz}, $K(E)=w+R'S$ with $R'=k/f$; since the
reversed walk lies in $S$ with every edge on the corresponding supporting line
and has the full area of $S$, it traverses $\partial S$ once.  If $R'=1$ then
$c=f$ and $E$ is convex.  Otherwise $P'=w/(1-R')$ is the centre of the
homothety, and $P'\in K(E)$ because the contraction $x\mapsto w+R'x$ maps
$S\supseteq K(E)$ into $K(E)$.  At a notched gap $A,M,D$ the reversed apex is
$T=A+D-M$, and the supporting lines at $T$ correspond to those at $M$, so
$M=P'+R'(T-P')$; solving gives \eqref{eq:notch} and the stated $T$.  A straight
gap has a common supporting line of $K(E)$ and $S$ through the centre, so it is
radial.

With $P'=0$, the reflected polygon turns at a tip $Y$ by the determinant
\[
  \Bigl[\tfrac{R'Y-X}{1+R'},\tfrac{Z-R'Y}{1+R'}\Bigr]
  =\frac{R'(d+g)-[X,Z]}{(1+R')^2},
\]
where $X,Z$ are the neighbours; at an inserted apex the turn is
$(1-R')[A,D]/(1+R')>0$.  Hence the reflected polygon is convex exactly when
\eqref{eq:wall} holds at every two-positive tip.  For the form
$n(v)=[X-Z,v]/(d+g)$ one has $n(Y)=1$ and $n(X)=n(Z)=[X,Z]/(d+g)$; conversely
$gX+dZ=[X,Z]Y$, so any $n$ with $n(Y)=1$, $n(X),n(Z)\le R'$ gives \eqref{eq:wall}.
On a convex cyclic list with a strict maximum of a linear form at $Y$, the next
largest value occurs at a neighbour of $Y$, which gives \eqref{eq:certificate}.

Conversely, given $C',P',R'$ with \eqref{eq:wall}, the reflected list is convex
and positively ordered.  The leg $[A,M]$ is parallel to the reflected leg
$[T,D]$ and passes through $M=P'+R'(T-P')$, and radial gaps lie on lines
through $P'$; so the original inner half-planes are the images of the reflected
ones under the contraction by $R'$ about $P'$, and \Cref{lem:halfplanes} gives
$K(E)=P'+R'(Y'-P')$.  In each nonradial sector the two triangles with third
vertices $P'$ and the notch each have the fraction $R'/(1+R')$ of the sector of
$C'$, and radial gaps have zero sector area; this gives \eqref{eq:fan-areas}
and $D=\area E(\area E(1+R')-2R'\area{C'})=0$.
\end{proof}

\begin{remark}
\label{rem:sector-gauge}
In a nonradial sector about $P'$, with $L_1,L_2$ the nonnegative linear
coordinates of a direction in the basis of the two tips, the reciprocal radii
of the hull and of $E$ are
\begin{equation}
  u=L_1+L_2,\qquad g=u+\beta'\min(L_1,L_2),\qquad \beta'=\frac1{R'}-1,
  \label{eq:sector-gauge}
\end{equation}
and the notch is $M=(1-\tau')(A+D)/2+\tau'P'$ with $\tau'=(1-R')/(1+R')$.  In
the coefficient coordinates of the sector the three bodies are
$\sigma\le1$ (hull), $\sigma+(t-1)\max(\lambda_1,\lambda_2)\le1$ (kernel) and
$\sigma+(t-1)\min(\lambda_1,\lambda_2)\le1$ (fan), with $t=1/R'$: equality is
the deletion of one available coefficient, since by \Cref{lem:two-coord}
(with $c_1=c_2=t-1$) the deletion of $(t-1)\max(\lambda_1,\lambda_2)$ is
$(t-1)\min(\lambda_1,\lambda_2)$.  Taking a triangle, the centre at a
vertex and one notch on the opposite side gives equality for every
$R'\in(0,1)$, so the factor two in \eqref{eq:C1} is sharp.
\end{remark}

\section{The local law}
\label{sec:local}

For $d\ge2$ and $t>1$ let
\[
  M_d(t)=\sup\Bigl\{\frac{\area{\conv F}}{\area K}:\ K\subset\R^d
  \text{ a convex body},\ F\text{ a }K\text{-ideal},\ \area F=t\area K\Bigr\},
\]
\[
  \Lambda_d=\limsup_{t\downarrow1}\frac{M_d(t)-1}{t-1}.
\]
Let $X=(X_1,\ldots,X_n)$ be independent standard exponential variables and,
for $r>0$,
\begin{equation}
  R_{n,r}=\sup_h\frac{\E(\Dop h(X))^r}{\E h(X)^r},
  \label{eq:Rnr}
\end{equation}
the supremum over convex, positively homogeneous, nonnegative $h$ on the closed
orthant $\R^n_{\ge0}$ with $\E h(X)^r>0$, where $\Dop h(\lambda)=\min_i\inf_{0\le
s\le\lambda_i}h(\lambda-se_i)$.  On the open orthant a convex $h$ agrees with its
closure $\operatorname{cl}h$, the lower semicontinuous hull of the extension of
$h$ by $+\infty$ off the closed orthant, since $h$ is continuous on the open
orthant, being convex and finite there~\cite[Theorems~10.1 and~7.4]{Rockafellar}.
The
function $\operatorname{cl}h$ is again convex, positively homogeneous and
nonnegative, it satisfies $\operatorname{cl}h\le h$ on the closed orthant, and it
is continuous there: it is lower semicontinuous, and upper semicontinuous
relative to the closed orthant, which is locally
simplicial~\cite[Theorem~10.2]{Rockafellar}; see also~\cite[Theorem~2]{GKR}.
Moreover $\Dop(\operatorname{cl}h)=\Dop h$ on the open orthant: for $\lambda$
there the points $\lambda-se_i$ with $0\le s<\lambda_i$ lie in the open orthant,
and at $s=\lambda_i$ the value of $h$ is at least that of $\operatorname{cl}h$,
which is the limit of the values at $s<\lambda_i$; so the endpoint lowers
neither infimum.  Since $X$ lies in the open orthant almost surely, the supremum
in \eqref{eq:Rnr} may be taken over continuous $h$, and we do so below.

\begin{lemma}[Moment bound]
\label{lem:moment-bound}
For $n\ge2$ and $r\ge1$, $0<R_{n,r}\le(n-1)/(n+r-1)$.  The supremum in
\eqref{eq:Rnr} for $r=1$ may be taken over symmetric $h$.
\end{lemma}

\begin{proof}
Symmetrization: for $r\ge1$ put $\bar h=(\frac1{n!}\sum_\pi h(\pi x)^r)^{1/r}$,
which is convex and homogeneous by Minkowski's inequality in $\ell^r$.  Since a
minimum of a sum is at least the sum of the minima, $(\Dop\bar h)^r\ge
\frac1{n!}\sum_\pi(\Dop h\circ\pi)^r$, while $\E\bar h^r=\E h^r$ and
$\E(\Dop h\circ\pi)^r=\E(\Dop h)^r$ by exchangeability.  So $\bar h$ has at least
the ratio of $h$.

Let $h$ be symmetric and order $x_1\ge x_2\ge\cdots\ge x_n$.  Put
$x^*=(x_2,x_2,x_3,\ldots,x_n)$, $h_*=h(x^*)$, $T=2x_2+x_3+\cdots+x_n$,
$U=x_1-x_2$.  Reducing the largest coordinate to $x_2$ gives $\Dop h\le h_*$.
Let $\gamma$ be a subgradient of $h$ at $x^*$ with $\gamma_1=\gamma_2$ (average a
subgradient with its transpose).  For a symmetric convex function, swapping two
coordinates and using monotonicity of the subdifferential gives
$(\gamma_i-\gamma_j)(x^*_i-x^*_j)\ge0$.  Almost surely the coordinates are
distinct (ties have probability zero), so $x^*_2>x^*_j$ for $j\ge3$ and
$\gamma_1=\gamma_2\ge\gamma_j$ for all $j$; and $\gamma\cdot x^*=h_*$ by
homogeneity.  Hence $h_*\le\gamma_1T$ and
$h(x)\ge h_*+\gamma_1U\ge h_*(1+U/T)$.  For the order statistics of $n$
exponentials, $U$ is a standard exponential independent of $(x_2,\ldots,x_n)$,
whose density is proportional to $e^{-T}$ on its cone; so $T$ has the Gamma$(n-1)$
law and is independent of $x^*/T$.  Writing $h_*=T\,b(x^*/T)$,
\[
  \frac{\E(\Dop h)^r}{\E h^r}\le\frac{\E T^r\,\E b^r}{\E(T+U)^r\,\E b^r}
  =\frac{\Gamma(n-1+r)\Gamma(n)}{\Gamma(n-1)\Gamma(n+r)}=\frac{n-1}{n+r-1}.
\]
Positivity follows from $h=\max_ix_i$, for which $\Dop h$ is the second largest
coordinate.
\end{proof}

\begin{theorem}[Local law]
\label{thm:local}
For every $d\ge2$ the upper limit defining $\Lambda_d$ is a limit, and
\begin{equation}
  \Lambda_d=\frac1{1-R_{d,1}} .
  \label{eq:LS}
\end{equation}
Moreover $R_{2,1}=1/3$ and $R_{3,1}=5/11$, both attained by $h=\max_ix_i$, so
\[
  \Lambda_2=\frac32,\qquad \Lambda_3=\frac{11}6 .
\]
\end{theorem}

\begin{proof}
\emph{Upper bound.}  Let $F$ be a $K$-ideal with $\area F=t\area K$.  All ratios
are affine invariant, so by John's theorem~\cite{John}, in the form
of~\cite[Theorem~1, p.~1]{Howard}, we may assume $B\subseteq K\subseteq dB$ for
the unit ball $B$.  (The factor $d$ also follows from the contact form
of~\cite[Theorem~3.1]{Ball}: if $B$ is the largest ellipsoid in $K$, there are
contact points $u_i\in\partial K\cap\partial B$ and weights $c_i>0$ with
$\sum_ic_iu_i=0$ and $\sum_ic_i\inner x{u_i}^2=\lvert x\rvert^2$ for all $x$, so
$\sum_ic_i=d$ by taking traces.  For $x\in K$ put $t_i=\inner x{u_i}$; then
$t_i\le1$, because the tangent hyperplane of $B$ at $u_i$ supports $K$, and
$t_i\ge-\lvert x\rvert$, while $\sum_ic_it_i=0$ and $\sum_ic_it_i^2=\lvert
x\rvert^2$; hence $0\le\sum_ic_i(1-t_i)(t_i+\lvert x\rvert)
=d\lvert x\rvert-\lvert x\rvert^2$, and $\lvert x\rvert\le d$.)
If $x\in F$ is at distance $s>0$ from $K$, separate it from $K$ by the
supporting hyperplane at its nearest point; the homothetic copy
$(1-\lambda)x+\lambda B$ with $\lambda=s/(2(d+s+1))$ lies in $\conv(K\cup\{x\})
\subseteq F$ and outside $K$, since $h_K\le d$.  Hence $\lambda^d\area B\le
\area{F\setminus K}=(t-1)\area K\le(t-1)d^d\area B$, so
$s\le4d(d+1)(t-1)^{1/d}$ once $2d(t-1)^{1/d}\le1/2$.  As $B\subseteq K$, this
gives $\conv F\subseteq(1+\eps)K$ with $\eps=\eps(t)\to0$ as $t\to1$.

Suppose first that $C=\conv F$ is a polytope.  Triangulate its boundary and take
the simplicial cones from $0$.  On a chart with vertex matrix $V_0$, by
\Cref{thm:free}, $g_K\circ V_0=\sigma+b_0$ with $0\le b_0\le\eps\sigma$ and
$\sigma\le g_F\circ V_0\le\sigma+\Dop b_0$.  In angular coordinates on the
simplex $\{\sigma=1\}$ the radial functions of $C$, $K$, $F$ are $1$,
$(1+b_0)^{-1}$ and at least $(1+\Dop b_0)^{-1}$, so the volume losses in the
chart are
\[
  c_i-f_i\le\kappa_i\int\bigl(1-(1+\Dop b_0)^{-d}\bigr),\qquad
  c_i-k_i=\kappa_i\int\bigl(1-(1+b_0)^{-d}\bigr),
\]
with a common positive factor $\kappa_i$.  Using $d(1+\eps)^{-d-1}u\le
1-(1+u)^{-d}\le du$ for $0\le u\le\eps$, and exponential radial integration of
the degree-one functions $\Dop b_0$ and $b_0$,
\[
  c_i-f_i\le(1+\eps)^{d+1}\frac{\E\,\Dop b_0(X)}{\E\,b_0(X)}(c_i-k_i)
  \le(1+\eps)^{d+1}R_{d,1}(c_i-k_i).
\]
Summing over the charts, $c-f\le(1+\eps)^{d+1}R_{d,1}(c-k)$ with $f=tk$.  With
$R_\eps=(1+\eps)^{d+1}R_{d,1}<1$ for $t$ near $1$ (\Cref{lem:moment-bound}),
this rearranges to $c/k-1\le(t-1)/(1-R_\eps)$, where $\eps=\eps(t)$ depends only
on $d$ and $t$ and is continuous in $t$.  For a general hull, let $K'\subseteq K$
be a polytope with $B(0,\rho)\subseteq K'$ for some $\rho>0$, and let
$X'\subseteq F$ be a finite $\eps'$-net of $F$.  Then $U(K',X')\subseteq F$, and
$(1-\eta)F\subseteq U(K',X')$ whenever $(1-\eta)\eps'\le\eta\rho$: for $x\in F$
pick $v\in X'$ with $\lvert x-v\rvert\le\eps'$; then
$(1-\eta)x=(1-\eta)v+\eta w$ with $w=(1-\eta)(x-v)/\eta\in B(0,\rho)\subseteq
K'$.  The pair $(K',U(K',X'))$ has a polytope hull, and the ratio is affine
invariant, so the polytope case applies to it after its own affine
normalization.  Letting $\eps'\to0$, $\eta\to0$ and $K'\uparrow K$, the volumes
of $U(K',X')$, of its hull and of $K'$ converge to $\area F$, $\area{\conv F}$
and $\area K$, and the inequality passes to the limit.  Hence
$\limsup_{t\downarrow1}(M_d(t)-1)/(t-1)\le(1-R_{d,1})^{-1}$.

\emph{Lower bound.}  In the simplex $\Delta=\{x\in\R^{d+1}_{\ge0}:\sum
x_i=1\}$, with $x=(x_0,x')$, take for a nonzero $h$ the convex core
$K_s=\{x_0\ge s\,h(x')\}$.  In the cone at the vertex $e_0$ with coefficient
coordinates $x'$, $g_\Delta=\sigma$ and $g_{K_s}=\sigma+sh$.  The set $K_s$ is
convex, and the cap union of $K_s$ from the vertices of $\Delta$ is
$F_s=\{x_0\ge s\,\Dop h(x')\}$.  Indeed, for $i\ge1$, $y\in\conv(K_s\cup\{e_i\})$
if and only if $y_0\ge s\,h(y'-\theta e_i)$ for some $0\le\theta\le y_i$: write
$y=(1-\theta)u+\theta e_i$ with $u\in K_s$, so that $y'-\theta e_i=(1-\theta)u'$
and $y_0=(1-\theta)u_0\ge s\,h(y'-\theta e_i)$, and conversely put
$u=(y-\theta e_i)/(1-\theta)$; and $\conv(K_s\cup\{e_0\})=K_s$, since
$y=(1-\theta)u+\theta e_0$ has $y_0\ge(1-\theta)u_0\ge s\,h(y')$.  The vertex $e_0$
lies on the boundary of $K_s$, so we use the layer-cake computation of the proof
of \eqref{eq:CT7} on the cone $\R^d_{\ge0}$ at $e_0$: for a compact set that is
star-shaped about the apex and has a continuous gauge $g$ on the cone, its
volume is $\frac1{d!}\int_{\R^d_{\ge0}}e^{-g}$ in the coordinates $x'$, by the
same proof.  Hence, with $X$ a vector of $d$ independent standard exponentials
and $\kappa>0$ a constant (the Jacobian of the coordinates divided by $d!$),
$c-f=\kappa\E(1-e^{-s\Dop h(X)})=\kappa(s\E\Dop h+O(s^2))$ and
$c-k=\kappa(s\E h+O(s^2))$.  If $\rho_h=\E\Dop h/\E h<1$, then $t(s)-1=(f-k)/k$
is continuous with positive derivative at $s=0$, so all small $t-1>0$ occur, and
$(c/k-1)/(t-1)=(c-k)/((c-k)-(c-f))\to(1-\rho_h)^{-1}$.  Taking $h$ with $\rho_h$
close to $R_{d,1}$ gives $\liminf_{t\downarrow1}(M_d(t)-1)/(t-1)\ge
(1-R_{d,1})^{-1}$, and \eqref{eq:LS} follows.

\emph{Dimension two.}  For symmetric $h$ and $x\ge y$, put
$c_0=\min_{0\le v\le1}h(1,v)$.  Reducing $x$ to $v_*y$ gives $\Dop h(x,y)\le
c_0y$, and $h(x,y)=xh(1,y/x)\ge c_0x$.  The minimum and maximum of two
exponentials have means $1/2$ and $3/2$, so $R_{2,1}\le1/3$, with equality for
$h=\max$.

\emph{Dimension three.}  By \Cref{lem:moment-bound} we may take $h$ symmetric.
Put $\phi(u)=\min_{0\le v\le1}h(1,u,v)$.  In the chamber $x\ge y\ge z$, reducing
$x$ to $vy$ gives $\Dop h(x,y,z)\le y\,h(v,1,z/y)$, so $\Dop h\le y\phi(z/y)$.
The ordered exponentials have density $6e^{-x-y-z}$ on $x\ge y\ge z\ge0$;
integrating $x$ over $[y,\infty)$ and substituting $z=yu$,
\[
  \E\Dop h\le\int_0^1\phi(u)\frac{12\,du}{(2+u)^3}=\frac56\E_Q\phi,\qquad
  dQ=\frac{72}5(2+u)^{-3}du\ \text{ on }[0,1].
\]
Ordering only the largest coordinate and substituting $y=xu$, $z=xv$,
\[
  \E h=\int_{[0,1]^2}h(1,u,v)\frac{18\,du\,dv}{(1+u+v)^4}
     =\frac{11}6\E_Ph(1,U,V),\qquad
  dP=\frac{108}{11}(1+u+v)^{-4}\,du\,dv .
\]
By symmetry $h(1,u,v)\ge\max(\phi(u),\phi(v))$.  By the layer-cake formula it
suffices to show
\begin{equation}
  P(A\times A)\le Q(A)\qquad(A\subseteq[0,1]\text{ measurable}),
  \label{eq:PQ}
\end{equation}
applied to the sublevel sets of $\phi$.  The density of $P$ with respect to
$Q\otimes Q$ is decreasing in each variable, since its logarithmic derivative in
the first is $3/(2+u)-4/(1+u+v)<0$ for $u,v\in[0,1]$.  Write $\rho$ for this
density, so $P(A\times A)=\int_A\int_A\rho\,dQ\,dQ$, and let $I=[0,s]$ with
$Q(I)=Q(A)$.  By the bathtub principle, for each fixed $v$ the integral
$\int_A\rho(u,v)\,dQ(u)$ over sets of $Q$-measure $Q(A)$ is largest for $I$,
because $\rho(\cdot,v)$ is decreasing; so $P(A\times A)\le\int_A\int_I
\rho\,dQ(u)\,dQ(v)$, and the same argument in $v$, for which
$\int_I\rho(u,\cdot)\,dQ(u)$ is decreasing, gives $P(A\times A)\le P(I\times
I)$.  So $P(A\times A)$ is largest for an initial interval $A=[0,s]$, where
\eqref{eq:PQ} reads
\[
  \frac{18}{11}\Bigl(1-\frac2{(1+s)^2}+\frac1{(1+2s)^2}\Bigr)\le
  \frac{9s(s+4)}{5(s+2)^2}.
\]
The difference of the two sides is
\[
  \frac{9s(1-s)\,(44+79s-3s^2-32s^3-4s^4)}{55(1+s)^2(2+s)^2(1+2s)^2}\ge0
  \qquad(0\le s\le1).
\]
Hence $R_{3,1}\le5/11$.  For $h=\max$, $\E h=1+\frac12+\frac13=\frac{11}6$ and
$\E\Dop h=\frac12+\frac13=\frac56$, so $R_{3,1}=5/11$ and $\Lambda_3=11/6$.
\end{proof}

\begin{remark}
$\Lambda_2=3/2$ is also the derivative at $t=1$ of the bound
$c/k\le t(t+1)/2$ that \eqref{eq:C1} gives for $f=tk$.  By
\Cref{lem:moment-bound}, $\Lambda_d\le d$ in every dimension.
\end{remark}

\section{The stability problem}
\label{sec:stab-statement}

\subsection{Notation and elementary reductions}

All polygons in \Cref{sec:stab-statement,sec:lower,sec:upper,sec:thin,sec:assembly}
are simple polygonal regions, counterclockwise, possibly with straight
subdivision points.  For such $F$ write $C_F=\conv F$, $K_F=K(F)$, $f,k,c$ for
the three areas, $D=f^2+kf-2kc$, $d(F,E)=\area{F\triangle E}$, and $z,a,e,Q,\Phi$
as in \Cref{sec:intro}.  A prime denotes a quantity of a comparison polygon.
Throughout,
\[
  B=10^{100},
\]
and $B^j$ is an ordinary power.  No constant below depends on a number of
vertices; the only count-dependent quantity is the term $Ne$ of
Theorem~\ref{thm:B}.  The letter $\Delta$ denotes an area distance
$\area{G\triangle E}$ (in \Cref{sec:upper} the symbols $\Delta_i$ denote
determinants, as defined there).

\begin{lemma}
\label{lem:elementary}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The area triples of simple polygonal regions are exactly those in
        \eqref{eq:A-fibres}.  (Sufficiency is proved in \Cref{prop:fibres}.)
  \item For a polygon, with $z,a,e$ as in \Cref{sec:intro},
        \begin{equation}
          \frac kf=z(1-e^2),\qquad \frac{c-f}f=\frac a{2z},\qquad
          1-\frac kf=a+ze^2 .
          \label{eq:zae}
        \end{equation}
  \item The function $\dstar$ is $1$-Lipschitz for the area distance, and an
        affine map of determinant $\delta$ multiplies $f,k,c,\dstar$ and $\Phi$
        by $\lvert\delta\rvert$ and maps $\Eq$ onto $\Eq$.
  \item For $z\ge1/2$, $\Phi/f$ lies between $\min(a,e/Q)$ and
        $3\min(a,e/Q)$, and
        \begin{equation}
          \min(a,e/Q)=\min\{a,\ e/\sqrt a,\ (ae^2)^{1/3}\}
          =\begin{cases}
             e/\sqrt a,& e\le a^{5/2},\\
             e^{2/3}a^{1/3},& a^{5/2}\le e\le a,\\
             a,& e\ge a.
          \end{cases}
          \label{eq:three-regimes}
        \end{equation}
        For $z\le1/2$, $\Phi/f$ lies within a factor $2\sqrt2$ of
        $\min\{1,e+e^2/z\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $c=f$, the region fills its hull, since a closed polygonal region missing
a point of its convex hull misses an open set of it; then $k=f$.  If $c>f$,
\eqref{eq:C1} gives $k\le f^2/(2c-f)$.  (b) From $e^2=1-k(2c-f)/f^2$ and
$2c-f=f/z$.  (c) The triangle inequality for the area distance, and
equivariance of kernels, hulls and \eqref{eq:C1} under affine maps; $z,a,e$
are invariant.  (d) $Q=\sqrt a$ exactly when $e\le a^{5/2}$, $Q=(e/a)^{1/3}$
when $a^{5/2}\le e\le a$, and $Q=1$ when $e\ge a$; in the three ranges $e/Q$ is
$e/\sqrt a\le a^2$, $e^{2/3}a^{1/3}\le a$, and $e\ge a$, which gives
\eqref{eq:three-regimes}, and comparing $e/\sqrt a$ with $(ae^2)^{1/3}$ gives
the middle expression.  For $z\ge1/2$, $e\le e+e^2/z\le3e$.  For $z\le1/2$,
$a\ge1/2$ and $1/\sqrt2\le Q\le1$.
\end{proof}

\begin{remark}
\label{rem:sharp-transition}
At $e=a^{5/2}$ the first two regimes give the common value
$e/\sqrt a=e^{2/3}a^{1/3}=a^2=e^{4/5}=(D/f^2)^{2/5}$.  This is the origin of the
exponent $2/5$ in (S3).
\end{remark}

\subsection{Structure of the proof}

The lower bound (S2) is proved in \Cref{sec:lower} by explicit polygons on
every fibre, with the comparison polygon unrestricted.  The upper bound (S1) is
proved in \Cref{sec:upper} for $z\ge1/2$ and in \Cref{sec:thin} for the thin
range, by an explicit construction of a comparison polygon that starts from the
minimal cap union of a slightly contracted kernel and moves an auxiliary centre
until a legal fan of \Cref{prop:fans} is reached.  \Cref{sec:assembly} combines
them.  The only inputs from earlier sections are the cut lattice, the free
deletion quotient, the Euler companion, the reversal lemma, the Lorentzian
form, \eqref{eq:C1} in its prescribed-guard form, and the fans of
\Cref{prop:fans}.

\section{Lower bounds}
\label{sec:lower}

\subsection{Three comparison lemmas}

\begin{lemma}[Convex comparison price]
\label{lem:convex-price}
For an equality fan $E$ with ratio $R'$ and any convex body $C_0$,
\[
  \area{E\triangle C_0}\ge\frac{(1-R')\area E}{6}.
\]
\end{lemma}

\begin{proof}
In the coefficient coordinates $(x,y)$ of a nonradial sector the fan is
$\sigma+\beta'\min(x,y)\le1$, $\beta'=1/R'-1$.  On the line $x+y=1-v$ near the
lid it consists of two end intervals of length $v/\beta'$ separated by a gap
of length $1-(2+\beta')v/\beta'$, for $0\le v\le\beta'/(\beta'+2)$.  A convex
set meets this line in one interval, which costs at least the smaller of the
gap and one end interval.  Integrating the smaller of the two, with the split at
$v=\beta'/(\beta'+3)$, gives
$\frac12\frac{\beta'}{\beta'+2}\frac1{\beta'+3}$, against the missing triangle
of area $\frac12\frac{\beta'}{\beta'+2}$: the fraction $R'/(1+2R')$.  Summing
over the disjoint sectors with \eqref{eq:fan-areas} gives the bound.
\end{proof}

\begin{lemma}[Strip fraction]
\label{lem:strip}
Let $E\in\Eq$ have diameter $W$, let $v$ be a unit vector parallel to a
diameter, and let $S_A=\{x:\lvert v\cdot x-b\rvert\le A\}$.  For $0<2t<W$,
\[
  \frac{\area{E\cap S_A}}{\area E}\le\frac12+\frac{4t}W+\frac{4A}t .
\]
Consequently, if more than $0.9$ of $\area E$ lies in a disk of radius $4$,
then $E$ has diameter at most $10^6$.
\end{lemma}

\begin{proof}
For a convex body the length of its sections perpendicular to $v$ is a concave
function of $v\cdot x$, whose maximum is at most twice its mean; so a substrip
of projected width $w$ carries at most $2w/W_0$ of the area of a convex body of
projected width $W_0$.  This settles the convex case.  For a nonconvex fan use
the sectors of \Cref{prop:fans}: each occupied sector has the same fraction
$2R'/(1+R')$ of its lid triangle.  The sectors both of whose tips have
$v$-coordinate within $t$ of $v\cdot P'$ lie in a strip of width $2t$, so they
carry at most $4t/W$ of $\area E$.  In every other sector one of the two equal
occupied triangles has projected width at least $t$ and carries at most the
fraction $4A/t$ of its area in $S_A$; charging the other in full gives at most
$1/2+4A/t$ of the sector.  For the consequence take $A=4$ and $t=\sqrt{AW}$.
\end{proof}

\begin{lemma}[Area to Hausdorff distance]
\label{lem:area-hausdorff}
If compact regions $G,E$ lie in the disk of radius $10^7$, each has a disk of
guards of radius at least $r$, and $\Delta=\area{G\triangle E}$, then
$\dH(G,E)\le4\cdot10^7\sqrt\Delta/r$.  A convex polygon of area $k_0$ and
diameter $D_0$ contains a disk of radius $k_0/(6D_0)$.
\end{lemma}

\begin{proof}
If $x\in G$ has distance $h$ from $E$ and $B(p,r)$ is a disk of guards of $G$,
then $(1-u)x+uB(p,r)$ with $u=h/(4\cdot10^7)$ lies in $G$, has radius $ur$, and
lies within $h/2$ of $x$, hence outside $E$; so $\Delta\ge\pi(ur)^2$.  For the
second statement, take a longest segment as base; if the largest distance from
its line is $h_0$ the polygon lies in a $D_0\times2h_0$ rectangle, so the
triangle on the base with apex at that distance has area at least $k_0/4$,
perimeter at most $3D_0$, and inradius at least $k_0/(6D_0)$.
\end{proof}

\subsection{The local angular fit}
\label{subsec:fit}

The amplified lower bound at the convex corner rests on a lemma that recovers
the comparison polygon's legs from an area discrepancy, with no a priori bound
on its number of vertices.  We work in an angular chart of rays about the
comparison centre $P'$ and use reciprocal radii: $g$ and $u$ denote the
reciprocal radii of the comparison fan and of its hull, and $G(\theta)$ the
reciprocal radius of the target on the observed band.  In a nonradial sector
of the comparison fan, \eqref{eq:sector-gauge} holds with nonnegative linear
coordinates $L_1,L_2$.  Let $J_0$ be the Jacobian factor from new physical
coordinates back to the original ones (a vertical magnification by $1/H$ has
$J_0=H$), and $\eps_0=\Delta/J_0$.

\begin{lemma}[Angular fit]
\label{lem:fit}
Suppose the target is observed on $P'+e_\theta/y$ with $\lvert
y-G(\theta)\rvert\le B^{-2}$, with membership $y\ge G(\theta)$; suppose
$B^{-1}\le G\le B$ and $\lvert G'\rvert\le B$ on its pieces, $0<L\le1$,
$0<b_{\rm obs}\le1$,
\[
  b_{\rm obs}/B\le\beta'\le Bb_{\rm obs},\qquad\beta'\le1,\qquad
  \eps_0\le B^{-1000}b_{\rm obs}L,
\]
adjacent target angular labels have spacings between $L/B$ and $BL$, and certain
target peaks and valleys are \emph{selected}.  Suppose that the downward jumps of the
reciprocal derivative of the target at the selected peaks are at least
$b_{\rm obs}/(BL)$, and that the test windows of the selected peaks, the interval of
radius $B^{-20}L$ about the peak and the measurement intervals of (iii), lie inside
the observation interval trimmed by $3B^{-3}L$ at each end; if the observation is the
whole circle there is no trimming and no condition.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item on the observation interval trimmed by $3B^{-3}L$ at each end,
        $B^{-2}\le u\le B^2$, $B^{-3}\le g\le B^3$, and
        $\int\lvert g-G\rvert\le B^{12}\eps_0$;
  \item a comparison peak lies within $B^{-20}L$ of each selected target peak,
        every selected target peak lies in the open interior of a distinct
        comparison gap, and the two legs of each such gap are at least $B^{-78}L$
        long;
  \item on disjoint measurement intervals at the selected peaks the fitted and true leg forms differ
        by at most $B^{190}\eps_j/L^2$ in covector norm and $B^{195}\eps_j/L$ in
        value within $3BL$ of the peak, where $\sum_j\eps_j\le B^{12}\eps_0$;
  \item at a target valley $\theta_i$ with jump $J_i>0$ that is the only target
        label between two consecutive selected peaks, the ends $l_i^\pm$ of the adjacent matched gaps satisfy
        \begin{equation}
          \lvert l_i^\pm-\theta_i\rvert\le(l_i^+-l_i^-)
          +B^{205}\frac{\eps_{j_1}+\eps_{j_2}}{LJ_i}.
          \label{eq:valley}
        \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We use three facts about the comparison chart.  A function of the angle is
\emph{linear in direction} if it has the form $\theta\mapsto\ell\cdot e_\theta$
for a fixed covector $\ell$.  On a nonradial sector, $L_1$ and $L_2$ are linear
in direction, so are $u$ and the two branches of $g$, and
\begin{equation}
  u\le g\le(1+\beta'/2)\,u ,
  \label{eq:fit-gu}
\end{equation}
since $\min(L_1,L_2)\le u/2$; outside the angular support of the comparison set
$u=g=+\infty$.  In a straight projective chart $t=\tan(\theta-\theta_0)$ the
function $\tilde u(t)=u(\theta)/\cos(\theta-\theta_0)$ is the hull gauge
evaluated on the line $\{e_{\theta_0}+te_{\theta_0}^\perp\}$, hence convex, and
linear-in-direction functions become affine; the same holds for $g$ on intervals
containing no comparison peak, since at a hull tip the branches of $g$ meet with
an upward jump of the derivative.  A \emph{peak} is a downward jump of the
angular derivative (at a comparison peak $L_1=L_2$; at a target peak the
target turns inward), and a \emph{valley} is an upward one.

\emph{(i) Control.}  On the band $P'+e_\theta/y$ the area element is
$y^{-3}\,dy\,d\theta$, and $y\le B+1$ on it.  The target occupies
$\{y\ge G(\theta)\}$ of the band, and the comparison, which is star-shaped about
$P'\in K(E)$, occupies $\{y\ge g(\theta)\}$.  Hence the symmetric difference on
the ray $\theta$ inside the band has $y$-length $\min(\lvert g-G\rvert,B^{-2})$,
and
\begin{equation}
  \int\min(\lvert g-G\rvert,B^{-2})\,d\theta\le(B+1)^3\eps_0\le B^4\eps_0 .
  \label{eq:fit-band}
\end{equation}
Put $l=B^{-3}L$.  By \eqref{eq:fit-band} every interval of length $l/B^5$
contains a \emph{good} angle, with $\lvert g-G\rvert\le B^{-2}/2$, because an
interval without one would carry $B^{-10}L/2>B^4\eps_0$.  At a good angle $g$ is
finite, so the ray is in the angular support.  For an angle $\theta$ at
distance at least $l$ from the ends of the observation take good angles
$\theta_1\in[\theta-l/2,\theta-l/4]$ and $\theta_2\in[\theta+l/4,\theta+l/2]$.
The support cone is convex and contains both rays, hence the ray $\theta$, so no
open set of unsupported comparison rays remains, even when $P'$ is on the
boundary of $C_E$.  Moreover $e_\theta=a_1e_{\theta_1}+a_2e_{\theta_2}$ with
$a_i\ge0$ and $a_1+a_2=\cos\bigl(\tfrac{\theta_1+\theta_2}2-\theta\bigr)/
\cos\tfrac{\theta_2-\theta_1}2\le2$, and sublinearity of the hull gauge gives
$u(\theta)\le2\max_iu(\theta_i)\le2\max_ig(\theta_i)\le2B+1\le4B+2$.  On the
part at distance at least $l$ from the ends, then, in a projective chart centred
at an angle at distance at least $2l$ from the ends, $0\le\tilde u\le10B$ on an
interval of radius $l/4$, and the secant slopes to its ends give $\lvert\tilde
u'\rvert\le80B/l$ on the middle half; since
$u'=\tilde u'\sec(\theta-\theta_0)-\tilde u\sin(\theta-\theta_0)$, we get
$\lvert u'\rvert\le500B/l$ at distance at least $2l$ from the ends.  At a good
angle, $G\ge B^{-1}$ and \eqref{eq:fit-gu} with $\beta'\le1$ give
$u\ge\frac23(B^{-1}-B^{-2}/2)\ge1/(3B)$, and every angle is within $l/B^5$ of a
good angle, so on the part at distance at least $3l$ from the ends
$u\ge1/(3B)-500B^{-4}\ge B^{-2}$.  Thus $B^{-2}\le u\le B^2$ there, and
$B^{-3}\le g\le B^3$ by \eqref{eq:fit-gu}.  Finally $\lvert g-G\rvert\le
2B^3$ there, so $\lvert g-G\rvert\le2B^5\min(\lvert g-G\rvert,B^{-2})$, and
\eqref{eq:fit-band} gives $\int\lvert g-G\rvert\le2B^9\eps_0\le B^{12}\eps_0$.
This is (i).  Call the trimmed interval of (i) the \emph{controlled interval}.

\emph{(ii) Step 1: a leg cannot end freely.}  Let $c$ be a comparison peak in
the controlled interval, and suppose one of its legs extends from $c$ for an
angular length $l_1\le1/10$ inside the controlled interval.  Then the other leg
extends for at least $B^{-6}l_1$ on its side, as far as the controlled interval
reaches.  Indeed $L_1(c)=L_2(c)=u(c)/2\in[B^{-2}/2,B^2/2]$, and on the measured
leg $0\le L_i\le u\le B^2$.  Writing $L_i(c+t)=L_i(c)\cos t+L_i'(c)\sin t$ and
evaluating at $t=\pm l_1$, with $\sin l_1\ge l_1/2$, gives $\lvert
L_i'(c)\rvert\le4B^2/l_1$.  For $\lvert t\rvert\le B^{-6}l_1$ both coefficients
are then at least $\frac12B^{-2}\cos t-4B^{-4}>0$, and the support cone, hence
the gap, cannot end before one of them vanishes.  The remote end of the long leg
is never used.

\emph{Step 2: the price of a tent.}  Let a complete comparison gap of angular
length $l_0$ lie in the controlled interval, and suppose that no target peak
lies in its open interior; so the target is projectively convex on it.  Let $c$
be its peak and $d_\pm$ the distances from $c$ to its ends.  One of them is at
least $l_0/2$, and Step 1 with $l_1=\min(l_0/2,1/10)$ gives
$d_\pm\ge B^{-7}l_0$.  The two coefficients vanish at the respective ends and
equal $u(c)/2$ at $c$, so the downward jump of the derivative of $g$ at $c$ is
\[
  J=\frac{\beta'u(c)}2(\cot d_-+\cot d_+)=
  \frac{\beta'u(c)\sin l_0}{2\sin d_-\sin d_+}.
\]
The hull gauge is linear in direction on the whole gap, and at its angular
midpoint it equals the sum of its two end values divided by $2\cos(l_0/2)$; by
(i) this forces $\cos(l_0/2)\ge B^{-4}$.  With $\sin l_0=2\sin(l_0/2)\cos(l_0/2)
\ge2B^{-4}l_0/\pi$, $\sin d_\pm\le l_0$, $u(c)\ge B^{-2}$ and $\beta'\ge
b_{\rm obs}/B$ we get $J\ge B^{-8}b_{\rm obs}/l_0$.  In the projective chart
centred at $c$ put $h=B^{-9}l_0$.  On $[-3h/2,3h/2]$ the comparison is affine on
each side of $c$, and for $\lvert t\rvert\le h/2$ its second difference
$2w(t)-w(t-h)-w(t+h)$ equals $J(h-\lvert t\rvert)$, while that of the convex
target is nonpositive.  Integrating the difference over $[-h/2,h/2]$ gives
$4\int_{[-3h/2,3h/2]}\lvert\tilde g-\tilde G\rvert\ge\frac34Jh^2$, and the change
of chart costs at most a factor $2$.  Hence the gap carries
\begin{equation}
  \int_{\rm gap}\lvert g-G\rvert\ge B^{-32}b_{\rm obs}l_0 .
  \label{eq:fit-tent}
\end{equation}
A target valley inside the gap is a convex break and does not affect this.

\emph{Step 3: erasure.}  Replace every comparison gap of Step 2 (complete in the
controlled interval, with no target peak of the observation, selected or not, in
its open interior) by the hull gauge $u$, that is, delete its tent.  By
\eqref{eq:fit-tent} and (i) their total angular length is at most
$B^{12}\eps_0/(B^{-32}b_{\rm obs})=B^{44}\eps_0/b_{\rm obs}$, and on them
$\lvert g-u\rvert\le\frac{\beta'}2u\le B^3b_{\rm obs}$, so the modified
function $\hat g$ satisfies $\int\lvert\hat g-G\rvert\le B^{12}\eps_0+B^{47}\eps_0
\le B^{50}\eps_0\le B^{-950}b_{\rm obs}L$ on the controlled interval.  At the end
of an erased tent the adjoining derivative jump stays nonnegative: an erased
tent ending at a tip had a nonpositive final derivative relative to the hull
chord, and one starting there a nonnegative initial one.  So $\hat g$ is
projectively convex between its remaining peaks.

\emph{Step 4: a remaining peak near each selected target peak.}  Let $\theta_p$
be a selected target peak, with downward jump at least $b_{\rm obs}/(BL)$; the
neighbouring target labels are at distance at least $L/B$, and by hypothesis
the interval of radius $B^{-20}L$ about $\theta_p$ lies in the controlled
interval.  If $\hat g$ had no peak within $\rho$ of $\theta_p$, for
$\rho\le B^{-20}L$, the second-difference test of Step 2 with $h=\rho/3$ and the
roles exchanged (now the target has the downward break and $\hat g$ is convex)
would give $\int\lvert\hat g-G\rvert\ge\frac1{32}\frac{b_{\rm obs}}{BL}
\frac{\rho^2}9$.  For $\rho=B^{-20}L$, $\rho=B^{-30}L$ and $\rho=B^{-120}L$ this
is at least $B^{-46}b_{\rm obs}L$, $B^{-64}b_{\rm obs}L$ and
$B^{-246}b_{\rm obs}L$, each larger than $B^{-950}b_{\rm obs}L$.  So $\hat g$
has a peak $c$ within $B^{-120}L$ of $\theta_p$.

\emph{Step 5: the gap of $c$ contains $\theta_p$ in its open interior.}  Let
$\rho\le B^{-30}L$ and let $c'$ be a remaining comparison peak within $\rho$ of
$\theta_p$ whose gap does not contain $\theta_p$ in its open interior.  Then the
leg of $c'$ towards $\theta_p$ ends within distance $\rho$ of $c'$.  If the other
leg left the controlled interval, its measured length would be at least
$B^{-20}L-2\rho$, and Step 1 would make the first leg longer than
$B^{-6}(B^{-20}L-2\rho)>\rho$; if the other leg ended inside the controlled
interval with length at least $B^{-14}L$, Step 1 would again give a contradiction.
So both legs are shorter than $B^{-14}L$, the gap is complete in the controlled
interval, it cannot reach another target peak (those are at distance at least
$L/B$), and its open interior contains no target peak; it was erased in Step 3,
which is absurd.  Hence the gap of every remaining peak within $B^{-30}L$ of
$\theta_p$ contains $\theta_p$ in its open interior.  Applied to $c$, this proves
the first assertion of (ii) (with $B^{-120}L$ in place of $B^{-20}L$).  Since the
open angular intervals of distinct comparison gaps are disjoint, $c$ is the only
remaining peak within $B^{-30}L$ of $\theta_p$.  If the gap of $c$ also contained
another selected peak $\theta_q$ in its open interior, Steps 4 and 5 at
$\theta_q$ would give a remaining peak within $B^{-120}L$ of $\theta_q$ whose gap
contains $\theta_q$ and is therefore the gap of $c$; but a gap has a single
peak, and $\lvert\theta_p-\theta_q\rvert\ge L/B$.  So distinct selected peaks
lie in distinct gaps.

\emph{Step 6: the legs are long.}  If the gap of $c$ had length less than
$B^{-70}L$, erase it as well; this adds at most $B^3b_{\rm obs}B^{-70}L=
B^{-67}b_{\rm obs}L$ to the error.  By Step 5 no remaining peak is left within
$B^{-30}L$ of $\theta_p$, so Step 4 with $\rho=B^{-30}L$ gives an error at least
$B^{-64}b_{\rm obs}L>B^{-950}b_{\rm obs}L+B^{-67}b_{\rm obs}L$, which is absurd.
So the gap has length at least $B^{-70}L$; one of its legs has length at least
$B^{-70}L/2$ or leaves the controlled interval after at least
$B^{-20}L-B^{-120}L$, and Step 1 gives the other at least $B^{-78}L$.  This
completes (ii).

\emph{(iii) Fitted forms.}  On each leg incident to a selected peak take the
measurement interval of length $d_*=B^{-90}L$ starting at distance $B^{-90}L$
from $\theta_p$; it lies in the controlled interval by hypothesis, in the
comparison leg by Step 6 (the comparison peak is within $B^{-120}L$), and in
the target leg (the next target label is at distance at least $L/B$).  The
intervals at different peaks are disjoint, and their errors
$\eps_j=\int\lvert g-G\rvert$ (for the unmodified $g$) sum to at most
$B^{12}\eps_0$ by (i).  On such an interval both $g$ and $G$ are linear in
direction, so their difference is $\delta(\theta)=\ell\cdot e_\theta$ for a
covector $\ell$.  Each outer quarter of the interval contains an angle with
$\lvert\delta\rvert\le4\eps_j/d_*$, and two such angles are at least $d_*/4$
apart; the determinant of the two unit vectors is at least
$\sin(d_*/4)\ge d_*/8$, so $\lvert\ell\rvert\le2\cdot(4\eps_j/d_*)/(d_*/8)=
64\eps_j/d_*^2\le B^{190}\eps_j/L^2$.  At an angle within $3BL$ of the peak the
value is at most $4\eps_j/d_*+\lvert\ell\rvert(3BL+2d_*)\le B^{195}\eps_j/L$.

\emph{(iv) Valleys.}  Let $\theta_i$ be the target valley between consecutive
selected peaks $\theta_{p_1}<\theta_i<\theta_{p_2}$, the only target label between
them (so the target is linear in direction on each of $[\theta_{p_1},\theta_i]$ and
$[\theta_i,\theta_{p_2}]$), let $l_i^-$ be the end of the
gap matched to $\theta_{p_1}$ and $l_i^+$ the beginning of the gap matched to
$\theta_{p_2}$, and let $A',D'$ be the fitted comparison forms of the two legs
ending at $l_i^-$ and starting at $l_i^+$, and $A,D$ the corresponding target leg
forms.  Every comparison gap between the two matched gaps is complete and
contains no target peak, so it was erased in Step 3, and $l_i^+-l_i^-\le
B^{44}\eps_0/b_{\rm obs}$.  The form $A'$ is the hull-chord form of its gap,
which is a linear minorant of the convex hull gauge $u$, plus $\beta'$ times the
coefficient that vanishes at $l_i^-$ and is negative just beyond it; so
$A'\le u$ on $[l_i^-,l_i^+]$, with equality at $l_i^-$.  Likewise $D'\le u$
there, with equality at $l_i^+$.  Hence $A'-D'\ge0$ at $l_i^-$ and $\le0$ at
$l_i^+$, and the two fitted forms meet at some $\theta^*\in[l_i^-,l_i^+]$.  The
true forms meet at $\theta_i$, so $A-D=\pm J_i\sin(\theta-\theta_i)$.  At
$\theta^*$, which is within $3BL$ of both peaks (it lies between the two comparison
peaks, which are within $B^{-120}L$ of $\theta_{p_1},\theta_{p_2}$, and consecutive
labels are at most $BL$ apart), (iii) gives
$J_i\lvert\sin(\theta^*-\theta_i)\rvert\le\lvert A-A'\rvert+\lvert
D-D'\rvert\le B^{195}(\eps_{j_1}+\eps_{j_2})/L$, where $j_1,j_2$ index the two
legs.  A true leg form $a\cdot e_\theta$ has $\lvert a\rvert\le\sqrt2B$ (from
$\lvert G\rvert,\lvert G'\rvert\le B$) and value at least $B^{-1}$ on its leg,
so a true leg has angular length at most $\pi-B^{-3}$; since $\theta^*$ lies
between the two comparison peaks, which are within $B^{-120}L$ of
$\theta_{p_1},\theta_{p_2}$, we get $\lvert\theta^*-\theta_i\rvert\le\pi-B^{-5}$
and hence $\lvert\sin(\theta^*-\theta_i)\rvert\ge B^{-6}\lvert
\theta^*-\theta_i\rvert$.  Therefore $\lvert\theta^*-\theta_i\rvert\le
B^{201}(\eps_{j_1}+\eps_{j_2})/(LJ_i)$, and $\lvert l_i^\pm-\theta_i\rvert\le
(l_i^+-l_i^-)+\lvert\theta^*-\theta_i\rvert$ gives \eqref{eq:valley}.  The tips
$l_i^\pm$ are actual comparison tips, and other comparison tips may lie between
them; no bound on the number of comparison tips is used.
\end{proof}

\begin{remark}
The reserves in \Cref{lem:fit} chain as follows: input $\eps_0\le
B^{-1000}b_{\rm obs}L$; controlled integral $B^{12}\eps_0$; erased length
$B^{44}\eps_0/b_{\rm obs}$; modified integral $B^{50}\eps_0\le
B^{-950}b_{\rm obs}L$; missing-peak prices $B^{-46}$, $B^{-64}$ and $B^{-246}$
times $b_{\rm obs}L$ on windows of radius $B^{-20}L$, $B^{-30}L$ and $B^{-120}L$;
extra cost $B^{-67}b_{\rm obs}L$ of erasing a short assigned gap; form errors
$B^{190}\eps_j/L^2$ and $B^{195}\eps_j/L$.
\end{remark}

\subsection{The square test}
\label{subsec:square}

Let $0<z<1$, $R=z$, $\ell=2R/(1+R)$, $\tau=1-\ell=(1-R)/(1+R)$, and
$0<\sigma\le B^{-1000}\min(a,e_\star)$ for a parameter $e_\star>0$.  The square
target $G$ has corners $(\pm1,\pm1)$ and notches
\begin{equation}
  (0,\pm(\ell-\sigma)),\qquad(\pm(\ell+\sigma),0),
  \label{eq:square-notches}
\end{equation}
so $f_G=4\ell$, $c_G=4$ and $f_G/(2c_G-f_G)=R$.  With $p_h=\tau+\sigma$,
$p_v=\tau-\sigma$, $\alpha=\ell-\sigma$, $\beta=\ell+\sigma$, the eight inner
half-planes are $\lvert y\rvert+p_h\lvert x\rvert\le\alpha$ and $\lvert
x\rvert+p_v\lvert y\rvert\le\beta$, and the kernel is their intersection.

\begin{lemma}
\label{lem:square-kernel}
If $\ell^2>4\sigma$ (which holds in all uses below, where $z\ge10^{-80}$ and
$\sigma\le B^{-1000}$), then
\[
  k_G=\frac{4(\ell^3-(2+\ell)\sigma^2)}{\ell(2-\ell)+\sigma^2},\qquad
  \frac{D_G}{f_G^2}=\frac{4\sigma^2}{\ell^2(\ell(2-\ell)+\sigma^2)} .
\]
In particular $k_G\ge Rf_G/2$ and $e_G\le2\sigma/z^{3/2}$.
\end{lemma}

\begin{proof}
In the first quadrant the two sloping lines meet at
$x_*=(\beta-p_v\alpha)/(1-p_hp_v)$, $y_*=(\alpha-p_h\beta)/(1-p_hp_v)$, whose
numerators are $\ell^2+2\sigma-\sigma^2$ and $\ell^2-2\sigma-\sigma^2$, both
positive; so both lines are kernel edges and $k_G=2(\alpha x_*+\beta y_*)$ by the
shoelace formula.  Simplifying gives the formula, and $D_G/f_G^2=1-k_G/(Rf_G)$
by \eqref{eq:zae}.  Then $D_G/f_G^2\le4\sigma^2/\ell^3<\ell/4\le1/4$, which gives
$k_G\ge Rf_G/2$, and $e_G\le2\sigma/\ell^{3/2}\le2\sigma/z^{3/2}$ since $\ell\ge
R=z$.
\end{proof}

\begin{proposition}[Square lower test]
\label{prop:square}
If $z\ge10^{-80}$, then every $E\in\Eq$ satisfies $\area{G\triangle E}\ge
B^{-5000}\sigma$, so $\dstar(G)/f_G\ge B^{-5100}\sigma$.
\end{proposition}

\begin{proof}
Put $\Delta=\area{G\triangle E}$, and suppose $\Delta<B^{-5000}\sigma$.  We
derive a contradiction in each of two branches.  Note $\tau=a/(2-a)\in[a/2,a]$
and $\ell=1-\tau$.

\emph{The branch $a\ge10^{-16}$.  Scale.}  Put $\zeta=10^{-85}$.  Since
$f_G=4\ell\ge4\cdot10^{-80}$, $\area{E\cap G}\ge f_G-\Delta$ and $\area E\le
f_G+\Delta$, more than $0.9$ of $\area E$ lies in the disk of radius four about
$0$, which contains $G$.  By \Cref{lem:strip}, $E$ has diameter at most $10^6$,
so $E$ and $G$ lie in the disk of radius $10^7$, and $C_E$ lies in a square of
side $2\cdot10^6$, so $c_E\le10^{14}$.  By \eqref{eq:fan-areas}, also when $E$
is convex, $k_E=f_E^2/(2c_E-f_E)\ge f_E^2/(2c_E)\ge10^{-160}/(2\cdot10^{14})
>\zeta^4$, and $k_G\ge Rf_G/2\ge2\cdot10^{-160}>\zeta^4$ by
\Cref{lem:square-kernel}.  The kernels are convex polygons of diameter at most
$2\cdot10^7$, so by \Cref{lem:area-hausdorff} they contain disks of radius
$\zeta^4/(1.2\cdot10^8)>\zeta^6$, and
\begin{equation}
  \dH(G,E)\le4\cdot10^7\zeta^{-6}\sqrt\Delta\le h\defeq\zeta^{-10}\sqrt\Delta,
  \qquad h<\zeta^{-10}B^{-2500}<\zeta^{2000}.
  \label{eq:sq-h}
\end{equation}
Taking convex hulls does not increase the Hausdorff distance, so $\dH(C_E,
[-1,1]^2)\le h$; since the square has support at least $1$ in every unit
direction, $(1-h)[-1,1]^2\subseteq C_E\subseteq[-1-h,1+h]^2$, and $\lvert
c_E-4\rvert\le8h+4h^2\le20h$.  The ratios $R'=f_E/(2c_E-f_E)$ and
$R=f_G/(2c_G-f_G)$ have denominators larger than $3$ and numerators at most $5$,
and $\lvert f_E-f_G\rvert\le\Delta\le h$, so $\lvert R'-R\rvert\le100h$.  Hence
$R'<1$, $E$ is not convex, $\lambda'\defeq1-R'\ge a/2$, and $R'\ge10^{-80}/2$.

\emph{Exactly four tips.}  The comparison hull vertex maximizing $x+y$ satisfies
$x+y\ge2(1-h)$ and $x,y\le1+h$, so it lies within $5h$ of $(1,1)$; likewise for
the other three diagonal directions, which gives four distinct comparison tips
near the corners.  Next,
\begin{equation}
  \lvert P'_1\rvert,\ \lvert P'_2\rvert\le\ell+a/10 .
  \label{eq:sq-centre}
\end{equation}
Suppose $P'_2>\ell+a/10$, and let $V$ be the comparison tip near $(1,1)$ or
$(-1,1)$ whose first coordinate has the sign opposite to $P'_1$ (if $P'_1=0$,
either).  The segment $[P',V]$ lies in $E$, because $P'\in K(E)$, and it meets the
line $x=0$ at height at least $\min(P'_2,1-5h)>\ell+a/10$, because $1-5h>
\ell+a/10$ (as $\tau\ge a/2$).  Near the line $x=0$ the target lies below
$y=\alpha+p_h\lvert x\rvert$, so a point $(0,y)$ of $E$, which is within $h$ of
$G$, has $y\le\alpha+\sqrt2h\le\ell+\sigma+2h<\ell+a/10$, which is a
contradiction.  The other three sides are the same with signs or coordinates
exchanged; the bound $\ell+\sigma+2h$ covers both notch depths $\tau\pm\sigma$.
By \eqref{eq:sq-centre} and the inner square of $C_E$,
$\operatorname{dist}(P',\partial C_E)\ge1-h-\ell-a/10=\tau-a/10-h\ge0.39a>\zeta$.
Let $Y$ be any comparison tip and $n$ its certificate \eqref{eq:certificate}.
Then $n\cdot(x-P')\le1$ on $C_E$ with equality at $Y$, so $\lvert n\rvert\le
1/\operatorname{dist}(P',\partial C_E)$, and in the unit direction
$n/\lvert n\rvert$ the tip $Y$ exceeds every other comparison tip by at least
$(1-R')/\lvert n\rvert\ge\lambda'\operatorname{dist}(P',\partial C_E)\ge
0.19a^2>\zeta^2/2$.  The hull of the four tips near the corners has support at
least that of the square minus $5h$, and $C_E$ has support at most that of the
square plus $h$; so a fifth tip would exceed those four by at most $6h<
\zeta^2/2$ in its own certificate direction.  Hence $E$ has exactly four hull
tips.  Since $P'\in\intr C_E$, all four gaps have positive determinant, and $E$
has exactly eight legs.

\emph{The eight lines.}  The target legs lie on the eight lines
\begin{equation}
  sy=\alpha+\epsilon p_hx\quad(0\le\epsilon x\le1),\qquad
  sx=\beta+\epsilon p_vy\quad(0\le\epsilon y\le1),\qquad s,\epsilon\in\{\pm1\},
  \label{eq:sq-lines}
\end{equation}
each through one corner (for instance $\alpha+p_h=\beta+p_v=1$), and in this
branch
\begin{equation}
  \alpha,\beta,p_h,p_v\ge100\zeta,\qquad 1-p_hp_v\ge1-\tau^2\ge\ell\ge100\zeta .
  \label{eq:sq-margins}
\end{equation}
Use the middle third of each leg in its graph parameter.  On the leg
$y=\alpha+p_hx$ the residual of the adjacent line $x=\beta+p_vy$ is
$x-\beta-p_v(\alpha+p_hx)=(1-p_hp_v)(x-1)$, since $\beta+p_v\alpha=1-p_hp_v$;
it has absolute value at least $\ell/3$ on the middle third.  The other carriers
of the same quadrant lie on the far side of this one, the other carrier of the
same notch lies over the opposite half-axis, and the lower carriers are at
distance at least $2\alpha$; so a strip of transverse thickness $\zeta/100$
about the middle third meets no other part of $\partial G$.  By symmetry this
holds for all eight legs.

On such a strip, a transverse line on which $\partial E$ has no point within
$20\Delta$ of the target graph contributes at least $20\Delta$ to $\Delta$: on
that window $E$ has a single membership value, while $G$ changes across the
graph.  By Fubini this happens on a set of length at most $1/20$, so on a subset
of the middle third of length at least $1/3-1/20>1/5$ there is a point of
$\partial E$ within $20\Delta$ of the target graph (when $\Delta=0$ use the
almost-everywhere version).  Such points lie on the legs of $E$, of which there
are eight, so one comparison leg supplies them on a set of length at least
$1/40$; it is not perpendicular to the strip, since a perpendicular segment covers
one transverse line only.  Take two of these parameters at least $1/100$ apart.
If the target line is $y=mx+q$ and the comparison leg lies on $y=m'x+q'$, then
$\lvert(m'-m)x_j+(q'-q)\rvert\le20\Delta$ for $j=1,2$, so $\lvert m'-m\rvert\le
4000\Delta$ and $\lvert q'-q\rvert\le5000\Delta$ (here $\lvert x_j\rvert\le1$);
for the second family exchange the coordinates.  The normalization
$(-m,1)\mapsto(-m,1)/\sqrt{1+m^2}$ is $2$-Lipschitz for $\lvert m\rvert\le2$, and
the intercepts are at most $2$, so in unit-normal form the comparison line
differs from the target line by at most $10^5\Delta$ on the disk of radius four.

These eight comparison legs correspond bijectively to the eight target lines.
A target line not through a given corner has residual of absolute value at least
$2\min(\alpha,\beta,p_h,p_v)\ge200\zeta$ there (substitute the corner: for
$y=\alpha+p_hx$ the residuals at $(-1,1)$, $(1,-1)$, $(-1,-1)$ are $2p_h$, $-2$,
$-2\alpha$), and two target lines through the same corner have normalized
determinant at least $(1-p_hp_v)/2\ge\ell/2$; so no comparison line is within
$10^5\Delta$ of two target lines, and the eight comparison legs, one for each
target line, are all the legs of $E$.  The two legs at the comparison tip $V$
near a corner $Q$ fit the two target lines through $Q$: a leg through $V$ fitting
a line $\ell_Q$ gives $\lvert\ell_Q(Q)\rvert\le10^5\Delta+5h\le10h$, which
excludes lines not through $Q$.  They are not interchanged: each fitted leg
contains a point within $10^5\Delta$ of the middle third of its target leg, so
the direction from $V$ to that point differs from the target direction at $Q$ by
at most $1000(h+\Delta)$ (the displacement has length at least $1/3$); the two
target directions at $Q$ have determinant at least $\ell/2$, and exchanging the
incoming and outgoing legs would make the turn of $E$ at the hull vertex $V$
negative.

\emph{The inverse.}  At a notch the two target normals have determinant $2p_h$
or $2p_v$, at a corner $1-p_hp_v$; after normalization all these are at least
$\zeta/2$ by \eqref{eq:sq-margins}.  Solving the two-by-two systems of fitted
lines therefore puts every comparison notch and every comparison tip within
$2\cdot10^5\Delta\cdot2/(\zeta/2)\le\zeta^{-6}\Delta$ of its target point.
Now apply the notch formula of \Cref{rem:sector-gauge},
$M'=(1-\tau')(A'+D')/2+\tau'P'$, to the top gap of $E$, with tips $A',D'$ near
$(\mp1,1)$.  Its inward depth below the old support $y=1$ is
\[
  d_+=1-M'_2=1-(1-\tau')\tfrac{A'_2+D'_2}2-\tau'P'_2
  =\tau'(1-P'_2)+(1-\tau')\bigl(1-\tfrac{A'_2+D'_2}2\bigr),
\]
and for the bottom gap $d_-=1+M''_2=\tau'(1+P'_2)+(1-\tau')(\ldots)$ with the
same kind of error term.  The centre terms cancel, and the corner errors give
$\lvert d_++d_--2\tau'\rvert\le2\zeta^{-6}\Delta$.  The target notch depths on
these two sides are both $1-\alpha=\tau+\sigma$, and the comparison notches are
within $\zeta^{-6}\Delta$ of the target notches, so $\lvert2(\tau+\sigma)-2\tau'
\rvert\le4\zeta^{-6}\Delta$.  On the two vertical sides the target depths are
$1-\beta=\tau-\sigma$, and the same computation gives $\lvert2(\tau-\sigma)-2\tau'
\rvert\le4\zeta^{-6}\Delta$.  Subtracting, $4\sigma\le8\zeta^{-6}\Delta$, so
$\sigma\le\zeta^{-10}\Delta$, which contradicts $\Delta<B^{-5000}\sigma$.

\emph{The branch $a\le10^{-16}$.  Ratio and hull.}  Here $\tau\le a$,
$\tau\pm\sigma\in[0.49a,1.01a]$ and $f_G=4\ell\ge3.9$.  By
\Cref{lem:convex-price} with $C_0=[-1,1]^2$, $(1-R')f_E/6\le\area{E\triangle
C_0}\le\Delta+(c_G-f_G)=\Delta+4\tau$, so $1-R'\le500a$.  Then
$\area{C_E\triangle C_G}\le(c_E-f_E)+\Delta+(c_G-f_G)\le2\cdot10^3a$ by
\eqref{eq:fan-areas}.  If a point of $B(0,1/4)$ were outside $C_E$, a line
through it would separate it from $C_E$ and cut from $B(0,1/2)\subseteq C_G$ an
area larger than $0.15>2\cdot10^3a$; so $B(0,1/4)\subseteq C_E$.  A point of $C_E$ at
distance $\rho$ from $0$ spans with this disk a set of area at least $\rho/8$,
so $C_E$ lies in the disk of radius $100$.  Put $\tau'=(1-R')/(1+R')\le500a$.
(If $E$ is convex, take $\tau'=0$ and any $P'\in E$; the patch argument below then
gives a contradiction directly, so $E$ is not convex.)

\emph{Patches.}  On each side of the square write its support as $n\cdot x=d$
($d=1$, $n$ the outer normal), use the longitudinal fraction $t\in[0,1]$ along
the side and the inward height $y=d-n\cdot x$, and let $\gamma=10^{-6}$.  The
three rectangles
\[
  [\gamma,2\gamma]\times[10^{-4}a,2\cdot10^{-4}a],\qquad
  [1-2\gamma,1-\gamma]\times[10^{-4}a,2\cdot10^{-4}a],\qquad
  [0.49,0.51]\times[\gamma,2\gamma]
\]
lie in $G$: at fraction $t\le2\gamma$ (or $t\ge1-2\gamma$) the leg of the side
has inward height at most $2t(\tau\pm\sigma)\le4.04\cdot10^{-6}a<10^{-4}a$, the
notch depth $1.01a$ is far below $\gamma$, and the other sides of $G$ are at
distance at least $10^{-6}$ from these rectangles.  Each rectangle has area at
least $2\cdot10^{-10}a>\Delta$, so it contains a point $p_j$ of $E$.  By
$E\supseteq P'+(1-\tau')(C_E-P')$: in each nonradial sector with tips $A,D$ the
notch $M=P'+(1-\tau')(\frac{A+D}2-P')$ is the midpoint of the contracted chord
from $A_\tau=P'+(1-\tau')(A-P')$ to $D_\tau=P'+(1-\tau')(D-P')$, so
$\conv\{P',A_\tau,D_\tau\}=\conv\{P',A_\tau,M\}\cup\conv\{P',M,D_\tau\}$ lies in
$\conv\{P',A,M\}\cup\conv\{P',M,D\}\subseteq E$.  So the triangle with vertices
$q_j=P'+(1-\tau')(p_j-P')$ lies in $E$.  Their heights are
$y(q_j)=(1-\tau')y(p_j)+\tau'(d-n\cdot P')$ and their fractions move by at most
$51\tau'\le10^5a$.  If $\tau'(d-n\cdot P')\le10^{-2}a$, then $y(q_1),y(q_2)$
lie in $[-6\cdot10^4a,0.011a]$ (as $\lvert d-n\cdot P'\rvert\le101$) and
$y(q_3)\ge0.9\gamma$; then the triangle covers the strip $0.4\le t\le0.6$,
$0.05a\le y\le0.1a$, because its lower edge $[q_1,q_2]$ stays below height
$0.011a$ and its two upper edges are above height $0.7\gamma$ there.  This strip
lies in the missing triangle of the notch of that side, whose depth is at least
$0.8\cdot0.49a$ on $0.4\le t\le0.6$, and it has area $0.02a>\Delta$: a
contradiction.  Hence on all four sides
\begin{equation}
  \tau'(d-n\cdot P')>10^{-2}a,\qquad d-n\cdot P'\ge2\cdot10^{-5},\qquad
  10^{-7}a\le1-R'\le500a .
  \label{eq:sq-patch}
\end{equation}

\emph{The angular fit.}  By \eqref{eq:sq-patch} the centre $P'$ is at least
$2\cdot10^{-5}$ inside every side, and every leg of $G$ is inclined to its side
by at most $2a$ and has its notch at depth at most $1.01a$; so every edge line of
$G$ has $P'$ strictly on its inner side, at distance at least $10^{-5}$.  Hence
$G$ is star-shaped about $P'$, its reciprocal radius $G(\theta)$ lies in
$[1/3,10^5]$, and $\lvert G'\rvert\le10^5$ on its pieces (on a line at distance
$s$ the reciprocal radius has derivative at most $1/s$).  The observation is the
whole circle about $P'$, with $L=1$, $J_0=1$, $\eps_0=\Delta\le
B^{-6000}a$, $b_{\rm obs}=a$; $\beta'=(1-R')/R'\in[a/B,Ba]$ by
\eqref{eq:sq-patch}; the eight target labels have angular spacings between
$1/B$ and $B$; and at a junction of edge vectors $d_1,d_2$ at the position $v$
(relative to $P'$) the jump of the reciprocal derivative is
\begin{equation}
  \lvert v\rvert\,\frac{\lvert[d_1,d_2]\rvert}{\lvert[v,d_1][v,d_2]\rvert},
  \label{eq:recip-jump}
\end{equation}
the norm of the difference of the two incident linear forms (which vanishes in
the direction $v$).  At a notch $\lvert[d_1,d_2]\rvert=2(\tau\pm\sigma)\ge
0.98a$ and $10^{-5}\le\lvert v\rvert\le3$, so the downward jump is at least
$a/B$; at a corner it is upward and at least $1/B$.  Select the four notches.
\Cref{lem:fit} applies.  By (ii) each target notch lies in the open interior of a
distinct comparison gap with legs at least $B^{-78}$ long; let $A',D'$ be its two
tips and $M'$ its notch.  By (iv), with $J_i\ge1/B$ and
$l_i^+-l_i^-\le B^{44}\Delta/a$ (by the proof of \Cref{lem:fit}(iv)), the angles of $A',D'$ are within
$B^{44}\Delta/a+B^{218}\Delta\le B^{220}\Delta/a$ of those of the target corners;
by (iii) their reciprocal radii are within $B^{207}\Delta+B\cdot B^{220}\Delta/a$
of the target values, and radii lie in $[10^{-5},3]$, so $A'$ and $D'$ are within
$B^{240}\Delta/a$ of the corners.  The comparison notch is where the two fitted
forms agree; the two target forms differ by the jump (at least $a/B$) times
$\sin(\theta-\theta_p)$, so by (iii) the notch angle is within $B^{215}\Delta/a$
of the target notch, and $M'$ is within $B^{240}\Delta/a$ of it.  Each of these
three comparison points lies on a fitted leg line that is within $B^{210}\Delta$
in normal distance of the corresponding target leg line on the disk of radius
three (by the value bound of (iii)), and the target legs are inclined to the side
by at most $2a$; so in the side normal $n$ each of the three points differs from
its target point by at most $B^{210}\Delta+2a\cdot2B^{240}\Delta/a\le
B^{250}\Delta$.  The notch formula $n\cdot M'=(1-\tau')(n\cdot A'+n\cdot
D')/2+\tau'n\cdot P'$ against the target value $n\cdot M=d-(\tau\pm\sigma)d$
gives on each side
\begin{equation}
  \bigl\lvert(\tau'-(\tau\pm\sigma))d-\tau'n\cdot P'\bigr\rvert\le B^{252}\Delta .
  \label{eq:sq-sidelaw}
\end{equation}
Adding the two horizontal sides ($n=(0,\pm1)$, $d=1$) the centre terms cancel and
$\lvert2\tau'-2(\tau+\sigma)\rvert\le B^{265}\Delta$; adding the two vertical sides
gives $\lvert2\tau'-2(\tau-\sigma)\rvert\le B^{265}\Delta$.  Subtracting,
$\sigma\le B^{265}\Delta$, which contradicts $\Delta<B^{-5000}\sigma$.

In both branches, therefore, $\area{G\triangle E}\ge B^{-5000}\sigma$ for every
$E\in\Eq$, and $\dstar(G)/f_G\ge B^{-5000}\sigma/4\ge B^{-5100}\sigma$.
\end{proof}

\subsection{Thin tests}
\label{subsec:thin-tests}

Let $0<R\le10^{-80}$.  The \emph{triangle} target has its tips at the vertices
of the regular triangle inscribed in the unit circle, centre $0$, ratio $R$, and
one notch displaced by $R\sigma$ parallel to its lid, $0\le\sigma\le10^{-4}$.
The \emph{diamond} target has tips $e_1,e_2,-e_1,-e_2$, ratio $R$, and all
notches \eqref{eq:notch} taken about the point $p=(-(R+u)/(1-R),0)$, $0\le
u\le10^{-3}R$.  Both have $2R<f_G<5R$ and $f_G/(2c_G-f_G)=R$, and both are simple
with the indicated hulls.  Indeed, for notches \eqref{eq:notch} about a centre
in the hull, each nonradial sector is occupied in the fraction $2R/(1+R)$ of its
triangle (the two triangles with third vertices the centre and the notch, as in
the converse part of \Cref{prop:fans}); this uses no wall inequality.  So
$f_G=2Rc_G/(1+R)$ and $f_G/(2c_G-f_G)=R$, with $c_G=3\sqrt3/4$ for the triangle
and $c_G=2$ for the diamond, which gives $2R<f_G<5R$.  In the triangle the
displaced notch moves parallel to its lid, which changes neither the height of
its pocket over the lid nor the pocket's area, so $f_G$ and $c_G$ are unchanged.
The notch of a sector with tips $A,D$ about the centre $q$ has coefficients
$R/(1+R)$ in the basis $A-q,D-q$; the displacement in the triangle changes them
by at most $2\cdot10^{-4}R$, so they stay positive with sum less than $1$, and
the diamond centre $p$ is interior to the diamond.  Hence every notch lies in
the open triangle of its sector, the target is the union of its sector triangles
about the centre, a simple star polygon, and its hull is the stated one.

\begin{lemma}[Thin arm inverse]
\label{lem:thin-inverse}
If $E\in\Eq$ and $\Delta=\area{G\triangle E}<10^{-35}R$, then there is exactly
one comparison tip $v_i'$ for each target tip $v_i$ and no other, in the same
cyclic order, and
\begin{equation}
  \lvert M_i'-M_i\rvert\le10^8\Delta,\qquad
  \lvert(v_i'-v_i)_{\perp v_i}\rvert\le10^{12}\Delta,\qquad
  \lvert(v_i'-v_i)_{\parallel v_i}\rvert\le10^{12}\Delta/R .
  \label{eq:thin-inverse}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: target tubes.}  The target is the union of the triangles with one
outer vertex $v_i$ and the other two among its centre and its two incident
notches.  The centre and the notches have norm less than $4R$ (for the triangle
$\lvert M\rvert\le\frac R{1+R}\lvert v_i+v_{i+1}\rvert+R\sigma<2R$; for the
diamond $\lvert p\rvert<2R$ and $\lvert M\rvert\le\lvert p\rvert+\frac
R{1+R}(\sqrt2+2\lvert p\rvert)<4R$).  So a point of the triangle with outer vertex
$v_i$ is $\theta v_i+(1-\theta)w$ with $\lvert w\rvert<4R$, and the target lies
in the union of the $5R$-neighbourhoods of the segments $[0,v_i]$.  In
coordinates $(x,y)$ along $v_i$ and along its positive perpendicular, a triangle
with another outer vertex $v_j$ has $x\le\max(v_j\cdot v_i,4R)\le4R$, since
$v_j\cdot v_i\le0$ for $j\ne i$.  So on $1/4\le x\le9/10$ only the two triangles
of the arm of $v_i$ meet the line $x={\rm const}$; they meet along the segment
from $v_i$ to the centre, and the section is the interval between the two legs,
\begin{equation}
  y_\pm(x)=\frac{(M_\pm)_\perp}{1-(M_\pm)_\parallel}(1-x),
  \label{eq:thin-legs}
\end{equation}
where $M_\pm$ are the incident notches.  In the triangle the transverse
coordinates of $M_\pm$ before the shift differ by $\sqrt3R/(1+R)$, and the shift
changes this by at most $10^{-4}R$.  In the diamond, at the tips $\pm e_2$ the
transverse coordinates of the two notches are $-u/(1+R)$ and $-(2R+u)/(1+R)$ up
to sign, and at $\pm e_1$ they are $\pm R/(1+R)$; in all cases they differ by
$2R/(1+R)$.  With denominators in $[1-4R,1+4R]$, the two slopes in
\eqref{eq:thin-legs} differ by at least $1.5R$, each has absolute value at most
$5R$, and the section has width at least $1.5R(1-x)\ge R/20$ on
$1/4\le x\le9/10$.

\emph{Step 2: a disk in $C_E$, and the ratio.}  Since $\Delta<10^{-35}R$ and
$f_G>2R$, more than $0.9$ of $\area E$ overlaps $G$, which lies in the disk of
radius four; by \Cref{lem:strip}, $E$ has diameter at most $10^6$ and lies in the
disk of radius $10^7$.  Each outer patch $0.85\le x\le0.9$ of a target arm has
area at least $0.05\cdot R/20>\Delta$, so it contains a point $p_i\in E$.  In
every unit direction $w$ some target ray has $w\cdot v_i\ge1/2$ (the rays are
$120^\circ$ or $90^\circ$ apart), so $h_{C_E}(w)\ge0.85/2-5R>1/4$, and
$B(0,1/4)\subseteq C_E$.  The ratio $R'=f_E/(2c_E-f_E)$ (valid also for convex
$E$) satisfies, by $R<f_E<6R$ and $\pi/16\le c_E\le10^{14}$,
\begin{equation}
  10^{-16}R\le R'\le100R .
  \label{eq:thin-ratio}
\end{equation}
In particular $E$ is not convex.

\emph{Step 3: the centre.}  For each arm let $\Pi_i$ be the target patch
$1/4\le x\le3/4$, of area at least $R/40$, and $H_i$ the image of $E\cap\Pi_i$
under the halving $x\mapsto P'+(x-P')/2$.  As $P'\in K(E)$, $H_i\subseteq E$,
and $\area{H_i}\ge(R/40-\Delta)/4>10^{-3}R$.  The set $H_i$ lies in the strip of
half-width $5R/2$ about the line through $P'/2$ in the direction $v_i$.  Such a
strip meets the $5R$-tube of a target ray not parallel to $v_i$ in area at most
$(5R)(10R)/\sin(\pi/3)<60R^2$ for the triangle and $50R^2$ for the diamond, so
in total less than $10^3R^2$; and $\area{H_i\setminus G}\le\Delta$.  As
$10^3R^2+\Delta<10^{-3}R$, the set $H_i$ meets the tube of a target ray parallel
to $\pm v_i$, so the two parallel midlines are at distance at most
$5R/2+5R$, that is, $\lvert P'\cdot v_i^\perp\rvert\le15R$.  Two independent
directions give $\lvert P'\rvert\le100R$.

\emph{Step 4: every comparison ray is macroscopic and assigned.}  By the inball
and $\lvert P'\rvert\le100R$, $P'$ is at distance at least $1/5$ from $\partial
C_E$, and distances from $P'$ to comparison tips lie between $1/5$ and
$3\cdot10^7$.  Let $Y,W$ be distinct comparison tips with unit directions
$v',w'$ from $P'$, and $n$ the certificate \eqref{eq:certificate} of $Y$.  Then
$1/(3\cdot10^7)\le\lvert n\rvert\le5$, so for $\hat n=n/\lvert n\rvert$ we have
$\hat n\cdot v'\ge1/(1.5\cdot10^8)$ and $\hat n\cdot w'\le R'\cdot
3\cdot10^7\cdot5\le1.5\cdot10^{10}R$; hence $\lvert v'-w'\rvert\ge10^{-9}$.  By
$\lvert Y-W\rvert^2=(r_1-r_2)^2+r_1r_2\lvert v'-w'\rvert^2$ with $r_i\ge1/5$,
distinct tips are at distance at least $2\cdot10^{-10}$, and the determinant of
two consecutive tip vectors about $P'$ (the length of the edge of $C_E$ between
them times its distance from $P'$) is at least $10^{-12}$.  Each tip is
therefore incident to an occupied triangle (with third vertex $P'$ or the notch)
of area at least $\frac{R'}{2(1+R')}10^{-12}\ge2.5\cdot10^{-29}R$, by
\eqref{eq:fan-areas} and \eqref{eq:thin-ratio}.  The subtriangle at the tip with
half the two incident edge lengths has a quarter of this area, more than
$10^{-30}R$.  Its two other original vertices, $P'$ and the notch
$M=P'+\rho'(A+D-2P')$, have norm at most $100R+100R(2\cdot10^7+1)\le10^{10}R$, so
the subtriangle lies in the tube of radius $10^{10}R+100R$ about the ray from $0$
parallel to the comparison ray, and its points have longitudinal coordinate at
least $\frac12(\frac15-100R)-10^{10}R>1/12$.  Since $\Delta<10^{-30}R$, the
subtriangle has a point $z$ of $G$, hence of a target tube.  Write
$z=rv'+\zeta_1=tv_j+\zeta_2$ with $r\ge1/12$, $t\ge0$,
$\lvert\zeta_1\rvert\le(10^{10}+100)R$, $\lvert\zeta_2\rvert\le5R$; then $\lvert
r-t\rvert\le\lvert\zeta_1\rvert+\lvert\zeta_2\rvert$ and
$r\lvert v'-v_j\rvert\le2(\lvert\zeta_1\rvert+\lvert\zeta_2\rvert)$, so $\lvert
v'-v_j\rvert<10^{13}R$.  Each comparison tip is thus assigned to a target ray,
and no two to the same one, since $2\cdot10^{13}R<10^{-9}$.

\emph{Step 5: no arm is missing.}  The point $p_i$ of Step 2 lies in a sector
triangle of $E$, so it is a convex combination of one comparison tip and points
of norm at most $10^{10}R$, and $p_i\cdot v_i\ge0.85$.  A comparison tip
assigned to $v_j\ne v_i$ has $v_i$-coordinate at most
$100R+3\cdot10^7\cdot10^{13}R<10^{-1}$, since $v_j\cdot v_i\le0$.  So the tip is
assigned to $v_i$, every target ray is represented, and its comparison tip has
$v_i$-coordinate at least $0.84$.  So there is exactly one comparison tip per
target tip and no other, in the same cyclic order.  For $x\in[1/4,1/2]$ in the
coordinates of $v_i$, every other comparison triangle has all its vertices at
$x<1/10$, and the two triangles of the matched tip $v_i'$ meet along $[P',v_i']$;
so the comparison section is the interval between the two legs at $v_i'$, which
are affine graphs over this interval, and the endpoint order agrees with the
target's by the positive orientation at the tip of largest longitudinal
coordinate.

\emph{Step 6: the anisotropic line inverse.}  The integral over $x\in[1/4,1/2]$
of the length of the symmetric difference of the two sections is at most
$\Delta$, so outside a set of length $1/20$ that length is at most $20\Delta$.
Disjoint sections would cost at least $R/20>20\Delta$; for overlapping intervals
the cost is the sum of the two endpoint differences.  So on a set of length at
least $1/8$ both endpoint errors are at most $20\Delta$ (when $\Delta=0$, use
the almost-everywhere equalities).  Two of its points at distance at least
$1/16$ give, for the comparison leg $y=m'x+q'$ against the target leg $y=mx+q$,
$\lvert m'-m\rvert\le640\Delta$ and $\lvert q'-q\rvert\le340\Delta$; we keep
$10^4\Delta$ for both.  At a notch the two target lines lie along different arm
directions, perturbed in slope by at most $5R$, so their unit normals have
determinant at least $1/2$, and the comparison normals, each within
$2\cdot10^4\Delta$, have determinant at least $1/3$; subtracting the normalized
equations at the target notch and inverting gives $\lvert M_i'-M_i\rvert\le
10^8\Delta$.  At a tip, evaluate the two fitted leg equations at the old
longitudinal coordinate $1$, where both target lines pass through $v_i$: their
ordinates differ by at most $4\cdot10^4\Delta$, and their slopes differ by at
least $1.5R-2\cdot10^4\Delta\ge R$, so their intersection has longitudinal error
at most $4\cdot10^4\Delta/R$.  Each fitted slope is at most $6R$, so the
transverse error is at most $2\cdot10^4\Delta+6R\cdot4\cdot10^4\Delta/R<
10^6\Delta$.  This proves \eqref{eq:thin-inverse}.
\end{proof}

\begin{proposition}[Thin lower tests]
\label{prop:thin-tests}
For the triangle, $e_G\le10^5\sigma$ and $\dstar(G)\ge10^{-40}R\sigma$.  For the
diamond, $e_G^2\le400u$ and $\dstar(G)\ge10^{-40}u$.
\end{proposition}

\begin{proof}
\emph{Triangle: the defect.}  Let $Y$ be the reflected polygon of the centred
regular triangle with ratio $R$, with tips $v_i$ and reflected apexes
$T_i=(v_i+v_{i+1})/(1+R)$.  By the turn computation in the proof of
\Cref{prop:fans}, its turn at a tip has determinant $(R(d+g)-[X,Z])/(1+R)^2=
\frac{\sqrt3}2\frac{1+2R}{(1+R)^2}$ (here $d=g=\sqrt3/2$, $[X,Z]=-\sqrt3/2$), and at
an apex $\frac{\sqrt3}2\frac{1-R}{1+R}$; both exceed $1/2$, and its edges have
lengths in $[0.99,1.01]$.  Displacing the notch $M$ of one gap $A,D$ by $\delta$,
$\lvert\delta\rvert=R\sigma$, moves the reflected apex $T=A+D-M$ by $-\delta$,
which keeps every turn positive and the sines between consecutive normals
above $1/5$; let $Y$ now denote the reflected polygon of $G$.  A leg $[A,M]$ of $G$
is parallel to the reflected leg $[T,D]$, so for their common outer normal $n$,
$n\cdot A=n\cdot M$ and $n\cdot D=n\cdot T$, and, with $M_0=RT_0$ the
undisplaced notch and apex,
\[
  n\cdot A-R\,n\cdot D=n\cdot M-R\,n\cdot T=n\cdot(M_0-RT_0)+(1+R)\,n\cdot\delta
  =(1+R)\,n\cdot\delta ;
\]
for undisplaced gaps the same quantity is $0$.  So the six inner half-planes of
$G$ are those of $RY$ with levels moved by at most $(1+R)R\sigma$.  Consecutive
normals have sine at least $1/5$, so the vertices of the intersection of these
half-planes are within $50R\sigma$ of the vertices of $RY$, and the edges of
$RY$, of length at least $0.99R$, keep length at least $0.99R-100R\sigma>0$.
Hence all six lines are edges of this convex polygon, which is $K(G)$ by
\Cref{lem:halfplanes}, and $u_0=h_K-Rh_Y$ satisfies $\lVert u_0\rVert_\infty,
\lVert u_0'\rVert_\infty\le100R\sigma$ (on each normal interval $u_0$ is the
support of the difference of two corresponding vertices).  Every edge of $G$
lies on a supporting line of $K=K(G)$, so the two sides of the support formula
agree: by \eqref{eq:support-formula} and the shoelace formula, $f_G=V(K,S)$ for
the Euler companion $S$ of $G$, which has the edge vectors of $G$ in normal order,
as does $Y$; so $S$ is a translate of $Y$ and $f_G=V(K,Y)$.  By
\Cref{lem:reversal}, $\area Y=2c_G-f_G$.  Writing $h_K=Rh_Y+u_0$ and expanding,
\begin{equation}
  D_G=f_G^2-k_G(2c_G-f_G)=V(K,Y)^2-\area Y\,V(K,K)
     =V(Y,u_0)^2-\area Y\,\Vf(u_0,u_0),
  \label{eq:DG-identity}
\end{equation}
since the terms in $R$ cancel.  Here $\lvert V(Y,u_0)\rvert=\frac12\lvert\sum_e
\ell_eu_0(n_e)\rvert\le\frac12\cdot7\cdot100R\sigma$ (the perimeter of $Y$ is
less than $7$: six edges of length at most $1.01$), $\lvert\Vf(u_0,u_0)\rvert\le\pi\cdot2\cdot10^4R^2\sigma^2$ and
$\area Y<10$, so $D_G\le5\cdot10^6R^2\sigma^2$ and, with $f_G\ge2R$,
$e_G\le10^5\sigma$.

\emph{Triangle: the inverse.}  Let $E\in\Eq$ with $\Delta<10^{-35}R$, and match
its tips by \Cref{lem:thin-inverse}.  Put $\rho=R/(1+R)$ and $\rho'=R'/(1+R')$.
For an undisplaced gap $v_j,v_{j+1}$ the target notch is $\rho(v_j+v_{j+1})$ and
the comparison notch is $P'+\rho'(v_j'+v_{j+1}'-2P')$, so
\[
  M_j'-M_j=(1-2\rho')P'+\rho'\bigl((v_j'-v_j)+(v_{j+1}'-v_{j+1})\bigr)
  +(\rho'-\rho)(v_j+v_{j+1}) .
\]
Subtracting this for the two undisplaced gaps removes $P'$ and leaves
$(\rho'-\rho)$ times a difference of two tip sums of length $\sqrt3$.  With
\eqref{eq:thin-inverse}, each tip error at most $2\cdot10^{12}\Delta/R$, and
$\rho'\le R'\le100R$, this gives
$\sqrt3\lvert\rho'-\rho\rvert\le2\cdot10^8\Delta+4\rho'\cdot2\cdot10^{12}
\Delta/R\le10^{15}\Delta$, hence $\lvert R'-R\rvert\le10^{17}\Delta$; and one of
the two equations, with $1-2\rho'>1/2$, gives $\lvert P'\rvert\le10^{19}\Delta$.
For the displaced gap the target notch is $\rho(v_j+v_{j+1})+\delta$, so the same
equation gives $R\sigma=\lvert\delta\rvert\le10^{22}\Delta$.  Hence, for every
$E\in\Eq$, $\Delta\ge\min(10^{-22}R\sigma,10^{-35}R)\ge10^{-40}R\sigma$, and
$\dstar(G)\ge10^{-40}R\sigma$.

\emph{Diamond: the defect.}  With $p=(p_x,0)$, $p_x=-(R+u)/(1-R)$, the wall
\eqref{eq:wall} at the tip $Y=e_1$, with neighbours $X=-e_2$ and $Z=e_2$, has
$[X,Y]_p=[Y,Z]_p=1-p_x$ and $[X,Z]_p=-2p_x$, so its value is
\[
  R\bigl([X,Y]_p+[Y,Z]_p\bigr)-[X,Z]_p=2R(1-p_x)+2p_x=-2u ;
\]
the wall at $-e_1$ has value $4R+2u$, and those at $\pm e_2$ have value $2R$.
For notches \eqref{eq:notch} about $p$ the reflected region $Y$ (notches replaced
by $T=p+(A+D-2p)/(1+R)$) is a simple region, radial about $p$, even where a
reflected turn is negative, and, as in the converse part of \Cref{prop:fans}, the
inner half-planes of $G$ are the images of those of $Y$ under the contraction by
$R$ about $p$.  By \Cref{lem:halfplanes} applied to both,
\begin{equation}
  K(G)=p+R(K(Y)-p),\qquad \frac{D_G}{f_G^2}=1-\frac{\area{K(Y)}}{\area Y},
  \label{eq:diamond-kernel}
\end{equation}
using $f_G=R\area Y$ and $2c_G-f_G=\area Y$ from the sector areas.  At $u=0$ the
reflected region $Y_0$ is convex (its turn at $e_1$ is zero), contains the
diamond, so its support levels about $0$ are at least $1/\sqrt2$, and lies in
the disk of radius three.  As $u$ increases, the tips are fixed and each
reflected apex moves by at most $2u$; the reflected legs have length at least
$1/2$, so their unit normals turn by at most $16u$.  Let $\{n_u\cdot x\le c_u\}$
be an inner half-plane of $Y$ and $\{n_0\cdot x\le c_0\}$ the corresponding one
of $Y_0$ (at the formerly flat turn at $e_1$ both new legs correspond to the
same old line).  Then $c_u\ge c_0-3\cdot16u-2u$, while for $x\in Y_0$,
$(1-200u)\,n_u\cdot x\le(1-200u)(c_0+48u)\le c_0-50u$ because $c_0\ge1/\sqrt2$.
So $(1-200u)Y_0$ lies in every inner half-plane of $Y$, hence in $K(Y)$.  The
area of $Y$ does not depend on $u$, since $\area Y=2c_G/(1+R)$, so
\eqref{eq:diamond-kernel} gives $e_G^2=D_G/f_G^2\le1-(1-200u)^2\le400u$.

\emph{Diamond: the inverse.}  Let $E\in\Eq$ with $\Delta<10^{-35}R$.  The
subtraction of \emph{Triangle: the inverse}, applied to two neighbouring gaps
whose tip sums differ by a vector of length $2$ (the remote tips of the two sums
are opposite), gives $\lvert R'-R\rvert+\lvert P'-p\rvert\le10^{20}\Delta$.  The
matched tip $e_1'$ has the neighbours $v_4'$ and $v_2'$ matched to $-e_2$ and
$e_2$, and its two determinants are close to $1-p_x>0$, so the wall
\eqref{eq:wall} holds there for $E$:
$R'([v_4',e_1']_{P'}+[e_1',v_2']_{P'})-[v_4',v_2']_{P'}\ge0$.  We compare this
with the target value $-2u$.  In $[v_4'-P',v_2'-P']$ the abscissas of
$v_4',v_2'$ (transverse to $\pm e_2$) have errors at most $10^{12}\Delta$ and
multiply ordinates of size at most two, while their ordinates have errors up to
$10^{12}\Delta/R$ but multiply abscissas of size at most $2R+2\cdot10^{20}\Delta$;
with the centre error this determinant changes by at most $10^{23}\Delta$.  The
other two determinants change by at most $10^{13}\Delta/R$ each, and they are
multiplied by $R'\le100R$; the change of $R'$ costs at most
$4\cdot10^{20}\Delta$; and the quadratic error terms are at most
$10^{33}\Delta^2/R\le\Delta$.  So the wall value changes by at most
$10^{25}\Delta$, and $0\le-2u+10^{25}\Delta$.  Hence, for every $E\in\Eq$,
$\Delta\ge\min(2\cdot10^{-25}u,10^{-35}R)\ge10^{-40}u$ (as $R\ge10^3u$), and
$\dstar(G)\ge10^{-40}u$.
\end{proof}

\subsection{The perpendicular arms}
\label{subsec:arms}

Let $0<H=3/(m+1)\le10^{-4}$, $0<\lambda\le10^{-8}H^2$, $0<s\le H^3$ and
$R=1-\lambda$.  Starting from $x_0=H$, $y_0=s-H$, let $x_i=(i+1)H$ for $0\le
i\le m$, $S_0=0$,
\begin{equation}
  S_i-S_{i-1}=\frac{2\lambda(x_iS_{i-1}-y_i)}{H-\lambda x_i},\qquad
  y_{i+1}=y_i+HS_i .
  \label{eq:arm-recursion}
\end{equation}
Reflect in $x=y$ to obtain the second arm, join the arms by the outer tips
$(4,1)$, $(4,5/2)$, $(5/2,4)$, $(1,4)$, close by the bevel $x+y=s$, and insert the
notches \eqref{eq:notch} about the external point $0$ on all other gaps.  Call
the resulting polygon $G$.  With $B_i=x_iS_i-y_i$,
\begin{equation}
  B_i=B_{i-1}\frac{H+\lambda x_i}{H-\lambda x_i},\qquad
  0.99H\le B_i\le1.01H,\quad 0\le S_i\le20\lambda/H,\quad
  1.9\lambda\le S_i-S_{i-1}\le2.1\lambda ,
  \label{eq:arm-bounds}
\end{equation}
since $\sum\log\frac{1+t_i}{1-t_i}\le4\sum t_i$ with $t_i=\lambda x_i/H$ and
$\sum x_i\le9/H$.  In detail: $B_i-B_{i-1}=x_i(S_i-S_{i-1})$ because
$B_{i-1}=x_iS_{i-1}-y_i$, and \eqref{eq:arm-recursion} reads
$H(S_i-S_{i-1})=\lambda(x_i(S_i+S_{i-1})-2y_i)=\lambda(B_{i-1}+B_i)$, which
gives the product formula; $\sum t_i\le9\lambda/H^2\le10^{-7}$ and
$B_0=H-s\in[H-H^3,H]$ give the bounds on $B_i$, then the slope formula gives
$1.9\lambda\le S_i-S_{i-1}\le2.1\lambda$ and $0\le S_i\le2.1\lambda m\le
20\lambda/H$, and $-1.01H\le y_m\le-0.98H$.  The ear and adjacent determinants
(about $0$) at an internal arm vertex are $H^2(S_i-S_{i-1})$, $HB_{i-1}$,
$HB_i$, and \eqref{eq:arm-recursion} is exactly equality in the unperturbed
wall: $H(S_i-S_{i-1})=\lambda(B_{i-1}+B_i)$.  (For consecutive tips $X,Y,Z$,
$[X,Z]=[X,Y]+[Y,Z]-[Y-X,Z-Y]$, so the wall value
$R([X,Y]+[Y,Z])-[X,Z]$ equals the ear minus $\lambda([X,Y]+[Y,Z])$.)

\begin{lemma}
\label{lem:arm-polygon}
$G$ is a simple polygon, its kernel is the intersection of $RY$ with $\{x+y\ge
s\}$, and
\[
  1<f_G,c_G<30,\qquad e_G\le10^6\lambda s,\qquad
  1-z_G=\lambda+\frac{\lambda s(2H-s)}{2\area Y} .
\]
\end{lemma}

\begin{proof}
\emph{The reflected list $Y$ is convex.}  The tips of $G$ are, in order, the
lower arm vertices $(x_i,y_i)$, the four outer tips, the reflected arm, and the
two ends $(H,s-H)$, $(s-H,H)$ of the bevel; every gap other than the bevel has
positive determinant about $0$ (on the arm it is $HB_i>0$, and at the outer
tips, e.g., $[(3,y_m),(4,1)]=3-4y_m>0$), and the tips other than the bevel ends
sweep an angle less than $\pi$ about $0$.  By the turn computation of
\Cref{prop:fans} (centre $0$), the reflected turn at a two-positive tip has the
sign of its wall value.  At the internal arm vertices it is zero.  At the outer
tips, and at the last arm tip $(3,y_m)$, the ear is at least $H/4$ (at the
outer tips at least $1/2$, since the adjoining directions turn by about
$45^\circ$ and are perturbed in inclination by less than $100\lambda$), while
$\lambda([X,Y]+[Y,Z])\le100\lambda<H/4$; so these turns are positive.  At an
inserted apex the turn is $(1-R)[A,D]/(1+R)>0$.  At the first tip $(H,s-H)$ the
incoming edge is the bevel, of direction $(1,-1)$, and the outgoing reflected
vector is $(Z-RY)/(1+R)$ with $Z-RY=(H+\lambda H,-\lambda(H-s))$ (as $S_0=0$),
whose determinant with $(1,-1)$ is $H+\lambda s>0$; the last tip is symmetric.
So $Y$ is convex.

\emph{$G$ is simple.}  Each notch $M=\frac R{1+R}(A+D)$ lies in the open
triangle $\conv\{0,A,D\}$ of its gap, and these triangles have disjoint
interiors because the gaps are in increasing angular order about $0$; so the
legs meet only at consecutive endpoints.  The notches have sum coordinate
$x+y$ larger than $s$: on the first arm gap the ends have sum coordinates $s$ and
$s+H$, so its notch has sum coordinate $\frac R{1+R}(2s+H)>s$, and the other gaps
have larger clearance.  So no leg meets the straight bevel except at its ends.

\emph{The kernel.}  By \Cref{lem:halfplanes}, $K(G)$ is the intersection of the
inner half-planes of the edges of $G$.  Each leg $[A,M]$ is parallel to the
reflected leg $[T,D]$ and passes through $M=RT$, so its inner half-plane is the
image of that of $[T,D]$ under the contraction by $R$ about $0$, as in the
converse part of \Cref{prop:fans}; the bevel keeps its own half-plane $\{x+y\ge
s\}$, whereas the contracted bevel half-plane of $RY$ is $\{x+y\ge Rs\}\supseteq
\{x+y\ge s\}$.  Since $Y$ is convex it is the intersection of its edge
half-planes, so $K(G)=RY\cap\{x+y\ge s\}$.  The two lines are at distance
$\lambda s/\sqrt2$; the edges of $RY$ adjacent to the bevel have length at least
$H/5$ and make angles between $1/4$ and $3/2$ with it, so the cut shortens them
by at most $10\lambda s$, and every other edge of $RY$ remains an edge of
$K(G)$.  Hence $u_0=h_K-Rh_Y$ vanishes at every normal of $Y$ other than the
bevel normal, where it equals $-\lambda s/\sqrt2$; on the two adjacent normal
intervals it is the support of a vector of length at most $3\lambda s$, so
$\lVert u_0\rVert_\infty,\lVert u_0'\rVert_\infty\le100\lambda s$.

\emph{Areas and defect.}  The hull $C_G$ lies in $[-1,4]^2$ and contains the
square $[1,3]^2$, so $4<c_G<30$.  The signed sector areas about $0$ (the bevel
sector is negative, of area $-s(2H-s)/2$, and each notched sector is occupied in
the fraction $1-\tau$, $\tau=(1-R)/(1+R)$) give $f_G=(1-\tau)c_G-\tau s(2H-s)/2$,
so $1<f_G<30$.  Every edge of $G$ lies on a supporting line of $K(G)$, so, as in
\Cref{prop:thin-tests}, $f_G=V(K,Y)$ and $\area Y=2c_G-f_G$, and
\eqref{eq:DG-identity} holds.  With $\lvert V(Y,u_0)\rvert\le\frac12\cdot
21\cdot100\lambda s$ (the perimeter of $Y$ is less than $21$),
$\lvert\Vf(u_0,u_0)\rvert\le2\pi(100\lambda s)^2$ and $\area Y<30$, it gives
$D_G\le3\cdot10^6\lambda^2s^2$ and $e_G\le10^6\lambda s$.  Finally
$V(Y,u_0)=\frac12\sum_e\ell_eu_0(n_e)$ by \eqref{eq:support-formula}; only the
bevel edge of $Y$, of length $\sqrt2(2H-s)$, contributes, so $V(Y,u_0)=
-\lambda s(2H-s)/2$, and $z_G=f_G/\area Y=(R\area Y+V(Y,u_0))/\area Y$ gives the
formula for $1-z_G$.
\end{proof}

\begin{lemma}[The fit for the arms]
\label{lem:FIT}
Let $E\in\Eq$ with $\Delta=\area{G\triangle E}\le B^{-2000}\lambda H^2$.  Then
$10^{-6}\lambda\le1-R'\le500\lambda$, and there are ordered distinct comparison
tips on each arm, one for each target tip with $0.9\le x_i\le2.1$, written
$x_i'=x_i+u_i$, $y_i'=y_i+S_iu_i+r_i$, such that
\begin{equation}
  \sum\lvert u_i\rvert\le\frac{C_0\Delta}{\lambda H},\qquad
  \sum\lvert r_i\rvert\le\frac{C_0\Delta}H,\qquad
  \lvert R'-R\rvert+\lambda\lvert P'\rvert\le C_0\Delta,\qquad C_0=B^{400}.
  \label{eq:FIT}
\end{equation}
The comparison may have any number of other tips.
\end{lemma}

\begin{proof}
\emph{Ratio and hull.}  The target lies in the box $[-1,4]^2$, its hull contains
$B((2,2),1/4)$, and $c_G-f_G=\tau(c_G+s(2H-s)/2)\le40\lambda$ by the signed
sector areas of \Cref{lem:arm-polygon}.  By
\Cref{lem:convex-price} with $C_0=C_G$, $(1-R')f_E/6\le\Delta+40\lambda$, so
$\lambda'\defeq1-R'\le500\lambda$ (convex $E$, $\lambda'=0$, is allowed at this
stage).  Then $\area{C_E\triangle C_G}\le(c_E-f_E)+\Delta+(c_G-f_G)\le
10^5\lambda$ by \eqref{eq:fan-areas}.  The disk $B((2,2),1/10)$ lies in $C_E$,
since otherwise a line separating a point of it from $C_E$ would cut a disk of
radius $1/20$ out of $B((2,2),1/4)$; and a point of $C_E$ at distance $\rho$ from
$(2,2)$ spans with this disk an area at least $\rho/10$, so all comparison points
have norm at most $1000$.

\emph{Patches on the macroscopic panels.}  The five macroscopic sides of $C_G$
are the gaps between $(3,y_m)$, $(4,1)$, $(4,5/2)$, $(5/2,4)$, $(1,4)$ and
$(y_m,3)$; they have lengths between $1$ and $3$.  On each, write its supporting
equation $n\cdot x=d$ with outer unit normal $n$ ($1\le d\le6$), the
longitudinal fraction $t\in[0,1]$ and the inward height $y=d-n\cdot x$.  The
target notch \eqref{eq:notch} about $0$ has depth $\tau d$, $\tau=
\lambda/(2-\lambda)$, and longitudinal fraction within $10\lambda$ of $1/2$.  With
$\gamma=10^{-6}$ the three patches
\begin{equation}
  [\gamma,2\gamma]\times[10^{-4}\lambda,2\cdot10^{-4}\lambda],\qquad
  [1-2\gamma,1-\gamma]\times[10^{-4}\lambda,2\cdot10^{-4}\lambda],\qquad
  [0.49,0.51]\times[\gamma,2\gamma]
  \label{eq:patches}
\end{equation}
lie in $G$: the first two are deeper than the local leg height, at most
$4\gamma\tau d\le25\gamma\lambda$; the third is deeper than the whole pocket,
whose depth is at most $6\lambda$; at the end patches the other hull supports
have slack at least $10^{-2}\gamma$ (for normals with sine at least $1/100$
relative to $n$ use the nearer end and the fixed adjacent turns; nearly opposite
normals have slack at least $1/4$ by the inball), at the central patch more than
$10^{-3}$, and every other notch has depth at most $6\lambda$.  Each patch has
area larger than $\Delta$, so it contains a point $p_j\in E$.  As in the proof of
\Cref{prop:square}, $E\supseteq P'+(1-\tau')(C_E-P')$, so the triangle with
vertices $q_j=P'+(1-\tau')(p_j-P')$ lies in $E$, with $y(q_j)=(1-\tau')y(p_j)+
\tau'(d-n\cdot P')$, fractions moved by at most $10^6\lambda$, and
$\tau'\le\lambda'\le500\lambda$.  If $\tau'(d-n\cdot P')\le\lambda/100$, then
$y(q_1),y(q_2)\in[-10^6\lambda,0.011\lambda]$ and $y(q_3)\ge0.9\gamma$, and the
triangle covers the strip $0.4\le t\le0.6$, $0.05\lambda\le y\le0.1\lambda$,
which lies in the missing notch triangle (depth at least $0.8\tau d\ge0.4\lambda$
there) and has area larger than $\Delta$; a contradiction.  So on all five
panels
\begin{equation}
  \tau'(d-n\cdot P')>\lambda/100,\qquad d-n\cdot P'\ge2\cdot10^{-5},\qquad
  10^{-6}\lambda\le\lambda'\le500\lambda .
  \label{eq:panel-heights}
\end{equation}
In particular $E$ is not convex.

\emph{The pin.}  Observe the target about $P'$ on the arc from fraction $0.1$ of
the first macroscopic side to fraction $0.9$ of the last.  Its legs are inclined
to their lids by at most $100\lambda$, so by \eqref{eq:panel-heights} their
supporting heights about $P'$ are at least $10^{-6}$; each pocket spans, seen
from $P'$, the same angular interval as its chord, and the five chords, being
consecutive edges of $C_G$ with $P'$ inside, have disjoint angular intervals.
So the target is radial on this arc, its labels are in strict angular order, and
the band of \Cref{lem:fit} meets no other part of $G$ (the end trimming separates
the nonincident pieces by more than $10^{-3}$).  Radii lie between $10^{-6}$
and $2000$, so the reciprocal radius lies in $[B^{-1},B]$ with derivative at most
$10^6$ on its pieces, and consecutive labels have angular separation with sine
at least $10^{-14}$ (the oriented determinant over the two radii).  By
\eqref{eq:recip-jump}, a notch has $\lvert[d_1,d_2]\rvert=\tau d$ times the lid
length, at least $\lambda$, so its downward jump is at least $\lambda/B$, and the
four outer tips, where $\lvert[d_1,d_2]\rvert\ge1/100$, have upward jumps at
least $1/B$.  With $L=1$, $J_0=1$, $\eps_0=\Delta$, $b_{\rm obs}=\lambda$ and
$\beta'=\lambda'/R'\in[\lambda/B,B\lambda]$, and the five notches selected (they
lie near the middles of their sides, far inside the observation),
\Cref{lem:fit} applies.

The three internal panels (the sides $x=4$, $x+y=13/2$ and $y=4$) have both
ends at outer tips adjacent to two selected notches.  As in the proof of
\Cref{prop:square}, (iv) and (iii) of \Cref{lem:fit} place the two tips and the
notch of the comparison gap matched to such a panel within $B^{240}\Delta/\lambda$
of their target points; the fitted leg lines are within $B^{210}\Delta$ in normal
distance of the target leg lines; and since the legs are inclined to the lid by
at most $100\lambda$, each of the three comparison points differs from its target
in the lid normal by at most $B^{210}\Delta+100\lambda\cdot2B^{240}\Delta/\lambda
\le B^{250}\Delta$.  These are the two actual tips of that comparison gap; they
need not coincide with the tips matched on the neighbouring panels.  The notch
formula of \Cref{rem:sector-gauge} for the comparison gap against the target
value $n\cdot M=(1-\tau)d$ gives, on each internal panel,
\begin{equation}
  \lvert(\tau'-\tau)d-\tau'\,n\cdot P'\rvert\le B^{252}\Delta .
  \label{eq:panel-law}
\end{equation}
In the unknowns $\tau'-\tau$, $\tau'P'_1$, $\tau'P'_2$ the three equations (the
middle one multiplied by $\sqrt2$) have the coefficient matrix
\[
  \begin{pmatrix}4&-1&0\\6.5&-1&-1\\4&0&-1\end{pmatrix}
\]
of determinant $1.5$.  Subtracting the first and third from the middle one gives
$1.5\lvert\tau'-\tau\rvert\le4B^{252}\Delta$, and then the first and third give
$\tau'\lvert P'\rvert\le20B^{252}\Delta$.  Since $\lambda=2\tau/(1+\tau)$,
$\lambda'=2\tau'/(1+\tau')$ and $\lambda\le10^6\lambda'\le2\cdot10^6\tau'$,
\begin{equation}
  \lvert\lambda'-\lambda\rvert+\lambda\lvert P'\rvert\le B^{270}\Delta .
  \label{eq:pin}
\end{equation}

\emph{The arms.}  On the lower arm magnify $y$ by $1/H$, so $J_0=H$ and
$\eps_0=\Delta/H$; the magnified centre has norm at most
$2B^{270}\Delta/(\lambda H)\le B^{-1700}H$.  The notch of the gap from
$(x_i,y_i)$ to $(x_{i+1},y_{i+1})$ is $(1-\tau)$ times its midpoint
$(x_{i+1/2},y_{i+1/2})$, so the two target leg slopes are
\begin{equation}
  S_i+\frac{\tau B_i}{H/2-\tau x_{i+1/2}},\qquad
  S_i-\frac{\tau B_i}{H/2+\tau x_{i+1/2}},
  \label{eq:arm-slopes}
\end{equation}
since $S_ix_{i+1/2}-y_{i+1/2}=B_i$; the corrections lie between $0.9\lambda$ and
$1.1\lambda$.  So the slope drops by between $1.8\lambda$ and $2.2\lambda$ at a
notch (a peak) and rises by between $3.7\lambda$ and $4.3\lambda$ at a tip (a
valley), that is, by amounts of order $\lambda/H$ in magnified coordinates.
Observe from the target tip of abscissa nearest $0.5$ to the one nearest $2.5$.
There the magnified ordinate lies between $-1.1$ and $-0.9$, the magnified slopes
are less than $10^{-5}$, and the angular derivative along the graph,
\[
  \frac{(x-P'_x)(dy/dx)/H-(y-P'_y)/H}{(x-P'_x)^2+((y-P'_y)/H)^2}\in[1/20,2] .
\]
The other arm, the bevel and the outer arc do not meet the observed band.
Consecutive labels have angular separations between $H/100$ and $10H$ and, by
\eqref{eq:recip-jump}, jumps between $10^{-4}\lambda/H$ and $10^4\lambda/H$.  All
target peaks of the observation are counted in Step 3 of the proof of
\Cref{lem:fit}; the selected peaks are those of the gaps incident to the tips with
$0.9\le x_i\le2.1$, and their windows lie well inside the observation.  So
\Cref{lem:fit} applies with $L=H$, $b_{\rm obs}=\lambda$, $\eps_0=\Delta/H\le
B^{-2000}\lambda H$.

For each target tip with $0.9\le x_i\le2.1$ select the comparison tip $l_i^-$
ending the gap matched to the preceding notch.  These are distinct and in order,
by the distinct assignment of the notches.  Summing \eqref{eq:valley} over these
valleys, with $J_i\ge10^{-4}\lambda/H$, $\sum(l_i^+-l_i^-)\le
B^{44}\Delta/(\lambda H)$ (by the proof of \Cref{lem:fit}(iv): the intervening gaps
were erased) and each $\eps_j$ counted at most twice, the angular
errors sum to at most $B^{44}\Delta/(\lambda H)+B^{205}\cdot10^4\cdot2B^{12}
\Delta/(\lambda H)\le B^{230}\Delta/(\lambda H)$.  Back in position: at a
selected tip the reciprocal radius differs from the target value by at most the
value error $B^{195}\eps_j/H$ plus $B$ times the angular error, and the
conversion from angle and reciprocal radius to magnified position costs at most
a factor $B^{10}$; so $\sum\lvert u_i\rvert\le B^{241}\Delta/(\lambda
H)+2B^{217}\Delta/H^2\le B^{260}\Delta/(\lambda H)$, the second term being
smaller because $\Delta/H^2=(\Delta/(\lambda H))(\lambda/H)$ and
$\lambda\le10^{-8}H^2$.  At the same comparison tip, the fitted leg is within
$B^{210}\eps_j/H$ of the target leg in magnified ordinate, hence within
$B^{210}\eps_j$ in the original one, and the target leg slope differs from $S_i$
by at most $10\lambda$ by \eqref{eq:arm-slopes}; so $\lvert r_i\rvert\le
B^{210}\eps_j+10\lambda\lvert u_i\rvert$ and $\sum\lvert r_i\rvert\le
B^{261}\Delta/H$.  With \eqref{eq:pin} this gives \eqref{eq:FIT}, with room.  The
upper arm is the mirror image in $x=y$, with $x$ magnified.  The matched
intervals of the two arms are disjoint.
\end{proof}

\begin{proposition}[Amplified corner obstruction]
\label{prop:wall-sum}
$\dstar(G)\ge B^{-3000}\lambda s/H$.
\end{proposition}

\begin{proof}
\emph{The centre sits above the bevel.}  First, if $\Delta<Hs/10^5$ then
\begin{equation}
  P'_x+P'_y\ge s/2 .
  \label{eq:bevel-centre}
\end{equation}
In the coordinates $(x,w)$, $w=x+y$, of determinant one, the strip
$s+s/20<w<s+s/10$ is occupied by $G$ for $H/4<x<H/2$: the bevel bounds $G$ from
below there, and the first legs of the two arms start at the bevel ends, where
$x$ or $y$ is at least $H$.  This region has area $Hs/80$, so by Fubini some line
$w=w_0$ in the strip meets it in a set of length at least $H/8$ that lies in
$E$.  If $w(P')<s/2$, the cone from $P'$ over that set lies in $E$, and its part
below the bevel, where $G$ has no points, has area at least
\[
  \frac H8\,\frac{(s-w(P'))^2}{2(w_0-w(P'))}\ge\frac H8\,\frac{s-w(P')}{2.4}
  \ge\frac{Hs}{40}>\frac{Hs}{10^5},
\]
since $w_0-w(P')\le1.2(s-w(P'))$; this holds also for a disconnected section,
by scaling its length on each level.  So \eqref{eq:bevel-centre} holds.

\emph{Setting up the wall sum.}  Suppose $\Delta<B^{-3000}\lambda s/H$.  Since
$s\le H^3$ and $\lambda\le10^{-8}H^2$, this implies $\Delta\le B^{-2000}\lambda
H^2$ and $\Delta<Hs/10^5$.  By \eqref{eq:bevel-centre} and the symmetry in $x=y$
we may assume $P'_y\ge s/4$ and work on the lower arm, with \Cref{lem:FIT}.  Then
$\lvert u_i\rvert\le H/100$ and $\lambda/2\le\lambda'\le2\lambda$.  Let
$l_i=H+u_{i+1}-u_i$ be the selected spacings, $S_i'$ the slopes between
consecutive selected tips, and $Y',Y$ the piecewise linear interpolants of the
selected comparison tips and of the target tips.  Subtracting,
\begin{equation}
  S_i'-S_i=\frac{r_{i+1}-r_i+(S_{i+1}-S_i)u_{i+1}}{l_i},\qquad
  \sum\lvert S_i'-S_i\rvert\le30C_0\frac\Delta{H^2},\qquad
  \int_1^2\lvert Y'-Y\rvert\le100C_0\Delta .
  \label{eq:arm-slope-errors}
\end{equation}
For the integral, extend the old line of each cell to the displaced abscissas:
its errors at the two ends are $r_i$ and $r_{i+1}+(S_{i+1}-S_i)u_{i+1}$, so the
cell costs at most $2H$ times their sum; the displaced cell boundaries cost at
most $10\lambda\lvert u_i\rvert^2$ each, by \eqref{eq:arm-bounds}.

\emph{The wall.}  At a selected triple $X=(x_{i-1}',y_{i-1}')$,
$Y=(x_i',y_i')$, $Z=(x_{i+1}',y_{i+1}')$ the certificate \eqref{eq:certificate}
of $Y$ gives the wall for the sublist, even if other comparison tips lie between
them; both determinants are positive by \eqref{eq:FIT},
\eqref{eq:arm-bounds}, \eqref{eq:arm-slope-errors} and the centre bound.  Put
\[
  B'_i=P'_y-y'_i+(x'_i-P'_x)S'_i .
\]
The two adjacent determinants about $P'$ are $[X-P',Y-X]=l_{i-1}B'_{i-1}$ and
$l_iB'_i$, and the ear is $[Y-X,Z-Y]=l_{i-1}l_i(S'_i-S'_{i-1})$.  Since the wall
says that the ear is at least $\lambda'$ times the sum of the two determinants,
\begin{equation}
  S_i'-S_{i-1}'\ \ge\ \lambda'\Bigl(\frac{B'_{i-1}}{l_i}+\frac{B'_i}{l_{i-1}}\Bigr).
  \tag{L-WALL}\label{eq:LWALL}
\end{equation}
At the equal mesh with $P'=0$ this is the equality
$H(S_i-S_{i-1})=\lambda(B_{i-1}+B_i)$.

\emph{Summation.}  Take $0\le\varphi\le1$ supported in $[1,2]$, equal to one on
$[5/4,7/4]$, with $\lvert\varphi'\rvert,\lvert\varphi''\rvert\le10^3$ (for
instance $10t^3-15t^4+6t^5$ on the rescaled transition quarters), and write
$\varphi_i=\varphi(x_i)$, $\varphi_i'=\varphi(x_i')$ (the prime marks the
evaluation point).  Only selected tips with $x_i\in[0.9,2.1]$ enter.  Multiply
\eqref{eq:LWALL} by $\varphi_i'$ and sum.  For piecewise linear functions,
integration by parts gives $\sum_i\varphi_i'(S_i'-S_{i-1}')=\int\varphi''Y'$ and
$\sum_i\varphi_i(S_i-S_{i-1})=\int\varphi''Y$, so by
\eqref{eq:arm-slope-errors} the left side is at most
$\sum_i\varphi_i(S_i-S_{i-1})+10^5C_0\Delta$.  On the right,
\begin{equation}
  \begin{gathered}
  B'_i-B_i=P'_y-S_iP'_x-r_i+(x'_i-P'_x)(S'_i-S_i),\\
  \lvert S_iP'_x\rvert\le20C_0\frac\Delta H\le\frac s{100},\qquad
  \sum_i\lvert-r_i+(x'_i-P'_x)(S'_i-S_i)\rvert\le200C_0\frac\Delta{H^2} .
  \end{gathered}
  \label{eq:support-change}
\end{equation}
In particular $P'_y-S_iP'_x\ge s/5$.  The weights $1/l_i+1/l_{i-1}$ of the tested
vertices, multiplied by $\varphi_i'$, have total at least $1/(5H^2)$, so after
multiplication by $\lambda'$ the favourable term is at least
$\lambda s/(50H^2)$.  The remainder in \eqref{eq:support-change}, weighted by the
crossed spacings, costs at most $10^3C_0\lambda\Delta/H^3\le10^3C_0\Delta/H$.

For the old heights do not move a denominator from one cell to its neighbour.
First replace $\varphi_i'$ by $\varphi_i$; as $l_i\ge0.98H$ and $B_i\le2H$, this
costs at most $10^4\sum\lvert u_i\rvert$ before the factor $\lambda'$.  Then
regroup by the reciprocal spacing:
\[
  \sum_i\varphi_i\Bigl(\frac{B_{i-1}}{l_i}+\frac{B_i}{l_{i-1}}\Bigr)=
  \sum_j\frac{A_j}{l_j},\qquad A_j=\varphi_jB_{j-1}+\varphi_{j+1}B_{j+1} .
\]
By $\lvert B_j-B_{j-1}\rvert=x_j(S_j-S_{j-1})\le100\lambda$ and
$\lvert\varphi_{j+1}-\varphi_j\rvert\le10^3H$, we have $0\le A_j\le4H$ and
$\lvert A_j-A_{j-1}\rvert\le10^4H^2$.  Since $1/l_j\ge1/H-(u_{j+1}-u_j)/H^2$,
summation by parts (the end terms vanish by the support of $\varphi$) gives
\begin{equation}
  \sum_j\frac{A_j}{l_j}\ge\sum_j\frac{A_j}H-10^4\sum_j\lvert u_j\rvert .
  \label{eq:old-heights}
\end{equation}
At the equal mesh, $\lambda\sum_jA_j/H=\sum_i\varphi_i(S_i-S_{i-1})$, the old
left side, and $\sum_jA_j/H\le10^3/H$; replacing $\lambda'$ by $\lambda$ in this
main sum costs at most $10^3C_0\Delta/H$, and the two errors proportional to
$\sum\lvert u_i\rvert$ cost at most $4\cdot10^4C_0\Delta/H$ after
multiplication by $\lambda'$.  Altogether
\[
  \sum_i\varphi_i(S_i-S_{i-1})+10^5C_0\Delta\ge
  \sum_i\varphi_i(S_i-S_{i-1})+\frac{\lambda s}{50H^2}
  -(10^3+10^3+4\cdot10^4)C_0\frac\Delta H ,
\]
that is,
\begin{equation}
  \frac{\lambda s}{100H^2}\le10^9C_0\frac\Delta H .
  \tag{L-SUM}\label{eq:LSUM}
\end{equation}
Then $\Delta\ge10^{-9}B^{-400}\lambda s/(100H)>B^{-3000}\lambda s/H$, which
contradicts the assumption.  Hence every $E\in\Eq$ has $\area{G\triangle E}\ge
B^{-3000}\lambda s/H$.
\end{proof}

\subsection{The coupled kernel cut and the lower fibres}
\label{subsec:fibres}

\begin{lemma}[Coupled kernel cut]
\label{lem:kernel-cut}
Let $G$ be a nonconvex polygon with $k_G>0$ and let $\eta>0$.  There is a
continuous family $G_t$, $0\le t\le1$, of polygons with $G_0=G$, the same area
and hull as $G$, at most six more vertices, $\area{G_t\triangle G}\le\eta$, and
$\area{K(G_t)}$ varying continuously from $k_G$ to $0$.  In particular every
value in $[0,k_G]$ is the kernel area of some $G_t$.
\end{lemma}

\begin{proof}
\emph{Two edge pieces.}  Some boundary point of $G$ lies outside $K=K(G)$: if
all did, the convex set $K$ would contain $\conv\partial G=C_G\supseteq G$, and
$G$ would be convex.  Since $K$ is closed, there is such a point $x$ in the
relative interior of an edge, and a small open subinterval $I_1$ of that edge
around $x$ outside $K$.  Some edge meets $\intr C_G$, since a simple closed
polygon contained in $\partial C_G$ is all of $\partial C_G$ and then $G=C_G$;
let $I_2$ be a small open subinterval of such an edge, of length $l$, contained
in $\intr C_G$ and disjoint from $I_1$.

\emph{The notch.}  Let $q$ be the point of $K$ nearest to $x$.  The line through
$x$ perpendicular to $x-q$ misses $K$, and so does every line through $x$ in a
neighbourhood of its direction; choose one, transverse to the edge of $I_1$, and
let $\rho>0$ be its distance from $K$.  In tangent and inward normal coordinates
$(\xi,\nu)$ of that edge, based at $x$, let $v=(v_t,1)$ be its direction.  Fix
$0<\gamma<\rho/(4(2+\diam G))$ and a small $h\in(0,1]$, and for $0\le t\le1$
replace the segment from $(-\gamma h,0)$ to $(\gamma h,0)$ by the two legs
through the apex $thv$.  At $t=1$ the legs lie on the lines
$\xi-v_t\nu=\pm\gamma(\nu-h)$, and their inner half-planes, which face away
from the removed triangle, intersect in the wedge
$\{\nu\ge h,\ \lvert\xi-v_t\nu\rvert\le\gamma(\nu-h)\}$.  Within the box
$\lvert\nu\rvert\le1+\diam G$, which contains $G$, every point of the wedge is at
distance at most $\gamma(2+\diam G)<\rho/4$ from the line $\{\xi=v_t\nu\}$,
hence outside $K$.

\emph{The bump.}  On $I_2$ erect an outward triangular bump of base $l$ and
height $2\gamma h^2t/l$.  It adds area $\gamma h^2t$, which is the area
$\frac12(2\gamma h)(th)$ removed by the notch, so $\area{G_t}=\area G$.

\emph{Choice of $h$.}  Shorten $I_1,I_2$ so that both have positive clearance
from the edges not containing them, from each other, and (for $I_2$) from the
exterior of $C_G$, and so that old remnants of both edges remain on both sides.
For $h$ below the least of these clearances divided by
$10(1+\lvert v\rvert+\gamma+\gamma/l)$, the notch and the bump stay inside
these neighbourhoods for all $t$.  Then $G_t$ is a simple polygon with at most
six new vertices, the bump stays inside $C_G$ and the notch inside $G$, so the
hull and its extreme vertices are unchanged, and $\area{G_t\triangle G}\le
2\gamma h^2\le\eta$ for $h$ small.

\emph{The kernel.}  By \Cref{lem:halfplanes}, $K(G_t)$ is the intersection of the
inner half-planes of the edges of $G_t$.  The old edge remnants lie on the old
edge lines, so $K(G_t)\subseteq K$, and at $t=1$ the two notch half-planes give
$K(G_1)\subseteq K\cap\{\text{wedge}\}=\emptyset$; it is not used that the bump
avoids $K$.  As $t$ varies, the finitely many edge lines vary continuously (as
$t\downarrow0$ the legs tend to the old edge line), so the indicator of $K(G_t)$
converges pointwise off the finitely many limiting lines, inside a fixed box;
hence $\area{K(G_t)}$ is continuous, equal to $k_G$ at $t=0$ and to $0$ at $t=1$.
The intermediate value theorem gives every value in $[0,k_G]$.
\end{proof}

\begin{proposition}[Lower bound on every fibre]
\label{prop:fibres}
Every triple \eqref{eq:A-fibres} is the area triple of a polygon.  For every
triple with $c>f$ and every $N\in\{14,15,\ldots\}\cup\{\infty\}$, there is a
polygon $F$ with these areas and at most $N$ boundary steps such that every
$E\in\Eq$ satisfies
\[
  \frac{\area{F\triangle E}}{f}\ge
  \begin{cases}
    10^{-55}\min\{1,e+e^2/z\},& z<10^{-80},\\
    B^{-6200}\min\{a,e\},& 10^{-80}\le z<1/2,\\
    B^{-6400}\min\{a,Ne,e/\sqrt a,(ae^2)^{1/3}\},& z\ge1/2.
  \end{cases}
\]
\end{proposition}

\begin{proof}
By \Cref{lem:elementary}(c) we may dilate, and $\dstar$ is $1$-Lipschitz, so a
coupled kernel cut (\Cref{lem:kernel-cut}) of cost below half of a lower bound
preserves half of it.  If $e=0$ and $c>f$, take a triangle of area $c$, the
centre at a vertex, and one notch \eqref{eq:notch} on the opposite side with
ratio $R=z$: by \eqref{eq:fan-areas} it has the required areas.  If $c=f$ take a
triangle.  The case $k=0$ ($e=1$) is included in the cut.

\emph{Thin, $z<10^{-80}$.}  Take $R=z$, $s_0=\min(e,\sqrt z)$, and the triangle
with $\sigma=10^{-7}s_0$ or the diamond with $u=10^{-5}s_0^2$, whichever lower
bound of \Cref{prop:thin-tests} is larger.  Their normalized defects are at most
$e$, and cutting the kernel to the prescribed value at fixed $f,c$ gives the
first bound, since $\max(s_0,s_0^2/z)$ is at least half of
$\min\{1,e+e^2/z\}$.

\emph{Intermediate, $10^{-80}\le z<1/2$.}  Take the square with
$\sigma=B^{-1000}\min(a,e)$ and \Cref{prop:square}; its defect satisfies
$e_G\le2\sigma/z^{3/2}<e$ by \Cref{lem:square-kernel}.  It uses at most $8+6$
vertices.  Here $a\ge1/2$ and $e+e^2/z\le(1+10^{80})e$.

\emph{Thick, $z\ge1/2$.}  Put
$M_\circ=\min\{N,a^{-1/2},(a/\min(e,a))^{1/3}\}$.  For $0<a\le1/2$,
\begin{equation}
  \min(a,e)M_\circ=\min\{a,\ Ne,\ e/\sqrt a,\ (ae^2)^{1/3}\} .
  \label{eq:Mo}
\end{equation}
Indeed, for $e<a$ the three entries of $M_\circ$ multiplied by $e$ give $Ne$,
$e/\sqrt a$ and $(ae^2)^{1/3}<a$; for $e\ge a$, $M_\circ=1$ and the other three
entries are at least $a$.  If $M_\circ<10^{14}$, the square gives $\min(a,e)\ge10^{-14}\min(a,e)M_\circ$ with
at most fourteen vertices.  If $M_\circ\ge10^{14}$, put $m=\lfloor10^{-8}M_\circ
\rfloor$, $H=3/(m+1)$ and $s=10^{-12}\min(e,a)/a$; then $H\le10^{-4}$,
$a\le10^{-8}H^2$ and $s\le H^3$.  As $\lambda$ runs from $a/2$ to $a$, the
formula of \Cref{lem:arm-polygon} takes $1-z_G$ from below $a$ to at least $a$,
so some $\lambda$ gives exactly $z$; then $e_G\le10^6\lambda s<e$, and
\Cref{prop:wall-sum} gives $\dstar\ge B^{-3000}\lambda s/H$ with $\lambda
s/H\ge10^{-21}\min(e,a)M_\circ$.  The polygon has $4m+11$ steps, at most $4m+17\le
N$ after the cut.  Dilation and the cut cost at most a factor $60$.  The
square branch loses at most $10^{14}\le B$ against \eqref{eq:Mo}, and the arm
branch gives at least $B^{-3001}$ times \eqref{eq:Mo}; both are above
$B^{-6400}$.
\end{proof}

\section{Upper bounds: normalization, opening and continuation}
\label{sec:upper}

\subsection{Normalization and the signal}
\label{subsec:signal}

Map a maximal-area triangle inscribed in $C=C_F$ to an equilateral triangle of
inradius one with centre $O=0$.  Every point of $C$ has barycentric coordinates
of absolute value at most one with respect to it (otherwise replacing a vertex
would enlarge the triangle), so
\begin{equation}
  B(O,1)\subseteq C\subseteq B(O,4).
  \label{eq:normal-frame}
\end{equation}
Assume $0<e\le1/3$ and $k>0$.  Let $K$ be the kernel of $F$ contracted by a
fraction $0<\xi\le e^2/100$ about one of its interior points; it guards $F$ and
lies in $\intr C$.  Let $U=U(K,\ext C)$, $u=\area U$, $R=\area K/u$, $b_0=1-R$,
and let $S$ be the Euler companion of $U$ with respect to $K$
(\Cref{thm:euler}).  Since $F\supseteq U$ and $U$ is a polygonal region with
prescribed guard $K$ and hull $C$, \Cref{thm:three-defect} applies to $U$.

\begin{lemma}[Minimal union and companion]
\label{lem:minimal-union}
\begin{equation}
  0\le f-u\le1.02fe^2,\qquad z(1-2e^2)\le R\le z,\qquad a\le b_0\le a+2e^2,
  \qquad e_U\le1.02e,
  \label{eq:min-union}
\end{equation}
where $e_U^2=1-\area K(2c-u)/u^2$, and
\begin{equation}
  \area S\le\frac uR<135,\quad S\subseteq B(O,135),\quad
  m_0\defeq\frac uR-\area S\le135(1.02e)^2,\quad
  \sum_j\ell_jg_j\le300e^2,
  \label{eq:companion-bounds}
\end{equation}
where $\ell_j,g_j$ are the lengths and prices of the legs of $U$ in
\Cref{lem:reversal}.
\end{lemma}

\begin{proof}
With $D(x)=x^2+\area Kx-2\area Kc$ we have $(f-u)(f+u+\area K)=D(f)-D(u)\le
D(f)$, and $D(f)=D+k(2c-f)(1-(1-\xi)^2)\le f^2e^2+2\xi f^2\le1.02f^2e^2$, using
$k(2c-f)\le f^2$.  Since $x\mapsto x/(2c-x)$ increases, $R\le u/(2c-u)\le z$; and
$R=(1-\xi)^2kf^{-1}\cdot f/u\ge(1-2\xi)(1-e^2)z\ge z(1-2e^2)$ by \eqref{eq:zae}.
The function $1-\area K(2c-x)/x^2$ increases on $(0,c]$, which gives $e_U^2\le
D(f)/f^2\le1.02e^2$.  Every edge of $U$ is tangent to $K$, so $V(K,S)=u$ and
\Cref{prop:lorentz} gives $\area K\area S\le u^2$, that is, $\area S\le u/R=
(2c-u)/(1-e_U^2)\le\frac83\cdot16\pi<135$.  A point of $S$ at distance $\rho$
from $O$ spans with the unit disk a triangle of area $\rho$ in $S$, so
$\rho\le135$.  By \Cref{lem:reversal}, $\frac12\sum\ell_jg_j=\area S-(2c-u)\le
u/R-(2c-u)=(u/R)e_U^2$, which gives the last two bounds.
\end{proof}

\begin{lemma}[Signal]
\label{lem:signal}
There is $p\in C$ such that for every unit $n$
\begin{equation}
  h_K(n)=Rh_S(n)+b_0\,n\cdot p+r(n),\qquad\lvert r(n)\rvert\le10^9Re .
  \label{eq:signal}
\end{equation}
\end{lemma}

\begin{proof}
Let $w=h_K/R-h_S$, and in Fourier coordinates write
$X=\sqrt\pi\,w_0$, $Y=\mathcal N(w)$, $\ell=\sqrt\pi\,(h_S)_0$,
$\nu=\mathcal N(h_S)$, where $\mathcal N(b)^2=\frac\pi2\sum_{j\ge2}(j^2-1)
(b_j^2+\tilde b_j^2)$; by \eqref{eq:fourier}, $\Vf(b,c)$ is the product of the
constant parts minus the $\mathcal N$-inner product.  From $\Vf(h_K,h_K)=Ru$,
$\Vf(h_K,h_S)=u$ and $\Vf(h_S,h_S)=\area S$ we get
\[
  Y^2=X^2+m_0,\qquad\lvert\ell X-m_0\rvert\le\nu Y,\qquad
  \ell^2-\nu^2=\area S\ge\pi,\qquad\ell\le135\sqrt\pi<250 .
\]
Hence $\ell-\nu=\area S/(\ell+\nu)>1/500$, $Y\le\lvert X\rvert+\sqrt{m_0}$, and
$\lvert X\rvert\le500(m_0+250\sqrt{m_0})$; with \eqref{eq:companion-bounds} both
$\lvert X\rvert$ and $Y$ are below $3\cdot10^6e$.  Since
$\sum_{j\ge2}(j^2-1)^{-1}=3/4$, Cauchy--Schwarz bounds the non-translation part
of $w$ uniformly by $\lvert X\rvert/\sqrt\pi+\sqrt{3/(2\pi)}\,Y<10^8e$.  So
$h_K=Rh_S+n\cdot z_*+r_*$ with $\lvert r_*\rvert\le10^8Re$.  From $K\subseteq
C\subseteq S$, $n\cdot z_*\le b_0h_C(n)+10^8Re$ for all unit $n$, so $z_*/b_0$
lies within $10^8Re/b_0$ of $C$; projecting it to $p\in C$ gives
\eqref{eq:signal}.
\end{proof}

The square root in the stability law enters exactly here: the residual of the
signal is controlled by $\sqrt{m_0}$, the negative norm in the Lorentzian
decomposition.

\subsection{Opening}
\label{subsec:opening}

In this subsection and the next assume
\begin{equation}
  e+e^2/z\le B^{-100}a,\qquad R\ge B^{-20}.
  \label{eq:range55}
\end{equation}
For a gap $A,M,D$ of $U$ (consecutive hull tips $A,D$ with notch $M$; for a
straight gap take for $M$ any point of the chord on $\partial K$, with price
zero) put $T=A+D-M$.  At either leg normal $n$, since $n\cdot M=h_K(n)$ and
$n\cdot T=h_S(n)-g(n)$, \eqref{eq:signal} gives
\begin{equation}
  n\cdot(M-RT)=b_0\,n\cdot p+r(n)+Rg(n).
  \label{eq:leg-identity}
\end{equation}
A leg is \emph{expensive} if $g>e$; by \eqref{eq:companion-bounds} the expensive
legs have total length at most $300e$.  A gap is of type DI if both legs are
inexpensive, OE if exactly one is, and EE if both are.

\begin{lemma}[Pair bounds]
\label{lem:pair-bounds}
At a DI gap, for every unit $n$,
\begin{equation}
  n\cdot(A+D)\le(1+R)h_S(n)+b_0\,n\cdot p+10^{12}Re .
  \label{eq:DI}
\end{equation}
At an OE gap with inexpensive leg normal $m$,
\begin{equation}
  h_S(m)-h_K(m)\le301e,\qquad 0\le h_S(m)-m\cdot A,\ h_S(m)-m\cdot D\le301e.
  \label{eq:OE}
\end{equation}
\end{lemma}

\begin{proof}
Let $n_1,n_2$ be the outer normals of the two legs of a DI gap; they are also the
normals of the two reversed legs at $T$, and $n_i\cdot T=h_S(n_i)-g(n_i)\ge1-e$
because $S\supseteq C\supseteq B(O,1)$.  A unit $n=c_1n_1+c_2n_2$ with
$c_1,c_2\ge0$ therefore has $(c_1+c_2)(1-e)\le n\cdot T\le\lvert T\rvert\le135$,
so $c_1+c_2\le270$.  By \eqref{eq:leg-identity},
$n_i\cdot M=R\,n_i\cdot T+b_0\,n_i\cdot p+r(n_i)+Rg(n_i)$; combining with weights
$c_i$ and using $A+D=M+T$,
\[
  n\cdot(A+D)=(1+R)\,n\cdot T+b_0\,n\cdot p+\sum_ic_i\bigl(r(n_i)+Rg(n_i)\bigr)
  \le(1+R)h_S(n)+b_0\,n\cdot p+270(10^9+1)Re ,
\]
since $T\in S$ and $g(n_i)\le e$ on a DI gap; this gives \eqref{eq:DI}.  For a
unit $n$ outside the cone of $n_1,n_2$, let $k_1,k_2$ be points of $K$ on the two
leg lines (the legs are tangent to $K$).  The normal cone at $M$ of the triangle
$\conv\{M,k_1,k_2\}$ is the cone of $n_1,n_2$, so $n\cdot M\le\max(n\cdot k_1,
n\cdot k_2)\le h_K(n)$, and $n\cdot(A+D)\le h_K(n)+h_S(n)$, which with
\eqref{eq:signal} gives \eqref{eq:DI} with $10^9Re$.  For a straight gap $M$ and
$T$ lie on the chord, $n\cdot M\le h_K(n)$ and $n\cdot T\le h_C(n)\le h_S(n)$, and
the same conclusion follows.

At an OE gap let $m$ be the normal of the inexpensive leg, and suppose its
reversed leg is $[A,T]$ (the other orientation is symmetric).  The original leg
with normal $m$ is $[M,D]$, since $T-A=D-M$.  Then $m\cdot A=m\cdot T$,
$h_S(m)-m\cdot T=g(m)\le e$, and $m\cdot D=m\cdot M=h_K(m)$.  So
$h_S(m)-m\cdot A\le e$, and $h_S(m)-h_K(m)=h_S(m)-m\cdot D\le e+m\cdot(A-D)
=e+m\cdot(T-D)\le e+\lvert T-D\rvert\le301e$, as $[T,D]$ is the expensive
reversed leg, of length at most $300e$.  The lower bounds hold because $A,D\in
C\subseteq S$.
\end{proof}

Coalesce each maximal cyclic path of EE gaps to one of its old tips, and call
the chosen tips, together with the tips of no EE gap, the \emph{retained} tips.
A path between two surviving gaps has length at most the sum of its old legs, and
every old tip of the path is within that length of the chosen one.  The paths
have total length at most $300e$, and since each path is charged only at its two
ends, the displacements of the endpoints of the surviving gaps total at most
$600e$.  Let $C_1$ be the hull of the retained tips.  Its support is within
$300e$ of that of $C$, so $B(O,1-300e)\subseteq C_1$; in particular not all gaps
are EE and at least three tips survive.  The retained list is in strictly convex
position, as a sublist of the extreme points of $C$, and every surviving gap
corresponds to exactly one old DI or OE gap, also when both of its endpoints were
moved.  Put
\begin{equation}
  \eps=10^{14}e,\qquad R_b=R+\eps,\qquad b=b_0-\eps,\qquad q_0=b_0p/b .
  \label{eq:shift}
\end{equation}
Since $\eps\le10^{14}B^{-100}a\le10^{-80}b_0$ by \eqref{eq:range55} and
\eqref{eq:min-union}, $b_0/b\le1+2\eps/b_0\le1+10^{-9}$; as $p\in C\subseteq
B(O,4)$, $\lvert q_0\rvert\le6$ and $\lvert q_0-p\rvert=\lvert p\rvert\eps/b\le
8\eps/b_0$.  The point $q_0$ may lie outside $C_1$.

\begin{lemma}[Certificates or witnesses]
\label{lem:certificates}
Every retained tip $v$ that is positive-positive relative to $q_0$ (both incident
determinants $[\cdot,\cdot]_{q_0}$ positive) either has a ratio-$R_b$ certificate
\eqref{eq:certificate} about $q_0$, or has a unit witness $m$ with
\begin{equation}
  m\cdot v\ge h_{C_1}(m)-\eta,\qquad
  H_1\defeq m\cdot q_0-h_{C_1}(m)\ge10^{12}e/b_0,\qquad\eta=1000e .
  \label{eq:witness}
\end{equation}
\end{lemma}

\begin{proof}
Classify a retained tip by the types $L_-,L_+$ of the original links at the two
ends of its coalesced component (a singleton or an EE path).  If both are DI,
let $n$ be the normal of the old reversed leg leaving the old end; after
coalescence $n\cdot v\ge h_S(n)-301e$.  Applying \eqref{eq:DI} to both links with
this single $n$ (allowed since \eqref{eq:DI} holds for all unit $n$), with the
endpoint allowance $600e$, gives for either neighbour $w$
\[
  n\cdot w-R_bn\cdot v-b\,n\cdot q_0\le(1+R)(h_S(n)-n\cdot v)-\eps\,n\cdot v
  +10^{12}Re+600e<-10^{13}e,
\]
using $h_S\ge1$ and \eqref{eq:range55}.  If $n\cdot(q_0-v)\le10^{13}e/(2b)$ both
neighbours lie strictly below $v$ in direction $n$, so $n$ supports $C_1$ at
$v$; at a positive-positive tip $n\cdot(v-q_0)>0$, and dividing by it gives the
ratio-$R_b$ certificate.  Otherwise $n\cdot q_0-h_{C_1}(n)\ge10^{13}e/(2b)-1000e
\ge10^{12}e/b_0$ and $n\cdot v\ge h_{C_1}(n)-1000e$.

If one of $L_\pm$ is OE, take its inexpensive witness $m$.  By \eqref{eq:OE} and
an endpoint displacement of at most $300e$, $m\cdot v\ge h_S(m)-601e$, and
\eqref{eq:signal} gives
\[
  b\bigl(m\cdot q_0-h_S(m)\bigr)=\eps h_S(m)-\bigl(h_S(m)-h_K(m)\bigr)-r(m)
  \ge10^{14}e-301e-10^9Re>10^{13}e .
\]
Since $C_1\subseteq S$, this gives \eqref{eq:witness} with $m$.  The eight
combinations (singleton or path; DI--DI, DI--OE, OE--DI, OE--OE) are all covered:
for DI--DI the witness of one end is used on both links, and for the others one
OE witness suffices.
\end{proof}

\emph{The opening charges.}  Replace each old notch $M$ by the free notch
$M_{\rm new}=q_0+\frac{R_b}{1+R_b}(A+D-2q_0)$ with parameters $(R_b,q_0)$, and put
$T_{\rm new}=A+D-M_{\rm new}$.  Then $M_{\rm new}-R_bT_{\rm new}=(1-R_b)q_0=bq_0=
b_0p$, while by \eqref{eq:leg-identity}, at a leg normal $n$,
$n\cdot(M-R_bT)=b_0\,n\cdot p+r(n)+Rg(n)-\eps\,n\cdot T$.  Since
$(M-R_bT)-(M_{\rm new}-R_bT_{\rm new})=(1+R_b)(M-M_{\rm new})$,
\[
  n\cdot(M-M_{\rm new})=\frac{r(n)+Rg(n)-\eps\,n\cdot T}{1+R_b}.
\]
The region changes only in the two triangles $\conv\{A,M,M_{\rm new}\}$ and
$\conv\{M,D,M_{\rm new}\}$, of areas $\frac12\ell\,\lvert n\cdot(M-M_{\rm new})
\rvert$ for the two legs of lengths $\ell$.  The legs of $U$ have total length
$\operatorname{Per}S\le270\pi$, so by \eqref{eq:signal} and
\eqref{eq:companion-bounds} the total is at most
$\frac12\bigl(270\pi(10^9Re+135\cdot10^{14}e)+R\sum_j\ell_jg_j\bigr)<10^{20}e$;
this uses the perimeter of the old legs, not that of the free fan.  Dropping the
EE paths costs less than $10^5e$.  Each removed lid has length at most its leg sum,
so the removed sector triangles about $q_0$, of height at most $12$, have bases
summing to at most $300e$ and total area at most $1800e$.  An endpoint shift
$\delta$ of a remaining lid moves its sector triangle by area at most $6\delta$,
and moves its free notch by at most $\delta$ (the notch is affine in the
endpoints, with coefficients at most one at fixed $q_0,R_b$), so its two legs,
of length at most $24$, sweep at most $48\delta$; the shifts total at most
$600e$, so these changes cost at most $54\cdot600e$, and with the removed sectors
the charge is at most $1800e+32400e<10^5e$.  A free gap of negative determinant $\Delta_i$
relative to $q_0$ has signed missing triangle of area
$\frac b{2(1+R_b)}\lvert\Delta_i\rvert$, and we keep these gaps straight.  The
sum of the negative determinants is twice the area of
$\conv(C_1\cup\{q_0\})\setminus C_1$, which lies in the parallel layer of width
$d_0=\operatorname{dist}(q_0,C_1)$ about $C_1\subseteq B(O,4)$, of area at most
$8\pi d_0+\pi d_0^2\le50d_0$; and $d_0\le\lvert q_0-p\rvert+\operatorname{dist}
(p,C_1)\le8\eps/b_0+300e<1$.  So the straight negative gaps cost at most
$50b\,d_0<10^{18}e$.

\subsection{The end crop}

If $q_0\in C_1$, \eqref{eq:witness} is impossible and every positive-positive tip
is certified.  Otherwise, take a candidate $v$ of \eqref{eq:witness} on the far
arc, translate $q_0$ to the origin, and use coordinates $(x,y)$ with
$y=-m\cdot(v-q_0)$ and $x$ the unit coordinate vanishing on the ray towards $O$,
oriented so that the coordinate map has positive determinant.  Then $O=(0,s_o)$
with $s_o-H_1=h_{C_1}(m)\ge1/2$, the inverse coordinate map has norm at most $30$
(its determinant is $s_o/\lvert q_0\rvert\ge1/12$ and both coordinate forms are
unit forms), $y\ge H_1$ on $C_1$, and $y_v\le H_1+\eta$.  Assume $x_v>0$; the
other end is the mirror image.  Since $v$ is a positive-positive tip, $C_1$ has a
support $(\alpha_1,\beta_1)$ at $v$ with positive height
$\alpha_1x_v+\beta_1y_v>0$, and testing the interior point $O$ gives
$\alpha_1x_v>\beta_1(s_o-y_v)$; so $\alpha_1>0$ (if $\beta_1\ge0$ by this
inequality, and if $\beta_1<0$ by the positive height).  Let $w$ be a point of
$C_1$ strictly beyond $v$ in angle, so $x_w/y_w>x_v/y_v$.  If $y_w\ge y_v$ then
$\alpha_1x_w+\beta_1y_w>(y_w/y_v)(\alpha_1x_v+\beta_1y_v)\ge\alpha_1x_v+\beta_1
y_v$, which contradicts the support; so $H_1\le y_w<y_v$.  The angular inequality
gives $x_w>x_vy_w/y_v\ge\frac{H_1}{H_1+\eta}x_v$, and the support inequality
$\alpha_1(x_w-x_v)\le\beta_1(y_v-y_w)$ gives $x_w\le(1+\frac\eta{s_o-y_v})x_v$
(if $\beta_1<0$, even $x_w<x_v$).  As $H_1\le d_0\ll1/3$ and $s_o-y_v\ge
1/2-\eta$, the ratio $\xi_w=x_w/x_v$ has $\lvert1-\xi_w\rvert\le\eta/H_1\le
10^{-9}b_0$ by \eqref{eq:witness}, and $\lvert y_w-\xi_wy_v\rvert\le\eta+
(\eta/H_1)(H_1+\eta)\le3\eta$.  Returning to the physical coordinates,
\begin{equation}
  w-q_0=\xi_w(v-q_0)+u_w,\qquad\lvert1-\xi_w\rvert\le10^3\eta/H_1,\qquad
  \lvert u_w\rvert\le10^4\eta,\qquad\xi_w>1/2 .
  \label{eq:crop}
\end{equation}

\begin{lemma}[Opened state]
\label{lem:opened}
In the range \eqref{eq:range55} there is a list in strictly convex position with
hull $C_*\supseteq B(O,1/2)$, such that every positive-positive tip relative to
$q_0$ carries a ratio-$R_b$ certificate, the signed readout of the free fan at
$(R_b,q_0)$ differs from $U$ by at most $10^{25}e$ in area, and the distance
from $q_0$ along the line towards $O$ to the hull is at most $10^{21}e/b$.
\end{lemma}

\begin{proof}
At each end of the far arc select the innermost offending ray, in angular order
relative to the ray towards $O$ (this does not depend on which witness of
\Cref{lem:certificates} was used), and delete the list points strictly beyond
it.  By \eqref{eq:crop}, every deleted point $w$ and every convex combination of
it with $q_0$ lies in the strip of width $2\cdot10^4\eta$ about the line
$q_0v$; the deleted sectors have disjoint interiors in the disk of radius $12$
about $q_0$, so their total area is at most $10^6\eta$, and the lost cap up to
the last deleted point lies in the same strip.

For the hidden closing edge $zw$, with $w$ removed and $z$ its retained hidden
neighbour, \eqref{eq:witness} and the bound on $d_0$ give $\lvert[z,w]\rvert\le
100d_0\le10^5H_1$ (determinants relative to $q_0$).  By \eqref{eq:crop},
$[z,w]=\xi_w[z,v]+[z,u_w]$, so $\lvert[z,v]\rvert\le2(\lvert[z,w]\rvert+\lvert
z\rvert\lvert u_w\rvert)$ and
\[
  \lvert[z,v]-[z,w]\rvert\le\lvert1-\xi_w\rvert\lvert[z,v]\rvert+\lvert
  z\rvert\lvert u_w\rvert\le2\lvert1-\xi_w\rvert(\lvert[z,w]\rvert+\lvert
  z\rvert\lvert u_w\rvert)+\lvert z\rvert\lvert u_w\rvert\le10^{10}\eta ,
\]
using $\lvert z\rvert\le12$ and $\eta/H_1\le10^{-9}$.  Also $\lvert[w,v]\rvert=
\lvert[u_w,v]\rvert\le12\cdot10^4\eta$, so the omitted triangle $z,w,v$, whose
doubled area is $\lvert[w,v]+[z,w]-[z,v]\rvert$, has area at most $10^{11}\eta$.
If the two cuts affect the same old hidden edge $w_1w_2$, expand
$[w_1,w_2]=\xi_1\xi_2[v_1,v_2]+\xi_1[v_1,u_2]+\xi_2[u_1,v_2]+[u_1,u_2]$; here
$\lvert[w_1,w_2]\rvert\le10^5\min(H_1,H_2)$, $\xi_1,\xi_2\in(1/2,2)$ and
$\lvert1-\xi_1\xi_2\rvert\le3\cdot10^3\eta/\min(H_1,H_2)$, so the determinant
changes by at most $10^{13}\eta$.  The omitted region is then the quadrilateral
$v_1,w_1,w_2,v_2$, whose doubled area is $\lvert[v_1,w_1]+[w_1,w_2]+[w_2,v_2]+
[v_2,v_1]\rvert$; here $[w_1,w_2]+[v_2,v_1]=[w_1,w_2]-[v_1,v_2]$ is the change
just bounded, and the two closing cross terms are $[v_1,w_1]=[v_1,u_1]$ and
$[w_2,v_2]=[u_2,v_2]$, each at most $12\cdot10^4\eta$ by \eqref{eq:crop}; so the
quadrilateral has area at most $10^{15}\eta$.

The new closing edges have nonpositive determinant relative to $q_0$, by their
angular position relative to the deleted part, and the last tip of each cut is an
end of the far arc, not an internal triple.  Every surviving internal
positive-positive tip keeps its neighbours, hence its certificate by
\Cref{lem:certificates}.  The hull loss is at most
$10^6\eta+2\cdot10^{11}\eta+10^{15}\eta<10^{20}e$; since $C_1\supseteq
B(O,1-300e)$, a point of $B(O,1/2)$ outside the new hull $C_*$ would force a loss
of area larger than $0.6$, so $B(O,1/2)\subseteq C_*$.

Let $d'$ be the distance from $q_0$ to $C_*$ and $\nu$ a unit normal with
$\nu\cdot q_0-h_{C_*}(\nu)=d'$.  Every retained point has height at least $d'$
above $q_0$ in the direction $-\nu$, and by \eqref{eq:crop} with $\xi_w>1/2$
every removed point has height at least $d'/2-10^4\eta$; so
$d_0\ge d'/2-10^4\eta$, and $d'\le2(d_0+10^4\eta)<10^{19}e/b$.  Along the line
from $q_0$ towards $O$, let $x_e$ be the first point of $\partial C_*$ and $\nu_e$
a support normal there; as $B(O,1/2)\subseteq C_*$ and $\lvert q_0\rvert\le6$,
$\nu_e$ has component at least $1/12$ along the line, while $\nu_e\cdot q_0-
h_{C_*}(\nu_e)\le d'$; so the entry distance is at most $12d'<10^{21}e/b$.
Adding the opening charges of \Cref{subsec:opening} ($10^{20}e$, $10^5e$,
$10^{18}e$) and the crop, the readout differs from $U$ by at most $10^{25}e$.
\end{proof}

\subsection{Motion prices and capacity}
\label{subsec:capacity}

Let $q$ be an exterior point and $x_i=v_i-q$ for a list in strictly convex
position.  The edges of positive determinant form the far chain.  On a positive
gap put $\Delta_i=[x_i,x_{i+1}]$ and, for a ratio $R_c$,
$u_iV=[V,x_{i+1}-R_cx_i]/\Delta_i$, $w_iV=[V,R_cx_{i+1}-x_i]/\Delta_i$; so
$u_ix_i=w_ix_{i+1}=1$ and $u_ix_{i+1}=w_ix_i=R_c$.  For tip velocities
$V=(V_i)$ define the price
\begin{equation}
  J(V)=\sum_{\Delta_i>0}\Delta_i\bigl(\lvert w_iV_i\rvert+R_c\lvert u_iV_i\rvert
  +\lvert u_iV_{i+1}\rvert+R_c\lvert w_iV_{i+1}\rvert\bigr).
  \label{eq:price}
\end{equation}
The legs of the free notch of ratio $R_c$ about $q$ are
$(R_cx_{i+1}-x_i)/(1+R_c)$ and $(x_{i+1}-R_cx_i)/(1+R_c)$, and the notch moves with
velocity $R_c(V_i+V_{i+1})/(1+R_c)$.  A segment whose endpoints move with
velocities $\dot P,\dot Q$ sweeps area at rate at most $\frac12(\lvert[Q-P,\dot
P]\rvert+\lvert[Q-P,\dot Q]\rvert)$; for the first leg
$\lvert[R_cx_{i+1}-x_i,V]\rvert=\Delta_i\lvert w_iV\rvert$ and for the second
$\lvert[x_{i+1}-R_cx_i,V]\rvert=\Delta_i\lvert u_iV\rvert$.  Adding the four
endpoint terms, the legs of gap $i$ sweep at rate at most
\[
  \frac{\Delta_i}{2(1+R_c)}\Bigl(\bigl(1+\tfrac{R_c}{1+R_c}\bigr)(\lvert
  w_iV_i\rvert+\lvert u_iV_{i+1}\rvert)+\tfrac{R_c}{1+R_c}(\lvert w_iV_{i+1}
  \rvert+\lvert u_iV_i\rvert)\Bigr)
\]
which is at most the $i$-th term of \eqref{eq:price}.  The chords cancel between
$\mathbf1_{C}$ and the notch triangles, so the swept area of the signed readout
under the tip motion is at most $J$.  From
$\Delta_i(u_i+w_i)V=(1+R_c)[V,x_{i+1}-x_i]$,
$\Delta_i(u_i-R_cw_i)V=(1-R_c^2)[V,x_{i+1}]$ and
$\Delta_i(w_i-R_cu_i)V=(1-R_c^2)[x_i,V]$, and since $\dot\Delta_i=[V_i,x_{i+1}]+
[x_i,V_{i+1}]$ at fixed $q$,
\begin{equation}
  \sum_{\Delta_i>0}\bigl(\lvert[V_i,x_{i+1}-x_i]\rvert+\lvert
  [V_{i+1},x_{i+1}-x_i]\rvert\bigr)\le J/R_c,\qquad
  (1-R_c)\sum_{\Delta_i>0}\lvert\dot\Delta_i\rvert_{\rm tips}\le J/R_c .
  \label{eq:hull-rate}
\end{equation}
The motion of the centre adds at most $\lvert\dot q\rvert\operatorname{Per}C$ to
the determinant variation.

At a protected positive internal tip $i$ with ratio $R_i$ and tight certificate
$n_i\cdot x_i=1$, $n_i\cdot x_{i\pm1}=R_i$, write $d=\Delta_{i-1}$, $g=\Delta_i$;
by \Cref{prop:fans}, $n_i\cdot V=[V,x_{i+1}-x_{i-1}]/(d+g)$.  Its wall in ear form,
$[v_i-v_{i-1},v_{i+1}-v_i]\ge(1-R_i)(\Delta_{i-1}+\Delta_i)$, says
$W\defeq R_i(d+g)-[x_{i-1},x_{i+1}]\ge0$.  Differentiating $W$, the coefficient
of $V_i$ is $R_i[V_i,x_{i+1}-x_{i-1}]=R_i(d+g)n_i\cdot V_i$, that of $V_{i-1}$ is
$[V_{i-1},R_ix_i-x_{i+1}]=-g\,n_i\cdot V_{i-1}$ and that of $V_{i+1}$ is
$[V_{i+1},x_{i-1}-R_ix_i]=-d\,n_i\cdot V_{i+1}$ (compare the values at $x_i$ and
$x_{i\pm1}$); the centre enters through $\dot x_j=V_j-\dot q$ and contributes
$(1-R_i)(d+g)n_i\cdot\dot q$; and $\dot R_i$ contributes $(d+g)\dot R_i$.
Dividing by $d+g$, keeping a tight wall nonnegative is the linear constraint
\begin{equation}
  R_in_i\cdot V_i-\frac g{d+g}n_i\cdot V_{i-1}-\frac d{d+g}n_i\cdot V_{i+1}
  \ge-(1-R_i)n_i\cdot\dot q-\dot R_i .
  \label{eq:wall-derivative}
\end{equation}
Only the velocities of the tips with tight walls are free in this finite problem.
With multipliers $\mu_i\ge0$ and pressures $P_i^-=\mu_ig/(d+g)$,
$P_i^+=\mu_id/(d+g)$, the force at the $i$-th tip is
$R_i\mu_in_i-An_{i-1}-D_+n_{i+1}$ with $A=P^+_{i-1}$ and $D_+=P^-_{i+1}$.

\emph{Feasibility and duality.}  The constraints \eqref{eq:wall-derivative} are
affine, $a_i\cdot V\ge c_i$, with right sides $c_i=-(1-R_i)n_i\cdot\dot q-\dot R_i$.
Suppose that no nonzero $\mu\ge0$ has zero force, $\sum_i\mu_ia_i=0$ (this is
checked after \Cref{lem:pressure} and after \eqref{eq:URATE}).  Gordan's
theorem~\cite{Gordan} (see~\cite[\S5.8.3, p.~262]{BoydV}), applied to the
homogeneous parts $a_i$, then gives $V_0$ with $a_i\cdot V_0>0$ for every tight
wall, and $V=tV_0$ satisfies all the inhomogeneous constraints strictly for $t$
large: the problem is strictly feasible.  The price \eqref{eq:price} is a finite
sum of absolute values of linear forms, convex and finite everywhere, and the
constraints are affine and feasible, so strong duality holds with attainment of
the dual optimum~\cite[\S5.2.3, (5.27)]{BoydV}.  The primal minimum is attained as
well, since $J$ is polyhedral and bounded below by $0$ on a nonempty polyhedron.  As
$J$ is positively homogeneous,
$\inf_V\{J(V)-\sum_i\mu_i(a_i\cdot V-c_i)\}$ equals $\sum_i\mu_ic_i$ if the force
$\sum_i\mu_ia_i$ lies in the dual unit ball $\partial J(0)$ and $-\infty$
otherwise, so
\begin{equation}
  \min J(V)=\sup_{\mu}\sum_i\mu_i\bigl(-(1-R_i)n_i\cdot\dot q-\dot R_i\bigr),
  \label{eq:duality}
\end{equation}
the supremum over $\mu\ge0$ whose forces lie in the dual unit ball of
\eqref{eq:price}: at each tip $\lvert F_i\cdot V\rvert\le J_i(V)$ for all $V$,
where $J_i(V)=d(\lvert u_{i-1}V\rvert+R_c\lvert w_{i-1}V\rvert)+g(\lvert
w_iV\rvert+R_c\lvert u_iV\rvert)$ is the part of \eqref{eq:price} containing $V_i$.

\begin{lemma}[Pressure]
\label{lem:pressure}
For equal ratios $R_i=R_c$, with $A=P^+_{i-1}$ and $D_+=P^-_{i+1}$,
$\lvert\mu_i-A-D_+\rvert\le2(d+g)$ and $\lvert A/d-D_+/g\rvert\le2$; hence
$\lvert P_i^+-P_{i-1}^+\rvert\le4d$, $\lvert P_i^--P_{i+1}^-\rvert\le4g$, and
\begin{equation}
  \mu_i\le16\min\Bigl\{\sum_{j\le i}\Delta_j,\ \sum_{j\ge i-1}\Delta_j\Bigr\}.
  \label{eq:pressure}
\end{equation}
No factor $1/R_c$ occurs.
\end{lemma}

\begin{proof}
The certificates of the neighbours are
$n_{i-1}=R_cn_i-(1-R_c^2)[x_i,\cdot]/d$ and $n_{i+1}=R_cn_i+(1-R_c^2)[x_i,\cdot]/g$
(check the values at $x_i$ and $x_{i\mp1}$).  \emph{Radial test}, $V=x_i$: then
$u_{i-1}x_i=R_c$, $w_{i-1}x_i=1$, $u_ix_i=1$, $w_ix_i=R_c$, so $J_i(x_i)=
2R_c(d+g)$, while $F_i\cdot x_i=R_c(\mu_i-A-D_+)$; this gives $\lvert\mu_i-A-D_+
\rvert\le2(d+g)$.  \emph{Tangential test}, $V=x_{i-1}-R_cx_i$, which spans the
kernel of $n_i$ and has $[x_i,V]=-d$: then $u_{i-1}V=1-R_c^2$, $w_{i-1}V=0$, and
writing $V=-\frac dg(x_{i+1}-R_cx_i)$, $u_iV=0$, $\lvert w_iV\rvert=\frac
dg(1-R_c^2)$; so $J_i(V)=2(1-R_c^2)\lvert[x_i,V]\rvert$, while
$F_i\cdot V=(1-R_c^2)[x_i,V](A/d-D_+/g)$; this gives $\lvert A/d-D_+/g\rvert\le2$.
Then $P_i^+-A=\mu_i\frac d{d+g}-A=\frac{dg}{d+g}\bigl(\frac{D_+}g-\frac
Ad\bigr)+\frac d{d+g}(\mu_i-A-D_+)$, so $\lvert P_i^+-P_{i-1}^+\rvert\le4d$, and
symmetrically $\lvert P_i^--P_{i+1}^-\rvert\le4g$.  At the first tight tip of a
run the incoming pressure $A$ is zero, so $P_i^+\le4d$ and $P_i^-=gP_i^+/d\le4g$.
Propagating forward with the first bound at $i$ and the second at $i-1$
($P_i^-\le P_{i-1}^-+4\Delta_{i-1}$), both pressures are at most
$8\sum_{j\le i}\Delta_j$, and $\mu_i=P_i^++P_i^-$; propagating from the right
gives the other bound; a non-tight tip restarts the propagation.  With zero force
the same tests give equalities, $\mu_i=A+D_+$ and $A/d=D_+/g$, and starting from
$A=0$ at the first tight tip they force $D_+=\mu_i=0$ and, inductively, $\mu=0$;
this is the hypothesis used for Gordan's theorem.
\end{proof}

\begin{lemma}[Capacity]
\label{lem:capacity}
Suppose the hull contains $B(O,1/4)$, all positions are within $D_0=1000$ of $q$,
and all ratios equal $R_c=1-b$.  Then for unit $\dot q$ and $\dot R_i=0$,
\begin{equation}
  \min J\le10^{16}\,b\,\min\{m,b^{-1/2}\},
  \tag{U-CAP}\label{eq:UCAP}
\end{equation}
where $m$ bounds the number of vertices.  No lower bound on $R_c$ is needed.
\end{lemma}

\begin{proof}
By \eqref{eq:duality} with $\lvert\dot q\rvert=1$, $\dot R_i=0$ and
$\lvert(1-R_c)n_i\cdot\dot q\rvert\le b\lvert n_i\rvert$, it suffices to bound
$\sum_i\mu_i/\beta_i$ for admissible $\mu$, where $\beta_i=1/\lvert n_i\rvert$ and
$\hat n_i=\beta_in_i$.  Note that $0<n_i\cdot x\le1$ on the far chain near $i$,
so $\beta_i$ is the support height of the hull above $q$ in the direction $\hat
n_i$.

\emph{Per tip.}  The far chain subtends an angle less than $\pi$ about $q$, so on
one side of $i$ the whole subarc from the neighbour of $i$ to the end of the chain
lies in $\{n_i\cdot x>0\}$; otherwise two rays of $\{n_i\cdot x=0\}$ at angle
$\pi$ would both meet it.  By the certificate this subarc and its sectors lie in
the strip $\{0<n_i\cdot x\le1\}$ of width $\beta_i$, inside $B(q,D_0)$; their
determinant sum, twice their area, is at most $4D_0\beta_i$, and
\eqref{eq:pressure} on that side gives $\mu_i/\beta_i\le64D_0$.  With at most $m$
tips this gives $\min J\le64D_0bm$, the bound with $m$.

\emph{High contacts}, $\beta_i\ge1/8$.  For two of them, the certificates give
$\hat n_i\cdot(x_i-x_j)\ge(1-R_c)\beta_i=b\beta_i$ and likewise with $i,j$
exchanged, so $(\hat n_i-\hat n_j)\cdot(x_i-x_j)\ge b(\beta_i+\beta_j)\ge b/8$.
For consecutive high contacts along the chain, Cauchy--Schwarz gives
$\sqrt{b/8}\,(N_{\rm high}-1)\le\sum\sqrt{\lvert\hat n_i-\hat n_j\rvert\,\lvert
x_i-x_j\rvert}\le\sqrt{2\pi\cdot2\pi D_0}$, since the normals turn by at most
$2\pi$ in total and the chords have total length at most $2\pi D_0$; so there are
at most $1+2\pi\sqrt{8D_0/b}<10^4/\sqrt b$ of them, each with
$\mu_i/\beta_i\le64D_0$.

\emph{Low contacts}, $\beta_i<1/8$.  Take the vertical axis from $q$ towards $O$.
Since $B(O,1/4)$ lies in the hull and $\hat n_i\cdot(x-q)\le\beta_i<1/8$ on the
hull, $\hat n_i\cdot(O-q)<-1/8$, so the vertical component of $\hat n_i$ is at
most $-1/(8D_0)$.  Write the support at $i$ as $k_ix-y=B_i$ in coordinates about
$q$; then $B_i=\beta_i\sqrt{1+k_i^2}$ and $\beta_i\le B_i\le10^5\beta_i$.  On the
positive horizontal side these contacts lie on the lower graph $u(x)$ of
$\conv(\{q\}\cup C)$, before its vertical tangent; on the other side use the
reflected graph, and a contact on the ray from $q$ to $O$ is not a low contact.
On that graph the intercept function $J_0(x)=xu'(x)-u(x)$ is $0$ at $q$,
nonnegative and nondecreasing (its jumps are $x$ times the slope jumps), and a
segment from $(x_1,u_1)$ to $(x_2,u_2)$ with slope $k$ has determinant
$x_1u_2-u_1x_2=(kx_1-u_1)(x_2-x_1)$, that is, $J_0$ times its abscissa step.
Hence
\begin{equation}
  \sum_{j<i}\Delta_j=\int_0^{x_i}J_0(x)\,dx,\qquad J_0(x)\le B_i\ (x<x_i),
  \label{eq:graph-area}
\end{equation}
the second because the slopes before $x_i$ are at most $k_i$.  For low contacts
$i<j$ on one side, the certificates $k_ix_j-y_j\le(1-b)B_i$ and $k_jx_i-y_i\le
(1-b)B_j$ give $(k_j-k_i)(x_j-x_i)\ge b(B_i+B_j)$, and the support at $j$ gives
$B_j-B_i\ge x_i(k_j-k_i)$.  In a box $X\le x_i<2X$, $U\le B_i<2U$, the abscissa
increments of consecutive contacts sum to at most $X$, the slope increments to at
most $U/X$, and each product is at least $bU$; so by Cauchy--Schwarz the box
contains at most $1+1/\sqrt b$ contacts.  Fix $x$ with $J_0(x)>0$.  The contacts
with $x_i>x$ have $B_i\ge J_0(x)$; those with $B_i\in[2^jJ_0(x),2^{j+1}J_0(x))$
and $x_i\in[2^kx,2^{k+1}x)$ contribute at most $(1+1/\sqrt b)2^{-j}$ to
$\sum_{x_i>x}J_0(x)/B_i$, and there are at most $2+\log_2(D_0/x)$ abscissa bands,
so $\sum_{x_i>x}J_0(x)/B_i\le2(1+1/\sqrt b)(2+\log_2(D_0/x))$.  Integrating with
\eqref{eq:graph-area}, $\beta_i^{-1}\le10^5B_i^{-1}$ and
$\int_0^{D_0}(2+\log_2(D_0/x))\,dx=D_0(2+1/\log2)<4D_0$,
\[
  S_{\rm side}\defeq\sum_i\beta_i^{-1}\sum_{j<i}\Delta_j\le10^5\cdot2\cdot
  \frac2{\sqrt b}\cdot4D_0\le\frac{3.2\cdot10^6D_0}{\sqrt b}
\]
on each side.

\emph{The extra determinant.}  The bound \eqref{eq:pressure} from the left also
contains $\Delta_i$.  Since $x_{i+1}-R_ix_i$ lies in the kernel of $n_i$ and
$\hat n_i\cdot x_i=\beta_i$, $\Delta_i=[x_i,x_{i+1}-R_ix_i]=\beta_i\lvert
x_{i+1}-R_ix_i\rvert$, so
\begin{equation}
  \Delta_i/\beta_i=\lvert x_{i+1}-R_ix_i\rvert\le\lvert x_{i+1}-x_i\rvert
  +(1-R_i)\lvert x_i\rvert .
  \label{eq:extra-det}
\end{equation}
The first terms sum to at most the length of the far chain, at most $2\pi D_0$.
For the second, take eight unit axes at angles $\pi/4$ apart; for each tip $i$ one
of the two axes closest to $x_i$ is not parallel to $n_i$, and the abscissa of
$x_i$ along it is at least $\lvert x_i\rvert/\sqrt2$; choose the transverse
orientation in which $n_i$ has negative second component.  This assigns every
tip to one of sixteen charts.  In a chart the lower graph of the hull with $q$
adjoined has value at most $0$ at the origin, so for two tips of the chart with
abscissas $x_j<x_i$, convexity gives $y_j\le(x_j/x_i)y_i$, hence
$n_i\cdot x_j\ge(x_j/x_i)n_i\cdot x_i=x_j/x_i$, while the certificate at $i$ gives
$n_i\cdot x_j\le R_i$.  So $x_j\le R_ix_i$, the abscissas in a chart decay at
least geometrically with ratio $r_{\max}=\max R_i$, and
\begin{equation}
  \sum_i(1-R_i)\lvert x_i\rvert\le b\,\frac{32D_0}{1-r_{\max}}\le64D_0 ,
  \label{eq:b-free}
\end{equation}
since $1-R_i\le b$, $1-r_{\max}\ge b/2$, sixteen charts and the factor $\sqrt2$.
This uses only the all-tip certificate, so it holds at every protected tip; two
uncertified ends add at most $2D_0$.  By \eqref{eq:pressure}, counting both sides,
\[
  \sum_i\frac{\mu_i}{\beta_i}\le\frac{10^4\cdot64D_0+2\cdot16\cdot32\cdot10^5D_0
  +32(2\pi+66)D_0}{\sqrt b}<\frac{1.1\cdot10^{11}}{\sqrt b},
\]
the three terms coming from the high contacts, from $S_{\rm side}$ (with the
factor $16$ of \eqref{eq:pressure}), and from the extra determinants (the chain
length $2\pi D_0$, \eqref{eq:b-free} and the two ends; here $1\le b^{-1/2}$).
Then $\min J\le b\sum\mu_i/\beta_i\le1.1\cdot10^{11}\sqrt b$, which gives
\eqref{eq:UCAP}.
\end{proof}

For unequal ratios we use the hypothesis
\begin{equation}
  \tfrac13\le1-b\le R_c\le R_i\le1-\tfrac b2,\qquad R_i-R_c\le\tfrac b4,
  \tag{U-RATE}\label{eq:URATE}
\end{equation}
with $b=1-R_b$ and $R_b=R_c(0)$.  Then the neighbouring certificates are
$n_{i\mp1}=R_{i\mp1}n_i+(\ldots)[x_i,\cdot]$ with the same computation, and the
two tests of the proof of \Cref{lem:pressure} give
\[
  \lvert R_i\mu_i-R_{i-1}A-R_{i+1}D_+\rvert\le2R_c(d+g),\qquad
  \Bigl\lvert(1-R_{i-1}R_i)\frac Ad-(1-R_iR_{i+1})\frac{D_+}g\Bigr\rvert\le5b ,
\]
because on the kernel of $n_i$ the absolute coefficients of \eqref{eq:price} on
each side, after removing $\lvert[x_i,V]\rvert$, are $1-R_cR_i$ and
$R_c\lvert R_i-R_c\rvert$, whose sum over both sides is at most $5b$; at an
inactive neighbour use its zero multiplier.  Put $L_1=1-R_{i-1}R_i$ and
$U_1=1-R_iR_{i+1}$, both in $[b/2,2b]$.  Then $A=dU_1D_+/(gL_1)+\xi$ with
$\lvert\xi\rvert\le10d$, and
\[
  P_i^-=\frac{dR_{i-1}U_1/L_1+gR_{i+1}}{(d+g)R_i}\,D_+
  +\frac{g(R_{i-1}\xi+\eps_*)}{(d+g)R_i},\qquad\lvert\eps_*\rvert\le2(d+g);
\]
the first coefficient lies in $[1/12,12]$ (as $U_1/L_1\in[1/4,4]$ and all ratios
lie in $[1/3,1]$), and the second term is at most $66g$.  So the pressures
propagate with factors between $1/20$ and $20$ and additive errors at most $200g$,
and the inverse step costs a factor at most $20$ and an additive error at most
$4000g$; the other side is the mirror image.  The zero-force versions of the two
tests are equalities, and from $A=0$ at the first tight tip they again force
$\mu=0$, which is the hypothesis of Gordan's theorem above.

Now let the exceptional ratios ($R_i\ne R_c$) sit on one residue class of period
$M\ge5$ along the chain, and call its members designated.  In a block from a
designated index $j$ to the next one, a propagation step at $i$ involves an
unequal ratio only if one of $i-1,i,i+1$ is designated, that is, at most two steps
at each end of the block, four in all; at the other steps \eqref{eq:pressure}'s
increments $4\Delta$ apply.  Starting from $\mu_j$ (or from zero incoming
pressure on the first tight tip of a run, which only lowers the bound), each step
multiplies the bound by at most $20$ and adds at most $4000$ times its
determinant, so within the block
\[
  \mu_i\le10^{12}\Bigl(\mu_j+\sum_{k=j-1}^i\Delta_k\Bigr),
\]
since $2\cdot4000\cdot20^4<10^{12}$.  Divide by $\beta_i\ge H_0$ at a charged
contact.  For the earlier segments, \eqref{eq:graph-area} gives
$\Delta_k\le B_il_k\le10^5\beta_il_k$, where $l_k$ is the projected abscissa
increment; each $l_k$ is used at most $M$ times (and the increment before the
block in at most two neighbouring blocks), and the forward determinant is
evaluated by \eqref{eq:extra-det}.  Hence, with $j$ the designated station of the
block,
\begin{equation}
  \sum_{\text{charged in a block}}\frac{\mu_i}{\beta_i}\le10^{25}\Bigl(
  \frac{M\mu_j}{H_0}+M\sum_{\text{block}}l_k+\sum_{\text{charged}}
  \frac{\Delta_i}{\beta_i}\Bigr).
  \label{eq:rate-block}
\end{equation}
The other side uses the reversed transport.  On each side the projected lengths
sum to at most twice the hull perimeter, by convexity of the graph.

\subsection{States and the closed-state lemma}
\label{subsec:states}

The auxiliary centre $q(t)$ moves at unit speed on a fixed line from the opened
position towards $O$.  A \emph{state} at time $t$ is a list in strictly convex
position (every member a distinct extreme vertex, the hull exactly its convex
hull), of length at most the initial one, with $B(O,1/4)\subseteq C_t\subseteq
B(O,500)$.  In the \emph{all-positive mode} all positive edges are tracked at the
common ratio $R_c$ and all positive-positive internal tips satisfy their walls.
In the \emph{interval mode} the initially positive gaps carry labels $1,\ldots,
m_0$ with initial determinants $d_j^0$, the tracked labels form a nonempty
consecutive interval $\Gamma$, the tips incident to tracked edges are protected
and satisfy their scheduled walls, and the counters below are kept.  The signed
readout is
\begin{equation}
  I_t=\mathbf1_{C_t}-\sum_{i\text{ tracked}}\mathbf1_{\conv\{v_i,M_i(R_c,q(t)),
  v_{i+1}\}} .
  \label{eq:readout}
\end{equation}
In interval mode let $L_\pm$ be the current sums of untracked positive
determinants at the two ends, $I_\pm^0$ the initial determinants outside $\Gamma$
on each side, and $D_\pm$ counters updated at losses of protection; require
\begin{equation}
  \begin{gathered}
  \lvert L_\pm-D_\pm\rvert\le Vt,\qquad0\le D_\pm\le K_0+Vt,\qquad0\le L_\pm\le
  K_0+2Vt,\\
  \mathcal L\defeq\sum_{j\in\Gamma}\lvert d_j-d_j^0\rvert+\lvert D_--I_-^0\rvert
  +\lvert D_+-I_+^0\rvert\le Vt,
  \end{gathered}
  \tag{U-L}\label{eq:U-L}
\end{equation}
and in both modes
\begin{equation}
  \area{C_t\triangle C_*}\le W_ht,\qquad\lVert I_t-I_0\rVert_1\le
  W_tt+b(D_-+D_+),\qquad0\le d_{\rm ent}(t)\le d_{\rm ent}(0)-t/4,
  \label{eq:state-bounds}
\end{equation}
with $d_{\rm ent}$ the remaining distance to entry along the line (the counter
term absent in all-positive mode), $W_hT<10^{-5}$, and $2K_0+4VT<1/8$.

\begin{lemma}[Closed states]
\label{lem:CS}
The set of times in $[0,T]$ admitting a state is closed.
\end{lemma}

\begin{proof}
\emph{Compactness.}  The hull bound in \eqref{eq:state-bounds} forces
$B(O,0.3)\subseteq C_t$: a point of $B(O,0.3)$ outside $C_t$ would cut a disk of
radius $1/20$ out of $B(O,1/2)\subseteq C_*$, of area larger than $W_hT$.  Since
$C_*\subseteq C\subseteq B(O,4)$ and $W_hT<10^{-5}$, $\area{C_t}<100$, and a cone from a point of $C_t$ over the perpendicular diameter
of $B(O,0.3)$ shows $C_t\subseteq B(O,400)$.  Take admissible times $t_j\to t_*$.
There are finitely many list lengths, tracked intervals, placements of the
tracked labels in the list and sign patterns of the gaps, so after passing to a
subsequence these are fixed, and all positions and counters converge.  The hulls
converge in the Hausdorff metric to a convex polygon $C_\infty\supseteq
B(O,0.3)$.

\emph{Order of the limit.}  With the common inball $B(O,r)$, $\dH(C_j,C_\infty)
\le\eta$ gives $C_j\subseteq(1+\eta/r)C_\infty$ and conversely, so the radial
functions about $O$ converge uniformly.  The vertex angles about $O$ have
increasing lifts of total change $2\pi$ (on each edge the angle increases, by its
positive support height); in the limit they are nondecreasing, and by the radial
convergence the limiting vertices and edges lie on $\partial C_\infty$ in this
order, with no backward excursion.  The limit centre $q_*$ is not interior to
$C_\infty$, by the same convergence.  A previously nonpositive edge has no limit
point in the open far arc, even if its length tends to zero: its outer normal had
$n_j\cdot(q_j-v_j)\ge0$, a limit of these normals is a support with the same
sign, whereas every support at a point of the open far arc has positive height
above $q_*$.  Two points of the open far arc on the same ray from $q_*$ coincide.

\emph{Vanishing tracked gaps.}  A tracked positive gap can have limiting
determinant zero only in one of four ways: (a) it becomes a radial edge, its
endpoints and $q_*$ collinear; such gaps are the two extreme gaps of the far
chain, since the far chain meets each ray once; (b) its endpoints merge into a
duplicate block; (c) $q_*$ lies in the relative interior of an edge, which is then
the near arc, and its neighbours keep positive determinants by strict convexity
of the limit; (d) $q_*$ is a vertex with both incident edges radial, which reduces
to (a).  In case (b), take the first vertex of the block touching a surviving
tracked positive edge; it is protected with two positive gaps (a limiting support
of zero height would contradict the preceding paragraph), and its wall in ear
form, $[v_i-v_{i-1},v_{i+1}-v_i]\ge(1-R_i)(\Delta_{i-1}+\Delta_i)$, has left side
tending to $0$ and right side bounded below by $\frac b2$ times the surviving
determinant (in all-positive mode by $1-R_b>0$ times it), which is impossible.
So a vanishing block cannot separate two surviving tracked positive pieces, and
vanishing tracked labels form a prefix or a suffix of $\Gamma$, never an interior
block.  At the ends, including the two sides of a radial segment through a
boundary centre, zero determinants are dropped; at the instant of entry the weak
cyclic word may be cut at a limit point of the old nonpositive arc, which by the
above has not crossed the open positive arc.  If an outer position incident to a
surviving tracked gap carries duplicate marks, keep the one with that gap's
label.  Remove the vanished labels, and suppress the unprotected straight or
repeated points (zero radial subdivisions have no sector area).  A certified tip
stays certified, since \eqref{eq:certificate} is an all-tip inequality, and at a
limiting protected tip with two positive gaps the normalized supports have a
limit of positive height, which satisfies the tests against all remaining tips.
The result is a list in strictly convex position.

\emph{Counters.}  The sums $L_\pm$ converge on the ordered weak word, since
determinants are continuous and the terms that change sign in the limit tend to
$0$.  At a straight reduction two adjacent collinear, consistently oriented
segments have determinants of one sign (or zero) whose sum is the replacement
determinant, so the positive sum on that end is preserved.  If a prefix with
initial mass $\sigma_0$ vanishes, $L_-$ and $D_-$ are unchanged, $I_-^0$ increases
by $\sigma_0$, the removed summands of $\mathcal L$ were $\sigma_0$ in the limit,
and $\lvert D_--I_-^0\rvert$ changes by at most $\sigma_0$; so $\mathcal L$ does
not increase.  The suffix is the same with the other sign.  The tracked interval
cannot empty: the total positive mass is twice the area of $\conv(C\cup\{q\})$,
at least $2\pi(0.3)^2>1/4$, while the untracked sums are below $1/8$ by
\eqref{eq:U-L} and $2K_0+4VT<1/8$.  No designated index is replaced by an
untracked one.  The readout indicators converge in $L^1$ (finite triangles with
converging vertices, and a triangle whose base determinant tends to $0$ has area
tending to $0$), and the entry distance, the oriented distance along the fixed
line to the radial intercept, is continuous by the radial convergence.  So all
conditions of a state hold at $t_*$.
\end{proof}

\emph{Zero-ear rule.}  The list of a state is in strictly convex position.  At
the first time an unprotected ear reaches zero, delete the redundant point and
keep the endpoints of the straight segment.  The two determinants add to the
replacement determinant, so the counters are unchanged as in the proof of
\Cref{lem:CS}.  The wall at a protected neighbour persists: its support separated
it from the whole old list, and its linear form is affine along the straight
segment.  A protected tip with two strictly positive gaps cannot be lost by an
uncharged zero ear, by the ear form of its wall.  At an end with a radial
degeneracy the prefix and suffix rule applies first.

\emph{Local extension.}  If no wall is tight, the state persists for a short time
with $V=0$.  Otherwise take a minimizing direction of \eqref{eq:duality} and add
a small strictly feasible increment (Gordan's theorem, as above); this makes the
derivative of every tight wall strictly positive, and all other wall, turn and
determinant signs of the strict finite list persist for a short time.  No uniform
bound on the length of this time is needed.  At the tangent end of the far arc
let $v$ be the outer endpoint and $w$ the inner one of the tangent edge,
$w-q=\theta(v-q)$ with $0<\theta<1$.  As that edge becomes exposed the wall at
$v$ tends to $(R_v-\theta)$ times the other determinant.  If $\theta<R_v$, release
the edge with both endpoints fixed (in interval mode it is untracked).  If
$\theta\ge R_v$, hold $v$ fixed and move $w$ either by $\dot w=(1-\theta)\dot q$,
which keeps the radial relation and costs at most $b$ times the hidden edge
length under \eqref{eq:URATE}, or, more strongly, along its fixed hidden
supporting line $\{n\cdot x=n\cdot w\}$ (where $n\cdot(v-q)<0$ and $n\cdot\dot
q<0$),
\begin{equation}
  \dot\theta=-(1-\theta)\frac{n\cdot\dot q}{n\cdot(v-q)},\qquad
  \dot w=(1-\theta)\dot q+\dot\theta(v-q),
  \label{eq:hold}
\end{equation}
obtained by differentiating $w-q=\theta(v-q)$ with $n\cdot\dot w=0$.  This
keeps $w$ on that line, decreases the entry distance at unit rate, and changes
the hull at rate $\frac12\lvert[w-v,\dot w]\rvert=\frac12(1-\theta)^2\lvert
[\dot q,v-q]\rvert$.  The case $\theta=R_v$ starts with the hold.  Two radial
edges cannot share an inner endpoint before entry, except at redundant collinear
points, which are removed.  At a hidden entering edge the normal velocity of the
entering point interpolates those of the two endpoints, which are fractions
between $0$ and $b$ of $n\cdot\dot q$ under the first rule and $0$ under the
second; so the last inequality of \eqref{eq:state-bounds} is preserved.

\emph{Speeds.}  In interval mode under \eqref{eq:URATE} the readout moves at
speed at most $10^{11}(J+b\lvert\dot q\rvert+\lvert\dot R_c\rvert)$.  Indeed each
tracked leg has length at most $\lvert x_{i+1}-x_i\rvert+(1-R_c)\lvert
x_{i+1}\rvert$, so the tracked legs have total length at most $2\operatorname{Per}
C_t+2(1-R_c)\sum\lvert x_i\rvert\le10^7$ by \eqref{eq:b-free} (as $1-R_c\le b$);
the notch $M_i=q+\frac{R_c}{1+R_c}(x_i+x_{i+1})$ moves with
$\frac{1-R_c}{1+R_c}\dot q+\frac{x_i+x_{i+1}}{(1+R_c)^2}\dot R_c$ from the
centre and the ratio; the tip motion is bounded by \eqref{eq:price} and
\eqref{eq:hull-rate} (and for straight untracked positive edges by
\eqref{eq:hull-rate} with $R_c\ge1/3$); and the holds cost as computed.  Signed
indicators of polygonal paths obey the same bounds, by decomposing the swept
strips into triangles, even if their boundaries cross.  In all-positive mode the
same bound holds for every $0<R_c<1$, since every positive edge is priced through
its two legs and no straight positive chord requires a division by $R_c$; the
hull moves at speed at most $10^{11}(J/R_c+b)$, by \eqref{eq:hull-rate} and the
holds \eqref{eq:hold}.  A gap born at zero has zero triangular cost.

\subsection{The terminal repair}

\begin{lemma}[Protected-arc repair]
\label{lem:repair}
Let a convex polygon have some tips protected at ratio $R'$ about a centre by
\eqref{eq:certificate}, and let $A_0$ be the total old sector area of the arcs
between consecutive protected tips that contain an unprotected tip.  These arcs can
be replaced by new tips on the old boundary, at most one in each old open side, so
that all new internal walls hold at ratio $R'$, the hull loss is at most
$6(1-R')A_0$, and the fan changes in area by at most
$\min\{10(1-R')A_0,4R'A_0\}$.
\end{lemma}

\begin{proof}
For an interior centre at $0$, traverse the flags $(v,n)$ of the old polygon with
normalized supports $n\cdot v=1$, between the protected tips, starting from the
incoming flag of the first unprotected tip and never subdividing an edge incident
to a protected tip.  From the last selected flag $(v,n)$ choose the first flag
$(w,m)$ with $n\cdot w\le R'$ and $m\cdot v\le R'$.  The traversal is linear in
the point along a side and runs through the interval of normalized supports at a
tip, so at a first hit one test is an equality (or a whole neighbouring edge is
passed).  Each step spans an angle less than $\pi$ (at the antipodal ray both
tests are nonpositive) and advances by at least $(1-R')\operatorname{dist}
(0,\partial C)$, by testing the support, so selection terminates.  On a completed
gap both endpoint values at the separating support are at least $R'$, and a
radial boundary point of the old sector has support value at most one, so the new
chord keeps the $R'$-contraction of the old sector: the completed gaps lose at
most $(1-R'^2)A_0\le2(1-R')A_0$ of hull.  Append the last old unprotected tip if
needed, then the protected end.  All selected points except the final two carry
neighbour certificates and so separate from the whole list, and the protected ends
keep their certificates, since the new points are convex combinations of old
points other than those ends.  At each of the final two positions delete the point
if its wall fails; the failed ear area is
$([X,Y]+[Y,Z]-[X,Z])/2<(1-R')([X,Y]+[Y,Z])/2$, at most $2(1-R')A_0$ in total, and
no certificate is lost.  So the hull loss is at most $4(1-R')A_0\le6(1-R')A_0$.
The fans on the changed arcs differ by at most the hull loss plus the old and new
pockets, which are the fraction $(1-R')/(1+R')\le1-R'$ of their sectors; this is
at most $8(1-R')A_0\le10(1-R')A_0$.  Alternatively the two fans on these arcs have
areas at most the occupied fraction $2R'/(1+R')$ of $A_0$ each, so they differ by
at most $4R'A_0$.  Two interior points of one old side share its support and
cannot both pass the tests, so at most one new tip lies in each old open side.

For a centre on the boundary, use the one-sided certificates of
\Cref{prop:fans} at the outer ends, and apply the construction with the ratio
increased by $\delta\to0$ and the centre moved into the hull by a displacement
small compared with $\delta$ and with the positive heights of the finitely many
protected certificates, so that these survive.  For each $\delta$ the selection
uses at most one new tip per old side, so the count is independent of $\delta$,
and every inequality defining legality is non-strict, so legality passes to a
limit of a subsequence.  Limit tips that coincide or become straight are
suppressed; this changes areas by zero.  In the uses below the inball of the state
and its small unprotected mass exclude a degenerate limit hull, and the converse
part of \Cref{prop:fans} gives the equality polygon.
\end{proof}

\subsection{Terminal comparisons}
\label{subsec:terminal}

\begin{proposition}[Thick upper bound]
\label{prop:thick-upper}
If $z\ge1/2$ and $F$ has $m$ hull vertices, then
\begin{equation}
  \frac{\dstar(F)}f\le B^{150}\min\{a,\ me,\ e/\sqrt a,\ (ae^2)^{1/3}\},
  \label{eq:thick-upper}
\end{equation}
attained by an explicit equality polygon with at most $4m$ boundary steps.  If
$z<1/2$ and \eqref{eq:range55} holds with $R\ge B^{-20}$, then
$\dstar(F)/f\le B^{30}e$.
\end{proposition}

\begin{proof}
Outside \eqref{eq:range55}, for $z\ge1/2$, $e+e^2/z\le3e$ and each of the four
entries is at least $B^{-100}a/3$, while the hull costs $(c-f)/f=a/(2z)\le a$.  So
assume \eqref{eq:range55}, and start from the opened state of \Cref{lem:opened},
with $T=10^{23}e/b$ and entry distance at most $10^{21}e/b<T/4$.

\emph{All-positive mode} (the $me$ and $e/\sqrt a$ bounds, and the fixed
intermediate band).  With the common ratio $R_b$, \eqref{eq:UCAP} and a strict
increment give price $2\cdot10^{16}b\min(m,b^{-1/2})$, readout speed
$10^{30}b\min(m,b^{-1/2})$ and hull speed that divided by $R_b$; over the horizon
these are at most $10^{53}e\min(m,b^{-1/2})$ and that divided by $R_b$.  For
$z\ge1/2$, $b\ge a/2$ and $e\le B^{-100}a$ keep the hull allowance below $10^{-5}$.
Let $\mathcal S$ be the set of times admitting a state.  It contains $0$, it is
closed by \Cref{lem:CS} (no connectedness is needed), every exterior state before
$T$ extends, and \eqref{eq:state-bounds} excludes an exterior state at $T$; so
there is a terminal state at entry.  There all positive walls are imposed and, by
\Cref{prop:fans} with a boundary centre, the readout is an equality polygon.  With
\eqref{eq:min-union} and \Cref{lem:opened}, the normalized cost is at most
$B^4e\min(m,b^{-1/2})$, and $f\ge2\pi/3$ for $z\ge1/2$; this proves the $me$ and
$e/\sqrt a$ bounds.  For $z<1/2$ with $R\ge B^{-20}$, \eqref{eq:min-union} gives
$R\le z<1/2$ and \eqref{eq:shift} gives $b\ge b_0/2\ge1/4$, so \eqref{eq:UCAP} is
at most $2\cdot10^{16}$ without \eqref{eq:URATE}; using the hold \eqref{eq:hold},
the hull bill is at most $2\cdot10^{53}eB^{20}\ll10^{-5}$, and since $f\ge\pi z\ge
\pi B^{-20}$ the fractional cost is below $B^{30}e$.

\emph{Middle branch}, $a^{5/2}\le e\le a$, $Q=(e/a)^{1/3}\le B^{-20}$.  (If
$Q>B^{-20}$, the hull costs $(c-f)/f\le a=(e/Q)Q^{-2}\le B^{40}e/Q$.)  Put
$M=\lceil1/Q\rceil$, $H_0=B^5Q^2$, $K_0=10^{10}H_0$.  At each end of the initial
list call \emph{eligible} the tips in the initial prefix whose determinant sum,
through their forward incident gap, is at most $BQ$.  Each determinant is
incident to two tips, so the incident tracked masses over the union of the two
prefixes sum to at most $4BQ$; among the $M$ residue classes choose one of least
such sum, at most $4BQ/M\le4BQ^2$, and call its eligible members
\emph{designated}.  These labels are set once.  Run
\begin{equation}
  \begin{gathered}
  R_c(t)=R_b+\frac{2bt}Q,\qquad R_i(t)=R_c(t)+\mathbf1_{i\text{ designated}}
  \frac{bt}{BQ^3},\\
  T=10^{23}e/b\le2\cdot10^{23}Q^3,\qquad V=\frac BQ,\qquad W_h=W_t=\frac{Bb}Q ,
  \end{gathered}
  \label{eq:rate-schedule}
\end{equation}
where $T\le2\cdot10^{23}Q^3$ because $b\ge a/2$ and $e/a=Q^3$.  The common
increase is at most $4\cdot10^{23}bQ^2\le b/4$ and the exceptional one at most
$2\cdot10^{23}b/B\le b/4$, so \eqref{eq:URATE} holds throughout (here $R_b\ge
R\ge0.49$); and $VT\le2\cdot10^{23}BQ^2\le B^2Q^2$, $K_0<B^6Q^2$, so
$2K_0+4VT<1/8$, and $W_hT\le2\cdot10^{23}BbQ^2<10^{-5}$.

\emph{Low contacts.}  A protected contact with $\beta_i<H_0$ is untracked from
its end through its forward incident gap, and stops imposing its wall.  The whole
current end then has mass at most $K_0$: by \eqref{eq:graph-area} the preceding
segments carry at most $x_iB_i\le10^5D_0\beta_i\le10^8H_0$, and by
\eqref{eq:extra-det} the forward gap at most $2D_0\beta_i\le2\cdot10^3H_0$.  Such
a drop cannot need the whole surviving block, by the lower bound on the surviving
mass used in \Cref{lem:CS}; a tracked edge reaching a radial zero is untracked at
price zero.  At a drop with current mass $d=\sum d_j$ and initial mass
$d^0=\sum d_j^0$ over the removed labels, increase $L_\pm$ and $D_\pm$ by $d$ and
$I^0_\pm$ by $d^0$: then $L_\pm-D_\pm$ is unchanged, $D_\pm\le K_0+Vt$ follows
from $L_\pm\le K_0$ just after the drop and $\lvert L_\pm-D_\pm\rvert\le Vt$, and
the change of $\lvert D_\pm-I^0_\pm\rvert$, at most $\lvert d-d^0\rvert\le\sum
\lvert d_j-d_j^0\rvert$, is covered by the removed summands of $\mathcal L$.  The
readout changes by at most $bd$, by the pocket fraction; no fixed cost per drop
accumulates, since the bound on $D_\pm$ is taken at the latest drop on that end.
On the motion intervals the determinant variation \eqref{eq:hull-rate} and the
centre term bound the variation of $L_\pm$ and of $\mathcal L$; a radial
appearance has mass zero, and a deletion inside a straight unprotected interval
replaces two determinants by their sum.  So \eqref{eq:U-L} gives
\begin{equation}
  I_-^0+I_+^0\le D_-+D_++Vt\le2K_0+3Vt<B^7Q^2 .
  \label{eq:untracked-mass}
\end{equation}
For a charged low contact of height below $Q$, the current prefix through its
forward edge has mass at most $10^{10}Q$, as above, so by
\eqref{eq:untracked-mass} and $\mathcal L\le VT\le B^2Q^2$ the corresponding
original prefix has mass at most $10^{10}Q+B^7Q^2+B^2Q^2<BQ$: every charged low
contact of height below $Q$ lies in the original eligible prefix, with no holes in
the tracked interval, and so within $M$ indices of a designated station or of the
grounded start of the first incomplete block.

\emph{The price.}  After the cutoffs every charged height is at least $H_0$.  For
$\beta_i\ge Q$ the term of \eqref{eq:duality} is
$\mu_i(-(1-R_i)n_i\cdot\dot q-\dot R_i)\le\mu_i(b/\beta_i-2b/Q)\le0$: the common
rate pays the adverse centre term.  The remaining charged terms satisfy
\eqref{eq:rate-block}; their cost per designated multiplier, over both
orientations, is at most $2\cdot10^{25}bM/H_0\le4\cdot10^{25}b/(B^5Q^3)<
b/(BQ^3)$, which the designated rate $\dot R_j-\dot R_c=b/(BQ^3)$ pays through
the term $-\mu_j\dot R_j$.  The other terms of \eqref{eq:rate-block}, with the
projected lengths at most twice the perimeter per side and \eqref{eq:extra-det},
\eqref{eq:b-free} for the forward determinants, leave a dual cost below
$10^{40}b/Q$, since $M\le2/Q$; with a strict increment the price is at most
$2\cdot10^{40}b/Q$.  Then \eqref{eq:hull-rate} gives determinant speed at most
$12\cdot10^{40}/Q+2\pi D_0<B/Q=V$, and the readout and hull speed bounds give
speeds below $Bb/Q=W_h=W_t$.  These are certified speeds of the state.

\emph{Terminal state and cost.}  The set of times admitting such a state contains
$0$ and is closed by \Cref{lem:CS}; at its supremum perform the low-contact
drops if needed (each consumes a surviving label, and the surviving mass forbids
consuming all of them); if the centre were exterior, local extension or a hold
would give a later state before $T$, and \eqref{eq:state-bounds} excludes an
exterior state at $T$.  So a terminal state at entry exists.  At entry restore
the untracked positive notches at the common ratio, at cost at most
$b(L_-+L_+)$.  The designated tips carry conflict-sector mass at most their
initial $4BQ^2$ plus twice the deviation allowance and the two current untracked
sums, below $B^8Q^2$; every other protected tip has the common ratio and is
separated from all other tips.  Repairing the arcs at the designated tips by
\Cref{lem:repair} costs at most $10bB^8Q^2\le B^{10}bQ^2$.  The integrated
readout change $W_tT$, the counters $b(D_-+D_+)$, the restoration and the repair
are each at most $B^{10}bQ^2$, and the opening and \eqref{eq:min-union} add
$O(e)$.  Since $b\le a+2e^2\le2a$ and $aQ^3=e$,
\begin{equation}
  bQ^2\le2aQ^2=2e/Q,
  \label{eq:bQ2}
\end{equation}
and with $f\ge2\pi/3$ the total normalized cost is at most $B^{30}e/Q=
B^{30}(ae^2)^{1/3}$.

Combining the branches gives \eqref{eq:thick-upper}; the repair adds at most one
tip per old side, so the comparison has at most $2m$ hull vertices and $4m$
boundary steps.
\end{proof}

\section{Upper bound in the thin range}
\label{sec:thin}

In this section keep the normalization of \Cref{subsec:signal}, with the
physical origin $O$, and assume
\begin{equation}
  R<B^{-20},\qquad L\defeq e+e^2/R\le B^{-20},\qquad \delta\defeq RL=Re+e^2 .
  \label{eq:thin-range}
\end{equation}
By \eqref{eq:signal} the point $o=b_0p$, with $\lvert o\rvert\le4$, satisfies
$h_K(n)-n\cdot o=Rh_S(n)+r(n)$ with $1\le h_S\le135$, so
\begin{equation}
  B(o,R/2)\subseteq K\subseteq B(o,200R).
  \label{eq:thin-core}
\end{equation}
Indeed $\lvert r\rvert\le10^9Re\le R/2$ by \eqref{eq:thin-range}, so
$R/2\le Rh_S(n)-\lvert r(n)\rvert\le h_K(n)-n\cdot o\le Rh_S(n)+\lvert
r(n)\rvert\le136R$ for every unit $n$.
Radii and angles below are measured about $o$.  For $v\notin K$ write
$C_v=\conv(K\cup\{v\})$ and $J_v=\{n:n\cdot v>h_K(n)\}$, an open arc of length less
than $\pi$ (the strictly positive test directions of $v-K$, which contains a
disk); by \Cref{thm:cut}, $y\in C_v$ if and only if $J_y\subseteq J_v$, and the
intersection of two caps is a cap or $K$.

\begin{lemma}[Coefficient bound]
\label{lem:C1N}
Let $\widetilde S$ be a convex body with $\lVert h_{\widetilde S}-h_S\rVert_\infty
\le10^{15}e$, where $B(O,1)\subseteq S\subseteq B(O,135)$.  Let $l,r$ be unit
directions bounding an arc of length $\vartheta<\pi$, and $V$ a point with
$\lvert V-o\rvert\le140$ such that at both endpoints
\[
  n\cdot(V-o)\ge0,\qquad h_{\widetilde S}(n)-n\cdot V\le3\cdot10^{15}e .
\]
Then every unit $n=c_1l+c_2r$ on the arc with $c_1,c_2\ge0$ has $c_1+c_2\le1600$.
\end{lemma}

\begin{proof}
$c_1+c_2=\cos(\varphi-\vartheta/2)/\cos(\vartheta/2)\le1/\cos(\vartheta/2)$, where
$\varphi$ is the angle from $l$ to $n$.  Let
$\mathcal B=\{n:h_{\widetilde S}(n)-n\cdot o<1/4\}$; since $\widetilde S$ contains
$B(O,1-10^{15}e)$, for $n\in\mathcal B$ we have $n\cdot o\ge3/4-10^{15}e$, so (for
$o\ne0$) $n\cdot o/\lvert o\rvert>0.18749$, and $\mathcal B=\varnothing$ if $o=0$.
If both endpoints lie in $\mathcal B$, the arc lies in a cap of half-angle
$\arccos(0.18749)<79.2^\circ$, so $1/\cos(\vartheta/2)<5.4$.  Otherwise one endpoint
has $h_{\widetilde S}-n\cdot o\ge1/4$, so its value on $V-o$ is at least
$1/4-3\cdot10^{15}e>0.249$, while the other is nonnegative; testing $V-o$ on the
bisector gives $0.249/(2\cos(\vartheta/2))\le\lvert V-o\rvert\le140$, so
$1/\cos(\vartheta/2)\le280/0.249<1600$.
\end{proof}

\subsection{Routing and the two-cap price}

Index the hull tips $A_i$ of $U$ in positive order and lift each cut
$J_{A_i}=(l_i,r_i)$ so that it contains the two hull normals at $A_i$; both of them
lie in $J_{A_i}$, because $K$ lies in $\intr C$ (the kernel was contracted in
\Cref{subsec:signal}).  If $\theta_i$ is the normal of the hull edge
$[A_i,A_{i+1}]$, then for $\theta_i<\theta<\theta_i+\pi$ the tip $A_{i+1}$ has
strictly larger projection than $A_i$, and $r_i$ lies in that range (as
$\theta_i\in J_{A_i}$ and $J_{A_i}$ is shorter than $\pi$); so at $r_i$,
$n\cdot A_{i+1}>n\cdot A_i=h_K(n)$, that is, $r_i\in J_{A_{i+1}}$, and
$r_i<r_{i+1}$.  The left endpoints are the mirror image.  Hence
\begin{equation}
  l_i<l_{i+1},\qquad r_i<r_{i+1},\qquad(l_{i+n},r_{i+n})=(l_i+2\pi,r_i+2\pi).
  \label{eq:lifts}
\end{equation}
A consecutive overlapping block contained in a single proper cut determines a
\emph{root}: the union of the block's cuts is one open arc, of length less than
$\pi$, and the root is the intersection of the two tangent lines of $K$ at the ends
of this arc, whose cut is that arc.  (At an interior positive combination of the
two end normals the root cannot have only a common contact with $K$, since the arc
contains a genuine old cut; the replacement and later omissions preserve the
strict order \eqref{eq:lifts}.)  If retained roots $A,D$ overlap, with a retained
block $C_0$ between them, and $a_0,c_0,d_0$ are the last old member of $A$ and the
first old members of $C_0$ and $D$, then $l_A<l_{C_0}<l_D<r_A<r_{C_0}<r_D$ and, for
$a_0\le i<c_0$,
\begin{equation}
  C_{A_{i+1}}\cap C_{A_{d_0}}\subseteq C_{C_0}\cap C_D .
  \label{eq:simultaneous}
\end{equation}
Indeed $l_{i+1}\le l_{c_0}=l_{C_0}<l_D=l_{d_0}$ and $r_{i+1}\le r_{c_0}\le r_{C_0}<
r_{d_0}\le r_D$ by \eqref{eq:lifts}, so $J_{A_{i+1}}\cap J_{A_{d_0}}=(l_D,r_{i+1})
\subseteq J_{C_0}\cap J_D$; and a point lies in the cap $C_v$ exactly when its cut is
contained in $J_v$, by \Cref{thm:cut}.  This uses the actual old labels, also those
omitted later.

\emph{Arrows.}  An expensive old leg $[A,M]$ gives an arrow from its tip $A$ to the
other tip $D$ of its gap.  The notch $M$ lies in both caps (it lies on the leg of
$D$ between $D$ and its point of contact with $K$, as in the proof of
\Cref{prop:fans}), and $C_A\subseteq C_M+[0,A-M]$, since
$(1-\theta)k+\theta A=(1-\theta)k+\theta M+\theta(A-M)$.  So removing $A$ in
favour of $D$ loses support at most $\lvert A-M\rvert$ over $C_M\subseteq C_D$, and
area at most $400R\lvert A-M\rvert$: the width of $C_M$ perpendicular to the leg
direction is that of $K$, as the leg line through $M$ is tangent to $K$, and it is at
most $400R$ by \eqref{eq:thin-core}.  An EE gap gives arrows both ways; coalesce
the consecutive two-way links into blocks $I$, with total leg length $l_I$, so that
$\sum_Il_I\le300e$ by \eqref{eq:companion-bounds}.  Follow outgoing arrows from a
nonsink block, moving inside a block along its two-way links if necessary.  If
there were no sink, the arrows would close a cycle, which in the circular order
of the quotient (the remaining links have no two-way edges) goes around the whole
list; a single full two-way component behaves the same way.  Then every old tip
would route to one fixed root generator along a path of total length at most
$300e$, and the whole old hull would lie within $300e$ of a single cap, whose width
transverse to its radial direction is at most $400R$, contradicting
\eqref{eq:normal-frame} and \eqref{eq:thin-range}.  So sinks exist, and a route can
be chosen to end at a neighbouring sink block without crossing another retained
block.  The material lost along the routes is covered by the union of the
individual arrow losses, counted once.

\emph{Sinks.}  For each sink block let $X$ be its largest tip radius about $o$.  If
$X\le10^9l_I$, omit the block, together with its inward two-way paths, using its
largest cap as the reference: that cap has support excess at most $X$ over $K$,
and, as points outside $K$ have radius at least $R/2$, its area outside $K$ is at
most $\frac12X\cdot400R\le400X^2\le10^{22}l_I^2$.  If $X>10^9l_I$, the paths of the
block lie on tangent lines of $K$ at distance at least $X-l_I$ from $o$, where the
angle about $o$ moves at rate at most $200R/(X-l_I)^2$ per unit length, so the
block spans an angle at most $500Rl_I/X^2$.  The cone from the point $P$ at radius
$X+10^4l_I$ on the longest old ray over $B(o,R/2)$ has, at radius at most $X$, a
section of half-width at least $\frac R2\cdot10^4l_I/(X+10^4l_I)>500Rl_I/X$, which
exceeds the transverse offsets of the block tips; so all block tips lie in
$C_P$, their cuts lie in $J_P$, and the block lies in one proper cut.  Replace it
by its root.  The root lies in $C_P\subseteq C_{v_{\max}}+[0,P-v_{\max}]$, so the
added support is at most $10^4l_I$ and the added area at most $4\cdot10^6Rl_I$.  A
block with $l_I=0$ is a singleton, kept at no cost.

Call the resulting list $\mathcal A$, its cap union $\widetilde U$, hull
$\widetilde C$ and companion $\widetilde S$.  Every lost point either left one
principal cap difference along its route or was in an omitted reference cap.  By
\Cref{prop:calibration} the companion's support changes by at most the sum of the
corresponding support differences, so
\begin{equation}
  \area{\widetilde U\triangle U}\le10^{30}\delta,\qquad
  \lVert h_{\widetilde S}-h_S\rVert_\infty\le10^{15}e,\qquad
  \dH(\widetilde C,C)\le10^{15}e,
  \label{eq:routing}
\end{equation}
since $300e(1+10^9+10^4)<10^{15}e$ and $300\cdot400Re+10^{22}(300e)^2+
4\cdot10^6\cdot300Re<10^{30}\delta$; the hull bound uses the Hausdorff displacement
of each route.  No bound on the number of singleton sinks is needed, and an empty
or one-root list would again violate the width bound.  So
$\widetilde S\supseteq B(O,1-10^{15}e)$ and $\widetilde S\subseteq B(O,136)$.

\begin{lemma}[Two-cap price]
\label{lem:two-cap}
For two retained roots $A\ne D$ and every unit $n$,
\begin{equation}
  h_{C_A\cap C_D}(n)\le h_K(n)+10^{21}Re .
  \label{eq:two-cap}
\end{equation}
\end{lemma}

\begin{proof}
It suffices to take overlapping neighbours: nonneighbouring intersections lie in
intervening adjacent ones by \eqref{eq:simultaneous}, and a disjoint pair has
intersection $K$.  Let $M$ be the intersection of the right tangent line of $A$
and the left tangent line of $D$, so that $C_A\cap C_D=C_M$ with $J_M=J_A\cap
J_D=(l_D,r_A)$, and put $T=A+D-M$.

\emph{The endpoint bound.}  Let $m=r_A$.  The last old member $A_f$ of $A$'s block
has $r_{A_f}=r_A$, and its outgoing old leg lies on the tangent line with normal
$m$; this leg is inexpensive, because the block is a sink, so the next old tip
$Y$ has $m\cdot Y=m\cdot T'\ge h_S(m)-e$, where $T'$ is the reversed apex of that
gap.  The route of $Y$ ends at $A$, at $D$ or at an omitted small reference cap
between them, and each step of a route moves the cap by at most its leg length in
support; so $m\cdot Y\le\max(m\cdot A,m\cdot D,h_K(m))+10^{15}e$.  Since
$m\cdot A=h_K(m)\le m\cdot D$ and by \eqref{eq:routing},
\begin{equation}
  h_{\widetilde S}(m)-m\cdot D\le3\cdot10^{15}e ,
  \label{eq:endpoint}
\end{equation}
and symmetrically at $l_D$ with $A,D$ exchanged.

\emph{$T\in\widetilde S$.}  By \Cref{thm:euler} and $S(C_v)=C_v$, the companion of
$C_A\cup C_D$ has support $\max(h_K,n\cdot A)+\max(h_K,n\cdot D)-\max(h_K,n\cdot
M)$, which is at least $\max(n\cdot A,n\cdot D)$ because $M\in C_A\cap C_D$.  If
$n\cdot T$ exceeds both $n\cdot A$ and $n\cdot D$, then $n\cdot(A-M)>0$ and
$n\cdot(D-M)>0$, so $n$ lies in the cone of the two tangent normals at $M$, where
$n\cdot M\ge h_K(n)$, $n\cdot A\ge h_K(n)$ and $n\cdot D\ge h_K(n)$, and the
support equals $n\cdot T$.  So $T$ lies in this companion, which lies in
$\widetilde S$ by the monotonicity of \Cref{prop:calibration}.

\emph{The arc.}  By \eqref{eq:signal} and \eqref{eq:routing}, $\lvert
h_K-Rh_{\widetilde S}-b_0\,n\cdot p\rvert\le3\cdot10^{15}Re$.  At the two
endpoints $n\in\{l_D,r_A\}$ of $J_M$ we have $n\cdot M=h_K(n)$, and $n\cdot T$ is
the projection of the opposite root, so $0\le h_{\widetilde S}(n)-n\cdot T\le
3\cdot10^{15}e$ by \eqref{eq:endpoint}; hence
$\lvert n\cdot(M-RT-b_0p)\rvert\le6\cdot10^{15}Re$ there.  The hypotheses of
\Cref{lem:C1N} hold with $V=T$: at the endpoints $n\cdot(T-o)\ge h_K(n)-n\cdot
o\ge R/2$, and $\lvert T-o\rvert\le140$ as $T\in\widetilde S$.  So for every $n$ in
the arc, $n\cdot(M-RT-b_0p)\le1600\cdot6\cdot10^{15}Re<10^{19}Re$, and since
$n\cdot T\le h_{\widetilde S}(n)$,
\[
  n\cdot M-h_K(n)\le10^{19}Re+\bigl(Rh_{\widetilde S}(n)+b_0\,n\cdot p-h_K(n)\bigr)
  \le10^{19}Re+3\cdot10^{15}Re .
\]
Outside $J_M$ the cap $C_M$ has no excess over $K$.
\end{proof}

\subsection{Long roots and shortening}

Two roots at radius at least $800R$ have unit ray directions at least $10^{-6}$
apart: otherwise the point at radius $400R$ on the first ray would lie in both
cones over $B(o,R/2)$ (its transverse offset from the second ray is at most
$4\cdot10^{-4}R$, while the available cone radius there is at least $R/4$), so in
the intersection of the two caps, at distance at least $200R$ from $K$, contrary to
\eqref{eq:two-cap}.  So there are at most $10^8$ roots at such radii.  For an
overlapping pair $A,D$ with a surviving root $C_0$ between them, let $m=r_A$; then
$m$ lies in $J_{C_0}$ and in $J_D$.  By \eqref{eq:endpoint} for the pair $A,C_0$,
$h_{\widetilde S}(m)-m\cdot C_0\le3\cdot10^{15}e$, and the two-cap valuation of
$C_0,D$ with \eqref{eq:two-cap} gives $h_{\widetilde S}(m)\ge m\cdot C_0+m\cdot
D-h_K(m)-10^{21}Re$; so
\begin{equation}
  \mu\defeq m\cdot D-h_K(m)\le10^{22}e,
  \label{eq:mu}
\end{equation}
and likewise in the other orientation.  If moreover $X=\lvert A-o\rvert\ge Y=
\lvert D-o\rvert\ge10^{40}(R+e)$, then
\begin{equation}
  \mu\le10^{25}(Re+e^2/X).
  \label{eq:mu-long}
\end{equation}

\emph{Proof of \eqref{eq:mu-long}.}  By \eqref{eq:thin-core}, the right tangent of
a long root is within $400R/X$ of its right perpendicular.  At $m$ the projection
of $D-o$ is $\mu+h_K(m)-m\cdot o\le10^{22}e+200R$, less than $10^{-16}Y$, so $m$ is
within $10^{-12}$ of a perpendicular of $D-o$; it is the entering one, since the
other would put the directions of $A$ and $D$ within $10^{-11}$ of each other,
contrary to their separation.  On the first $10^{-6}$ radians of the cut of $D$,
the angular derivative of $n\cdot D-h_K(n)$ lies between $0.9Y$ and $1.1Y$ (the
projection derivative of $D-o$, minus that of $h_K(n)-n\cdot o$, which is at most
$200R$).  The first old member $D_f$ of the block of $D$ has the same entering
tangent and lies within $10^9e$ of $D$: the longest old tip $v$ of the block lies in
$C_D$, at radius within $10^4l_I$ of that of $D$, so $v=(1-\theta)k+\theta D$ with
$k\in K$ and $1-\theta\le3\cdot10^4l_I/Y$, whence $\lvert D-v\rvert\le10^5l_I$, and
$D_f$ is within $l_I$ of $v$; likewise the last old member $A_f$ of $A$'s block is
within $10^9e$ of $A$.  So the same derivative bounds hold for
$\phi_f(n)=n\cdot D_f-h_K(n)$, which vanishes at the common entering normal $l_D$
with $\phi(n)=n\cdot D-h_K(n)$; integrating from $l_D$, $\phi_f\ge\frac
{0.9}{1.1}\cdot0.99\,\phi\ge\phi/2$ on that range.

Along any old gap the departing tip lies within its departing leg length of the
receiver's cap (as for the arrows), and iterating these inclusions bounds the
distance from $A_f$ to the cap of the first old member of $C_0$ by the sum of the
departing leg lengths on the way.  That distance exceeds $10^{-9}X$: if $C_0$ has
radius at most $X/10$, by \eqref{eq:thin-core}; otherwise by the $10^{-6}$
separation, the tube of width $200R$ about the ray of $C_0$, and the $10^9e$
displacement of $A_f$, since a point at radius $X$ is at distance at least
$X\gamma/2$ from a ray of unit-direction separation $\gamma\le2$.  So the departing
lengths from $A_f$ to $C_0$ sum to more than $10^{-10}X$.  Stop at the first link
at which the cumulative departing length reaches $10^{-12}X$.  At each link start
$a_j$ before that, $A_f\in C_{a_j}+B(0,10^{-12}X)$, so $a_j$ has radius at least
$0.99X$ and direction within $10^{-9}$ of that of $A$, and its right tangent
$m_j=r_{a_j}$ is within $10^{-8}$ of $m$; by \eqref{eq:lifts} and
\eqref{eq:simultaneous}, $m\le m_j<r_{C_0}<r_{D_f}$ on the same lift, an interval
shorter than $\pi$, so $m_j$ lies in the first $10^{-6}$ radians of the cut of
$D_f$ and $m_j\cdot D_f-h_K(m_j)\ge\phi(m)/2=\mu/2$.  By \eqref{eq:simultaneous},
$C_{a_{j+1}}\cap C_{D_f}\subseteq C_{C_0}\cap C_D$, whose support is at most
$h_K+10^{21}Re$; the two-cap valuation in the original union $U$ therefore gives,
for the price of the departing leg of $a_j$,
\[
  g_j=h_S(m_j)-m_j\cdot a_{j+1}\ge m_j\cdot D_f-h_K(m_j)-10^{21}Re\ge
  \mu/2-10^{21}Re .
\]
Multiplying by the departing lengths, which sum to at least $10^{-12}X$, and using
$\sum_j\ell_jg_j\le300e^2$ gives $(\mu/2-10^{21}Re)10^{-12}X\le300e^2$, which is
\eqref{eq:mu-long}.  The other orientation is the same, using the entering
endpoint of the longer interval.  The derivative bounds integrate across the
finitely many nondifferentiable normals of $h_K$.

\emph{Shortening.}  Shorten every retained root about $o$ by the fraction
\begin{equation}
  \alpha_x=\begin{cases}\min\bigl(1,10^{28}(e+e^2/(Rx))\bigr),
  & x\ge10^{40}(R+e),\\ \min(1,10^{25}e/R),& x<10^{40}(R+e),\end{cases}
  \label{eq:shorten}
\end{equation}
$x$ its radius.  Moving $v$ to $o+(1-\alpha)(v-o)$ reduces a strictly exceeding
projection $n\cdot v>h_K(n)$ by $\alpha\,n\cdot(v-o)\ge\alpha R/2$, by
\eqref{eq:thin-core}.  For a pair controlled by \eqref{eq:mu-long} the tested
member is the shorter one, of radius $Y\le X$, and $\alpha_YR/2\ge
5\cdot10^{27}(Re+e^2/Y)\ge\mu$; for a small tested member $\alpha R/2\ge
5\cdot10^{24}e\ge\mu$ by \eqref{eq:mu}; a factor $1$ puts the tip into $K$.  So the
tested endpoint excess is removed.  The shortened cut is an open arc contained in
$(l_D,r_D)$ and not containing $r_A$; being connected, it lies either in
$(r_A,r_D)$, disjoint from $J_A$, or in $(l_D,r_A)$, and in the second case the
shortened cap lies in $C_A\cap C_D$, whose excess is at most $10^{21}Re$ by
\eqref{eq:two-cap}.  Then shorten all roots simultaneously, about the same $o$, by
the further fraction $\alpha_*=\min(1,10^{23}e)$: every contained-side root
enters $K$, since $10^{21}Re<\alpha_*R/2$, and disjoint-side cuts stay disjoint;
the result does not depend on the order of the shortenings.  Now no three retained
cuts are active at one direction: a triple, lifted through the common direction,
would have two outer members with an intervening root, to which the test was
applied.  Omitting empty and contained cuts (and equal copies) leaves an antichain
of \emph{surviving} cuts
with union $\widehat U$ and hull $\widehat C$, and
\begin{equation}
  \area{\widehat U\triangle U}\le B^2\delta,\qquad\dH(\widehat C,C)\le10^{70}L .
  \label{eq:shortened}
\end{equation}
Indeed the at most $10^8$ long roots move by at most
$10^{28}(ex+e^2/R)\le10^{31}L$ each, at area cost at most $400R$ times the
displacement; the small roots and their core lie in the disk of radius
$2\cdot10^{40}(R+e)$ about $o$ and are contracted by the common factor, so their
union loses at most $2\alpha_x$ of that disk, at most $10^{109}Re$ for $e\le R$
and $10^{83}e^2$ for $e>R$, with no count of roots needed; the uniform contraction
costs at most $2\alpha_*$ times the area of the previous union, at most
$2\alpha_*(10^4R+10^{30}\delta)<10^{56}\delta$; removing a contained cap does not
change the union; and the largest displacement in the two contractions is below
$10^{68}L$.  So $\widehat C\supseteq B(O,1/2)$ and $\widehat C\subseteq B(O,5)$.

\begin{lemma}
\label{lem:thin-support}
At every unit $n$ at which at most one surviving cut is strictly active,
\begin{equation}
  h_{\widetilde S}(n)-h_{\widehat C}(n)\le10^{73}L .
  \label{eq:thin-support}
\end{equation}
Every surviving root has a private direction, at which it is the only active root,
and $\widehat U=U(K,\ext\widehat C)$.
\end{lemma}

\begin{proof}
Let $n$ be such a normal.  If at most one of the original roots is active at $n$,
the bound follows from the displacement bound.  If exactly two are, the two-cap
valuation bounds the excess of $h_{\widetilde S}(n)$ over the larger projection by
the excess of the smaller one over $h_K(n)$.  The larger projection is at most
$h_{\widehat C}(n)$ plus the displacement, because every shortened root lies in
$\widehat U$.  Since at most one surviving cut is strictly active at $n$, at least one
of the two roots has either a shortened copy that does not exceed $h_K(n)$, and then
its original excess over $h_K(n)$ is at most its displacement, or was omitted because
its cut is contained in a surviving one, and then its cap lies in an intersection of
two original caps and \eqref{eq:two-cap} bounds its excess, up to its displacement.  The smaller of the two
excesses is at most this one.  If at least three were originally active, take $v$ to be the middle one of three
consecutive active roots, so that its preceding and next roots are retained
neighbours.  The right tangent of the preceding root and the left tangent of the
next root straddle $n$ inside the cut of $v$; at each of them
\eqref{eq:endpoint} gives $h_{\widetilde S}(n')-n'\cdot v\le3\cdot10^{15}e$, and
$n'\cdot(v-o)\ge0$ because $n'$ lies in the cut of $v$, and $\lvert v-o\rvert\le140$
since $v\in\widetilde C\subseteq\widetilde S\subseteq B(O,136)$.  \Cref{lem:C1N} with $V=v$
gives $h_{\widetilde S}(n)-n\cdot v\le1600\cdot3\cdot10^{15}e<10^{19}e$, and the
shortened point is in $\widehat U$ within $10^{68}L$ of $v$.  Since no triple is
active, the intersections of a surviving cut with the others are disjoint relatively
open subsets that cannot cover it, which gives private directions.  At a private
direction $n$ of a surviving root $v$, every other root and every point of $K$ has
projection at most $h_K(n)<n\cdot v$, so $v$ is the unique maximizer of $n$ on
$\widehat C=\conv(K\cup\mathcal A)$, and $v$ is an extreme point of $\widehat C$.
The other extreme points of $\widehat C$ lie in $K$, and their caps are $K$.  Hence
$\widehat U=U(K,\ext\widehat C)$.
\end{proof}

The restriction on $n$ cannot be dropped: for a regular triangular fan of very small
ratio, at the normal opposite to a tip two cuts are active and the two supports
differ by about half the circumradius.  The lemma is used only at normals that
satisfy it.  At a private normal one surviving root is active.  At a terminal normal
of a surviving cut that root has zero excess, and at most one other surviving cut is
strictly active, since two others would form an active triple immediately inside the
first cut; on a nonstraight gap this is the cut of the adjacent root, by the ordered
lift, so the corresponding reflected leg has support exactly $h_{\widehat C}$ there.
A chord with an endpoint on $K$ supports $K$ and is straight.

Put $\eps=10^{80}\delta$, $R_b=R+\eps$, $b=1-R_b$, $q_0=b_0p/b$; then
$R_b/R\le1+10^{80}L<1+10^{-20}$.  At a private normal $n$ of a surviving root $v$,
$n\cdot v=h_{\widehat C}(n)\ge1/2$, and \eqref{eq:signal}, \eqref{eq:routing} and
\eqref{eq:thin-support} give $R\,n\cdot v+b_0\,n\cdot p\ge h_K(n)-10^9Re-
R(10^{15}e+10^{73}L)>h_K(n)-10^{75}\delta$; adding $\eps\,n\cdot v\ge\eps/2$,
\begin{equation}
  R_b\,n\cdot v+b\,n\cdot q_0\ge h_K(n),
  \label{eq:thin-certificate}
\end{equation}
with margin.  All other roots and $K$ have projection at most $h_K(n)$ at $n$, so if
$v$ is a positive-positive tip relative to $q_0$, then $n\cdot(v-q_0)>0$ (both
incident edge lines have $q_0$ strictly on their inner side, so every support at $v$
has positive height above $q_0$) and dividing gives its ratio-$R_b$ certificate: $n\cdot(w-q_0)\le R_b\,n\cdot(v-q_0)$
for every other $w$.  Where $h_{\widehat C}(n)=h_K(n)$, the same computation gives
$n\cdot q_0>h_{\widehat C}(n)$, so a piece of $\partial\widehat C$ supported only by
$K$ produces no uncertified internal positive-positive tip.  At each old leg normal
of the preceding paragraph the reflected height is $h_{\widehat C}$, so the
free-notch displacement numerator there is at most $10^9Re+R\cdot10^{73}L+
5\eps\le10^{82}\delta$; the legs of $\widehat U$ have total length at most the
perimeter of its companion, which lies in $\widetilde S\subseteq B(O,136)$ by
monotonicity, hence at most $10^4$, so the notch sweeps cost below $10^{86}\delta$,
and the old straight chords with midpoint notches are covered by the same estimate.
Since $p\in C\subseteq S$, \eqref{eq:signal} gives $h_K(n)-n\cdot p=R(h_S(n)-
n\cdot p)+r(n)\ge-10^9Re$, so $\operatorname{dist}(p,K)\le10^9Re$, and
$\lvert q_0-p\rvert\le8\eps$; so the distance from $q_0$ to $\widehat C\supseteq K$,
the suppressed negative sectors (as in \Cref{subsec:opening}) and the entry
distance (as in \Cref{lem:opened}) are below $10^{86}\delta$.  This is an opened
state at area cost at most $B^3\delta$.

\begin{proposition}[Thin upper bound]
\label{prop:thin-upper}
In the range \eqref{eq:thin-range},
$\dstar(F)\le B^6(Re+e^2)$ in the normalized frame.
\end{proposition}

\begin{proof}
If $q_0\in\widehat C$ the certificates \eqref{eq:thin-certificate} suffice, by the
converse part of \Cref{prop:fans}.  Otherwise run the all-positive continuation of
\Cref{subsec:states} with equal ratios $R_b$, horizon $T=B\delta$, no designated
tips and no counters, and the hold \eqref{eq:hold}.  Since $b>1/2$,
\eqref{eq:UCAP} gives a price below $2\cdot10^{16}$, and with room for strict
directions the speed bounds of \Cref{subsec:states} allow $W_t=10^{40}$ and
$W_h=10^{40}/R_b$; then $W_hT\le10^{40}B\delta/R_b\le B^2L<10^{-5}$ by
\eqref{eq:thin-range}, the hull allowance being kept separate from the readout
allowance.  The admissible times are closed by \Cref{lem:CS}, every exterior state
before $T$ extends, and $T/4>10^{86}\delta$ excludes an exterior state at $T$; so a
terminal state at entry exists, and its readout is an equality polygon, at
readout cost at most $W_tT=10^{40}B\delta$ from the opened state.  Adding
\eqref{eq:shortened}, the opening charges and $f-u\le1.02fe^2$ gives
$\dstar(F)\le B^6(Re+e^2)$.
\end{proof}

\section{Proof of Theorems~\ref{thm:A} and~\ref{thm:B}}
\label{sec:assembly}

Put $C=B^{20000}$.  Since $B^{20000}=B_1^2\le B_2$, every bound below with
constant $C$, $100C^2$, $10^4C^5$ or $40C^2$ implies the corresponding bound of
Theorem~\ref{thm:A} with $C_*=B_{260}$, $B_{261}$ or $B_{262}$.

\begin{proof}[Proof of (S1)]
If $e=0$ take $E=F$; if $c=f$, $F$ is convex.  By \Cref{lem:elementary}(c) we may
use the normalized frame of \Cref{subsec:signal}.

\emph{Complementary range.}  If $e>1/3$, $k=0$, or $e+e^2/z>B^{-100}a$, then
$\Phi/f\ge\min(a,e+e^2/z)\ge B^{-100}a/3$ (for $z\ge1/2$ use $e\le e+e^2/z\le3e$
and \eqref{eq:three-regimes}; for $z<1/2$ use $Q\le1$).  The nearer of the hull
and an interior triangle costs at most $f\min(1,a/(2z))\le2fa$, which is at most
$6B^{100}\Phi$.

\emph{Range \eqref{eq:range55}.}  If $z\ge1/2$, \Cref{prop:thick-upper} and
\Cref{lem:elementary}(d) give $\dstar(F)\le B^{150}f\min(a,e/Q)\le B^{150}\Phi$.
If $z<1/2$, \eqref{eq:min-union} gives $z/2\le R\le z$.  If $R<B^{-20}$ then
$e+e^2/R\le2(e+e^2/z)\le2B^{-100}a\le B^{-20}$, \Cref{prop:thin-upper} applies,
and since $f=2cz/(1+z)\ge\pi z$ in the normalized frame,
$\dstar(F)/f\le B^7(Re+e^2)/z\le B^7(e+e^2/z)$; if $R\ge B^{-20}$,
\Cref{prop:thick-upper} gives $\dstar(F)/f\le B^{30}e$.  Since $a\ge1/2$ and $Q\le1$,
the definition of $\Phi$ gives $\Phi/f\ge\min\{1/2,e+e^2/z\}=e+e^2/z\ge e$ here, so
in the first case $\dstar(F)\le B^{8}\Phi$, in the second $\dstar(F)\le
B^{30}\Phi$; both are at most $C\Phi$.

\emph{Simultaneous bounds.}  Among the constructed comparison polygon, the hull,
the kernel when $k>0$, and a triangle inside $F$ (all of which are equality
polygons), take the nearest; its distance is at most $C\Phi$, at most $c-f$, at
most $f-k$ when $k>0$, and at most $f$.

\emph{The polynomial bounds.}  Put $x=k/f$ and $v=d/f\le1$.  For $z\ge1/2$,
$1-x=a+ze^2$ and $v\le3C\min(a,e/Q)$.  If $e\le a^{5/2}$, $av^2\le9C^2e^2$ and
$v^5\le243C^5e^4(e/a^{5/2})$; if $a^{5/2}\le e\le a$, $av^2\le9C^2e^2(a^{5/2}/e)^{2/3}$
and $v^5\le243C^5e^4(a^{5/2}/e)^{2/3}$; if $e\ge a$, $av^2\le9C^2a^3\le9C^2e^2$ and
$v^5\le243C^5a^5\le243C^5e^4$; and $x(1-x)v^2\le av^2+ze^2v^2\le av^2+e^2$.  For
$z<1/2$, $x\le z$ and $v\le\sqrt2C\min(1,e+e^2/z)$: if $e\le z$, $v\le2\sqrt2Ce$,
so $xv^2\le8C^2e^2$ and $x^2v^5\le(2\sqrt2)^5C^5e^5\le200C^5e^4$; if $z\le e\le\sqrt
z$, $v\le2\sqrt2Ce^2/z$, so $xv^2\le8C^2e^4/z\le8C^2e^2$ and $x^2v^5\le200C^5e^{10}/z^3
\le200C^5e^4$; if $e\ge\sqrt z$, $xv^2\le z\le e^2$ and $x^2v^5\le z^2\le e^4$.  In
all cases
\begin{equation}
  x(1-x)v^2\le100C^2e^2,\qquad x^2v^5\le10^4C^5e^4,
  \label{eq:117}
\end{equation}
which is $k(f-k)d^2\le100C^2f^2D$ and $k^2d^5\le10^4C^5f^3D^2$.
\end{proof}

\begin{proof}[Proof of (S2)]
\Cref{prop:fibres} gives, on every fibre, a polygon $F$ with $\area{F\triangle
E}\ge B^{-6402}\Phi\ge C^{-1}\Phi$ for every $E\in\Eq$: in the thin range $\Phi/f\le\sqrt2\min(1,e+e^2/z)$; in the
intermediate range $\Phi/f\le\min\{a,\sqrt2(1+10^{80})e\}\le2\cdot10^{80}\min(a,e)$;
in the thick range, with $N=\infty$, $\Phi/f\le3\min(a,e/Q)$ and
\eqref{eq:three-regimes}.  With (S1) this gives $C^{-1}\Phi\le\Mfib\le C\Phi$.  For
$\Lfib=0$ on a nonconvex triple, start from the triangular equality fan with the
prescribed $f,c$ and kernel $f^2/(2c-f)$ and apply \Cref{lem:kernel-cut} with
arbitrarily small area change; on the convex triple $\Lfib=0$ trivially.
\end{proof}

\begin{proof}[Proof of (S3)]
(a) In the class $1-x\ge\delta$, \eqref{eq:117} gives $xv^2/e^2\le100C^2/\delta$.
For $0<\delta\le1/2$ take the fibre with $a=\delta$, $e=a^{5/2}$, $z=1-a$: then
$x=(1-a)(1-a^5)\ge1/4$, $1-x\ge a=\delta$, and $Q=\sqrt a$, so $\Phi/f\ge a^2$; the
polygon of (S2) has $x(\dstar/f)^2/e^2\ge\frac14(a^2/C)^2/a^5=1/(4C^2\delta)$.  For
$\delta>1/2$ take $z=(1-\delta)/2$ and $e=\sqrt z$: then $x/e^2=1-z\ge3/4$,
$1-x\ge\delta$, and $\Phi/f=a\ge3/4$.  Hence $1/(40C^2\delta)\le A_{\rm opt}(\delta)
\le100C^2/\delta$.

(b) The first statement is the second bound of \eqref{eq:117} divided by
$\kappa^2$.  For the witness, the fibre $f=1$, $z=1-a$, $e=a^{5/2}$ has
$c=(1+z)/(2z)=(2-a)/(2(1-a))$, $k=(1-a)(1-a^5)$ and $D=a^5$ by \eqref{eq:zae}, and
$\Phi\ge a^2$; (S2) gives $\dstar\ge C^{-1}a^2\ge c_*a^2$.  A bound $\dstar/f\le
C'(D/f^2)^p$ with $p>2/5$ would give $a^2\le CC'a^{5p}$ for all small $a$.

(c) is \Cref{lem:elementary}(d).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $N\ge14$ and $z\ge1/2$.  The lower bound is \Cref{prop:fibres}, whose polygon
has at most $N$ boundary steps.  For the upper bound, a polygon with at most $N$
boundary steps has $m\le N$ hull vertices, and \Cref{prop:thick-upper} gives
$\dstar(F)\le B^{150}f\,\mathcal W_N(a,e)$ in the range \eqref{eq:range55}.  Outside
it, $e>B^{-100}a/3$, so each entry of $\mathcal W_N$ is at least $B^{-100}a/3$ and
the hull, at cost at most $fa$, suffices.  If $k=0$ then $e=1\ge a$ and
$\mathcal W_N=a$.
\end{proof}

\begin{remark}
At $e=a^{5/2}$, $\mathcal W_N=\min(Na^{5/2},a^2)$; the exponent $2/5$ in (S3) is
therefore a property of unrestricted inputs, and the growth of the comparison cost
does not come from a bound on the complexity of the comparison polygons, which is
never imposed.
\end{remark}

\section{The rank-three deleted moment}
\label{sec:rank3}

Let $X\ge Y\ge Z$ be the decreasing order statistics of three independent standard
exponential variables.  For a nonzero continuous, convex, positively homogeneous,
nonnegative function $h$ on $\R^3_{\ge0}$ and $r>0$ let
\[
  R_3(r)=\sup_h\frac{\E(\Dop h)^r}{\E h^r},\qquad
  \Dop h(x)=\min_i\inf_{0\le u\le x_i}h(x-ue_i).
\]
For $r\ge1$ this is $R_{3,r}$ of \eqref{eq:Rnr}, by the reduction to
continuous $h$ in the paragraph after \eqref{eq:Rnr}.
Put $m=r+1$,
\[
  A=1-2\cdot2^{-m}+3^{-m},\qquad B'=2^{-m}-3^{-m},\qquad b_r=\frac{2B'}A,
\]
and for $0\le s\le1$
\begin{equation}
  \begin{aligned}
  U_m(s)&=2^{-m}-(2+s)^{-m}, &
  V_m(s)&=1-2(1+s)^{-m}+(1+2s)^{-m},\\
  W_m(s)&=(2/3)^m-\Bigl(\frac{1+s}{2+s}\Bigr)^m, &
  Z_m(s)&=\frac{m(1-s)}{1+s}-2\Bigl(\frac{1+s}{1+2s}\Bigr)^m+2(2/3)^m .
  \end{aligned}
  \label{eq:UVWZ}
\end{equation}
Let $r^*$ be the root in $(1,2)$ of
\[
  3(3/4)^{r+1}-3(1/2)^{r+1}+(1/3)^{r+1}=1;
\]
numerically $r^*=1.46102604778985\ldots$.

\begin{theorem}[Rank-three deleted moment]
\label{thm:rank3}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item If $0<r\le r^*$, then $R_3(r)=b_r$, and $h=\max_ix_i$ is the only optimizer
        up to a positive factor.
  \item If $r>r^*$, there is a unique $s_r\in(0,1)$ with
        \begin{equation}
          U_m(s_r)Z_m(s_r)=V_m(s_r)W_m(s_r),
          \label{eq:station}
        \end{equation}
        and
        \begin{equation}
          R_3(r)=\frac{2U_m(s_r)}{V_m(s_r)}=\frac{2W_m(s_r)}{Z_m(s_r)} .
          \label{eq:rank3-value}
        \end{equation}
        Up to a positive factor the unique optimizer is
        $h_r(x)=\max\{x_{(1)},(x_{(1)}+x_{(2)})/(1+s_r)\}$, where $x_{(1)}\ge
        x_{(2)}\ge x_{(3)}$ are the ordered coordinates.
\end{enumerate}
Uniqueness holds without a symmetry assumption on the optimizer.
\end{theorem}

\begin{corollary}[The quadratic moment]
\label{cor:rank3-quadratic}
At $r=2$, $x=(1-s_2)/(1+s_2)$ is the unique root in $(0,1)$ of
\begin{equation}
  16x^7+64x^6-887x^5+1177x^4+3766x^3+118x^2+15633x-3375=0,
  \label{eq:septic}
\end{equation}
with $213/1000<x<2131/10000$ (so $x=0.2130852769\ldots$ and
$0.648<s_2<0.650$), and
\begin{equation}
  R_3(2)=\frac{(19+3x-15x^2-7x^3)(3-x)^3}{(3+x)^3(85-150x+39x^2+28x^3+3x^4-6x^5+x^6)},
  \qquad\frac{19}{85}<R_3(2)<\frac9{40}.
  \label{eq:R32}
\end{equation}
\end{corollary}

\begin{proposition}[High moments]
\label{prop:rank3-high}
As $r\to\infty$, $s_r\sim\frac12(3/4)^{r+1}$ and
$R_3(r)\sim\frac2{r+1}(2/3)^{r+1}$.
\end{proposition}

\subsection{The two measures}

Let $Q$ be the probability on $[0,1]$ with density proportional to
$(2+u)^{-m-1}$, and $P$ the law of $\max(u,v)$ under the probability on $[0,1]^2$
with density proportional to $(1+u+v)^{-m-2}$; their distribution functions are
$Q(s)=U_m(s)/B'$ and $P(s)=V_m(s)/A$, with densities $q,p$.  For a symmetric $h$ put
$\phi(u)=\inf_{0\le v\le1}h(1,u,v)$.  Then
\begin{equation}
  \E(\Dop h)^r\le\E Y^r\int_0^1\phi^r\,dQ,\qquad
  \E h^r=\E X^r\int_{[0,1]^2}h(1,u,v)^r\,d\mathbf P,\qquad
  h(1,u,v)\ge\max(\phi(u),\phi(v)),
  \label{eq:rank3-reduction}
\end{equation}
where $\mathbf P$ is the probability on the square, and $\E Y^r/\E X^r=b_r$.  The
first follows by decreasing the largest coordinate to $vY$ with $v\in[0,1]$,
integrating $X$ over $[Y,\infty)$ and putting $Z=uY$; the second by putting
$Y=uX$, $Z=vX$ and integrating the radial variable; the third by symmetry.  None
uses convexity.  The density of $\mathbf P$ relative to $Q\otimes Q$ is decreasing in
each variable, since $(m+1)/(2+u)<(m+2)/(1+u+v)$ for $u,v\in[0,1]$; so for fixed
$Q(D)$ the mass $\mathbf P(D\times D)$ is largest when $D$ is an initial interval.
The ratio $p/q$ is proportional to
$((2+s)/(1+s))^{m+1}-((2+s)/(1+2s))^{m+1}$, which vanishes at $0$ and whose
derivative has the sign of $3((1+s)/(1+2s))^{m+2}-1$, a decreasing function; so
$p/q$ is unimodal.  (Indeed $\frac d{ds}\frac{2+s}{1+s}=-(1+s)^{-2}$ and $\frac d{ds}\frac{2+s}{1+2s}=
-3(1+2s)^{-2}$, so the derivative of the bracket is
$(m+1)(2+s)^m(1+s)^{-m-2}\bigl(3((1+s)/(1+2s))^{m+2}-1\bigr)$.)  Since $Q-P$
vanishes at $0$ and $1$ and $p/q$ starts at $0$, rises and then decreases, $Q-P$
first increases and then, once $p/q>1$, decreases; so $P\le Q$ on $[0,1]$ if and
only if $p(1)\ge q(1)$, and if $p(1)<q(1)$ then $P>Q$ near $1$.  Differentiating
$U_m$ and $V_m$,
\[
  q(1)=\frac{m\,3^{-m-1}}{B'},\qquad p(1)=\frac{2m(2^{-m-1}-3^{-m-1})}A .
\]
With $a=2^{-m}$ and $c=3^{-m}$, $2(2^{-m-1}-3^{-m-1})B'=(a-\frac23c)(a-c)$ and
$3^{-m-1}A=\frac c3(1-2a+c)$, whose difference is $a^2-ac+\frac{c^2}3-\frac c3=
\frac c3\bigl(3(3/4)^m-3(1/2)^m+3^{-m}-1\bigr)$.  So, as $A,B'>0$, $p(1)-q(1)$ has
the sign of
\[
  f(m)=3(3/4)^m-3(1/2)^m+3^{-m}-1 .
\]
Ordered by increasing base $1/3,1/2,3/4,1$, the coefficients $1,-3,3,-1$ have
three sign changes, so $f$ has at most three real zeros, counted with
multiplicity: for an exponential sum $\sum_jc_je^{\lambda_jm}$ with
$\lambda_1<\cdots<\lambda_k$, choose $\lambda$ strictly between the exponents of
one sign change; then $\frac d{dm}\bigl(e^{-\lambda m}\sum_jc_je^{\lambda_jm}\bigr)=
\sum_jc_j(\lambda_j-\lambda)e^{(\lambda_j-\lambda)m}$ has one sign change fewer, and
by Rolle's theorem at most one zero fewer, so induction on the number of sign
changes gives the bound.  Now $f(-1)=4-6+3-1=0$, $f(0)=0$, $f(2)>0$ and
$f(3)<0$, so $f$ has exactly one zero $m^*$ in $(2,3)$, all three zeros are
simple, $f>0$ on $(0,m^*)$ and $f<0$ on $(m^*,\infty)$; and $m^*=r^*+1$.

\begin{lemma}
\label{lem:perspective}
For symmetric $h$, $\phi(u)/(1+u)$ is nonincreasing on $[0,1]$.
\end{lemma}

\begin{proof}
$g(x,y)=\inf_{z\ge0}h(x,y,z)$ is convex, homogeneous and symmetric, and for
$0\le y\le1$ the infimum defining $g(1,y)$ may be taken over $z\le1$, since once $z$
is the largest coordinate a subgradient has its largest, nonnegative, component
there; so $g(1,u)=\phi(u)$.  On the segment $x+y=1$, $g$ is nonincreasing from
$(1,0)$ to $(1/2,1/2)$, and $\phi(u)/(1+u)=g(1/(1+u),u/(1+u))$.
\end{proof}

\subsection{Proofs}

\begin{proof}[Proof of \Cref{thm:rank3}]
\emph{Symmetrization.}  Replacing $h$ by $\bar h=(\frac16\sum_\pi h\circ\pi^r)^{1/r}$
keeps $\E h^r$ and does not decrease $\E(\Dop h)^r$, since a minimum of a sum is at
least the sum of the minima; $\bar h$ is symmetric, and convex when $r\ge1$.  The
reduction \eqref{eq:rank3-reduction} needs only symmetry.

\emph{(i).}  For $r\le r^*$, $P\le Q$, so by the rearrangement
$\mathbf P(D\times D)\le\mathbf P(I\times I)=P(s)\le Q(s)=Q(D)$ for every measurable
$D$, where $I=[0,s]$ has $Q(I)=Q(D)$.  With $D_t=\{\phi^r\le t\}$, the layer-cake
formula gives
\[
  \begin{aligned}
  \int_0^1\phi^r\,dQ&=\int_0^\infty(1-Q(D_t))\,dt\le\int_0^\infty
  (1-\mathbf P(D_t\times D_t))\,dt\\
  &=\int\max(\phi(u),\phi(v))^r\,d\mathbf P\le\int h(1,u,v)^r\,d\mathbf P,
  \end{aligned}
\]
and \eqref{eq:rank3-reduction} gives $\E(\Dop h)^r\le b_r\E h^r$ for symmetric
$h$, hence for all $h$; $h=\max$ attains it.

\emph{(i), uniqueness.}  Let $h$ be an optimizer.  Then $\E\bar h^r=\E h^r$ and
$\E(\Dop\bar h)^r\ge\frac16\sum_\pi\E(\Dop(h\circ\pi))^r=\E(\Dop h)^r$, so $\bar h$
is an optimizer as well, and
\begin{equation}
  \E(\Dop\bar h)^r=\frac16\sum_\pi\E(\Dop(h\circ\pi))^r .
  \label{eq:sym-equality}
\end{equation}
For $\bar h$ every inequality above is an equality.  At $r<r^*$, $f(m)>0$ gives
$p(1)>q(1)$, and at $r=r^*$, $p(1)=q(1)$; in both cases $Q-P>0$ on $(0,1)$ by the
shape of $p/q$.  So $\mathbf P(D_t\times D_t)<Q(D_t)$ whenever $0<Q(D_t)<1$, and
equality forces $Q(D_t)\in\{0,1\}$ for almost every $t$.  The function $\phi$ is
continuous, because $\bar h$ is, so $\phi$ is a constant $c$; then $\bar h(1,u,v)\ge
c$ with equality almost everywhere, hence everywhere, and by symmetry and
homogeneity $\bar h=c\max_ix_i$.  It remains to pass from $\bar h$ to $h$.

\emph{Case $r>1$.}  On a chamber $\{x_i>x_j,x_k\}$ the function $\bar h=c\max$ is
linear.  For $x,y$ in the chamber and $0<t<1$, write $a=(h(\pi x))_\pi$ and
$b=(h(\pi y))_\pi$ in $\R^6_{\ge0}$.  Convexity of $h$ coordinatewise and the
triangle inequality in $\ell^r$ give
\[
  \bar h((1-t)x+ty)\le6^{-1/r}\lVert(1-t)a+tb\rVert_r\le(1-t)\bar h(x)+t\bar h(y),
\]
and the two ends are equal.  Equality in the triangle inequality of the strictly
convex norm $\ell^r$ forces $a$ and $b$ to be proportional, and they are nonzero
since $\bar h>0$ off the origin.  So $h/\bar h$ is constant on each chamber, and by
continuity of $h$ across the common boundaries of the chambers the three constants
agree: $h=\lambda\max_ix_i$.

\emph{Case $r\le1$.}  Here we use \eqref{eq:sym-equality} directly.  Pointwise,
with the minimum over the available reductions $\rho$,
\[
  (\Dop\bar h)^r=\min_\rho\frac16\sum_\pi h(\pi\rho x)^r\ge\frac16\sum_\pi\min_\rho
  h(\pi\rho x)^r=\frac16\sum_\pi(\Dop(h\circ\pi))^r ;
\]
both sides are continuous, since $h$ is, so
\eqref{eq:sym-equality} makes this an equality everywhere.  At $x=(x_1,y,z)$ with
$x_1>y>z>0$, every reduction of the first coordinate to a value $w\in[0,y]$
attains the minimum of the left side, which is the box value $y$.  Hence for every
$\pi$ and every such $w$, $h(\pi(w,y,z))=\min_\rho h(\pi\rho x)$: the value of
$h$ at a point whose largest coordinate $y$ is strict over a third coordinate
$z$ does not depend on a further coordinate $w\le y$.  Applying this first to $w$
with third coordinate $z>0$ and then to $z$ with third coordinate $y/2$, and using
continuity, $h=c_jx_j$ on the chamber where $x_j$ is largest, with
$c_j=h(e_j)$, and continuity at the ties $x_j=x_k$ gives $c_1=c_2=c_3$.  So $h$ is a
multiple of $\max_ix_i$.

\emph{(ii), the family.}  Let $r>r^*$ (so $r>1$) and
$H_s=\max\{(1+s)x_{(1)},x_{(1)}+x_{(2)}\}$.  Deletion reduces the largest coordinate
to zero, $\Dop H_s=Y(1+\max(s,Z/Y))$, and all three relations in
\eqref{eq:rank3-reduction} are equalities, so with $b_s(u)=(1+\max(s,u))^r$ the
ratio of $H_s$ is $b_rJ_s$, $J_s=\int b_s\,dQ/\int b_s\,dP$, and
\begin{equation}
  J_s'=\frac{r(1+s)^{r-1}}{\int b_s\,dP}\bigl(Q(s)-J_sP(s)\bigr).
  \label{eq:Jprime}
\end{equation}
$J_s$ increases near $0$, $J_1=1$, and $J_s>1$ just left of $1$ because $P>Q$ near
$1$.  At any critical point $s_0$ (one exists, at an interior maximum), with value
$J=J_{s_0}$, $w=q-Jp$ satisfies
$\int_0^{s_0}w=0$ and $\int_{s_0}^1(1+u)^rw=0$; by unimodality of $p/q$ its sign
pattern is $+,-,+$ with $s_0$ in the negative part, so
\begin{equation}
  Q(s)-JP(s)>0\ (0<s<s_0),\qquad
  \int_{s_0}^s(1+u)^rw<0\ (s_0<s<1),
  \label{eq:signs}
\end{equation}
and $J''_{s_0}$ has the sign of $w(s_0)<0$.  Every critical point is a strict local
maximum, so the station is unique.  Evaluating the head and tail integrals,
\[
  \int_s^1(1+u)^r\,dQ=\frac{W_m(s)}{B'},\qquad\int_s^1(1+u)^r\,dP=\frac{Z_m(s)}A,
\]
and equating the head ratio $Q(s_0)/P(s_0)$ with the tail ratio gives
\eqref{eq:station}; the roots of \eqref{eq:station} in $(0,1)$ are exactly the
critical points of $J$, and $b_rJ$ is \eqref{eq:rank3-value}.

\emph{(ii), optimality.}  Let $h$ be symmetric; by the symmetrization step it
suffices to treat this case, and $h$ is convex since $r>1$.  On the head, $Q|_{[0,s_0]}$ and
$J\mathbf P|_{[0,s_0]^2}$ have equal mass, and the initial-interval rearrangement
with \eqref{eq:signs} gives $J\mathbf P(D\times D)\le Q(D)$ for $D\subseteq[0,s_0]$;
the layer-cake formula gives
$\int_0^{s_0}\phi^r\,dQ\le J\int_{[0,s_0]^2}h(1,u,v)^r\,d\mathbf P$.  On the tail use
$h(1,u,v)\ge\phi(\max(u,v))$; with $L(u)=(\phi(u)/(1+u))^r$, nonincreasing by
\Cref{lem:perspective}, and $T(s)=\int_{s_0}^s(1+u)^rw\le0$ vanishing at both ends,
\[
  \int_{s_0}^1L(u)(1+u)^rw(u)\,du=-\int_{s_0}^1T\,dL\le0 .
\]
In detail, $\E h^r\ge\E X^r\bigl(\int_{[0,s_0]^2}h(1,u,v)^r\,d\mathbf P+
\int_{s_0}^1\phi^rp\,du\bigr)$, since off the square $\max(u,v)$ has density $p$ on
$(s_0,1]$; and $\int_{s_0}^1\phi^rw=\int_{s_0}^1L(u)(1+u)^rw(u)\,du\le0$.  Adding
gives $\E(\Dop h)^r\le b_rJ\E h^r$.

\emph{(ii), uniqueness.}  For a symmetric optimizer every inequality is an
equality.  On the head, $J\mathbf P(D_t\times D_t)<Q(D_t)$ whenever
$0<Q(D_t)<Q(s_0)$, by the rearrangement and \eqref{eq:signs}, so $\phi$ is constant
on $[0,s_0]$.  On the tail, $-\int_{s_0}^1T\,dL=0$ with $T<0$ on $(s_0,1)$ and $dL\le
0$ forces $L$ to be constant on $[s_0,1]$, so $\phi/(1+u)$ is constant there.  By
continuity at $s_0$, $\phi(u)=c(1+\max(s_0,u))$, and the equalities
$h(1,u,v)=\max(\phi(u),\phi(v))$ on the head square and $h(1,u,v)=\phi(\max(u,v))$
off it, which hold almost everywhere and so everywhere by continuity, give
$h(1,u,v)=c(1+\max(s_0,u,v))$, that is, $h=cH_{s_0}$.  For a general optimizer $h$,
$\bar h$ is a symmetric optimizer, so $\bar h=cH_{s_0}$.  The orthant is the union of
the closures of the open cones on which $H_{s_0}$ is linear (on the chamber of
$x_i$, the cone where the second largest coordinate is below $s_0x_i$, and for each
$j\ne i$ the cone where $x_j$ is the second largest coordinate and exceeds
$s_0x_i$), and the argument of the case $r>1$ above shows that $h/\bar h$ is
constant on each of them; continuity across their common boundaries gives one
constant, so $h$ is a multiple of $h_r$.  Uniqueness of $s_r$ is the uniqueness
of the station.
\end{proof}

\begin{proof}[Proof of \Cref{cor:rank3-quadratic}]
The polynomial identities and the numerical values in this proof are
computer-algebra computations; the ancillary script
\texttt{rank3\_quadratic.py}, deposited with this version of the paper,
reproduces each of them in exact rational arithmetic.  At $m=3$, substituting $s=(1-x)/(1+x)$ into $U_3Z_3-V_3W_3$ and clearing
denominators gives $x(x-1)$ times the left side of \eqref{eq:septic}, divided by
$216(x-3)^3(x+3)^3$.  The septic is $-3375$ at $0$ and positive at $1$; by
\Cref{thm:rank3}(ii) it has exactly one root in $(0,1)$.  Its values at
$213/1000$ and $2131/10000$ lie in $(-2,-1)$ and $(0,1)$.  Substituting the root in
$2U_3/V_3$ gives \eqref{eq:R32}.  The lower bound is strict by \Cref{thm:rank3},
since the box value at $r=2$ is $19/85$.  In the variable $x$ both $U_3$ and $V_3$
decrease, so $R_3(2)<2U_3(x_-)/V_3(x_+)<9/40$ with $x_-=213/1000$,
$x_+=2131/10000$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:rank3-high}]
Put $s=c(3/4)^m$ with $c>0$ fixed.  Since $ms\to0$, $U_m(s)\sim2^{-m}ms/2$,
$V_m(s)\sim m(m+1)s^2$, $W_m(s)\sim(2/3)^m$ and $Z_m(s)\sim m$, so
$U_mZ_m/(V_mW_m)\to1/(2c)$.  Taking $c$ on either side of $1/2$ and using
uniqueness of the root gives $s_r\sim\frac12(3/4)^m$, and \eqref{eq:rank3-value}
gives $R_3(r)\sim2W_m/Z_m\sim\frac2m(2/3)^m$.
\end{proof}

\section{Rank four}
\label{sec:rank4}

For a nonzero continuous, convex, positively homogeneous, nonnegative $h$ on
$\R^4_{\ge0}$ and four independent standard exponentials with order statistics
$X\ge Y\ge Z\ge W$, let $R_4(r)=\sup_h\E(\Dop h)^r/\E h^r$, $r>0$.

\begin{proposition}[No box chamber]
\label{thm:rank4-box}
With $k=r+1$, $b=2^{-k}$, $c=3^{-k}$, $d=4^{-k}$, the box value is
$R_{\rm box}(r)=(3b-6c+3d)/(1-3b+3c-d)$, and $R_4(r)>R_{\rm box}(r)$ for every
$r>0$.  The functions $\max\{(1+s)x_{(1)},x_{(1)}+x_{(2)}\}$ with $s<1$ close to $1$
improve on the box.
\end{proposition}

\begin{proof}
Let $0\le s\le1$ and $H_s(x)=\max\{(1+s)x_{(1)},x_{(1)}+x_{(2)}\}$, a maximum of
two convex functions; $H_1=2\max_ix_i$ is the box.  Reducing the largest
coordinate to $0$ gives $H_s(Y,Z,W,0)=Y\max(1+s,1+Z/Y)$, and every other
available reduction leaves a value at least this, so with
$\varphi_s(u)=\max(1+s,1+u)^r$,
\[
  \E H_s^r=\E X^r\varphi_s(Y/X),\qquad\E(\Dop H_s)^r=\E Y^r\varphi_s(Z/Y).
\]
Put $m=r+3$.  The order statistics have density $24e^{-x-y-z-w}$ on $x\ge y\ge
z\ge w\ge0$.  For the first expectation integrate $w$ over $[0,z]$, put $y=ux$,
$z=vx$ with $0\le v\le u\le1$, and integrate $x$:
$\int_0^\infty x^{r+2}(e^{-x(1+u+v)}-e^{-x(1+u+2v)})\,dx=
\Gamma(m)\bigl((1+u+v)^{-m}-(1+u+2v)^{-m}\bigr)$; integrating $v$ over $[0,u]$
gives $\E H_s^r=24\Gamma(m)\int_0^1\varphi_sP_1'\,du$ with
\[
  P_1'(u)=\frac{(1+u)^{1-m}-2(1+2u)^{1-m}+(1+3u)^{1-m}}{2(m-1)} .
\]
For the second integrate $x$ over $[y,\infty)$ and $w$ over $[0,z]$, which leaves
$24e^{-2y-z}(1-e^{-z})$ on $y\ge z\ge0$; with $z=uy$,
$\int_0^\infty y^{r+1}(e^{-y(2+u)}-e^{-y(2+2u)})\,dy=\Gamma(m-1)\bigl((2+u)^{1-m}
-(2+2u)^{1-m}\bigr)$, so $\E(\Dop H_s)^r=24\Gamma(m)\int_0^1\varphi_sQ_1'\,du$ with
\[
  Q_1'(u)=\frac{(2+u)^{1-m}-(2+2u)^{1-m}}{m-1}.
\]
Both densities are positive on $(0,1]$.  With $k=m-2$, so that $2^{2-m}=b$,
$3^{2-m}=c$, $4^{2-m}=d$,
\[
  \int_0^1Q_1'=\frac{b-2c+d}{2(m-1)(m-2)},\qquad
  \int_0^1P_1'=\frac{1-3b+3c-d}{6(m-1)(m-2)},
\]
whose ratio is $R_{\rm box}$, the value of $H_1$; and the endpoint ratio is
\[
  R_{\rm edge}=\frac{Q_1'(1)}{P_1'(1)}=\frac{2(3^{1-m}-4^{1-m})}{2^{1-m}-2\cdot3^{1-m}
  +4^{1-m}}=\frac{4c-3d}{3b-4c+\frac32d}.
\]
Both denominators are positive (they are positive multiples of
$\int_0^1P_1'$ and $P_1'(1)$), so $R_{\rm edge}-R_{\rm box}$ has the sign of
$(4c-3d)(1-3b+3c-d)-(3b-6c+3d)(3b-4c+\frac32d)$, which, divided by $c=3^{-k}$, is
\[
  F(k)=4-12(3/4)^k+18(1/2)^k-\tfrac92(3/8)^k-12(1/3)^k+8(1/4)^k-\tfrac32(3/16)^k .
\]
Ordered by base, the coefficients have five sign changes, so by the generalized rule
of Descartes for exponential sums (divide by the smallest exponential, differentiate,
and apply Rolle's theorem inductively) $F$ has at most five real zeros counted with
multiplicity.  It vanishes at $k=-2$, $k=0$, and doubly at $k=-1$, and
$F'(0)=\frac{19}2\log2-6\log3<0$ (as $2^{19}<3^{12}$) while $F(1)=1/32>0$; so the
fifth zero lies in $(0,1)$ and $F>0$ on $[1,\infty)$.  Hence $R_{\rm edge}>R_{\rm
box}$ for all $r>0$.

Finally let $s<1$ be close to $1$.  The normalized profile
$\varphi_s/(1+s)^r=\max\bigl(1,((1+u)/(1+s))^r\bigr)$ equals $1$ on $[0,s]$ and
exceeds it on $(s,1]$; put $\eps(s)=\int_s^1\bigl(((1+u)/(1+s))^r-1\bigr)du>0$.
Since $P_1'$ and $Q_1'$ are continuous at $1$, the numerator and denominator are
$N_0+Q_1'(1)\eps(s)(1+o(1))$ and $D_0+P_1'(1)\eps(s)(1+o(1))$ as $s\uparrow1$, with
$N_0/D_0=R_{\rm box}$.  So the quotient minus $R_{\rm box}$ equals
$\eps(s)P_1'(1)(R_{\rm edge}-R_{\rm box}+o(1))/(D_0+O(\eps))>0$, and $H_s$ improves
on the box.
\end{proof}

To state the high-moment result, let $m=r+3$ and define on
$\mathcal T=\{0\le\xi\le1,\ 0\le v\le(1-\xi)/2\}$
\[
  q(\xi,v)=(3/2+\xi/2+v)^{-m},\qquad p(v)=(1+v)^{-m}-(1+2v)^{-m},
\]
and for $0<s<1$, $s/(1+s)<t<1/2$, with $X_s=(1-s)/(1+s)$ and
$L_t(\xi)=\min(t,(1-\xi)/2)$,
\begin{equation}
  \begin{aligned}
  H_m(s)&=\frac{3\bigl(2^{2-m}-2(2+s)^{2-m}+(2+2s)^{2-m}\bigr)}
              {1-3(1+s)^{2-m}+3(1+2s)^{2-m}-(1+3s)^{2-m}},\\
  \mathcal M_m(s,t)&=\frac{\int_0^{X_s}\int_0^{L_t(\xi)}q\,dv\,d\xi}
                          {\int_0^{X_s}\int_0^{L_t(\xi)}p\,dv\,d\xi},\qquad
  \mathcal T_m(t)=\frac{\int_t^{1/2}(1+v)^r\int_0^{1-2v}q\,d\xi\,dv}
                       {\int_t^{1/2}(1+v)^r(1-2v)p(v)\,dv}.
  \end{aligned}
  \label{eq:rank4-functions}
\end{equation}

\begin{theorem}[Rank four at high moments]
\label{thm:rank4-high}
Let $m=r+3\ge1000$.  The equations
\begin{equation}
  H_m(s)=\mathcal M_m(s,t)=\mathcal T_m(t)
  \label{eq:rank4-system}
\end{equation}
have a unique solution with
$10^{-5}m(2/3)^m\le s\le100m(2/3)^m$ and $10^{-5}(8/9)^m\le t\le100(8/9)^m$.  The
common value is $R_4(r)$, and up to a positive factor the unique optimizer is
\[
  h_{s,t}(x)=\max\Bigl\{(1+s)x_{(1)},\ x_{(1)}+x_{(2)},\
  \frac{x_{(1)}+x_{(2)}+x_{(3)}}{1+t}\Bigr\}.
\]
Moreover $s\sim\frac{3m}{32}(2/3)^m$, $t\sim\frac3{16}(8/9)^m$,
$R_4(r)\sim\frac{32}{m^2}(3/4)^m$, and
\begin{equation}
  \Bigl\lvert\frac{R_4(997)}{(32/991032)(3/4)^{1000}}-1\Bigr\rvert<10^{-35}.
  \label{eq:rank4-check}
\end{equation}
\end{theorem}

\begin{proof}
\emph{Reduction.}  Let $\bar h$ be the $\ell^r$ mean of the functions
$h\circ\sigma$ over the permutations $\sigma$ of the coordinates.  It is again convex,
$\E\bar h^r=\E h^r$, and $\E(\Dop\bar h)^r\ge\E(\Dop h)^r$, because $\Dop$ commutes
with permutations and the minimum of an $\ell^r$ mean is at least the $\ell^r$ mean of
the minima.  So we may take $h$ symmetric in computing the supremum.  Let $g(x,y,z)=\inf_{v\ge0}h(x,y,z,v)$, convex, homogeneous and
symmetric, the minimum attained at $v$ at most the largest of $x,y,z$ (as in
\Cref{lem:perspective}: once the last coordinate is the largest, a subgradient has
its largest, nonnegative, component there).  Then $\Dop h(X,Y,Z,W)\le g(Y,Z,W)$,
by reducing the largest coordinate to the minimizing value, and
$h(X,Y,Z,W)\ge g(X,Y,Z)$, and likewise with any other coordinate omitted.  For the
deleted moment, integrating the largest exponential over $[Y,\infty)$ leaves the
density $24e^{-2x-y-z}$ for $(Y,Z,W)$, renamed $(x,y,z)$, on $x\ge y\ge z\ge0$; for
the moment, integrating the smallest over $[0,Z]$ leaves
$24e^{-x-y-z}(1-e^{-z})$ for $(X,Y,Z)$.  Use the chamber coordinates
$\sigma=x+y$, $\xi=(x-y)/(x+y)$, $v=z/(x+y)$, with Jacobian $\sigma^2/2$, and
$g_0(\xi,v)=g((1+\xi)/2,(1-\xi)/2,v)$; the chamber is $\sigma\ge0$,
$(\xi,v)\in\mathcal T$, and $2x+y+z=\sigma(3/2+\xi/2+v)$, $x+y+z=\sigma(1+v)$.
Integrating $\sigma^{r+2}$ against the exponentials gives the common radial factor
$12\Gamma(m)$: the deleted moment is at most $12\Gamma(m)\int_{\mathcal T}g_0^rq$ and
the moment at least $12\Gamma(m)\int_{\mathcal T}g_0^rp$.  In the coordinates
$(\sigma,\xi,u,v)$ with $u=Z/\sigma$, $v=W/\sigma$ unordered on $[0,(1-\xi)/2]^2$,
the density of the four order statistics is $12e^{-\sigma(1+u+v)}\sigma^3/2$
(Jacobian $\sigma^3/2$), which after the radial integration and the
factor $12\Gamma(m)$ is $\frac m2(1+u+v)^{-m-1}$ (as $6\Gamma(m+1)=12\Gamma(m)
\frac m2$); its mass on $[0,l]^2$ is
$\frac{1-2(1+l)^{1-m}+(1+2l)^{1-m}}{2(m-1)}=\int_0^lp=P(l)$, and on this square
$h/\sigma\ge\max(g_0(\xi,u),g_0(\xi,v))$.

\emph{Scalar solution.}  In the rectangle, $s/t<10^{-30}$ and $mt<10^{-40}$ (at
$m=1000$ from the endpoint powers, and these improve with $m$).  The function
$H_m(s)$ is the ratio of the integrals of $(2+u+v)^{-m}$ and of
$(1+u+v)^{-m}-(1+u+2v)^{-m}$ over $0\le v\le u\le s$ (integrate $Q_1'$ and $P_1'$
over $[0,s]$).  These integrands are $2^{-m}(1+\theta_1)$ and $mv(1+\theta_2)$
with $\lvert\theta_i\rvert\le10ms$ (the second is
$\int_0^vm(1+u+v+w)^{-m-1}dw$), so the integrals are
$2^{-m}\frac{s^2}2(1+\theta_1')$ and $m\frac{s^3}6(1+\theta_2')$, and $H_m(s)$ lies
between $2.99$ and $3.01$ times $2^{-m}/(ms)$.  The ratio of the derivatives in
$s$ of the two integrals is, by the same bounds, between $1.99$ and $2.01$ times
$2^{-m}/(ms)$, smaller than the ratio of the integrals; so $H_m$ is strictly
decreasing.  In the tail use $a=v/(1+v)$ and $y=\xi/(1+v)$, so that $v=a/(1-a)$,
$\xi=y/(1-a)$, the Jacobian is $(1-a)^{-3}$, and the domain is
$t/(1+t)\le a\le1/3$, $0\le y\le1-3a$.  Since $3/2+\xi/2+v=(3-a+y)/(2(1-a))$,
$1+v=1/(1-a)$, $1+2v=(1+a)/(1-a)$ and $m=r+3$, the tail densities, with the
factor $(1+v)^r$ and the Jacobian, are exactly $((3-a+y)/2)^{-m}$ and
$1-(1+a)^{-m}$.  For the numerator put $u=1/3-a$ and $l=u+y$, so that
$(3-a+y)/2=\frac43(1+\frac38l)$ and $l/4\le u\le l$; over the whole wedge $u\ge0$,
$0\le y\le3u$ the integral is
$(3/4)^m\int_0^\infty\frac{3l}4(1+\frac{3l}8)^{-m}dl=(3/4)^m\frac{16}{3(m-1)(m-2)}$,
and the part outside the domain has $l\ge0.33$, so its relative size is at most
$(1+0.33\cdot\frac38)^{1-m}(1+(m-1)0.33\cdot\frac38)<10^{-42}$, by direct
integration of $l(1+\frac{3l}8)^{-m}$.  The denominator is
$\int_{a_t}^{1/3}(1-3a)(1-(1+a)^{-m})\,da$ with $a_t=t/(1+t)$; with
$\int_0^{1/3}(1-3a)\,da=\frac16$, $\int_0^\infty(1-3a)(1+a)^{-m}da=\frac1{m-1}-
\frac3{(m-1)(m-2)}$, the tail $\int_{1/3}^\infty3a(1+a)^{-m}da\le10(3/4)^{m-2}$ and
the removed initial interval of length $a_t\le t$, it equals
$\frac16-\frac1{m-1}+\frac3{(m-1)(m-2)}+\eps_m$ with $\lvert\eps_m\rvert\le
2t+10(3/4)^{m-2}$; the main part is $(m^2-9m+32)/(6(m-1)(m-2))>0.16$.  Hence
\[
  \Bigl\lvert\frac{\mathcal T_m(t)}{32(3/4)^m/(m^2-9m+32)}-1\Bigr\rvert<10^{-36}
\]
throughout the rectangle.  On $0\le v\le t$, $0.999mv\le p(v)\le1.001mv$ and
$0.999(3/2+\xi/2)^{-m}\le q\le(3/2+\xi/2)^{-m}$, and the $\xi$-integral of $(3/2+\xi/2)^{-m}$ over $[0,1]$ is
$\frac3{m-1}(2/3)^m(1-(3/4)^{m-1})$; the part of $[0,1]\times[0,t]$ outside the
cell has $\xi$-width at most $2t+2s$, so integrating these bounds gives
$5.9(2/3)^m/(m^2t)\le\mathcal M_m(s,t)\le6.1(2/3)^m/(m^2t)$.  So $H_m(s(t))=
\mathcal T_m(t)$ defines a continuous function $s(t)$ with values in the stated range.
At $t=10^{-5}(8/9)^m$ we have $\mathcal M_m\ge5.9\cdot10^5(3/4)^m/m^2>\mathcal T_m$,
and at $t=100(8/9)^m$ we have $\mathcal M_m\le0.061(3/4)^m/m^2<\mathcal T_m$.  So
$\mathcal M_m(s(t),t)-\mathcal T_m(t)$ changes sign; a solution exists.  At a
solution, $3\cdot2^{-m}/(ms)\sim6(2/3)^m/(m^2t)\sim32(3/4)^m/m^2$, which gives the
asymptotics of $s$, $t$ and the common value, and at $m=1000$,
$m^2-9m+32=991032$, which gives \eqref{eq:rank4-check} once optimality is proved.
Let $A$ be the common value.

\emph{Head cell} ($Y/X\le s$).  Divide each vector by its largest coordinate.  For the
deleted moment let $u,v\in[0,s]$ be the two smaller fractions of the three-vector, in
either order; their density is proportional to $(2+u+v)^{-m}$.  For the moment let
$u,v,w\in[0,s]$ be the three smaller fractions of the four-vector; their density is
proportional to $(1+u+v+w)^{-m-1}$.  The total masses of the two cells have ratio
$H_m(s)=A$.  Since $h(X,Y,Z,W)$ is at least the value of $g$ at each of the three
triples that contain $X$, the event $\{h^r\le\theta\}$ forces all three pairs $(u,v)$,
$(u,w)$, $(v,w)$ into $D=\{g(1,\cdot,\cdot)^r\le\theta\}$.

For a symmetric set $D\subseteq[0,s]^2$ of uniform
area fraction $x$, the probability under independent uniform coordinates that all
three pairs of three points lie in $D$ is at most $x^{3/2}$ (Cauchy--Schwarz twice
on $\int f(u,v)f(v,w)f(u,w)$).  Both normalized densities are within factors $1\pm10^{-4}$ of
uniform there, since their largest and smallest values differ by the factors
$(1+s)^m$ and $(1+3s)^{m+1}$ and $ms<10^{-30}$.  Write $\pi_{\rm cube}$ for the
probability of the all-pairs event under the normalized cube density and
$\pi_{\rm sq}$ for that of $D$ under the normalized square density.  If
$x\le0.99$, then $\pi_{\rm cube}\le(1+10^{-4})x^{3/2}\le(1-10^{-4})x\le\pi_{\rm sq}$.
If $x\ge0.99$, pass to complements: $1-x^{3/2}\ge1.4(1-x)$ on $[0.99,1]$, so
\[
  1-\pi_{\rm cube}\ge(1-10^{-4})(1-x^{3/2})\ge(1-10^{-4})\,1.4\,(1-x)>
  (1+10^{-4})(1-x)\ge1-\pi_{\rm sq}.
\]
So $\pi_{\rm cube}\le\pi_{\rm sq}$, with equality only if $x$ is $0$ or $1$.  The layer-cake
formula over $\theta$ bounds the head numerator by $A$ times the head denominator, and
equality forces $g(1,\cdot,\cdot)$ to be constant on $[0,s]^2$.

\emph{Middle cell} ($0\le\xi\le X_s$, $0\le v\le L_t(\xi)$).  Write
$Q_\xi(u)=\int_0^uq(\xi,v)\,dv$ and $A_0=1-2t$.  Fix $\theta$ and let
$D_\xi$ be the section at $\xi$ of the set $\{g_0^r\le\theta\}$.  Since $h$ is at least
the value of $g$ at both triples that contain the two largest coordinates, the event
$\{h^r\le\theta\}$ forces both smaller fractions into $D_\xi$.  Let $\Pi(D_\xi)$ be the
mass of $D_\xi\times D_\xi$ under the square density, and $Q_\xi(D_\xi)$ the integral of
$q(\xi,\cdot)$ over $D_\xi$.  By the layer-cake formula and the middle equation of
\eqref{eq:rank4-system} it suffices to show
$\int_0^{X_s}[Q_\xi(D_\xi)-A\,\Pi(D_\xi)]\,d\xi\ge0$.

The sections can be replaced by initial intervals.  The ratio
\[
  \varrho(u,v)=\frac{\frac m2(1+u+v)^{-m-1}}{q(\xi,u)\,q(\xi,v)}
\]
is decreasing in each variable, because $\partial_u\log\varrho=
\frac m{3/2+\xi/2+u}-\frac{m+1}{1+u+v}<0$ for $v\le1/2$.  So its superlevel sets have
the form $\{v<\phi(u)\}$ with $\phi$ nonincreasing.  With $\mu$ the measure
$q(\xi,v)\,dv$ and $I$ the initial interval with $\mu(I)=\mu(D_\xi)$,
\[
  \int_{D_\xi}\mu\bigl(D_\xi\cap[0,\phi(u))\bigr)\,d\mu(u)
  \le\int_{D_\xi}\min\{\mu(D_\xi),\mu[0,\phi(u))\}\,d\mu(u)
  \le\int_I\min\{\mu(I),\mu[0,\phi(u))\}\,d\mu(u),
\]
since the last integrand is nonincreasing in $u$; integrating over the levels of
$\varrho$ gives $\Pi(D_\xi)\le\Pi(I)$.  Hence the number $u_\xi$ with
$P(u_\xi)=\Pi(D_\xi)$ satisfies $u_\xi\le L_t(\xi)$ and $Q_\xi(u_\xi)\le Q_\xi(D_\xi)$.
The function $g_0(\xi,v)$ is nondecreasing in $\xi$, so the sections decrease with
$\xi$; as the square density does not depend on $\xi$, $u_\xi$ is nonincreasing.  It
suffices to show $\int_0^{X_s}[Q_\xi(u_\xi)-AP(u_\xi)]\,d\xi\ge0$.

On $[0,t]$ the function $p$ is increasing, as $(1+2t)^{m+1}<1.001$, and $q(\xi,\cdot)$
is decreasing, so $u\mapsto Q_\xi(u)-AP(u)$ is strictly concave and vanishes at $0$.
For $A_0\le\xi\le X_s$, $l=(1-\xi)/2$ runs from $t$ down to $l_0=s/(1+s)$.  There
$Q_\xi(l)\le(2-t)^{-m}l\le1.001\cdot2^{-m}l$, $P(l)\ge0.999\,ml^2/2$ and
$A\ge2.99\cdot2^{-m}/(ms)$, so
\[
  \frac{Q_\xi(l)}{AP(l)}\le0.68\,\frac sl\le0.68(1+s)<0.70 .
\]
So on $[0,l]$ the concave function has its minimum at $u=l$, and only there.  Put
$G=\int_0^{A_0}(Q_\xi(t)-AP(t))\,d\xi$.  The middle equation of
\eqref{eq:rank4-system} gives $G=\int_{A_0}^{X_s}(AP(l)-Q_\xi(l))\,d\xi$.  Hence
$G\le AP(t)(X_s-A_0)\le2tAP(t)$, and
$G\ge0.30A\cdot2\int_{l_0}^tP(l)\,dl\ge0.10\,tAP(t)$, because $P(l)$ is within
$0.1\%$ of $ml^2/2$ and $l_0/t<10^{-20}$.  On the prefix, with $v(\xi)=u_\xi/t$, concavity of
$Q_\xi$ and $P(vt)\le v^{3/2}P(t)$ (from $up(u)/P(u)>1.9$) give
\[
  Q_\xi(vt)-AP(vt)\ge v\bigl(Q_\xi(t)-AP(t)\bigr)+\tfrac12AP(t)v(1-v).
\]
Both $v$ and $Q_\xi(t)-AP(t)$ are nonincreasing in $\xi$, so integrating gives at least
$\bar vG+\frac12A_0AP(t)v_0(1-\bar v)$, with $\bar v$ the mean of $v$ and $v_0$ its
left limit at $A_0$.  If $v_0\ge16t$ the prefix is at least $G$, because
$\frac12A_0AP(t)v_0>2tAP(t)\ge G$, and the end is at least $-G$.  If $0<v_0<16t$ the
end is at least $-2tAP(t)v_0^{3/2}$ and the prefix at least $v_0G\ge0.1v_0tAP(t)$,
which is larger.  If $v_0=0$ the end vanishes and the prefix is at least $\bar vG$.

Equality in the cell forces the following for almost every $\theta$.  In the first case
$\bar v=1$ and $u_\xi=l$ on the end, so the sections are full; the second case is
strict; in the third case $\bar v=0$ and the sections are empty.  So $g_0$ is constant
on the middle cell.

\emph{Tail cell.}  Use the variables $a,y$ of the scalar solution, with densities
$q_a(y)=((3-a+y)/2)^{-m}$ and $1-(1+a)^{-m}$, and put
$G_1(a,y)=g((1-a+y)/2,(1-a-y)/2,a)$.  At fixed $a$, increasing $y$ spreads the first
two arguments at a fixed sum, so $G_1$ increases in $y$ (a symmetric convex
function is minimal, along a segment of fixed sum, at the balanced point), while
$q_a$ decreases in $y$ and the denominator density is constant in $y$; by
Chebyshev's inequality for oppositely monotone functions,
$\int_0^{1-3a}G_1^rq_a\,dy\le M(a)\int_0^{1-3a}q_a\,dy$ with $M(a)$ the $y$-mean of
$G_1^r$.  At fixed $\omega=y/(1-3a)$ the three-vector at $(a,\omega)$ equals
$(1-3a)$ times the vector at $(0,\omega)$ plus $3a$ times the equal vector
$(\frac13,\frac13,\frac13)$; $g$ is convex and minimal at the equal vector on the
simplex, so it is nonincreasing along this segment, and $M$ is nonincreasing in $a$.
Let $N(a)=\int_0^{1-3a}q_a\,dy$ and $D(a)=(1-3a)(1-(1+a)^{-m})$ be the two marginal
densities in $a$, and
\[
  \rho(a)=\frac{N(a)}{D(a)}=\frac{\int_0^1((3-a+(1-3a)\omega)/2)^{-m}\,d\omega}
  {1-(1+a)^{-m}} .
\]
Its numerator is an integral of the strictly log-convex functions
$a\mapsto\exp(-m\log\frac{3-a+(1-3a)\omega}2)$, hence strictly log-convex by
H\"older's inequality, and its denominator is positive and concave, hence
log-concave; so $\rho$ is strictly log-convex on $(0,1/3)$.  At $a_t=t/(1+t)$ the
numerator of $\rho$ is at most $1.001\int_0^1((3+\omega)/2)^{-m}d\omega\le
3.01(2/3)^m/(m-1)$, as $mt<10^{-40}$, and the denominator is at least
$0.999\,ma_t\ge0.998\,mt$; with $A=\mathcal M_m\ge5.9(2/3)^m/(m^2t)$ this gives
$\rho(a_t)<0.6A$.  As $a\to1/3$, $\rho(a)\to(4/3)^{-m}/(1-(4/3)^{-m})=
1/((4/3)^m-1)>(3/4)^m$, which exceeds $A\le33(3/4)^m/m^2$ (as
$m^2-9m+32\ge0.99m^2$).  A strictly log-convex
function below the level $A$ at one end and above it at the other crosses it
exactly once, from below.  So $N-AD$ is negative and then positive, and its
primitive $\Phi(a)=\int_{a_t}^a(N-AD)$ vanishes at $a_t$ and, by the third equation
of \eqref{eq:rank4-system}, at $1/3$, and is $\le0$ in between, $<0$ in the
interior.  The tail denominator is $\int M D\,da$ exactly, so the tail numerator
minus $A$ times it is at most $\int M\,d\Phi=-\int\Phi\,dM\le0$, since $\Phi\le0$
and $M$ is nonincreasing.
The numerator density is strictly decreasing in $y$ and the signed primitive is negative
between its ends, so equality forces $G_1$ to be constant on the tail.

\emph{Assembly.}  The three cells partition the ordered chamber, since
$s/(1+s)<t$, and the three comparisons use restrictions of the same denominator
integral; summing gives $R_4(r)\le A$.

\emph{Attainment.}  The function $h_{s,t}$ does not depend on the smallest coordinate
and is nondecreasing in each coordinate, so $h_{s,t}(X,Y,Z,W)=g(X,Y,Z)$ and
$\Dop h_{s,t}(X,Y,Z,W)=g(Y,Z,W)$, where $g$ is given by the same formula in three
variables.  Because $s/(1+s)<t$, the three terms in the formula are the largest on the
three cells in turn: $g(1,u,v)=1+s$ on the head, since $1+2s\le(1+s)(1+t)$; $g_0=1$ on
the middle cell; and $G_1=1/(1+t)$ on the tail, since $(1+s)(1-t)\le1$.  So $g$ is
constant in the normalization used in each cell, every step above is an equality, and
$\E(\Dop h_{s,t})^r=A\,\E h_{s,t}^r$.  Thus $R_4(r)=A$.

\emph{Uniqueness.}  Let $h$ be a symmetric optimizer.  Equality in the three cells makes
$g$ a multiple of $x$, of $x+y$ and of $x+y+z$ on the three cones, and by continuity
the multiples are in the ratios $1+s$, $1$ and $1/(1+t)$; so $g$ is a multiple of the
function just described.  Equality also forces $h(X,Y,Z,W)=g(X,Y,Z)$ almost everywhere,
so $h$ is a multiple of $h_{s,t}$.  If an optimizer $h$ is not assumed symmetric, then
$\bar h$ is an optimizer, so $\bar h=ch_{s,t}$ with $c>0$.  On each of the three cones of
the ordered chamber $\bar h$ is linear, and it is the $\ell^r$ norm, up to a constant, of
the vector of the convex functions $h\circ\sigma$.  Since $r>1$, this norm is strictly
convex, and linearity of $\bar h$ forces $h\circ\sigma=w_\sigma\bar h$ there with
constants $w_\sigma$.  The constants agree on adjacent cones, and on adjacent chambers,
because $\bar h>0$ on their common faces; so they are all equal, and $h$ is symmetric.
Finally, if $(s,t)$ and $(s',t')$ both solve \eqref{eq:rank4-system}, then $h_{s,t}$ and
$h_{s',t'}$ are proportional.  Both equal $x_{(1)}+x_{(2)}$ near the ray through
$(1,1,0,0)$, so they are equal; their values at $(1,0,0,0)$ and at $(1,1,1,0)$ are $1+s$
and $3/(1+t)$, which gives $s=s'$ and $t=t'$.
\end{proof}

\section{The local constant in high dimension}
\label{sec:highdim}

In this section $d\ge2$, $X=(X_1,\ldots,X_d)$ are independent standard
exponential variables with decreasing order statistics $X_{(1)}\ge\cdots\ge
X_{(d)}$, and $R_{d,r}$ is the supremum \eqref{eq:Rnr}.  By the paragraph after
\eqref{eq:Rnr} it may be taken over nonzero continuous $h$; no symmetry or
monotonicity of $h$ is assumed.  We write $\Hn_d=\sum_{k=1}^d1/k$ for the
harmonic numbers (the sans-serif letter keeps $H$ free for the functions of
\Cref{sec:rank4,sec:R4one}).  By the representation of exponential order
statistics through independent spacings~\cite{Renyi}, the spacings
$X_{(j)}-X_{(j+1)}$, $1\le j\le d$, with $X_{(d+1)}=0$, are independent and
exponential with means $1/j$; hence
\begin{equation}
  \E X_{(j)}=\Hn_d-\Hn_{j-1}\qquad(1\le j\le d,\ \Hn_0=0).
  \label{eq:renyi-means}
\end{equation}
For $Y=(Y_1,\ldots,Y_{d-1})$ independent standard exponentials and $r\ge1$ put
\[
  \theta_{d,r}=\frac{\E\,(X_{(2)}+\cdots+X_{(d)})^r}{\E\,(Y_1+\cdots+Y_{d-1})^r} .
\]
Since $X_{(2)}+\cdots+X_{(d)}=\sum_iX_i-X_{(1)}\le X_2+\cdots+X_d$ and
$(X_2,\ldots,X_d)$ has the law of $Y$, we have $0<\theta_{d,r}<1$.  By
\eqref{eq:renyi-means}, $\theta_{d,1}=(d-\Hn_d)/(d-1)$, and $\theta_{2,r}=2^{-r}$,
because $X_{(2)}=\min(X_1,X_2)$ is exponential with mean $1/2$.

\subsection{A convex order on the simplex}

For $m\ge1$ let $\Delta_{m-1}=\{v\in\R^m_{\ge0}:\sum_iv_i=1\}$, let $V$ be
uniformly distributed on $\Delta_{m-1}$, and $T=\max_iV_i\in[1/m,1]$.  For
$m\ge2$ the function $T$ is linear on each of the cells
$D_i=\{v\in\Delta_{m-1}:v_i>\max_{j\ne i}v_j\}$, which cover $\Delta_{m-1}$ up to
a null set, and its gradient along $\Delta_{m-1}$ has the same length on every
cell.  By the coarea formula the law of $T$ has a density that is positive on
$(1/m,1)$, and the normalized $(m-2)$-dimensional Hausdorff measure on the slice
$\{v\in\Delta_{m-1}:T(v)=t\}$, $1/m<t<1$, is a regular conditional law of $V$
given $T=t$.  For a continuous $f$ on $\Delta_{m-1}$ we write
$\E[f(V)\mid T=t]$ for the average of $f$ over this slice; it is a version of the
conditional expectation, continuous in $t$.  We use the following facts on
majorization~\cite[Chapters~1--2 and Theorem~2.B.2]{MOA}: if $x,y\in\R^n$ have
equal sums and the partial sums of the decreasing rearrangement of $y$ dominate
those of the decreasing rearrangement of $x$, then
$x$ is a convex combination of coordinate permutations of $y$; consequently
$f(x)\le f(y)$ for every symmetric convex $f$.

\begin{theorem}[Truncated-simplex convex order]
\label{thm:trunc-simplex}
Let $m\ge1$ and let $f:\Delta_{m-1}\to\R$ be continuous and convex.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item For $m\ge2$, the conditional expectation $\phi(t)=\E[f(V)\mid T=t]$ is
        nondecreasing on $(1/m,1)$.
  \item For all $m\ge1$, the truncated expectation $\psi(t)=\E[f(V)\mid T\le
        t]$ is nondecreasing on $(1/m,1]$ for $m\ge2$ \textup(and trivially
        constant on $\{1\}$ when $m=1$\textup).
\end{enumerate}
\end{theorem}

\begin{proof}
It suffices to treat symmetric $f$: the law of $V$, the slice laws and the events
$\{T\le t\}$ are invariant under permutations of the coordinates, so $\phi$ and
$\psi$ are unchanged when $f$ is replaced by $\frac1{m!}\sum_\pi f\circ\pi$, which
is continuous, symmetric and convex.  So let $f$ be symmetric.

For $m\ge2$, (1) implies (2).  Let $1/m<t_1<t_2\le1$.  Conditioning on the
partition $\{T\le t_1\}\cup\{t_1<T\le t_2\}$,
\[
  \psi(t_2)=\frac{\Pr(T\le t_1)}{\Pr(T\le t_2)}\,\psi(t_1)
  +\frac{\Pr(t_1<T\le t_2)}{\Pr(T\le t_2)}\,\E[\phi(T)\mid t_1<T\le t_2],
\]
and since $\phi$ is nondecreasing, $\psi(t_1)=\E[\phi(T)\mid T\le
t_1]\le\phi(t_1)\le\E[\phi(T)\mid t_1<T\le t_2]$, so $\psi(t_2)\ge\psi(t_1)$.

We prove (1) and (2) together by induction on $m$.  For $m=1$, $\Delta_0=\{1\}$ and
$T\equiv1$, so (1) is vacuous and (2) is trivial.  For $m=2$, given $T=t\in(1/2,1)$
the vector $V$ is uniform on $\{(t,1-t),(1-t,t)\}$, so $\phi(t)=f(t,1-t)$ by
symmetry.  For $1/2<t_1<t_2<1$ put $\lambda=(t_1-(1-t_2))/(2t_2-1)$, which lies in
$(1/2,1)$; then $(t_1,1-t_1)=\lambda(t_2,1-t_2)+(1-\lambda)(1-t_2,t_2)$, and
convexity and symmetry give $\phi(t_1)\le\lambda f(t_2,1-t_2)+(1-\lambda)
f(1-t_2,t_2)=\phi(t_2)$.  So (1), and hence (2), hold for $m=2$.

Let $m\ge3$ and assume (2) in dimension $m-1$.  By symmetry of $f$ and of the law
of $V$, $\phi(t)=\E[f(V)\mid V\in D_1,\ V_1=t]$ for $1/m<t<1$, and the conditional
law of $(V_2,\ldots,V_m)$ given $V\in D_1$, $V_1=t$, is uniform on
$\{u\in(1-t)\Delta_{m-2}:\max_ju_j<t\}$, because the gradient of $v_1$ along
$\Delta_{m-1}$ is constant.  The homothety $u=(1-t)w$ maps
$\{w\in\Delta_{m-2}:\max_jw_j<\tau(t)\}$ onto this set, where
\[
  \tau(t)=\min\Bigl(1,\frac t{1-t}\Bigr)\in\Bigl(\frac1{m-1},1\Bigr],
\]
since $t>1/m$ gives $t/(1-t)>1/(m-1)$.  So, with $W$ uniform on $\Delta_{m-2}$
and $T_{m-1}=\max_jW_j$,
\[
  \phi(t)=\E\bigl[f(t,(1-t)W)\bigm|T_{m-1}\le\tau(t)\bigr].
\]
Fix $1/m<t_1<t_2<1$, so that $1/(m-1)<\tau(t_1)\le\tau(t_2)\le1$.  The function
$g_{t_2}(w)=f(t_2,(1-t_2)w)$ is continuous, symmetric and convex on
$\Delta_{m-2}$, so (2) in dimension $m-1$ gives
\[
  \phi(t_2)=\E[g_{t_2}(W)\mid T_{m-1}\le\tau(t_2)]\ge
  \E[g_{t_2}(W)\mid T_{m-1}\le\tau(t_1)] .
\]
Now let $w\in\Delta_{m-2}$ with $\max_jw_j\le\tau(t_1)\le t_1/(1-t_1)$, and let
$w_{(1)}\ge\cdots\ge w_{(m-1)}$ be its decreasing rearrangement.  Since
$(1-t_2)w_{(1)}<(1-t_1)w_{(1)}\le t_1<t_2$, the decreasing rearrangements of
$p(t_1)=(t_1,(1-t_1)w)$ and $p(t_2)=(t_2,(1-t_2)w)$ are
$(t_i,(1-t_i)w_{(1)},\ldots,(1-t_i)w_{(m-1)})$.  Both vectors sum to $1$, and for
$1\le k\le m$ the difference of their $k$-th partial sums is
\[
  (t_2-t_1)\Bigl(1-\sum_{j=1}^{k-1}w_{(j)}\Bigr)\ge0 .
\]
So $p(t_1)$ is a convex combination of permutations of $p(t_2)$, and
$f(p(t_1))\le f(p(t_2))=g_{t_2}(w)$.  Averaging over $W$ given $T_{m-1}\le\tau(t_1)$,
\[
  \phi(t_1)=\E[f(t_1,(1-t_1)W)\mid T_{m-1}\le\tau(t_1)]\le
  \E[g_{t_2}(W)\mid T_{m-1}\le\tau(t_1)]\le\phi(t_2).
\]
This is (1) in dimension $m$, which implies (2) in dimension $m$.
\end{proof}

\subsection{The bound}

\begin{theorem}[Universal bound]
\label{thm:highdim-bound}
Let $d\ge2$ and $r\ge1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item $R_{d,r}\le(d-1)\theta_{d,r}/(d-\theta_{d,r})$.  At $d=2$ the bound is
        exact for every $r\ge1$: $R_{2,r}=(2^{r+1}-1)^{-1}$.
  \item For every $d\ge2$,
        \[
          R_{d,1}\le\frac{(d-1)(d-\Hn_d)}{d^2-2d+\Hn_d},\qquad
          \Lambda_d\le\frac{d-2+\Hn_d/d}{\Hn_d-1} .
        \]
        Consequently, as $d\to\infty$,
        \[
          R_{d,1}=1-(1+o(1))\frac{\log d}d,\qquad
          \Lambda_d=(1+o(1))\frac d{\log d} .
        \]
\end{enumerate}
\end{theorem}

This improves the bound $\Lambda_d\le d$, which the remark after
\Cref{thm:local} deduces from \Cref{lem:moment-bound}, by a factor of order
$\log d$.  The lower half of
the asymptotic statement uses the following lemma.

\begin{lemma}[Ky Fan sums]
\label{lem:kyfan}
For $1\le k\le d-1$ let $S_k(x)=x_{(1)}+\cdots+x_{(k)}$ be the sum of the $k$
largest coordinates.  Then $\E S_k(X)=k(\Hn_d-\Hn_k+1)$,
$\E(S_k-\Dop S_k)(X)=\Hn_k$, and
$\Lambda_d\ge k(\Hn_d-\Hn_k+1)/\Hn_k$.
\end{lemma}

\begin{proof}
$S_k$ is symmetric, convex, positively homogeneous and coordinatewise
nondecreasing.  For a coordinatewise nondecreasing $h$ the inner infimum in
$\Dop h$ is attained at full deletion, $\inf_{0\le s\le x_i}h(x-se_i)=h(x-x_ie_i)$;
and deleting a largest coordinate leaves a vector whose decreasing rearrangement,
$(x_{(2)},\ldots,x_{(d)},0)$, is dominated coordinatewise by the rearrangement left
by deleting any other coordinate.  So $\Dop S_k(x)=x_{(2)}+\cdots+x_{(k+1)}$ and
$S_k-\Dop S_k=x_{(1)}-x_{(k+1)}$, whose mean is $\Hn_k$ by
\eqref{eq:renyi-means}.  Also by \eqref{eq:renyi-means}, $\E
S_k=\sum_{j=1}^k(\Hn_d-\Hn_{j-1})=k\Hn_d-(k\Hn_k-k)$, using
$\sum_{j=1}^{k-1}\Hn_j=k\Hn_{k-1}-(k-1)=k\Hn_k-k$.  By \Cref{thm:local},
$\Lambda_d=(1-R_{d,1})^{-1}\ge(1-\E\Dop S_k/\E S_k)^{-1}=\E S_k/\E(S_k-\Dop S_k)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:highdim-bound}]
\emph{Reductions.}  Fix a nonzero continuous $h$.  By the symmetrization in the
proof of \Cref{lem:moment-bound} (its first paragraph, which holds for every
$r\ge1$), $\bar h=(\frac1{d!}\sum_\pi h(\pi x)^r)^{1/r}$ is continuous, convex,
positively homogeneous and symmetric, with $\E\bar h(X)^r=\E h(X)^r>0$ and
$\E(\Dop\bar h(X))^r\ge\E(\Dop h(X))^r$.  Write $\bar h(y,v)$ for the value of
$\bar h$ at the point with first $d-1$ coordinates $y\in\R^{d-1}_{\ge0}$ and last
coordinate $v$, and put $g(y)=\inf_{v\ge0}\bar h(y,v)$.

We claim $\bar h(y,v)\le\bar h(y,v')$ whenever $v'>v\ge\max_iy_i$.  If $y=0$ and
$v=0$ this is $0\le\bar h(0,v')$.  Otherwise put $\alpha=(v'+\sum_iy_i)/(v+\sum_i
y_i)>1$.  The vectors $\alpha(y,v)$ and $(y,v')$ have equal sums, their decreasing
rearrangements begin with $\alpha v$ and $v'$, and the difference of their
$k$-th partial sums is
\[
  (v'-\alpha v)+(1-\alpha)\sum_{j<k}y_{(j)}
  =\frac{(v'-v)\sum_{j\ge k}y_{(j)}}{v+\sum_iy_i}\ge0\qquad(1\le k\le d),
\]
where $y_{(1)}\ge\cdots\ge y_{(d-1)}$ is the decreasing rearrangement of $y$.  So
$\alpha(y,v)$ is a convex combination of permutations of $(y,v')$, and symmetry,
convexity and homogeneity give $\bar h(y,v)\le\alpha^{-1}\bar h(y,v')\le\bar
h(y,v')$.  Hence the infimum defining $g(y)$ is a minimum over $v\in[0,\max_iy_i]$.
On a neighbourhood of a point $y$ it is then the minimum over a fixed compact
interval, so $g$ is continuous; it is also symmetric, convex (a partial
minimization of a jointly convex function), positively homogeneous and
nonnegative.  Two inequalities follow: deleting a largest coordinate of $X$ down
to the minimizing value,
\begin{equation}
  \Dop\bar h(X)\le g(X_{(2)},\ldots,X_{(d)}),
  \label{eq:hd-del}
\end{equation}
and $\bar h(X)\ge g(X^{(-k)})$ for every $k$, where $X^{(-k)}\in\R^{d-1}_{\ge0}$
omits the $k$-th coordinate.  If $g\equiv0$ then $\Dop\bar h(X)=0$ and all bounds
hold; assume $g\not\equiv0$.  Since $r\ge1$ and $g\ge0$ is convex, $f=g^r$ is
continuous, symmetric and convex on $\Delta_{d-2}$.

\emph{Radial integration.}  Write $Y=RV$, with $R=\sum_iY_i$ of law
$\mathrm{Gamma}(d-1)$ independent of $V$ uniform on $\Delta_{d-2}$, and put
$T=\max_iV_i$ and $N=\E R^r=\Gamma(d-1+r)/\Gamma(d-1)$.  Let
\[
  A=\E g(X_{(2)},\ldots,X_{(d)})^r,\qquad M=\E g(Y)^r,\qquad B=\E\bar h(X)^r .
\]
Then $A\ge\E(\Dop\bar h(X))^r$ by \eqref{eq:hd-del}.  The order statistics have
density $d!\,e^{-\sum x_j}$ on $x_1\ge\cdots\ge x_d\ge0$, and the decreasing
rearrangement of $Y$ has density $(d-1)!\,e^{-\sum y_j}$.  Integrating $x_1$ over
$[x_2,\infty)$ shows that the density of $(X_{(2)},\ldots,X_{(d)})$ is
$d\,e^{-\max Y}$ times that of the rearrangement of $Y$.  Since $g$ is symmetric
and homogeneous, and $\E[R^re^{-cR}]=N(1+c)^{-(d-1+r)}$ for $c\ge0$,
\[
  M=N\,\E g(V)^r,\qquad A=d\,\E\bigl[e^{-RT}R^rg(V)^r\bigr]
  =N\,\E\bigl[d(1+T)^{-(d-1+r)}g(V)^r\bigr].
\]
For $g(y)=y_1+\cdots+y_{d-1}$, for which $g(V)\equiv1$, $A$ and $M$ are the
numerator and denominator of $\theta_{d,r}$, so
$\theta_{d,r}=\E\,d(1+T)^{-(d-1+r)}$.

\emph{Proof of (a).}  At $d=2$, $T\equiv1$ and $A=\theta_{2,r}M$.  For $d\ge3$,
$A=N\,\E[w(T)\phi(T)]$ with $w(t)=d(1+t)^{-(d-1+r)}$, which is decreasing, and
$\phi(t)=\E[g(V)^r\mid T=t]$, which is nondecreasing on $(1/(d-1),1)$ by
\Cref{thm:trunc-simplex}(1) with $m=d-1$.  For an independent copy $T'$ of $T$,
$(w(T)-w(T'))(\phi(T)-\phi(T'))\le0$, and taking expectations gives Chebyshev's
inequality $\E[w(T)\phi(T)]\le\E w(T)\,\E\phi(T)$; so $A\le\theta_{d,r}M$.  Next,
on the event of probability one that the $X_i$ are distinct, the tuples
$X^{(-1)},\ldots,X^{(-d)}$ consist of $(X_{(2)},\ldots,X_{(d)})$, up to order,
together with $d-1$ tuples each satisfying $g(X^{(-k)})\le\bar h(X)$.  Each
$X^{(-k)}$ has the law of $Y$, so
\[
  dM=\sum_{k=1}^d\E g(X^{(-k)})^r\le A+(d-1)B .
\]
Combining, $dA\le d\theta_{d,r}M\le\theta_{d,r}(A+(d-1)B)$, and since
$\theta_{d,r}<1<d$,
\[
  \frac{\E(\Dop h(X))^r}{\E h(X)^r}\le\frac{\E(\Dop\bar h(X))^r}{\E\bar h(X)^r}
  \le\frac AB\le\frac{(d-1)\theta_{d,r}}{d-\theta_{d,r}} .
\]
Taking the supremum over $h$ proves (a).  At $d=2$ the bound is
$2^{-r}/(2-2^{-r})=(2^{r+1}-1)^{-1}$.  It is attained by $h=\max(x_1,x_2)$: then
$\Dop h=\min(x_1,x_2)$, $\E\min(X_1,X_2)^r=2^{-r}\Gamma(r+1)$, and
$\E\max(X_1,X_2)^r=\Gamma(r+1)(2-2^{-r})$, since $\max(X_1,X_2)$ has density
$2e^{-x}(1-e^{-x})$.

\emph{Proof of (b).}  With $\theta_{d,1}=(d-\Hn_d)/(d-1)$, (a) gives
\[
  R_{d,1}\le\frac{d-\Hn_d}{d-\frac{d-\Hn_d}{d-1}}=\frac{(d-1)(d-\Hn_d)}{d^2-2d+\Hn_d},
  \qquad
  1-R_{d,1}\ge\frac{d(\Hn_d-1)}{d^2-2d+\Hn_d},
\]
and $\Lambda_d=(1-R_{d,1})^{-1}$ by \Cref{thm:local}, which is the stated bound.
Since $\Hn_d=\log d+O(1)$, the bound is $(1+o(1))\,d/\log d$.  For the lower bound
take $k=d-1$ in \Cref{lem:kyfan}: $\Lambda_d\ge(d-1)(1+1/d)/\Hn_{d-1}=(1+o(1))\,
d/\log d$.  Hence $\Lambda_d=(1+o(1))\,d/\log d$ and
$R_{d,1}=1-\Lambda_d^{-1}=1-(1+o(1))\log d/d$.
\end{proof}

\section{Rank four at the first moment}
\label{sec:R4one}

In this section $r=1$ and $m=r+3=4$.  We use the notation of \Cref{sec:rank4}:
$X\ge Y\ge Z\ge W$ are the order statistics of four independent standard
exponential variables, $H_s(x)=\max\{(1+s)x_{(1)},x_{(1)}+x_{(2)}\}$ for $0\le
s\le1$, $P_1'$ and $Q_1'$ are the densities of the proof of
\Cref{thm:rank4-box}, and
\[
  q(\xi,v)=(3/2+\xi/2+v)^{-4},\qquad p(v)=(1+v)^{-4}-(1+2v)^{-4},\qquad
  X_s=\frac{1-s}{1+s} .
\]
Let
\[
  P_5(s)=1212s^5+2488s^4+3447s^3+1575s^2-88s-114 .
\]

\begin{theorem}[Rank four at the first moment]
\label{thm:R4one}
The polynomial $P_5$ is irreducible over $\mathbb Q$ and has a unique positive
root $s_1\in[230935\cdot10^{-6},\,230936\cdot10^{-6}]$
\textup($s_1=0.230935271369041165032\ldots$\textup).  Over all nonzero
continuous, convex, positively homogeneous, nonnegative $h$ on $\R^4_{\ge0}$,
with no symmetry or monotonicity assumed,
\[
  R_4(1)=A\defeq\frac{(2s_1+1)^2(3s_1+1)^2(s_1^2+6s_1+6)}
  {16\,s_1(s_1+2)^2(3s_1+2)(s_1^2+3s_1+1)}=0.526836441921388031008\ldots,
\]
with $A\in[52683\cdot10^{-5},\,52685\cdot10^{-5}]$,
\[
  \Lambda_4=\frac1{1-R_4(1)}=2.11343410312646855153\ldots,
\]
and $H_{s_1}(x)=\max\{(1+s_1)x_{(1)},x_{(1)}+x_{(2)}\}$ is the unique optimizer up
to a positive factor.
\end{theorem}

The proof follows the cells of the proof of \Cref{thm:rank4-high}, with $t=1/2$,
for which the tail cell is empty.  It is computer-assisted in the following
sense.  The identities of \Cref{lem:R4-family}(i), last part, and (ii), and the
irreducibility of $P_5$ modulo $17$, are computer-algebra computations, and the
brackets of $s_1$ and $A$ are exact rational evaluations.  The numerical
inequalities (H1)--(H5) of \Cref{lem:R4-head} and
(M1)--(M10) of \Cref{lem:R4-mid} are finitely many evaluations of explicit
rational functions at rational points; in each of them $s_1$ and $A$ enter only
through the intervals $[230935,230936]\cdot10^{-6}$ and $[52683,52685]\cdot
10^{-5}$, which contain them.  The ancillary script
\texttt{rank4\_first\_moment.py}, deposited with this version, checks the
identities and the irreducibility by computer algebra, the brackets in exact
rational arithmetic, and each inequality in exact rational interval arithmetic, and
computes the decimal values printed in \Cref{thm:R4one}, which the proof does not
use.

\subsection{The reduction and the two-term gauges}

\begin{lemma}[Reduction]
\label{lem:R4-red}
Let $h$ be a nonzero continuous, convex, positively homogeneous, nonnegative
function on $\R^4_{\ge0}$ and $\bar h=\frac1{24}\sum_\pi h\circ\pi$, the sum over
the permutations of the coordinates.  Then $\bar h$ is such a function, it is
symmetric, $\E\bar h=\E h$ and $\E\Dop\bar h\ge\E\Dop h$.  The function
$g(x,y,z)=\inf_{w\ge0}\bar h(x,y,z,w)$ is continuous, convex, positively
homogeneous, symmetric and nonnegative on $\R^3_{\ge0}$, the infimum is attained
at some $w\le\max(x,y,z)$, and
\[
  \Dop\bar h(X,Y,Z,W)\le g(Y,Z,W),\qquad \bar h(X,Y,Z,W)\ge g(\text{any three of }X,Y,Z,W).
\]
Let $0<s<1$ and put $g_0(\xi,v)=g((1+\xi)/2,(1-\xi)/2,v)$ and $\mathcal
C_s=\{(\xi,v):0\le\xi\le X_s,\ 0\le v\le(1-\xi)/2\}$.  Then
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \[
          \begin{aligned}
          \E[\bar h(X,Y,Z,W);\,Y\le sX]&=96\int_{[0,s]^3}\bar h(1,u,v,w)\,
          (1+u+v+w)^{-5}\,du\,dv\,dw,\\
          \E[g(Y,Z,W);\,Z\le sY]&=72\int_{[0,s]^2}g(1,u,v)\,(2+u+v)^{-4}\,du\,dv;
          \end{aligned}
        \]
  \item $\E[g(Y,Z,W);\,Z>sY]=72\int_{\mathcal C_s}g_0(\xi,v)\,q(\xi,v)\,dv\,d\xi$,
        and
        \[
          \E[\bar h(X,Y,Z,W);\,Y>sX]\ge72\int_0^{X_s}\iint_{[0,(1-\xi)/2]^2}
          \max\{g_0(\xi,u),g_0(\xi,v)\}\,\frac{2\,du\,dv}{(1+u+v)^5}\,d\xi,
        \]
        with equality if $\bar h(X,Y,Z,W)=\max\{g(X,Y,Z),g(X,Y,W)\}$ almost
        surely on $\{Y>sX\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
$\bar h$ is an average of such functions.  Since $\Dop$ commutes with
permutations and a minimum of a sum is at least the sum of the minima,
$\Dop\bar h\ge\frac1{24}\sum_\pi(\Dop h)\circ\pi$, and exchangeability gives
$\E\bar h=\E h$ and $\E\Dop\bar h\ge\E\Dop h$.  The statements about $g$, and the
two inequalities, are those of the proof of \Cref{thm:highdim-bound} with $d=4$
and $r=1$.

The order statistics have density $24e^{-x-y-z-w}$ on $x\ge y\ge z\ge w\ge0$.
(a) On $\{Y\le sX\}$ write $Y=uX$, $Z=vX$, $W=wX$, with $s\ge u\ge v\ge w\ge0$;
by symmetry of $\bar h$ the ordered triple may be replaced by an unordered one in
$[0,s]^3$ at the cost of a factor $1/6$, and $\int_0^\infty x^4e^{-x(1+u+v+w)}\,dx
=24(1+u+v+w)^{-5}$; this gives $4\cdot24=96$.  Integrating the largest variable
over $[y,\infty)$ leaves the density $24e^{-2y-z-w}$ for $(Y,Z,W)$ on $y\ge z\ge
w\ge0$; on $\{Z\le sY\}$ write $Z=uY$, $W=vY$, unorder $(u,v)$ (a factor $1/2$),
and use $\int_0^\infty y^3e^{-y(2+u+v)}\,dy=6(2+u+v)^{-4}$; this gives $72$.
(b) For $(Y,Z,W)$ use $\sigma=Y+Z$, $\xi=(Y-Z)/\sigma$, $v=W/\sigma$, with
Jacobian $\sigma^2/2$; then $2Y+Z+W=\sigma(3/2+\xi/2+v)$, the chamber is
$(\xi,v)\in\mathcal T$, and $Z>sY$ if and only if $\xi<X_s$.  Since
$g(Y,Z,W)=\sigma g_0(\xi,v)$ and $\int_0^\infty12\sigma^3e^{-\sigma a}\,d\sigma=
72a^{-4}$, the first formula follows.  For the four order statistics use
$\sigma=X+Y$, $\xi=(X-Y)/\sigma$, $u=Z/\sigma$, $v=W/\sigma$, with Jacobian
$\sigma^3/2$; then $X+Y+Z+W=\sigma(1+u+v)$, $Y>sX$ if and only if $\xi<X_s$, and
after unordering $(u,v)\in[0,(1-\xi)/2]^2$ the density is
$12e^{-\sigma(1+u+v)}\sigma^3/2$.  As $\bar h(X,Y,Z,W)=\sigma\bar
h((1+\xi)/2,(1-\xi)/2,u,v)\ge\sigma\max\{g_0(\xi,u),g_0(\xi,v)\}$ and
$\int_0^\infty6\sigma^4e^{-\sigma a}\,d\sigma=144a^{-5}$, the inequality follows,
with equality in the stated case.
\end{proof}

For $0<s<1$ put
\[
  h_Q(s)=\int_0^sQ_1',\quad h_P(s)=\int_0^sP_1',\quad
  t_Q(s)=\int_s^1(1+u)Q_1'(u)\,du,\quad t_P(s)=\int_s^1(1+u)P_1'(u)\,du,
\]
\[
  Z_2(s)=\int_{[0,s]^2}\frac{du\,dv}{(2+u+v)^4},\qquad
  Z_3(s)=\int_{[0,s]^3}\frac{du\,dv\,dw}{(1+u+v+w)^5},
\]
and let $A(s)$ be the rational function of $s$ displayed in \Cref{thm:R4one}
with $s_1$ replaced by $s$.

\begin{lemma}[The two-term gauges]
\label{lem:R4-family}
For $0<s<1$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $h_Q(s)=\frac13\bigl(\frac1{16}-\frac1{2(2+s)^2}+\frac1{16(1+s)^2}\bigr)$
        and $h_P(s)=\frac1{36}\bigl(1-\frac3{(1+s)^2}+\frac3{(1+2s)^2}-\frac1{(1+3s)^2}
        \bigr)$; both are increasing, and $h_Q(s)/h_P(s)=A(s)$;
  \item $h_Q(s)t_P(s)-h_P(s)t_Q(s)=\dfrac{s^2(s-1)P_5(s)}{41472\,(s+1)^2(s+2)^2(2s+1)^2(3s+1)^2}$;
  \item $\E H_s(X,Y,Z,W)=144\bigl((1+s)h_P(s)+t_P(s)\bigr)$ and
        $\E\Dop H_s(X,Y,Z,W)=144\bigl((1+s)h_Q(s)+t_Q(s)\bigr)$;
  \item $Z_2(s)=2h_Q(s)$, $Z_3(s)=\frac32h_P(s)$, $\int_{\mathcal C_s}q=2t_Q(s)$ and
        $\int_{\mathcal C_s}p=2t_P(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
At $m=4$, $Q_1'(u)=((2+u)^{-3}-(2+2u)^{-3})/3$ and
$P_1'(u)=((1+u)^{-3}-2(1+2u)^{-3}+(1+3u)^{-3})/6$, both positive on $(0,1]$, and
integrating them gives (i) except the last identity; that identity, like (ii), is
an identity between explicit rational functions, checked by computer algebra.
(iii) is the computation in the proof of \Cref{thm:rank4-box} at $m=4$, since
$\varphi_s(u)=\max(1+s,1+u)$ is $1+s$ on $[0,s]$ and $1+u$ on $[s,1]$, and
$24\Gamma(4)=144$.  For (iv), apply \Cref{lem:R4-red} to $h=H_s$, which is
symmetric, coordinatewise nondecreasing and independent of the smallest
coordinate: then $\bar h=H_s$, $g(x,y,z)=\max\{(1+s)x,x+y\}$ for $x\ge y\ge z$,
$\Dop H_s(X,Y,Z,W)=g(Y,Z,W)$ and $H_s(X,Y,Z,W)=g(X,Y,Z)$, so both parts of
\Cref{lem:R4-red} hold with equality.  On the head cells $g(1,u,v)=1+s$ and
$H_s(1,u,v,w)=1+s$; on the middle cells $g_0=1$, because $(1+s)(1+\xi)/2\le1$
for $\xi\le X_s$.  Comparing \Cref{lem:R4-red}(a) with the parts of (iii) where
$Y/X\le s$, respectively $Z/Y\le s$, gives $96Z_3=144h_P$ and $72Z_2=144h_Q$.
Comparing \Cref{lem:R4-red}(b) with the remaining parts gives
$72\int_{\mathcal C_s}q=144t_Q$ and $72\int_0^{X_s}P((1-\xi)/2)\,d\xi=144t_P$,
where $P(l)=\iint_{[0,l]^2}2(1+u+v)^{-5}=\int_0^lp$ as in the proof of
\Cref{thm:rank4-high}; and $\int_0^{X_s}P((1-\xi)/2)\,d\xi=\int_{\mathcal C_s}p$.
\end{proof}

By Descartes' rule of signs ($+,+,+,+,-,-$) $P_5$ has exactly one positive root
$s_1$, and $P_5(230935\cdot10^{-6})<0<P_5(230936\cdot10^{-6})$.  By
\Cref{lem:R4-family}(ii), $h_Q(s_1)t_P(s_1)=h_P(s_1)t_Q(s_1)$, so
\begin{equation}
  A=A(s_1)=\frac{h_Q(s_1)}{h_P(s_1)}=\frac{t_Q(s_1)}{t_P(s_1)},\qquad
  \frac{Z_2(s_1)}{Z_3(s_1)}=\frac43A,\qquad
  \int_{\mathcal C_{s_1}}q=A\int_{\mathcal C_{s_1}}p .
  \label{eq:R4-masses}
\end{equation}
Since $h_Q$ and $h_P$ are increasing, $h_Q(s_-)/h_P(s_+)<A<h_Q(s_+)/h_P(s_-)$ for
$s_\pm$ the two ends of the bracket, and these rational numbers lie in
$(52683\cdot10^{-5},52685\cdot10^{-5})$.  From now on $s=s_1$ in the
cell definitions, and $u_c=s/(1+s)=(1-X_s)/2$; the brackets give
$0.6247<X_s<0.6249$ and $0.1876<u_c<0.1877$.

\subsection{The head cell}

\begin{lemma}[Head cell]
\label{lem:R4-head}
With $h,\bar h,g$ as in \Cref{lem:R4-red} and $s=s_1$,
$\E[g(Y,Z,W);\,Z\le sY]\le A\,\E[\bar h(X,Y,Z,W);\,Y\le sX]$.  Equality holds
only if $g(1,\cdot,\cdot)$ is constant on $[0,s]^2$ and $\bar
h(1,u,v,w)=\max\{g(1,u,v),g(1,u,w),g(1,v,w)\}$ on $[0,s]^3$.
\end{lemma}

\begin{proof}
Write $w_3(u,v,w)=(1+u+v+w)^{-5}$ on $[0,s]^3$ and $w_2(u,v)=(2+u+v)^{-4}$ on
$[0,s]^2$, so that $Z_3=\int w_3$ and $Z_2=\int w_2$.

\emph{The coupling.}  For $0\le t\le2s$, $0\le x\le s$ and $0\le w\le s$ put
\[
  \beta(t)=\frac{(2+t)^{-4}}{4A}-\frac{(1+t)^{-4}-(1+t+s)^{-4}}{12},\qquad
  \bar\beta(x)=\int_0^s\beta(x+y)\,dy,
\]
\[
  \psi(w)=\frac{1+\frac34(1-2w/s)}s,
\]
so that $\psi>0$ on $[0,s]$ and $\int_0^s\psi=1$, and define on $[0,s]^3$
\[
  \begin{aligned}
  \kappa(u,v,w)={}&\tfrac13w_3(u,v,w)+\beta(u+v)\psi(w)
  -\tfrac12\bigl(\beta(u+w)\psi(v)+\beta(v+w)\psi(u)\bigr)\\
  &+\tfrac12\bigl(\bar\beta(u)\psi(v)\psi(w)+\bar\beta(v)\psi(u)\psi(w)
  -2\bar\beta(w)\psi(u)\psi(v)\bigr).
  \end{aligned}
\]
Since $\int_0^s\int_0^s\bigl((1+u+v)^{-4}-(1+u+v+s)^{-4}\bigr)\,du\,dv=4Z_3$,
\eqref{eq:R4-masses} gives $\int_0^s\bar\beta=Z_2/(4A)-Z_3/3=0$.  Then:
($\kappa$1) $\kappa(u,v,w)=\kappa(v,u,w)$, by inspection;
($\kappa$2) $\kappa(u,v,w)+\kappa(u,w,v)+\kappa(w,v,u)=w_3(u,v,w)$, because in
this sum each product $\beta(\cdot+\cdot)\psi(\cdot)$ has coefficient
$1-\frac12-\frac12=0$ and each product $\bar\beta(\cdot)\psi(\cdot)\psi(\cdot)$ has
coefficient $\frac12+\frac12-1=0$;
($\kappa$3) $3\int_0^s\kappa(u,v,w)\,dw=\frac{3}{4A}w_2(u,v)=\frac{Z_3}{Z_2}w_2(u,v)$,
because $\int_0^sw_3\,dw=\frac14((1+u+v)^{-4}-(1+u+v+s)^{-4})$, $\int_0^s\psi=1$,
$\int_0^s\beta(u+w)\,dw=\bar\beta(u)$ and $\int_0^s\bar\beta=0$, so that the
terms containing $\bar\beta$ cancel and
$\frac14((1+u+v)^{-4}-(1+u+v+s)^{-4})+3\beta(u+v)=\frac3{4A}(2+u+v)^{-4}$ remains.

\emph{Positivity of $\kappa$.}  The proof uses the following inequalities, in which
all quantities are explicit rational functions of $s$ and $A$:
\begin{itemize}[leftmargin=3.2em]
  \item[(H1)] $\dfrac{2s}{1+5s/2}\Bigl(\dfrac{2+2s}{1+5s/2}\Bigr)^6>\dfrac1A$;
  \item[(H2)] $\beta'(2s)>0$;
  \item[(H3)] $C_2(0)\le-0.0613$ and $C_2(1)\le-0.0062$;
  \item[(H4)] $\lambda_2\ge0.0137$, $\lambda(0)\le-0.0135$ and $\lambda(2)\le-0.0205$;
  \item[(H5)] $\mu_2\le-0.0015$, $\mu(0)\ge0.0041$ and $\mu(2)\ge0.0071$,
\end{itemize}
with $C_2$, $\lambda$ and $\mu$ defined below.  (a) We have
$\beta''(t)=\frac5A(2+t)^{-6}-\frac53\bigl((1+t)^{-6}-(1+t+s)^{-6}\bigr)$, and by
Jensen's inequality for the convex function $\eta\mapsto(1+t+\eta)^{-7}$,
$(1+t)^{-6}-(1+t+s)^{-6}=6\int_0^s(1+t+\eta)^{-7}d\eta\ge6s(1+t+s/2)^{-7}$.  So
$\beta''(t)<0$ whenever $\frac{2s}{1+t+s/2}\bigl(\frac{2+t}{1+t+s/2}\bigr)^6>
\frac1A$.  Both factors decrease in $t$, because $2>1+s/2$, and at $t=2s$ this is
(H1); so $\beta$ is strictly concave on $[0,2s]$.  (b) Hence $\beta'$ decreases, and
$\beta'\ge\beta'(2s)>0$ by (H2): $\beta$ is increasing, so
$\bar\beta'(x)=\beta(x+s)-\beta(x)>0$, and $\bar\beta''(x)=\beta'(x+s)-\beta'(x)<0$.
(c) Put $(u,v,w)=(sx,sy,sz)$ with $(x,y,z)\in[0,1]^3$, and write $\psi(sz)=A_\psi+
B_\psi z$ with $A_\psi=7/(4s)$, $B_\psi=-3/(2s)$.  By concavity,
\[
  \begin{gathered}
  \beta(s(x+y))\ge a_0+a_1(x+y),\qquad
  \beta(s(x+z))\le b_0+b_1(x+z),\qquad \beta(s(y+z))\le b_0+b_1(y+z),\\
  \bar\beta(sx)\ge c_0+c_1x,\qquad \bar\beta(sy)\ge c_0+c_1y,\qquad
  \bar\beta(sz)\le d_0+d_1z,
  \end{gathered}
\]
where $a_0=\beta(0)$ and $a_1=(\beta(2s)-\beta(0))/2$ (the chord on $[0,2s]$),
$b_1=s\beta'(11s/10)$ and $b_0=\beta(11s/10)-\frac{11}{10}b_1$ (the tangent at
$t=11s/10$), $c_0=\bar\beta(0)$ and $c_1=\bar\beta(s)-\bar\beta(0)$ (the chord), and
$d_1=s\bar\beta'(s)=s(\beta(2s)-\beta(s))$ and $d_0=\bar\beta(s)-d_1$ (the tangent
at $z=1$).  Since $\psi>0$, using the lower bounds where $\beta$ or $\bar\beta$ has a
positive coefficient in $\kappa$ and the upper bounds where it has a negative one
gives
\[
  \kappa(sx,sy,sz)\ge\tfrac13\bigl(1+s(x+y+z)\bigr)^{-5}+C_0(z)+C_1(z)(x+y)+C_2(z)xy,
\]
with the functions, affine in $z$,
\[
  \begin{aligned}
  C_0(z)&=a_0\psi(sz)-(b_0+b_1z)A_\psi+\psi(sz)c_0A_\psi-(d_0+d_1z)A_\psi^2,\\
  C_1(z)&=a_1\psi(sz)-\tfrac12\bigl(b_1A_\psi+(b_0+b_1z)B_\psi\bigr)
  +\tfrac12\psi(sz)(c_1A_\psi+c_0B_\psi)-(d_0+d_1z)A_\psi B_\psi,\\
  C_2(z)&=-b_1B_\psi+\psi(sz)c_1B_\psi-(d_0+d_1z)B_\psi^2 .
  \end{aligned}
\]
(d) By (H3) and affinity, $C_2<0$ on $[0,1]$.  With $S=x+y\in[0,2]$ and $xy\le S^2/4$,
\[
  \kappa(sx,sy,sz)\ge F(S,z)\defeq\tfrac13\bigl(1+s(S+z)\bigr)^{-5}+C_0(z)+C_1(z)S
  +\tfrac14C_2(z)S^2 .
\]
(e) $\partial_z^2F=10s^2(1+s(S+z))^{-7}>0$, so $\partial_zF(S,z)\le\partial_zF(S,1)$
for $z\le1$.  The function $\chi_1(S)=-\frac53s(1+s(S+1))^{-6}$ is concave, so it
lies below its tangent at $S_0=3/5$, and $\partial_zF(S,1)\le\lambda(S)\defeq
\lambda_0+\lambda_1S+\lambda_2S^2$ with
$\lambda_0=\chi_1(S_0)-S_0\chi_1'(S_0)+C_0(1)-C_0(0)$,
$\lambda_1=\chi_1'(S_0)+C_1(1)-C_1(0)$ and $\lambda_2=\frac14(C_2(1)-C_2(0))$.  By
(H4) $\lambda$ is convex and negative at $0$ and $2$, hence negative on $[0,2]$; so
$\partial_zF<0$ on $[0,2]\times[0,1]$ and $F(S,z)\ge F(S,1)$.  (f) The function
$\chi_2(S)=\frac13(1+s(S+1))^{-5}$ is convex, so it lies above its tangent at $S=1$,
and $F(S,1)\ge\mu(S)\defeq\mu_0+\mu_1S+\mu_2S^2$ with
$\mu_0=\chi_2(1)-\chi_2'(1)+C_0(1)$, $\mu_1=\chi_2'(1)+C_1(1)$ and
$\mu_2=\frac14C_2(1)$.  By (H5) $\mu$ is concave and positive at $0$ and $2$, hence
positive on $[0,2]$.  So $\kappa>0$ on $[0,s]^3$.

\emph{The comparison.}  For $\theta\ge0$ let $D(\theta)=\{(u,v)\in[0,s]^2:
g(1,u,v)\le\theta\}$, a symmetric set, and $f=\mathbf 1_{D(\theta)}$.  Since
$\kappa>0$ and ($\kappa$2) holds, for every $(u,v,w)\in[0,s]^3$
\begin{equation}
  f(u,v)f(u,w)f(v,w)\,w_3(u,v,w)\le\kappa(u,v,w)f(u,v)+\kappa(u,w,v)f(u,w)
  +\kappa(w,v,u)f(v,w):
  \label{eq:R4-pointwise}
\end{equation}
if the three values of $f$ are $1$ both sides equal $w_3$, and otherwise the left
side vanishes.  Integrating over $[0,s]^3$, renaming variables, and using the
symmetry of $f$, ($\kappa$1) and ($\kappa$3),
\[
  \int_{[0,s]^3}f(u,v)f(u,w)f(v,w)\,w_3\le3\int_{[0,s]^3}\kappa(u,v,w)f(u,v)
  =\frac{Z_3}{Z_2}\int_{[0,s]^2}f\,w_2 .
\]
Let $\pi_3=w_3/Z_3$ and $\pi_2=w_2/Z_2$.  Since $\bar h(1,u,v,w)$ is at least the
value of $g$ at each of the triples $(1,u,v)$, $(1,u,w)$, $(1,v,w)$, the event
$\{\bar h(1,U,V,W)\le\theta\}$ is contained in $\{f(U,V)f(U,W)f(V,W)=1\}$, and so
$\pi_3(\bar h(1,\cdot)\le\theta)\le\pi_2(D(\theta))$ for every $\theta$.  By the
layer-cake formula $\E_{\pi_3}\bar h(1,\cdot)\ge\E_{\pi_2}g(1,\cdot)$, and by
\Cref{lem:R4-red}(a) and \eqref{eq:R4-masses},
\[
  \begin{aligned}
  \E[g(Y,Z,W);\,Z\le sY]&=72Z_2\,\E_{\pi_2}g(1,\cdot)\le72Z_2\,\E_{\pi_3}\bar
  h(1,\cdot)\\
  &=\frac{72Z_2}{96Z_3}\,\E[\bar h;\,Y\le sX]=A\,\E[\bar h;\,Y\le sX].
  \end{aligned}
\]

\emph{Equality.}  If equality holds, then for almost every $\theta$ two things
hold: $\pi_3(\bar h(1,\cdot)\le\theta)=\pi_3(f(U,V)f(U,W)f(V,W)=1)$, and equality
holds in~\eqref{eq:R4-pointwise} almost everywhere.  The first, for almost every
$\theta$, gives
\[
  \bar h(1,u,v,w)=\max\{g(1,u,v),g(1,u,w),g(1,v,w)\}
\]
almost everywhere, hence everywhere by continuity.  For the second, since $\kappa>0$,
equality in~\eqref{eq:R4-pointwise} forces the three values $f(u,v)$, $f(u,w)$,
$f(v,w)$ to be equal for almost every $(u,v,w)$.  Suppose $D(\theta)$ has positive
measure.  By Fubini's theorem there are $u_0$ and $v_0$ with $(u_0,v_0)\in
D(\theta)$ such that $f(u_0,w)=f(v_0,w)=f(u_0,v_0)=1$ for almost every $w$; then,
again by Fubini's theorem, $f(v,w)=f(u_0,v)=1$ for almost every $(v,w)$, so
$D(\theta)$ has full measure.  Hence $\pi_2(D(\theta))\in\{0,1\}$ for almost every
$\theta$, so $g(1,U,V)$ is almost surely constant under $\pi_2$, whose density is
positive; by continuity $g(1,\cdot,\cdot)$ is constant on $[0,s]^2$.
\end{proof}

\subsection{The middle cell}

For $0\le u\le\frac12$ and $\xi\ge0$ put
\[
  \Theta(u,\xi)=\int_0^\xi\bigl(q(t,u)-Ap(u)\bigr)\,dt,\qquad
  L_u=\min(X_s,1-2u),
\]
so that $\Theta(u,\xi)=\frac23\bigl((\frac32+u)^{-3}-(\frac32+\frac\xi2+u)^{-3}
\bigr)-A\xi p(u)$.  For $0<\xi\le1$ let $\bar q_\xi(u)=\xi^{-1}\int_0^\xi q(t,u)\,dt$.

\begin{lemma}[Unimodality]
\label{lem:R4-unimodal}
For every $t\ge0$ and $0<u\le\frac12$,
\[
  \frac{\partial}{\partial u}\log\frac{p(u)}{q(t,u)}>0\iff
  \frac{2(2+t)}{1+t}\Bigl(\frac{1+u}{1+2u}\Bigr)^5>1 .
\]
Consequently $u\mapsto p(u)/q(t,u)$ is unimodal on $(0,\frac12]$: increasing, then
decreasing, or monotone.
\end{lemma}

\begin{proof}
With $a=\frac32+\frac t2+u$, the left inequality is $p'(u)a+4p(u)>0$, that is,
$(1+u)^{-5}\bigl((1+u)-a\bigr)>(1+2u)^{-5}\bigl((1+2u)-2a\bigr)$.  Here
$(1+u)-a=-\frac{1+t}2$ and $(1+2u)-2a=-(2+t)$, which gives the right inequality.
Since $(1+u)/(1+2u)$ decreases, the right side holds on an initial interval.
\end{proof}

\begin{lemma}[Middle cell]
\label{lem:R4-mid}
With $h,\bar h,g,g_0$ as in \Cref{lem:R4-red} and $s=s_1$,
$\E[g(Y,Z,W);\,Z>sY]\le A\,\E[\bar h(X,Y,Z,W);\,Y>sX]$.  Equality holds only if
$g_0$ is constant on $\mathcal C_s$ and $\bar h(X,Y,Z,W)=\max\{g(X,Y,Z),g(X,Y,W)\}$
almost surely on $\{Y>sX\}$.
\end{lemma}

\begin{proof}
\emph{Reduction to initial intervals.}  Fix $\theta\ge0$, and for $0\le\xi\le X_s$
let $D_\xi=\{v\in[0,(1-\xi)/2]:g_0(\xi,v)\le\theta\}$.  Write
$Q_\xi(E)=\int_Eq(\xi,v)\,dv$, $Q_\xi(u)=Q_\xi([0,u])$, $\Pi(E)=\iint_{E\times
E}2(1+u+v)^{-5}\,du\,dv$ and $P(l)=\Pi([0,l])=\int_0^lp$.  By \Cref{lem:R4-red}(b)
and the layer-cake formula, the difference of the two sides of the claim is
\[
  72\int_0^\infty\!\!\int_0^{X_s}\Bigl(\bigl[Q_\xi(\tfrac{1-\xi}2)-AP(\tfrac{1-\xi}2)
  \bigr]-\bigl[Q_\xi(D_\xi)-A\Pi(D_\xi)\bigr]\Bigr)\,d\xi\,d\theta ,
\]
and $\int_0^{X_s}[Q_\xi(\frac{1-\xi}2)-AP(\frac{1-\xi}2)]\,d\xi=\int_{\mathcal
C_s}(q-Ap)=0$ by \eqref{eq:R4-masses}.  So it suffices to show
$\int_0^{X_s}[Q_\xi(D_\xi)-A\Pi(D_\xi)]\,d\xi\ge0$ for every $\theta$.  The ratio
$\varrho(u,v)=2(1+u+v)^{-5}/(q(\xi,u)q(\xi,v))$ is decreasing in each variable on
$[0,\frac12]^2$, since $\partial_u\log\varrho=\frac4{3/2+\xi/2+u}-\frac5{1+u+v}$
has numerator $4v-\frac72-\frac52\xi-u<0$.  So the rearrangement in the proof of
\Cref{thm:rank4-high} (the paragraph on replacing the sections by initial
intervals, which uses only this monotonicity) gives $\Pi(D_\xi)\le\Pi(I)$ for the
initial interval $I$ with $Q_\xi(I)=Q_\xi(D_\xi)$.  Let $u_\xi\in[0,(1-\xi)/2]$ be
defined by $P(u_\xi)=\Pi(D_\xi)$; then $Q_\xi(u_\xi)\le Q_\xi(D_\xi)$, and
\[
  Q_\xi(D_\xi)-A\Pi(D_\xi)\ge Q_\xi(u_\xi)-AP(u_\xi) .
\]
A symmetric convex function of two variables does not decrease when its arguments
spread at a fixed sum, so $g_0(\xi,v)$ is nondecreasing in $\xi$; the sections
$D_\xi$ decrease with $\xi$, the square density does not depend on $\xi$, and so
$u_\xi$ is nonincreasing.  Put $\xi(u)=\sup\{\xi\in[0,X_s]:u_\xi>u\}$ ($\sup
\emptyset=0$), a nonincreasing function with $\xi(u)\le L_u$, as $u_\xi\le
(1-\xi)/2$.  By Fubini's theorem
\[
  \int_0^{X_s}\bigl(Q_\xi(u_\xi)-AP(u_\xi)\bigr)\,d\xi
  =\int_0^{1/2}\Theta\bigl(u,\xi(u)\bigr)\,du .
\]

\emph{Shape of $\Theta$.}  Since $q(t,u)$ decreases in $t$, $\Theta(u,\cdot)$ is
strictly concave with $\Theta(u,0)=0$.  The proof uses the following facts:
\begin{itemize}[leftmargin=3.6em]
  \item[(M1)] $3(5/6)^5>1$;
  \item[(M2)] $p(\frac14)/q(0,\frac14)>1/A$ and $p(\frac12)/q(0,\frac12)=
        \frac{175}{81}>1/A$;
  \item[(M3)] $(1.36/1.18)^5>2$, $(1.34/1.17)^5<2$, and $u_c>0.18$;
  \item[(M4)] $\bar q_{0.64}(0.18)<Ap(\frac14)$;
  \item[(M5)] $\Theta(0.103,X_s)>0>\Theta(0.104,X_s)$.
\end{itemize}
(a) For $t\in[0,1]$, $2(2+t)/(1+t)\ge3$, and for $u\le\frac14$,
$(1+u)/(1+2u)\ge\frac56$; so by \Cref{lem:R4-unimodal} and (M1),
$q(t,u)/p(u)$ is strictly decreasing in $u\in(0,\frac14]$, with negative
logarithmic derivative.  Averaging over $t$, for every $0\le c<c'\le1$ the
function $u\mapsto\frac1{c'-c}\int_c^{c'}q(t,u)\,dt/p(u)$ is strictly decreasing
on $(0,\frac14]$, with negative derivative.  (b) By (M2) and the unimodality of
$p/q(0,\cdot)$, $p/q(0,\cdot)>1/A$ on $[\frac14,\frac12]$; as $q(t,u)\le q(0,u)$,
$q(t,u)<Ap(u)$ for all $t\ge0$ and $u\in[\frac14,\frac12]$, and $\Theta(u,\xi)<0$
there for every $\xi>0$.  (c) By (M3), $p'(u)<0$ if and only if
$((1+2u)/(1+u))^5>2$, so $p$ is decreasing on $[0.18,\frac12]$ and increasing on
$[0,0.17]$.  On $[u_c,\frac14]$, $L_u=1-2u$ and $\Theta(u,1-2u)=(1-2u)(\bar
q_{1-2u}(u)-Ap(u))$, where $\bar q_{1-2u}(u)=\int_0^1(\frac32+\frac\theta2+
(1-\theta)u)^{-4}\,d\theta$ decreases in $u$; so by (M4) and $u_c>0.18$,
$\bar q_{1-2u}(u)\le\bar q_{0.64}(0.18)<Ap(\frac14)\le Ap(u)$, and
$\Theta(u,1-2u)<0$ on $[u_c,\frac14]$.  (d) On $(0,u_c]$, $L_u=X_s$ and
$\Theta(u,X_s)/(X_sp(u))=\bar q_{X_s}(u)/p(u)-A$ is strictly decreasing by (a),
while $\Theta(0,X_s)=\int_0^{X_s}q(t,0)\,dt>0$.  With (M5), (b) and (c):
$\Theta(u,L_u)$ has a unique zero $u_*\in(0.103,0.104)$ in $[0,\frac12)$, it is
positive on $[0,u_*)$ and negative on $(u_*,\frac12)$, and $L_u=X_s$ on $[0,u_*]$.

(e) Let $0<c<X_s$.  Since $\Theta(u_*,\cdot)$ is strictly concave and vanishes at
$0$ and $X_s$, $\Theta(u_*,c)>0$; and $\Theta(\frac{1-c}2,c)=\Theta(u',1-2u')<0$
for $u'=\frac{1-c}2>u_c$, by (b) and (c).  By (a) and (b), $u\mapsto\Theta(u,c)$
has exactly one zero $u_{\rm neg}(c)$ in $(0,\frac12]$; it lies in
$(u_*,\min(\frac14,\frac{1-c}2))$, $\Theta(\cdot,c)$ is positive before it and
negative after it, and $\partial_u\Theta(u_{\rm neg},c)<0$.  Likewise
$\Delta_c(u)=\Theta(u,X_s)-\Theta(u,c)=\int_c^{X_s}(q(t,u)-Ap(u))\,dt$ is positive at
$u=0$, negative at $u_*$, and by (a) has exactly one zero $u_{\rm cut}(c)$ in
$(0,\frac14]$; it lies in $(0,u_*)$, $\Delta_c$ is positive before it and negative
after it on $(0,\frac14]$, and $\Delta_c'(u_{\rm cut})<0$.  At $u=u_{\rm neg}(c)$
the strictly decreasing integrand $t\mapsto q(t,u)-Ap(u)$ has integral $0$ over
$[0,c]$, so $q(c,u_{\rm neg})-Ap(u_{\rm neg})<0$; at $u=u_{\rm cut}(c)$ it has
integral $0$ over $[c,X_s]$, so $q(c,u_{\rm cut})-Ap(u_{\rm cut})>0$.  By the
implicit function theorem $u_{\rm neg}$ and $u_{\rm cut}$ are continuously
differentiable on $(0,X_s)$ and strictly decreasing.

\emph{The comparison function.}  Put $c=\xi(u_*)\in[0,X_s]$.  Since $\xi(\cdot)$ is
nonincreasing, $\xi(u)\in[c,X_s]$ on $[0,u_*]$ and $\xi(u)\in[0,\min(c,L_u)]$ on
$[u_*,\frac12]$, and by concavity of $\Theta(u,\cdot)$,
\[
  \int_0^{1/2}\Theta(u,\xi(u))\,du\ge\mathcal W(c)\defeq
  \int_0^{u_*}\min\{\Theta(u,c),\Theta(u,X_s)\}\,du
  +\int_{u_*}^{1/2}\min\{0,\Theta(u,\min(c,1-2u))\}\,du .
\]
Here $\mathcal W$ is continuous on $[0,X_s]$, $\mathcal W(0)=0$, and $\mathcal
W(X_s)=\int_0^{1/2}\Theta(u,L_u)\,du=\int_{\mathcal C_s}(q-Ap)=0$.  We show
$\mathcal W>0$ on $(0,X_s)$.  For $0<c<X_s$, (e) gives
\[
  \mathcal W(c)=\int_0^{u_{\rm cut}}\Theta(u,c)\,du+\int_{u_{\rm cut}}^{u_*}
  \Theta(u,X_s)\,du+\int_{u_{\rm neg}}^{(1-c)/2}\Theta(u,c)\,du
  +\int_{(1-c)/2}^{1/2}\Theta(u,1-2u)\,du .
\]
Differentiating, the boundary terms at $u_{\rm cut}$ and $u_{\rm neg}$ vanish, and
those at $(1-c)/2$ cancel; so
\[
  \mathcal W'(c)=\int_0^{u_{\rm cut}(c)}\bigl(q(c,u)-Ap(u)\bigr)\,du
  +\int_{u_{\rm neg}(c)}^{(1-c)/2}\bigl(q(c,u)-Ap(u)\bigr)\,du .
\]
Differentiating again, with $q(c,\frac{1-c}2)=2^{-4}$,
\[
  \mathcal W''(c)=\int_0^{u_{\rm cut}}\partial_cq\,du+\int_{u_{\rm neg}}^{(1-c)/2}
  \partial_cq\,du+u_{\rm cut}'\,(q-Ap)|_{u_{\rm cut}}-u_{\rm neg}'\,(q-Ap)|_{u_{\rm neg}}
  +\tfrac12\bigl(Ap(\tfrac{1-c}2)-2^{-4}\bigr),
\]
and by (e) the two middle terms are negative.  Since $\partial_cq(c,u)=-2(\frac32+
\frac c2+u)^{-5}$ is negative and increasing in $c$, for $c\in[c_a,c_b]\subseteq
(0,0.35]$, with $u^-\le u_{\rm cut}(c_b)$, $u^+\ge u_{\rm neg}(c_a)$ and
$u^+<\frac{1-c_b}2$, and with $p$ decreasing on $[0.18,\frac12]$,
\begin{equation}
  \mathcal W''(c)<\tfrac12\Bigl[(\tfrac32+\tfrac{c_b}2+u^-)^{-4}-(\tfrac32+
  \tfrac{c_b}2)^{-4}\Bigr]+\tfrac12\Bigl[2^{-4}-(\tfrac32+\tfrac{c_b}2+u^+)^{-4}\Bigr]
  +\tfrac12\Bigl[Ap(\tfrac{1-c_b}2)-2^{-4}\Bigr].
  \label{eq:R4-Wsecond}
\end{equation}
For $\mathcal W'$ on $[c_a,c_b]\subseteq[0.35,X_s)$: on $[0,u^+]$ with $u^+\ge
u_{\rm cut}(c_a)$ and $u^+\le0.17$ the function $q(c_a,\cdot)-Ap$ is decreasing (by
(c)), so if it is positive at $u^+$ the first integral is at most
$\int_0^{u^+}(q(c_a,u)-Ap(u))\,du$, using $q(c,\cdot)\le q(c_a,\cdot)$ and
$u_{\rm cut}(c)\le u_{\rm cut}(c_a)$.  On $[u_{\rm neg}(c),\frac12]$ the integrand
is negative, since it is negative at both ends (by (e) and (M2)) and
$p/q(c,\cdot)$ is unimodal; so for $u^{++}\ge u_{\rm neg}(c_a)$ and
$U\le\frac{1-c_b}2$ with $u^{++}<U$ the second integral is at most
$\int_{u^{++}}^U(q(c_a,u)-Ap(u))\,du$.  Hence
\begin{equation}
  \mathcal W'(c)\le\int_0^{u^+}\bigl(q(c_a,u)-Ap(u)\bigr)\,du
  +\int_{u^{++}}^U\bigl(q(c_a,u)-Ap(u)\bigr)\,du .
  \label{eq:R4-Wfirst}
\end{equation}
The integrals have the closed forms $\int_a^bq(c,u)\,du=\frac13((\frac32+\frac c2+
a)^{-3}-(\frac32+\frac c2+b)^{-3})$ and $\int_a^bp=\frac13((1+a)^{-3}-(1+b)^{-3})-
\frac16((1+2a)^{-3}-(1+2b)^{-3})$.  The following facts hold, where
$u_{\rm cut}(c)>u^-$ means $\Delta_c(u^-)>0$, $u_{\rm cut}(c)<u^+$ means
$\Delta_c(u^+)<0$, and $u_{\rm neg}(c)<u^+$ means $\Theta(u^+,c)<0$ for $c>0$
(for $c\in(0,0.20]$ we use $\Theta(0.215,c)<0$, which follows from
$q(0,0.215)<Ap(0.215)$):
\begin{itemize}[leftmargin=4.2em]
  \item[(M6)] on $(0,0.20]$: $u_{\rm cut}(0.20)>0.084$, $q(0,0.215)<Ap(0.215)$,
        $0.215<0.40$, and \eqref{eq:R4-Wsecond} with $(c_b,u^-,u^+)=(0.20,0.084,0.215)$
        is at most $-0.016717$;
  \item[(M7)] on $[0.20,0.35]$: $u_{\rm cut}(0.35)>0.073$, $u_{\rm neg}(0.20)<0.160$,
        $0.160<0.325$, and \eqref{eq:R4-Wsecond} with $(c_b,u^-,u^+)=(0.35,0.073,0.160)$
        is at most $-0.004137$;
  \item[(M8)] on $[0.35,0.45]$: $u_{\rm cut}(0.35)<0.074$,
        $q(0.35,0.074)>Ap(0.074)$, $u_{\rm neg}(0.35)<0.135<0.275$, and
        \eqref{eq:R4-Wfirst} with $(c_a,u^+,u^{++},U)=(0.35,0.074,0.135,0.275)$ is at
        most $-0.000291$;
  \item[(M9)] on $[0.45,0.55]$: $u_{\rm cut}(0.45)<0.068$,
        $q(0.45,0.068)>Ap(0.068)$, $u_{\rm neg}(0.45)<0.122<0.225$, and
        \eqref{eq:R4-Wfirst} with $(c_a,u^+,u^{++},U)=(0.45,0.068,0.122,0.225)$ is at
        most $-0.000472$;
  \item[(M10)] on $[0.55,X_s)$: $0.55<X_s$, $u_{\rm cut}(0.55)<0.063$,
        $q(0.55,0.063)>Ap(0.063)$, $u_{\rm neg}(0.55)<0.111<0.1876$, and
        \eqref{eq:R4-Wfirst} with $(c_a,u^+,u^{++},U)=(0.55,0.063,0.111,0.1876)$ is at
        most $-0.000451$; here $U=0.1876<u_c<\frac{1-c}2$.
\end{itemize}
In (M6)--(M7) the term $Ap$ is bounded with the upper end of the bracket of $A$,
and in (M8)--(M10) the terms $-Ap$ with the lower end.  So $\mathcal W''<0$ on
$(0,0.35]$ and $\mathcal W'<0$ on $[0.35,X_s)$.  Since $\mathcal W(X_s)=0$, the
second gives $\mathcal W>0$ on $[0.35,X_s)$; since $\mathcal W(0)=0<\mathcal
W(0.35)$, strict concavity gives $\mathcal W(c)>\frac c{0.35}\mathcal W(0.35)>0$ on
$(0,0.35)$.  Hence $\mathcal W>0$ on $(0,X_s)$, and $\int_0^{1/2}\Theta(u,\xi(u))\,
du\ge\mathcal W(c)\ge0$.  This proves the inequality.

\emph{Equality.}  If equality holds, then for almost every $\theta$ the chain above
consists of equalities, so $\mathcal W(c)=0$ and $c\in\{0,X_s\}$.  If $c=0$, then
$\xi(u)=0$ on $(u_*,\frac12]$; on $[0,u_*)$ the function $\Theta(u,\cdot)$ is
strictly concave with $\Theta(u,0)=0<\Theta(u,X_s)$, so it is positive on
$(0,X_s]$, and equality forces $\xi(u)=0$ for almost every $u$; then $u_\xi=0$ and
$\Pi(D_\xi)=0$ for almost every $\xi$.  If $c=X_s$, then $\xi(u)=X_s=L_u$ on
$[0,u_*]$, and on $(u_*,\frac12)$ the function $\Theta(u,\cdot)$ is strictly
concave with $\Theta(u,0)=0>\Theta(u,L_u)$, so it exceeds $\Theta(u,L_u)$ on
$[0,L_u)$, and equality forces $\xi(u)=L_u$ for almost every $u$; then
$u_\xi=(1-\xi)/2$ and $D_\xi$ has full measure for almost every $\xi$.  So for
almost every $\theta$ the set $\{g_0\le\theta\}$ is null or of full measure in
$\mathcal C_s$, and $g_0$, which is continuous, is constant on $\mathcal C_s$.
Equality in \Cref{lem:R4-red}(b) gives the last assertion.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:R4one}}{the theorem}}

\emph{Irreducibility and the root.}  The coefficients of $P_5$ have greatest common
divisor $1$, and $17\nmid1212$.  Modulo $17$, $P_5$ is irreducible of degree $5$
(a computer-algebra computation in the ancillary script).  If $P_5$ factored over
$\mathbb Q$, Gauss's lemma would give a factorization over $\mathbb Z$ into
factors of positive degree whose leading coefficients are prime to $17$, and its
reduction would factor $P_5$ modulo $17$.  The root $s_1$ and the bracket of $A$
were obtained after \eqref{eq:R4-masses}.

\emph{Upper bound.}  Let $h$ be a nonzero continuous, convex, positively
homogeneous, nonnegative function on $\R^4_{\ge0}$, and $\bar h$, $g$ as in
\Cref{lem:R4-red}.  The events $\{Z\le sY\}$ and $\{Z>sY\}$ partition the sample
space, and so do $\{Y\le sX\}$ and $\{Y>sX\}$, so by \Cref{lem:R4-red},
\Cref{lem:R4-head} and \Cref{lem:R4-mid}
\[
  \E\Dop h\le\E\Dop\bar h\le\E g(Y,Z,W)\le A\,\E\bar h=A\,\E h .
\]
Hence $R_4(1)\le A$.

\emph{Attainment.}  By \Cref{lem:R4-family}(iii) and \eqref{eq:R4-masses},
$\E\Dop H_{s_1}=144\bigl((1+s_1)h_Q+t_Q\bigr)=144A\bigl((1+s_1)h_P+t_P\bigr)=
A\,\E H_{s_1}$.  So $R_4(1)=A$.  By \Cref{thm:local} and the paragraph after
\eqref{eq:Rnr}, $\Lambda_4=(1-R_{4,1})^{-1}=(1-R_4(1))^{-1}$.

\emph{Uniqueness for symmetric optimizers.}  Let $h$ be a symmetric optimizer, so
$\bar h=h$ and every inequality in the upper bound is an equality, in particular
those of \Cref{lem:R4-head} and \Cref{lem:R4-mid}.  The first gives a constant
$\kappa_1$ with $g(x,y,z)=\kappa_1x$ for $x\ge y\ge z$, $y\le sx$; the second a
constant $\kappa_2$ with $g(x,y,z)=\kappa_2(x+y)$ for $x\ge y\ge z$, $y>sx$.  By
continuity at $y=sx$, $\kappa_1=(1+s)\kappa_2$, so $g(x,y,z)=\kappa_2\max\{(1+s)x,
x+y\}$ on the chamber.  The equality clauses then give $h=\kappa_2(1+s)x_{(1)}$ where
$x_{(2)}\le sx_{(1)}$ and $h=\kappa_2(x_{(1)}+x_{(2)})$ elsewhere, almost everywhere
and hence everywhere: $h=\kappa_2H_{s_1}$.

\emph{Uniqueness in general.}  Let $h$ be any optimizer, normalized so that $\E
h=\E H_{s_1}$.  Then $\bar h$ is an optimizer, so $\bar h=H_{s_1}$, and
$\E\Dop\bar h=\frac1{24}\sum_\pi\E\Dop(h\circ\pi)$; as
$\Dop\bar h\ge\frac1{24}\sum_\pi\Dop(h\circ\pi)$ pointwise and both sides are
continuous, $\Dop\bar h=\frac1{24}\sum_\pi\Dop(h\circ\pi)$ everywhere.  If
$\Dop\bar h(x)=\bar h(x-x_je_j)$, then
\[
  \Dop\bar h(x)=\frac1{24}\sum_\pi\Dop(h\circ\pi)(x)\le\frac1{24}\sum_\pi
  \inf_{0\le t\le x_j}(h\circ\pi)(x-te_j)\le\frac1{24}\sum_\pi(h\circ\pi)(x-x_je_j)
  =\Dop\bar h(x),
\]
so for every $\pi$,
\begin{equation}
  \inf_{0\le t\le x_j}(h\circ\pi)(x-te_j)=(h\circ\pi)(x-x_je_j).
  \label{eq:R4-star}
\end{equation}
Write $s=s_1$ and let $B_i=\{x_i>\max_{k\ne i}x_k/s\}$ and, for $i\ne j$,
$P_{ij}=\{x_i>x_j>sx_i,\ x_k<x_j\text{ for }k\ne i,j\}$; up to null sets these open
cones cover the open orthant, and $H_s$ is linear on each of them.  A convex
combination of convex functions that is affine on an open convex set has affine
summands there; so $h$ is linear on the closure of each cone:
$h(x)=\alpha_ix_i+\sum_{k\ne i}\beta_{ik}x_k$ on $\overline{B_i}$ and
$h(x)=a_{ij}x_i+b_{ij}x_j+\gamma_{ij,k}x_k+\gamma_{ij,l}x_l$ on $\overline{P_{ij}}$,
where $\{i,j,k,l\}=\{1,2,3,4\}$.
\begin{itemize}[leftmargin=2em]
  \item Fix $i\ne k$, choose $M>1/s$ and $0<\eps_n<s$ for $n\notin\{i,k\}$, and put
        $x=Me_k+e_i+\sum_{n\notin\{i,k\}}\eps_ne_n$.  The minimum defining $\Dop
        H_s(x)$ is attained by deleting the coordinate $k$, and $x-Me_k\in
        \overline{B_i}$.  For $t=M-\delta$ with $0<\delta<s$, $x-te_k\in B_i$, and
        \eqref{eq:R4-star} gives $\delta\beta_{ik}=h(x-te_k)-h(x-Me_k)\ge0$.  The
        coefficient of $x_k$ in $H_s=\bar h$ on $B_i$ is $0$, and averaging over the
        permutations gives $\sum_{p\ne q}\beta_{pq}=0$; so every $\beta_{ik}=0$.  Put
        $c_i=\alpha_i/(1+s)$; then $h=c_i(1+s)x_i$ on $\overline{B_i}$ and
        $\frac14\sum_ic_i=1$.
  \item Fix distinct $i,j,k,l$, choose $M>1/s$, $s<\lambda<1$, $0<\eps<\lambda$, and
        put $x=Me_k+e_i+\lambda e_j+\eps e_l$.  The minimum defining $\Dop H_s(x)$ is
        attained by deleting $k$, $x-Me_k\in\overline{P_{ij}}$, and $t=M-\delta$ with
        $0<\delta<\lambda$ in \eqref{eq:R4-star} gives $\gamma_{ij,k}\ge0$.
        Averaging gives $\sum\gamma_{ij,k}=0$ over the ordered triples, so all
        $\gamma_{ij,k}=0$, and $h=a_{ij}x_i+b_{ij}x_j$ on $\overline{P_{ij}}$.
  \item Continuity at $e_i+se_j\in\overline{B_i}\cap\overline{P_{ij}}$ gives
        $a_{ij}+sb_{ij}=(1+s)c_i$, and continuity at $e_i+e_j\in\overline{P_{ij}}\cap
        \overline{P_{ji}}$ gives $a_{ij}+b_{ij}=a_{ji}+b_{ji}\eqqcolon2\gamma_{ij}$.
        Eliminating $b_{ij}$, $(1-s)(a_{ij}-b_{ij})=2(1+s)(c_i-\gamma_{ij})$.
        Convexity of $h$ at the midpoint $e_i+e_j$ of $(1+\eps)e_i+(1-\eps)e_j\in
        \overline{P_{ij}}$ and $(1-\eps)e_i+(1+\eps)e_j\in\overline{P_{ji}}$, for
        $0<\eps<(1-s)/2$, gives $a_{ij}-b_{ij}+a_{ji}-b_{ji}\ge0$, hence
        $\gamma_{ij}\le(c_i+c_j)/2$.  Averaging over the permutations gives
        $\sum_{i\ne j}a_{ij}=\sum_{i\ne j}b_{ij}=12$, since $H_s=x_i+x_j$ on
        $P_{ij}$.  Summing over the twelve ordered pairs,
        $12=\sum_{i\ne j}\gamma_{ij}\le3\sum_ic_i=12$, so
        $a_{ij}+b_{ij}=c_i+c_j$ for all $i\ne j$.  For distinct $i,j,k$ the point
        $e_i+e_j+e_k$ lies in $\overline{P_{ij}}\cap\overline{P_{ik}}\cap
        \overline{P_{jk}}$, since $s<1$; continuity gives
        $c_i+c_j=c_i+c_k=c_j+c_k$.  So all $c_i=1$, $\gamma_{ij}=1$ and
        $a_{ij}=b_{ij}=1$, and $h=H_{s_1}$ on the closures of all the cones, which
        cover $\R^4_{\ge0}$.
\end{itemize}
This completes the proof.

\section{A mixed-volume bound for visibility ideals}
\label{sec:mixed}

In this section $d\ge2$ and $K\subset\R^d$ is a nonempty compact convex set,
which need not have interior points.  A compact set $F\subset\R^d$ is a
\emph{$K$-ideal} if $K\subseteq F$ and $[p,x]\subseteq F$ for all $p\in K$ and
$x\in F$; for a convex body $K$ with $0\in\intr K$ this is the notion of
\Cref{sec:ideals}.  We use the mixed volume $V(K_1,\ldots,K_d)$ of nonempty
compact convex sets~\cite[\S5.1]{Schneider}: it is
symmetric and Minkowski-linear in each argument, $V(K,\ldots,K)=\area K$, it is
increasing in each argument with respect to inclusion, and it is continuous in the
Hausdorff metric.  We write $V(K[d-m],L[m])$ for the mixed volume with $d-m$
arguments $K$ and $m$ arguments $L$.  Moreover
$V(K[d-1],L)=\frac1d\int h_L\,dS_{d-1}(K,\cdot)$, where $S_{d-1}(K,\cdot)$ is the
surface area measure of $K$~\cite[Theorem~5.1.7 and \S4.2]{Schneider}.  If
$K$ is a polytope with nonempty interior, with facets $G_j$, outer unit normals
$u_j$ and $(d-1)$-volumes $A_j$, then $S_{d-1}(K,\cdot)=\sum_jA_j\delta_{u_j}$; if
$\dim K=d-1$, $K$ lies in a hyperplane with unit normal $u$ and has
$(d-1)$-volume $A$, then $S_{d-1}(K,\cdot)=A(\delta_u+\delta_{-u})$; and if
$\dim K\le d-2$, then $S_{d-1}(K,\cdot)=0$.  Finally we use the
Aleksandrov--Fenchel inequality~\cite[Theorem~7.3.1]{Schneider}.  When $F$ is convex, $F=\conv F$, and the inequality of the
next theorem reduces to the monotonicity $V(K[d-1],F)\le V(F[d])=\area F$ of mixed
volumes~\cite[\S5.1]{Schneider}.

\begin{theorem}[A mixed-volume bound]
\label{thm:mixed-one}
Let $d\ge2$, let $K\subset\R^d$ be a nonempty compact convex set, and let $F$ be a
compact $K$-ideal, with convex hull $C=\conv F$.  Then
\[
  V(K[d-1],C)\le\area F .
\]
Moreover, when $K$ is a convex polytope with nonempty interior and irredundant
facet description $K=\bigcap_{j=1}^M\{x:u_j\cdot x\le h_j\}$, with unit outer
normals $u_j$ and facets $G_j=K\cap\{u_j\cdot x=h_j\}$, put
$J=\{j:h_C(u_j)>h_j\}$ and choose for each $j\in J$ a point $p_j\in F$ with
$u_j\cdot p_j=h_C(u_j)$.  Then the pyramids $P_j=\conv(G_j\cup\{p_j\})$ lie in $F$,
their interiors are pairwise disjoint and disjoint from $K$, and
\[
  \area F-V(K[d-1],C)=\Bigl\lvert F\setminus\Bigl(K\cup\bigcup_{j\in J}P_j\Bigr)
  \Bigr\rvert\ge0 .
\]
\end{theorem}

\begin{proof}
Since $F$ is compact, so is $C$.  For a point $p$ of $F$ and a convex set
$G\subseteq K$, $\conv(G\cup\{p\})=\bigcup_{g\in G}[g,p]$ lies in $F$, because $F$
is a $K$-ideal.

\emph{Case $\dim K\le d-2$.}  Then $S_{d-1}(K,\cdot)=0$ and
$V(K[d-1],C)=0\le\area F$.

\emph{Case $\dim K=d-1$.}  Let $K\subset H=\{u\cdot x=h_0\}$ with $\lvert
u\rvert=1$, and let $A>0$ be its $(d-1)$-volume.  Then
\[
  V(K[d-1],C)=\frac Ad\bigl(h_C(u)+h_C(-u)\bigr)=\frac Ad\bigl((h_C(u)-h_0)
  +(h_C(-u)+h_0)\bigr).
\]
Choose $p_\pm\in F$ with $u\cdot p_+=h_C(u)\ge h_0$ and $-u\cdot p_-=h_C(-u)\ge
-h_0$.  The pyramids $\conv(K\cup\{p_+\})\subseteq\{u\cdot x\ge h_0\}$ and
$\conv(K\cup\{p_-\})\subseteq\{u\cdot x\le h_0\}$ lie in $F$, meet only in the null
set $H$, and have volumes $\frac Ad(h_C(u)-h_0)$ and $\frac Ad(h_C(-u)+h_0)$.  So
$\area F\ge V(K[d-1],C)$.

\emph{Case of a polytope with nonempty interior.}  With the notation of the
statement, the $u_j$ are pairwise distinct, $A_j$ denotes the $(d-1)$-volume of
$G_j$, and $h_C(u_j)\ge h_K(u_j)=h_j$, because $K\subseteq F\subseteq C$.  For
$j\in J$, compactness of $F$ gives $p_j$, and $P_j\subseteq F$.  Since
$u_j\cdot p_j>h_j$, $P_j$ is a pyramid of height $h_C(u_j)-h_j$ and volume
$\frac1dA_j(h_C(u_j)-h_j)$, and its interior is
$\{(1-\lambda)g+\lambda p_j:g\in\operatorname{relint}G_j,\ 0<\lambda<1\}$.  For
$i\in J$ put $n_i(x)=(u_i\cdot x-h_i)/(h_C(u_i)-h_i)$.  We claim that for $j\in J$
and $q\in\intr P_j$, $n_j(q)>0$ and $n_i(q)<n_j(q)$ for every $i\in J$, $i\ne j$.
Write $q=(1-\lambda)g+\lambda p_j$ with $g\in\operatorname{relint}G_j$ and
$0<\lambda<1$.  Then $u_j\cdot q-h_j=\lambda(h_C(u_j)-h_j)$, so $n_j(q)=\lambda>0$.
For $i\ne j$, $u_i\cdot g\le h_i$; if equality held, then since $g$ is a relative
interior point of $G_j$, $u_i\cdot v=h_i$ for every $v\in G_j$, so the hyperplanes
$\{u_i\cdot x=h_i\}$ and $\{u_j\cdot x=h_j\}$ would coincide, and as $\intr K$ lies
strictly on the negative side of both, $u_i=u_j$, which is excluded.  So
$u_i\cdot g<h_i$, while $u_i\cdot p_j\le h_C(u_i)$, and
\[
  u_i\cdot q-h_i=(1-\lambda)(u_i\cdot g-h_i)+\lambda(u_i\cdot p_j-h_i)
  <\lambda(h_C(u_i)-h_i),
\]
that is, $n_i(q)<\lambda$.  This proves the claim.  The open sets
\[
  W_j=\Bigl\{x:n_j(x)>\max\bigl(0,\max_{i\in J\setminus\{j\}}n_i(x)\bigr)\Bigr\}
\]
are pairwise disjoint and disjoint from $K$, on which every $n_i\le0$; and $\intr P_j\subseteq W_j$.  So
$K$ and the sets $\intr P_j$ are pairwise disjoint subsets of $F$.  The boundaries
$\partial P_j$ are null, and
\[
  \area K+\sum_{j\in J}\area{P_j}=\frac1d\sum_{j=1}^MA_jh_j+\frac1d\sum_{j\in J}
  A_j\bigl(h_C(u_j)-h_j\bigr)=\frac1d\sum_{j=1}^MA_jh_C(u_j)=V(K[d-1],C),
\]
since $h_C(u_j)=h_j$ for $j\notin J$; here $\area K=\frac1d\sum_jA_jh_j$ is the
case $L=K$ of the formula for $V(K[d-1],L)$.  This gives the identity, and the
inequality for such $K$.

\emph{General $K$ with nonempty interior.}  Choose convex polytopes $K_n\subseteq K$
with nonempty interior converging to $K$ in the Hausdorff metric, for instance the
convex hulls of finite $1/n$-nets of $K$ together with a fixed simplex in $K$.
Since $K_n\subseteq K$, $F$ is a $K_n$-ideal, so $V(K_n[d-1],C)\le\area F$, and
continuity of mixed volumes gives $V(K[d-1],C)\le\area F$.
\end{proof}

For $t\ge1$ and $1\le m\le d$ let
\[
  M_{d,m}(t)=\sup\frac{V(K[d-m],(\conv F)[m])}{\area K},
\]
the supremum over convex bodies $K\subset\R^d$ with $\area K>0$ and compact
$K$-ideals $F$ with $\area F=t\area K$,
so that $M_{d,d}$ is the function $M_d$ of \Cref{sec:local} for $t>1$.

\begin{corollary}[The mixed-volume hierarchy]
\label{cor:mixed-hierarchy}
For every $d\ge2$, every convex body $K\subset\R^d$ with $k=\area K>0$, every
compact $K$-ideal $F$, with $f=\area F$, $C=\conv F$ and $c=\area C$, and every
$1\le m\le d$,
\[
  k^{m-1}V(K[d-m],C[m])\le V(K[d-1],C)^m\le f^m .
\]
In particular $M_{d,1}(t)=t$ for all $t\ge1$, $M_{d,m}(t)\le t^m$ for all $1\le m\le
d$, and
\[
  k^{d-1}c\le f^d,\qquad\text{equivalently}\qquad\frac ck\le\Bigl(\frac fk\Bigr)^d .
\]
\end{corollary}

For $d=2$ the last inequality, with $K$ the kernel of a simple polygon, is
Nakano's inequality between Sibley's guard-point and exterior
ratios~\cite[Theorem~1(i)]{Nakano}, and for $d=2$ the proof below has the same
two steps as his.  For a simple polygon $F$ with kernel $K$, his Lemmas~2
and~3~\cite{Nakano} give $2V(K,\conv F)\le2\area F$, which is the case of
\Cref{thm:mixed-one} with $d=2$, $F$ a simple polygon and $K$ its kernel; his
planar Wulff inequality is the case $d=2$ of the Aleksandrov--Fenchel step below.

\begin{proof}
Put $V_j=V(K[d-j],C[j])$ for $0\le j\le d$.  The Aleksandrov--Fenchel inequality,
applied with the arguments $K$ and $C$ and the remaining arguments $d-j-1$ copies of
$K$ and $j-1$ copies of $C$, gives $V_j^2\ge V_{j-1}V_{j+1}$ for $1\le j\le d-1$.
By monotonicity, $V_j\ge V_0=k>0$, since $K\subseteq C$.  So the ratios
$V_j/V_{j-1}$ are positive and nonincreasing in $j$, and
\[
  \frac{V_m}{V_0}=\prod_{j=1}^m\frac{V_j}{V_{j-1}}\le\Bigl(\frac{V_1}{V_0}\Bigr)^m .
\]
Multiplying by $k^m$ and using \Cref{thm:mixed-one}, $k^{m-1}V_m\le V_1^m\le f^m$.
Dividing by $k^m$ gives $M_{d,m}(t)\le t^m$, and $m=d$ gives $k^{d-1}c\le f^d$.

For $M_{d,1}(t)\ge t$, let $K$ be a convex polytope with nonempty interior and the
notation of \Cref{thm:mixed-one}, let $q$ be a relative interior point of $G_1$, and
put $p_\lambda=q+\lambda u_1$ and $F_\lambda=\conv(K\cup\{p_\lambda\})$ for
$\lambda\ge0$.  Then $F_\lambda$ is convex, hence a $K$-ideal with $\conv
F_\lambda=F_\lambda$.  Let $J=\{j:u_j\cdot p_\lambda>h_j\}$; for $j\in J$,
$h_{F_\lambda}(u_j)=u_j\cdot p_\lambda$, so $p_j=p_\lambda$ is admissible in
\Cref{thm:mixed-one}.  Every $x\in F_\lambda\setminus K$ lies in some $P_j$, $j\in
J$: write $x=(1-\nu)y+\nu p_\lambda$ with $y\in K$, and let $g$ be the last point of
the segment $[y,p_\lambda]$ in $K$; then $x\in[g,p_\lambda]$, $g\ne p_\lambda$, and
some facet inequality is attained at $g$ and violated just beyond $g$, say
$u_j\cdot g=h_j<u_j\cdot p_\lambda$, so $j\in J$, $g\in G_j$ and $x\in P_j$.  By the
identity of \Cref{thm:mixed-one}, $V(K[d-1],F_\lambda)=\area{F_\lambda}$.  The
volume $\area{F_\lambda}$ is continuous in $\lambda$, equals $\area K$ at
$\lambda=0$, and is at least $\area{\conv(G_1\cup\{p_\lambda\})}=A_1\lambda/d$; so
every $t\ge1$ is the ratio $\area{F_\lambda}/\area K$ for some $\lambda$, and then
$V(K[d-1],\conv F_\lambda)/\area K=t$.
\end{proof}

For $m=2$, \Cref{thm:mixjoin} improves the bound $M_{d,2}(t)\le t^2$ of \Cref{cor:mixed-hierarchy} to
$M_{d,2}(t)\le\frac12t(t+1)$, and \Cref{thm:mixjoin-diagram} shows that this is attained for every $t\ge1$.

\section{A kernel--hull inequality over local fields}
\label{sec:padic}

Let $\mathbb L$ be a non-archimedean local field, with ring of integers $\Oo$,
uniformizer $\varpi$ and residue field $\Oo/\varpi\Oo$ with $q\ge2$ elements, and let
$\mu$ be a Haar measure on $\mathbb L^d$, $d\ge2$.  A \emph{lattice} is an
$\Oo$-submodule of $\mathbb L^d$ that is free of rank $d$ and spans $\mathbb L^d$;
lattices are compact and open.  For a lattice $K$, a \emph{$K$-ideal} is a compact
set $F\supseteq K$ such that $u+ax\in F$ for all $u\in K$, $x\in F$ and $a\in\Oo$.
Its \emph{hull} $C(F)$ is the smallest lattice containing $F$, and its
\emph{kernel} is $K(F)=\{p\in F:ap+x\in F\text{ for all }a\in\Oo,\ x\in F\}$.  For
a finite $\Oo$-module $M$ we write $\lvert M\rvert$ for its number of elements.  By
the structure theorem for finitely generated modules over a principal ideal
domain~\cite[Chapter~III, \S7]{Lang}, a finite $\Oo$-module $M$ is isomorphic to $\bigoplus_{j=1}^r\Oo/
\varpi^{e_j}\Oo$ with $e_1\ge\cdots\ge e_r\ge1$, and the exponents $e_j$ are
determined by $M$; we call $q^{e_1},\ldots,q^{e_r}$ the orders of the invariant
factors of $M$, so that $\lvert M\rvert=q^{e_1+\cdots+e_r}$, and $r=\dim_{\Oo/
\varpi}(M/\varpi M)$.

\begin{lemma}[Lattice ideals]
\label{lem:padic-basic}
Let $K$ be a lattice and $F$ a $K$-ideal.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $F$ is a finite union of cosets of $K$; $F/K$ is a finite subset of the
        $\Oo$-module $\mathbb L^d/K$ that contains $0$ and is stable under
        multiplication by $\Oo$; and $F=\bigcup_{x\in F}(K+\Oo x)$.
  \item $C(F)=K+\sum_{x\in F}\Oo x$, and $C(F)/K$ is the $\Oo$-submodule of
        $\mathbb L^d/K$ generated by $F/K$; it is generated by at most $d$
        elements.
  \item $K(F)$ is a lattice containing $K$, and $F$ is a $K(F)$-ideal.
  \item $\mu(F)=\lvert F/K\rvert\,\mu(K)$ and $\mu(C(F))=\lvert C(F)/K\rvert\,\mu(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Taking $a=1$ gives $K+F=F$, so $F$ is a union of cosets of the open subgroup
$K$, finitely many by compactness.  Taking $u=0$ gives $\Oo F\subseteq F$, and
$0\in K\subseteq F$.  Each $x\in F$ lies in $K+\Oo x\subseteq F$.  (ii) Let
$x_1,\ldots,x_n$ represent $F/K$.  Then $M=K+\sum_i\Oo x_i=K+\sum_{x\in F}\Oo x$ is
a finitely generated torsion-free $\Oo$-module containing $K$, hence free of rank
$d$, that is, a lattice; it contains $F$, and every $\Oo$-submodule containing $F$
contains it.  So $C(F)=M$, and $M/K$ is generated by the classes of the $x_i$.  As
$M\cong\Oo^d$, its quotient $M/K$ is generated by $d$ elements.  (iii) $K\subseteq
K(F)$, because $ap\in K$ and $K+F=F$ for $p\in K$.  For $p_1,p_2\in K(F)$,
$a,b,c\in\Oo$ and $x\in F$, $c(ap_1+bp_2)+x=(ca)p_1+((cb)p_2+x)\in F$, and the case
$c=1$, $x=0$ gives $ap_1+bp_2\in F$; so $K(F)$ is an $\Oo$-submodule.  It contains
$K$ and is contained in the finite union of cosets $F$, so it is $K$ plus finitely
many elements, hence a lattice as in (ii).  For $u\in K(F)$, $x\in F$ and $a\in\Oo$,
$ax\in F$ and $u+ax\in F$ by the definition of $K(F)$.  (iv) The cosets of $K$ are
disjoint translates of $K$.
\end{proof}

So everything below applies to every lattice $K$ for which $F$ is a $K$-ideal, in
particular to $K=K(F)$.  Moreover $K(F)$ is the largest such lattice: if $F$ is a
$K'$-ideal and $p\in K'$, then $p\in F$ and $ap\in K'$, so $ap+x\in F$ for all
$a\in\Oo$ and $x\in F$, and $p\in K(F)$.  For a lattice $K$ and a $K$-ideal $F$ write $k=\mu(K)$,
$f=\mu(F)$, $C=C(F)$ and $c=\mu(C)$.  For integers $d\ge2$, $q\ge2$ and real $t\ge1$
put
\[
  \Psi_{q,d}(t)=\max\Bigl\{\prod_{j=1}^dq^{c_j}:c_1,\ldots,c_d\in\mathbb Z_{\ge0},\
  \sum_{j=1}^d(q^{c_j}-1)\le t-1\Bigr\}.
\]

\begin{lemma}[The step function]
\label{lem:psi}
For real $t\ge1$ let $a\in\mathbb Z_{\ge0}$ and $s\in\{0,1,\ldots,d-1\}$ be the
unique integers with
\[
  d(q^a-1)+s(q^{a+1}-q^a)\le t-1<d(q^a-1)+(s+1)(q^{a+1}-q^a).
\]
Then $\Psi_{q,d}(t)=q^{da+s}$, and at every jump point
$t_{a,s}=1+s(q^{a+1}-1)+(d-s)(q^a-1)$ the maximizers $(c_1,\ldots,c_d)$ are,
up to permutation, exactly $(a+1,\ldots,a+1,a,\ldots,a)$ with $s$ entries $a+1$
and $d-s$ entries $a$.  Moreover $\Psi_{q,d}(t)\le((t+d-1)/d)^d$, with equality if
and only if $s=0$ and $t=t_{a,0}=dq^a-(d-1)$.
\end{lemma}

\begin{proof}
The intervals in the statement partition $[0,\infty)$, since
$d(q^a-1)+d(q^{a+1}-q^a)=d(q^{a+1}-1)$.  If $c_i-c_j\ge2$, replacing $(c_i,c_j)$ by
$(c_i-1,c_j+1)$ keeps $\sum c_k$, hence $\prod q^{c_k}$, and strictly decreases
$\sum(q^{c_k}-1)$, because $(q^{c_i}+q^{c_j})-(q^{c_i-1}+q^{c_j+1})=(q-1)(q^{c_i-1}
-q^{c_j})>0$.  So for a fixed sum $S=\sum c_j=da'+s'$, $0\le s'<d$, the unique
minimizer of $\sum(q^{c_j}-1)$ up to permutation is the balanced tuple with $s'$
entries $a'+1$ and $d-s'$ entries $a'$, of cost $t_{a',s'}-1=d(q^{a'}-1)+s'(q^{a'+1}
-q^{a'})$, which is strictly increasing in $S$.  Hence the largest admissible $S$
is $da+s$, $\Psi_{q,d}(t)=q^{da+s}$, and the maximizers at $t=t_{a,s}$ are as
stated.  Finally, by the inequality of arithmetic and geometric means,
$\prod q^{c_j}\le(\frac1d\sum q^{c_j})^d\le((t+d-1)/d)^d$, with equality if and only
if all $c_j$ are equal and $\sum(q^{c_j}-1)=t-1$, that is, $s=0$ and $t=t_{a,0}$.
\end{proof}

\begin{theorem}[Kernel--hull inequality over a local field]
\label{thm:padic}
Let $K$ be a lattice and $F$ a $K$-ideal, with $k,f,C,c$ as above.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Four-term identity.}  Let $r=\dim_{\Oo/\varpi}\bigl((C/K)/\varpi(C/K)
        \bigr)\in\{0,1,\ldots,d\}$.  There are $v_1,\ldots,v_r\in F$ such that the
        cyclic submodules $M_j=\Oo\bar v_j$ of $C/K$, where $\bar v_j$ is the class
        of $v_j$, generate $C/K$.  For any such $v_1,\ldots,v_r$ put $N_0=0$,
        $N_j=M_1+\cdots+M_j$, $I_j=M_j\cap N_{j-1}$, $X_j=\lvert M_j\rvert$,
        $Z_j=\lvert I_j\rvert$, $Y_j=\lvert N_j/N_{j-1}\rvert=X_j/Z_j$, and
        $F_0=\bigcup_{j=1}^r(K+\Oo v_j)\subseteq F$.  Then $Y_j=q^{c_j}$ with
        integers $c_j\ge1$ for $j\le r$; put $Y_j=1$ and $c_j=0$ for $r<j\le d$.  Then
        $c/k=\prod_{j=1}^dY_j$, and
        \[
          \begin{aligned}
          \Bigl(\frac fk+d-1\Bigr)-d\Bigl(\frac ck\Bigr)^{1/d}
          ={}&\frac{\mu(F\setminus F_0)}k+\sum_{j=2}^r\Bigl\lvert M_j\cap\Bigl(N_{j-1}
          \setminus\bigcup_{\ell<j}M_\ell\Bigr)\Bigr\rvert\\
          &+\sum_{j=2}^r(Z_j-1)(Y_j-1)
          +\Bigl(\sum_{j=1}^dY_j-d\prod_{j=1}^dY_j^{1/d}\Bigr),
          \end{aligned}
        \]
        in which all four terms are nonnegative.
  \item \emph{Bounds.}  $f/k\ge1+\sum_{j=1}^d(q^{c_j}-1)$, and
        \[
          \frac ck\le\Psi_{q,d}\Bigl(\frac fk\Bigr)\le\Bigl(\frac{f/k+d-1}d\Bigr)^d .
        \]
  \item \emph{Equality.}
        \begin{itemize}[leftmargin=1.2em]
          \item $c/k=((f/k+d-1)/d)^d$ if and only if there is an integer $a\ge0$ with
                $C=\varpi^{-a}K$ and $F=\bigcup_{j=1}^d(K+\Oo w_j)$ for some
                $w_1,\ldots,w_d$ such that $\varpi^aw_1,\ldots,\varpi^aw_d$ is an
                $\Oo$-basis of $K$ (for $a=0$ this means $F=K$).  Then
                $f/k=dq^a-(d-1)$ and $c/k=q^{da}$.
          \item At every jump point $f/k=t_{a,s}$ \textup($a\ge0$, $0\le s\le
                d-1$\textup), $c/k=\Psi_{q,d}(t_{a,s})=q^{da+s}$ if and only if
                $F=\bigcup_{j=1}^{r}(K+\Oo w_j)$ with $C/K=\bigoplus_{j=1}^r\Oo\bar
                w_j$, $s$ summands of order $q^{a+1}$ and $r-s$ of order $q^a$, where
                $r=d$ if $a\ge1$ and $r=s$ if $a=0$.
          \item Off the jump points, equality does not force a direct sum of this
                kind.  Let $q=2$ and $d=2$, let $K=\Oo^2$ and
                $C=\varpi^{-2}\Oo\oplus\varpi^{-1}\Oo$, identify $C/K$ with
                $\Oo/\varpi^2\oplus\Oo/\varpi$ \textup(for $\mathbb L=\mathbb Q_2$ this
                is $\mathbb Z/4\oplus\mathbb Z/2$\textup), and let $F\supseteq K$ be
                the union of the cosets of $K$ whose classes lie in $M_1\cup M_2$,
                where $M_1$ and $M_2$ are generated by $(1,0)$ and $(1,1)$.  Then $F$
                is a $K$-ideal with $C(F)=C$, $f/k=6$, which lies strictly between the
                jump points $t_{1,1}=5$ and $t_{2,0}=7$, and $c/k=8=\Psi_{2,2}(6)$;
                for this choice $Z_2=2$; and $F$ contains no cosets $K+\Oo w_1$,
                $K+\Oo w_2$ with $C/K=\Oo\bar w_1\oplus\Oo\bar w_2$, since $(\varpi,0)$
                is the only nonzero element of $F/K$ annihilated by $\varpi$ and it lies
                in every cyclic submodule of order $4$ contained in $F/K$.
        \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By \Cref{lem:padic-basic}(ii), $C/K$ is a finite $\Oo$-module generated by the
finitely many cyclic submodules $\Oo\bar x$, $x\in F$, so their images span the
$\Oo/\varpi$-vector space $V=(C/K)/\varpi(C/K)$, of dimension $r\le d$.  Choose
$v_1,\ldots,v_r\in F$ whose images form a basis of $V$; then $N_r+\varpi(C/K)=
C/K$, so $\varpi\bigl((C/K)/N_r\bigr)=(C/K)/N_r$, and since $\varpi^R(C/K)=0$ for
some $R$, $N_r=C/K$.  Conversely, if the $M_j$ generate $C/K$, the images of the
$v_j$ span $V$, and being $r$ vectors they form a basis.  For each $j$,
$N_j/N_{j-1}\cong M_j/I_j$, so $Y_j=X_j/Z_j$ and $c/k=\lvert C/K\rvert=\prod_jY_j$
by \Cref{lem:padic-basic}(iv).  The class $\bar v_j$ is not in $N_{j-1}$, since its
image in $V$ is not in the span of the images of $\bar v_1,\ldots,\bar v_{j-1}$; so
$I_j$ is a proper submodule of the cyclic module $M_j\cong\Oo/\varpi^e$, and
$Y_j=[M_j:I_j]=q^{c_j}$ with $c_j\ge1$.  Also $I_1=0$ and $Z_1=1$.

Put $A_1=M_1\setminus\{0\}$ and $A_j=M_j\setminus\bigcup_{\ell<j}M_\ell$ for $j\ge2$;
these sets partition $(F_0/K)\setminus\{0\}$, and $\lvert A_1\rvert=X_1-1=X_1-Z_1$.
For $j\ge2$, $\bigcup_{\ell<j}M_\ell\subseteq N_{j-1}$, so $M_j\setminus I_j=
M_j\setminus N_{j-1}\subseteq A_j$, with complement $M_j\cap(N_{j-1}\setminus
\bigcup_{\ell<j}M_\ell)$ in $A_j$.  Hence, by \Cref{lem:padic-basic}(iv),
\[
  \frac fk-1=\frac{\mu(F\setminus F_0)}k+\sum_{j=1}^r\lvert A_j\rvert
  =\frac{\mu(F\setminus F_0)}k+\sum_{j=2}^r\Bigl\lvert M_j\cap\Bigl(N_{j-1}\setminus
  \bigcup_{\ell<j}M_\ell\Bigr)\Bigr\rvert+\sum_{j=1}^r(X_j-Z_j).
\]
Since $X_j-Z_j=Z_j(Y_j-1)=(Y_j-1)+(Z_j-1)(Y_j-1)$, $Z_1=1$, and $Y_j-1=0$ for $j>r$,
adding $d-d(c/k)^{1/d}$ gives the identity.  The first three terms are nonnegative
by construction, and the fourth by the inequality of arithmetic and geometric means.

(2) By the identity of (1) without its fourth term, $\sum_{j=1}^d(Y_j-1)\le f/k-1$,
which is the first claim, while $c/k=\prod q^{c_j}$; so $c/k\le\Psi_{q,d}(f/k)$ by
definition, and \Cref{lem:psi} gives the last inequality.

(3) If $c/k=((f/k+d-1)/d)^d$, then both inequalities in (2) are equalities, so by
\Cref{lem:psi} $f/k=dq^a-(d-1)$ and $c/k=q^{da}$ for some $a\ge0$; the left side of
the identity in (1) vanishes, so all four terms vanish, and the vanishing of the
fourth makes all $Y_j$ equal, to $q^a$.  If $a=0$, then $c=k$, so $C=K$ and $F=K$.
If $a\ge1$, then $r=d$; the third term gives $Z_j=1$ for $j\ge2$, so $I_j=0$ and
$C/K=\bigoplus_jM_j$ with $\lvert M_j\rvert=q^a$; hence $C/K\cong(\Oo/\varpi^a)^d$,
$\varpi^aC\subseteq K$, and as $[C:K]=q^{da}=[\varpi^{-a}K:K]$, $C=\varpi^{-a}K$.
The elements $\varpi^av_j\in K$ have classes generating $K/\varpi^aK\cong C/K$ under
multiplication by $\varpi^a$, hence generating $K/\varpi K$, so by Nakayama's lemma
they generate $K$ and form a basis.  The first term gives $\mu(F\setminus F_0)=0$;
$F\setminus F_0$ is open, so $F=F_0$, and $w_j=v_j$ will do.  Conversely, for such
$F$ the submodules $\Oo\bar w_j$ meet pairwise in $0$, so $f/k=1+d(q^a-1)$ and
$c/k=q^{da}$.

At a jump point, equality $c/k=q^{da+s}$ makes $(c_1,\ldots,c_d)$ a maximizer in the
definition of $\Psi_{q,d}(t_{a,s})$, so by \Cref{lem:psi} it is a permutation of the
balanced tuple and $\sum_j(Y_j-1)=t_{a,s}-1=f/k-1$.  By the displayed formula for
$f/k-1$ in the proof of (1), the first three terms of the identity vanish: $F=F_0$,
$Z_j=1$ for $2\le j\le r$, and $C/K=\bigoplus_{j\le r}M_j$ with $\lvert
M_j\rvert=Y_j$.  If $a\ge1$ all $c_j\ge1$, so $r=d$; if $a=0$ the tuple has $s$ entries
$1$, so $r=s$.  Conversely such an $F$ has $f/k=1+\sum_j(\lvert\Oo\bar w_j\rvert-1)=
t_{a,s}$ and $c/k=q^{da+s}$.

For the example, $M_1=\{(x,0)\}$ and $M_2=\{(x,\bar x)\}$, $x\in\Oo/\varpi^2$, are
cyclic of order $4$ and meet in $\{(x,0):x\in\varpi\Oo/\varpi^2\}$, of order $2$; so
$\lvert M_1\cup M_2\rvert=6$, $M_1+M_2=C/K$ has order $8$, and $M_1\cup M_2$ is
stable under $\Oo$.  So $F$ is a $K$-ideal with $C(F)=C$, $f/k=6$ and $c/k=8$;
$t_{1,1}=1+3+1=5$, $t_{2,0}=1+2\cdot3=7$, and $\Psi_{2,2}(6)=8$ by \Cref{lem:psi}.
With $v_1=(1,0)$, $v_2=(1,1)$, $Z_2=\lvert M_1\cap M_2\rvert=2$.  A nonzero element of
$M_1\cup M_2$ annihilated by $\varpi$ is $(x,\bar x)$ or $(x,0)$ with
$x\in\varpi\Oo/\varpi^2$, so it is $(\varpi,0)$.  A direct sum $C/K=\Oo\bar
w_1\oplus\Oo\bar w_2$ with $\bar w_1,\bar w_2\in F/K$ needs a summand of order $2$,
generated by a nonzero element annihilated by $\varpi$, that is, by $(\varpi,0)$; and
the other summand, of order $4$, is generated by an element $(x,y)$ with $x$ a unit,
whose multiple $\varpi(x,y)=(\varpi x,0)$ equals $(\varpi,0)$, as
$\varpi\Oo/\varpi^2$ has a single nonzero element.  So the sum is not direct.
\end{proof}

\begin{proposition}[Invariant factors]
\label{prop:padic-invariant}
Let $K$ be a lattice, $F$ a $K$-ideal and $C=C(F)$, and let $q^{e_1}\ge\cdots\ge
q^{e_r}$ be the orders of the invariant factors of $C/K$.  Then $r\le d$,
$c/k=q^{e_1+\cdots+e_r}$, and
\[
  \frac fk\ge1+\sum_{j=1}^r\bigl(q^{e_j}-1\bigr).
\]
In particular $c/k\le\Psi_{q,d}(f/k)$.
\end{proposition}

In \Cref{thm:padic} the exponents $c_j$ are attached to the chosen elements
$v_1,\ldots,v_r$; the bound of \Cref{prop:padic-invariant} is stated in terms of the
module $C/K$ alone.

\begin{proof}
By \Cref{lem:padic-basic}, $r\le d$, $c/k=\lvert C/K\rvert$, and $f/k=\lvert S\rvert$
for $S=F/K$, a subset of the finite $\Oo$-module $M=C/K$ that contains $0$, is
stable under $\Oo$, and generates $M$.  It suffices to show, for every finite
$\Oo$-module $M$ with invariant factors of orders $q^{e_1}\ge\cdots\ge q^{e_r}$ and
every such $S\subseteq M$, that $\lvert S\rvert\ge1+\sum_j(q^{e_j}-1)$.  We induct on
$\lvert M\rvert$; for $M=0$, $\lvert S\rvert\ge1$.  Let $M\ne0$, so that
$\varpi^{e_1}M=0\ne\varpi^{e_1-1}M$.  If $\varpi^{e_1-1}x=0$ for all $x\in S$, then
$\varpi^{e_1-1}M=0$, because $S$ generates $M$; so there is $x\in S$ with
$\varpi^{e_1-1}x\ne0$, and $\Oo x\cong\Oo/\varpi^{e_1}$ has $q^{e_1}$ elements and
lies in $S$.  The ring $R=\Oo/\varpi^{e_1}$ is self-injective: its ideals are
$\varpi^iR$, and a homomorphism $\phi:\varpi^iR\to R$ is determined by
$y=\phi(\varpi^i)$, which satisfies $\varpi^{e_1-i}y=0$, so $y=\varpi^iz$ and $\phi$ is
multiplication by $z$; by Baer's criterion $R$ is injective as an $R$-module.  So
the inclusion of the free $R$-module $\Oo x$ into the $R$-module $M$ splits,
$M=\Oo x\oplus M'$, and by uniqueness of the invariant factors $M'\cong M/\Oo x$ has
invariant factors of orders $q^{e_2},\ldots,q^{e_r}$.  Let $\pi:M\to M/\Oo x$.  The set
$\pi(S)$ contains $0$, is stable under $\Oo$ and generates $M/\Oo x$; each of its
nonzero elements has a preimage in $S$, which lies outside $\Oo x$, and distinct
elements have distinct preimages.  So $\lvert S\rvert\ge\lvert\Oo x\rvert+\lvert
\pi(S)\rvert-1$, and by induction
\[
  \lvert S\rvert\ge q^{e_1}+\sum_{j=2}^r\bigl(q^{e_j}-1\bigr)=1+\sum_{j=1}^r\bigl(
  q^{e_j}-1\bigr).
\]
The last claim follows from the definition of $\Psi_{q,d}$ with $c_j=e_j$ for $j\le r$
and $c_j=0$ for $r<j\le d$.
\end{proof}

\section{Kernel--hull inequalities in higher dimensions}
\label{sec:higher}

For a compact set $F\subset\R^d$ with kernel $K(F)$ write $f=\area F$,
$k=\area{K(F)}$ and $c=\area{\conv F}$, or $k=\area K$ for a prescribed convex
$K\subseteq K(F)$.  For a simple polygonal region, \eqref{eq:C1} reads
$2kc\le f(f+k)$, that is,
$c/k\le t(t+1)/2$ with $t=f/k$.  Its analogue in $\R^d$ with the rising factorial
is
\[
  \mathrm{RF}_d:\qquad d!\,k^{d-1}c\le\prod_{j=0}^{d-1}(f+jk),\qquad\text{that
  is,}\qquad \frac ck\le F_d(t)\defeq\frac1{d!}\prod_{j=0}^{d-1}(t+j) .
\]
Let $\sigma(x)=\sum_ix_i$, let $\mathbf\Delta_d=\{x\in\R^d_{\ge0}:\sigma(x)\le1\}$
be the simplex with vertices $e_0=0,e_1,\ldots,e_d$, of volume $1/d!$, and for
$x\in\R^d_{\ge0}$ let $x_{(1)}\ge\cdots\ge x_{(d)}$ be its coordinates in
decreasing order.  For a continuous, convex, positively homogeneous, nonnegative
$h$ on $\R^d_{\ge0}$ and $s>0$ put
\[
  K_s(h)=\{x\in\R^d_{\ge0}:\sigma(x)+s\,h(x)\le1\},\qquad
  F_s(h)=U\bigl(K_s(h),\{e_0,e_1,\ldots,e_d\}\bigr).
\]
We say that a symmetric $h$ depends only on the top $d-1$ coordinates if
$h(x)=h(x_{(1)},\ldots,x_{(d-1)},0)$ for all $x$.

\begin{lemma}[Simplex charts]
\label{lem:chart}
Let $d\ge2$, $s>0$, and let $h:\R^d_{\ge0}\to[0,\infty)$ be continuous, convex
and positively homogeneous.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $K_s(h)$ is a compact convex body contained in $\mathbf\Delta_d$ with
        nonempty interior, and translating an interior point of $K_s(h)$ to $0$
        places $0\in\intr K_s(h)$.
  \item $F_s(h)=\{x\in\R^d_{\ge0}:\sigma(x)+s\,\Dop h(x)\le1\}$, where $\Dop
        h(x)=\min_i\inf_{0\le\tau\le x_i}h(x-\tau e_i)$, and $\conv
        F_s(h)=\mathbf\Delta_d$, with volume $c=1/d!$.
  \item If $h$ is symmetric, coordinatewise nondecreasing, and depends only on the
        top $d-1$ coordinates \textup(in particular every
        $S_m(x)=\sum_{j=1}^mx_{(j)}$ with $1\le m\le d-1$, and every
        $H_\tau(x)=\max\{(1+\tau)x_{(1)},x_{(1)}+x_{(2)}\}$ with $\tau\in[0,1]$ and
        $d\ge3$\textup), then $\Dop h(x)=h(x_{(2)},\ldots,x_{(d)},0)$ on
        $\R^d_{\ge0}$, and the kernel satisfies $K(F_s(h))=K_s(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $K_s(h)$ is closed and convex because $h$ is continuous and convex, and
$K_s(h)\subseteq\mathbf\Delta_d$ because $sh\ge0$; so it is compact.  Choose
$\delta\in(0,1)$ with $1-\delta>s\,h(\delta/d,\ldots,\delta/d)$; by continuity the
point $(\delta/d,\ldots,\delta/d)$ is an interior point.

(2) Since $0\in K_s(h)$, $\conv(K_s(h)\cup\{e_0\})=K_s(h)$, which is the case
$\tau=0$ below.  For $1\le i\le d$, $y\in\R^d_{\ge0}$ lies in
$\conv(K_s(h)\cup\{e_i\})$ if and only if $y=(1-\tau)u+\tau e_i$ with $\tau\in[0,1]$
and $u\in K_s(h)$; necessarily $\tau\le y_i$, as $u_i\ge0$.  If $\tau=1$ then
$y=e_i$, which satisfies $\sigma(e_i)+s\,\Dop h(e_i)=1$.  If $\tau<1$, then
$u=(y-\tau e_i)/(1-\tau)\ge0$ satisfies $\sigma(u)+s\,h(u)\le1$ if and only if
$(\sigma(y)-\tau)+s\,h(y-\tau e_i)\le1-\tau$, that is, $\sigma(y)+s\,h(y-\tau
e_i)\le1$.  Taking the union over $i$ and $\tau\in[0,y_i]$, and using that the
infimum over the compact interval $[0,y_i]$ is attained, gives the formula.  Since
$e_0,\ldots,e_d\in F_s(h)\subseteq\mathbf\Delta_d$, $\conv F_s(h)=\mathbf\Delta_d$.

(3) Since $F_s(h)$ is a $K_s(h)$-ideal, $K_s(h)\subseteq K(F_s(h))\subseteq F_s(h)
\subseteq\mathbf\Delta_d$.  Conversely, let $p\in\mathbf\Delta_d\setminus K_s(h)$,
so $\sigma(p)+s\,h(p)>1$.  Order $p_{\pi(1)}\ge\cdots\ge p_{\pi(d)}$, let
$i=\pi(d)$, and put $y=\frac12p+\frac12e_i\in[p,e_i]$.  As $p_{\pi(1)}\le1$,
$y_i\ge\frac12\ge\frac12p_{\pi(1)}=y_{\pi(1)}\ge\cdots\ge y_{\pi(d-1)}$, so the
decreasing rearrangement of $y$ is $(y_i,\frac12p_{\pi(1)},\ldots,\frac12
p_{\pi(d-1)})$.  For every $j$ and $\tau\in[0,y_j]$, monotonicity and symmetry give
$h(y-\tau e_j)\ge h(y-y_je_j)$, and the decreasing rearrangement of $y-y_je_j$
dominates that of $y-y_ie_i$ coordinatewise, since $y_i\ge y_j$.  Hence
\[
  \Dop h(y)=h(y-y_ie_i)=h\bigl(\tfrac12p_{\pi(1)},\ldots,\tfrac12p_{\pi(d-1)},0\bigr)
  =\tfrac12h(p),
\]
because $h$ depends only on the top $d-1$ coordinates; the same argument shows
$\Dop h(x)=h(x_{(2)},\ldots,x_{(d)},0)$ for every $x$.  So
$\sigma(y)+s\,\Dop h(y)=\frac12(\sigma(p)+s\,h(p)+1)>1$ and $y\notin F_s(h)$.  As
$e_i\in F_s(h)$ and $y\in[p,e_i]$, $p\notin K(F_s(h))$.
\end{proof}

\subsection{The rising factorial fails in every dimension \texorpdfstring{$d\ge4$}{d >= 4}}

\begin{theorem}[Rational counterexamples to $\mathrm{RF}_d$]
\label{thm:RF}
Fix an integer $d\ge4$ and $s>0$.  Let $S_2(x)=x_{(1)}+x_{(2)}$, and put
$K_s=K_s(S_2)$, $F_s=F_s(S_2)$ in $\mathbf\Delta_d$.  Then $K_s$ is a compact
convex polytope, whose interior contains $(\frac1{2d},\ldots,\frac1{2d})$ for $0<s\le
\frac12$, and $(\frac\delta d,\ldots,\frac\delta d)$ for $0<\delta<\frac d{d+2s}$ in
general; $F_s$ is a finite union of convex polytopes with kernel $K(F_s)=K_s$ and
convex hull $\conv F_s=\mathbf\Delta_d$; and:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Volumes.}
        \[
          k=\frac1{(1+s)(2+2s)\prod_{j=3}^d(j+2s)},\qquad
          f=\frac1{(2+s)\prod_{j=3}^d(j+2s)},
        \]
        \[
          c=\frac1{d!},\qquad t=\frac fk=\frac{2(1+s)^2}{2+s} .
        \]
  \item \emph{First-order violation.}  As $s\downarrow0$,
        \[
          \frac ck-F_d(t)=\tfrac12(\Hn_d-2)\,s+O(s^2),
        \]
        and $\Hn_d\ge\Hn_4=\frac{25}{12}>2$.  Hence $\mathrm{RF}_d$ is false in every
        dimension $d\ge4$: $c/k>F_d(t)$ whenever $0<s<s_{\rm crit}$, with
        $s_{\rm crit}$ as in \textup{(3)}.
  \item \emph{The case $d=4$.}
        \[
          f(f+k)(f+2k)(f+3k)-24k^3c=\frac{s\,(2s^5+13s^4+33s^3+37s^2+13s-4)}
          {64(s+1)^6(s+2)^8(2s+3)^4},
        \]
        which is negative for $0<s<s_{\rm crit}=0.18839907695\ldots$, equivalently
        for $1<f/k<t_{\rm crit}=1.29070824511\ldots$.
  \item \emph{A rational witness.}  For $d=4$ and $s=\frac1{10}$,
        \[
          k=\frac{625}{20328},\quad f=\frac{125}{3528},\quad c=\frac1{24},\quad
          t=\frac{121}{105},\quad \frac ck=\frac{847}{625},\quad
          F_4\Bigl(\frac{121}{105}\Bigr)=\frac{493308167}{364651875},
        \]
        so $c/k-F_4(t)=\frac{868054}{364651875}>0$, and
        $24k^3c/\bigl(f(f+k)(f+2k)(f+3k)\bigr)=1.0017596586\ldots>1$.
\end{enumerate}
\end{theorem}

The chamber weights behind (1) for $4\le d\le8$, the identities in (3) and (4), and the constants
$s_{\rm crit}$ and $t_{\rm crit}$, are checked in exact arithmetic by the ancillary script
\texttt{rf\_counterexample.py}, deposited with this version.

\begin{proof}
$S_2(x)=\max_{i<j}(x_i+x_j)$ is symmetric, convex, coordinatewise nondecreasing,
and depends only on the top $2\le d-1$ coordinates, so \Cref{lem:chart} gives
$K(F_s)=K_s$ and $\conv F_s=\mathbf\Delta_d$.  $K_s$ is cut out by $x\ge0$ and the
finitely many inequalities $\sigma(x)+s(x_i+x_j)\le1$, so it is a polytope, and
$F_s$ is the union of the polytopes $\conv(K_s\cup\{e_i\})$.  At
$x=(\delta/d,\ldots,\delta/d)$, $\sigma(x)+sS_2(x)=\delta(1+2s/d)<1$ if and only if
$\delta<d/(d+2s)$, and $\delta=\frac12$ is admissible for $s\le\frac12$.

(1) In the chamber $x_1\ge\cdots\ge x_d\ge0$ use the spacings $u_j=x_j-x_{j+1}\ge0$
($x_{d+1}=0$), so that $x_j=\sum_{l\ge j}u_l$, with Jacobian $1$.  Then
\[
  \sigma(x)+s(x_1+x_2)=(1+s)u_1+(2+2s)u_2+\sum_{j=3}^d(j+2s)u_j,
\]
and, by \Cref{lem:chart}(3), $\Dop S_2(x)=x_2+x_3$, so
\[
  \sigma(x)+s(x_2+x_3)=u_1+(2+s)u_2+\sum_{j=3}^d(j+2s)u_j .
\]
A simplex $\{u\ge0:\sum_jw_ju_j\le1\}$ has volume $1/(d!\prod_jw_j)$, and there are
$d!$ chambers; this gives $k$ and $f$, and $t=(1+s)(2+2s)/(2+s)$.

(2) $t=(1+2s+s^2)(1-s/2+O(s^2))=1+\frac32s+O(s^2)$, and
\[
  \frac ck=\frac{(1+s)(2+2s)\prod_{j=3}^d(j+2s)}{d!}=(1+s)^2\prod_{j=3}^d\Bigl(1+
  \frac{2s}j\Bigr)=1+(2\Hn_d-1)s+O(s^2),
\]
since $2\sum_{j=3}^d1/j=2\Hn_d-3$.  As $F_d(1)=1$ and $F_d'(1)=F_d(1)\sum_{j=0}^{d-1}
\frac1{1+j}=\Hn_d$, $F_d(t)=1+\frac32\Hn_ds+O(s^2)$, and the difference is
$\frac12(\Hn_d-2)s+O(s^2)$.  For $d\ge4$, $\frac12(\Hn_d-2)\ge\frac1{24}$.  For
$s>0$ let $Q_d(s)=(c/k)/F_d(t)$.  Since $t$ does not depend on $d$,
\[
  \frac{Q_{d+1}(s)}{Q_d(s)}=\frac{d+1+2s}{d+t}>1\qquad(s>0),
\]
because $(1+2s)-t=s/(2+s)>0$.  So $Q_d(s)$ increases with $d$.  As
$Q_4(s)=24k^3c/(f(f+k)(f+2k)(f+3k))$, (3) gives $Q_4(s)>1$ for
$0<s<s_{\rm crit}$; hence $Q_d(s)\ge Q_4(s)>1$ for every $d\ge4$ and every
$0<s<s_{\rm crit}$.

(3) The identity follows by substituting the formulas of (1) at $d=4$.  The quintic
$2s^5+13s^4+33s^3+37s^2+13s-4$ has one sign change in its coefficients, so by
Descartes' rule it has exactly one positive root $s_{\rm crit}$; it is $-4$ at $0$
and $94$ at $1$, so it is negative on $(0,s_{\rm crit})$.  As $t$ is increasing in
$s$, this is the range $1<t<t_{\rm crit}=t(s_{\rm crit})$.

(4) Substituting $s=\frac1{10}$ in (1) gives the stated rationals, and
$F_4(\frac{121}{105})=\frac{121\cdot226\cdot331\cdot436}{24\cdot105^4}$.
\end{proof}

\begin{remark}
\label{rem:RF4}
For $d=4$ the failure of $\mathrm{RF}_4$ for a prescribed convex guard already
follows from \Cref{thm:local} and \Cref{thm:rank4-box}.  Since $F_4(1)=1$ and
$F_4'(1)=\Hn_4=\frac{25}{12}$, $\mathrm{RF}_4$ would give $\Lambda_4\le\frac{25}{12}$,
that is, $R_{4,1}\le\frac{13}{25}$; but \Cref{thm:rank4-box} at $r=1$ gives
$R_4(1)>R_{\rm box}(1)=\frac{13}{25}$, and $R_{4,1}=R_4(1)$ by the paragraph after
\eqref{eq:Rnr}.  \Cref{thm:R4one} gives the value $\Lambda_4=2.1134\ldots$.  In
every dimension $d\ge4$ the failure for a prescribed convex guard also follows from
\Cref{lem:kyfan} with $k=2$, which gives $\Lambda_d\ge\frac43(\Hn_d-\frac12)$: as
before, $\mathrm{RF}_d$ would give $\Lambda_d\le F_d'(1)=\Hn_d$, and
$\frac43(\Hn_d-\frac12)>\Hn_d$ exactly when $\Hn_d>2$, that is, when $d\ge4$.  By the
expansions in the proof of \Cref{thm:RF}(2), $(c/k-1)/(t-1)\to\frac43(\Hn_d-\frac12)$
as $s\downarrow0$, so the family of \Cref{thm:RF} attains this slope by explicit
finite unions of polytopes whose kernel is the core itself.
\end{remark}

\subsection{The cubic inequality on one chart of the simplex in \texorpdfstring{$\R^3$}{R3}}

For $d=3$ the inequality $\mathrm{RF}_3$ is the cubic inequality
\[
  6k^2c\le f(f+k)(f+2k),\qquad\text{that is,}\qquad\frac ck\le\frac{t(t+1)(t+2)}6 .
\]
In this subsection $d=3$, $s=1$, and $h$ is a continuous, convex, positively
homogeneous, nonnegative function on $\R^3_{\ge0}$; we write $K_1(h)$ and
$F_1(h)=U(K_1(h),\{e_0,e_1,e_2,e_3\})$ as above, and normalize by
$c=\area{\mathbf\Delta_3}=\frac16$:
\[
  \mathsf k(h)=6\area{K_1(h)},\qquad\mathsf f(h)=6\area{F_1(h)} .
\]
The cubic inequality for a pair with hull $\mathbf\Delta_3$ reads $6K^2\le
F(F+K)(F+2K)$ with $F=f/c$ and $K=k/c$.  For a compact set that is star-shaped
about $0$ in the orthant with continuous gauge $g$ on $\R^3_{\ge0}$, the volume is
$\frac1{3!}\int_{\R^3_{\ge0}}e^{-g}$, by the layer-cake computation in the proof of
\Cref{thm:local}; so $\mathsf k(h)=\int e^{-(\sigma+h)}$, and
$\mathsf f(h)=\int e^{-(\sigma+\Dop h)}$ by \Cref{lem:chart}(2), $\Dop h$ being
continuous because $h$ is.  We call the orthant $\R^3_{\ge0}$, the cone from the
vertex $e_0=0$ of $\mathbf\Delta_3$ over the opposite facet
$\{x\in\mathbf\Delta_3:\sigma(x)=1\}$, a chart, as in the lower bound of the proof of
\Cref{thm:local}; unlike the charts of \Cref{thm:free}, its apex lies on the boundary
of the core: on it the gauges of $\mathbf\Delta_3$, $K_1(h)$ and $F_1(h)$
are $\sigma$, $\sigma+h$ and $\sigma+\Dop h$, the last by \Cref{lem:chart}(2).

For measurable $\phi:[0,1]\to[0,\infty]$ put, with $(A+\infty)^{-p}=0$,
\[
  \mathcal F(\phi)=6\int_0^1\frac{du}{(2+u+\phi(u))^2},\qquad
  \mathcal K(\phi)=6\iint_{[0,1]^2}\frac{du\,dv}{(1+u+v+\max(\phi(u),\phi(v)))^3} .
\]
For a constant $a\ge0$, $\mathcal F(a)=6/((2+a)(3+a))$ and
$\mathcal K(a)=6/((1+a)(2+a)(3+a))$; $\mathcal F(a)$ decreases strictly from $1$ to
$0$, so for $F_0\in(0,1]$ there is a unique $a_0=a_0(F_0)\ge0$ with $\mathcal
F(a_0)=F_0$, and $\mathcal F(\phi)\le1$ for every $\phi$.  Let $\mathcal C$ be the
set of nondecreasing $\phi:[0,1]\to[0,\infty)$ with $\phi(u)/(1+u)$ nonincreasing,
and $\mathcal U$ the set of measurable $\phi:[0,1]\to[0,\infty]$ for which there is
$u_*\in[0,1]$ with $\phi$ nonincreasing on $[0,u_*]$ and nondecreasing on $[u_*,1]$,
and with $\phi(u)/(1+u)$ nonincreasing on $[0,1]$ (where $\infty/(1+u)=\infty$).  For
a set $\mathcal X$ of profiles, $\mathcal X(F_0)=\{\phi\in\mathcal X:\mathcal
F(\phi)=F_0\}$.  We use the functions
\[
  \alpha(u,y)=\frac6{(2+u+y)^2},\qquad\beta(u,y)=\frac6{(1+u+y)^2}-\frac6{(1+2u+y)^2},
\]
\[
  \gamma(u,y)=\frac6{(1+2u+y)^2}-\frac6{(2+u+y)^2},
\]
so that $\mathcal F(\phi)=\int_0^1\alpha(u,\phi(u))\,du$, and, since
$12\int_0^u(1+u+v+y)^{-3}dv=\beta(u,y)$ and $12\int_u^1(1+u+v+y)^{-3}dv=\gamma(u,y)$,
\begin{equation}
  \mathcal K(\phi)=\int_0^1\beta(u,\phi(u))\,du\quad(\phi\text{ nondecreasing}),\qquad
  \mathcal K(\phi)=\int_0^1\gamma(u,\phi(u))\,du\quad(\phi\text{ nonincreasing}).
  \label{eq:cubic-mono}
\end{equation}
The identities between explicit rational functions used in this subsection are
checked by computer algebra in the ancillary script
\texttt{cubic\_chart\_identities.py}, deposited with this version; each can also
be checked by hand.

\begin{lemma}[The normalized cubic]
\label{lem:cubic-norm}
For $F\in(0,1]$ and $K>0$, $6K^2\le F(F+K)(F+2K)$ if and only if $K\le\Psi(F)$,
where
\[
  \Psi(F)=\frac{3F^2+F\sqrt{F^2+24F}}{4(3-F)},
\]
with equality if and only if $K=\Psi(F)$.  The function $\Psi$ is strictly
increasing on $(0,1]$, and $\Psi(\mathcal F(a))=\mathcal K(a)$ for every constant
$a\ge0$.
\end{lemma}

\begin{proof}
$6K^2-F(F+K)(F+2K)=(6-2F)K^2-3F^2K-F^3=:Q_F(K)$.  As $6-2F>0$ and $Q_F(0)=-F^3<0$,
$Q_F$ has exactly one positive root, which is $\Psi(F)$, and for $K>0$, $Q_F(K)\le0$
if and only if $K\le\Psi(F)$.  At the positive root $\partial_KQ_F>0$, and
$\partial_FQ_F=-2K^2-6FK-3F^2<0$, so $\Psi'=-\partial_FQ_F/\partial_KQ_F>0$.  For
constants, $\mathcal F(a)=(1+a)\mathcal K(a)$, and $6\mathcal K^2=\mathcal
K^3(1+a)(2+a)(3+a)$ is the identity $6=\mathcal K(a)(1+a)(2+a)(3+a)$; so the pair
$(\mathcal F(a),\mathcal K(a))$ gives equality, and $\mathcal K(a)=\Psi(\mathcal
F(a))$.
\end{proof}

\begin{lemma}[The kernel of a chart]
\label{lem:cubic-kernel}
Let $h:\R^3_{\ge0}\to[0,\infty)$ be continuous, convex and positively homogeneous,
with no symmetry or monotonicity assumed.  Put $F=F_1(h)$ and let $K_{\rm
act}=K(F)$ be its kernel.  Then there is a unique continuous, convex, positively
homogeneous $\tilde h:\R^3_{\ge0}\to[0,\infty)$ with $K_{\rm act}=K_1(\tilde h)$
and $F_1(\tilde h)=F$; moreover $0\le\tilde h\le h$, and if $h$ is symmetric, so is
$\tilde h$.
\end{lemma}

\begin{proof}
$F$ is a compact $K_1(h)$-ideal in $\mathbf\Delta_3$, so $K_1(h)\subseteq K_{\rm
act}\subseteq F\subseteq\mathbf\Delta_3$.  The kernel is compact, being the
intersection over $y\in F$ of the closed sets $\{p\in F:[p,y]\subseteq F\}$, and
convex: for $p_1,p_2\in K_{\rm act}$, $y\in F$ and $\theta,\lambda\in[0,1]$, the
point $q=(1-\lambda)((1-\theta)p_1+\theta p_2)+\lambda y$ equals $\alpha p_1+
(1-\alpha)r$ with $\alpha=(1-\lambda)(1-\theta)$; if $\alpha=1$ then $q=p_1$, and
otherwise $r=((1-\lambda)\theta p_2+\lambda y)/(1-\alpha)\in[p_2,y]\subseteq F$ and
$q\in[p_1,r]\subseteq F$.  So $F$ is a $K_{\rm act}$-ideal, and
$F=U(K_1(h),\{e_i\})\subseteq U(K_{\rm act},\{e_i\})\subseteq F$.

Let $M_h=\max\{h(x):\sigma(x)=1,\ x\ge0\}$ and $\delta=(1+M_h)^{-1}$.  For
$x\in\delta\mathbf\Delta_3$, $\sigma(x)+h(x)\le(1+M_h)\sigma(x)\le1$, so
$\delta\mathbf\Delta_3\subseteq K_1(h)\subseteq K_{\rm act}\subseteq\mathbf\Delta_3$.
Let $g(x)=\inf\{\lambda>0:x\in\lambda K_{\rm act}\}$ on $\R^3_{\ge0}$; then
$\sigma\le g\le\delta^{-1}\sigma$, $g$ is positively homogeneous and convex, and
$K_{\rm act}=\{g\le1\}$.  It is lower semicontinuous, since its sublevel sets
$\lambda K_{\rm act}$ are closed.  For upper semicontinuity at $x_0$, let
$I=\{i:x_{0,i}>0\}$, let $x^{(n)}\to x_0$ in $\R^3_{\ge0}$, and put
$\mu_n=\min_{i\in I}x^{(n)}_i/x_{0,i}$ ($\mu_n=0$ if $I=\emptyset$); then $\mu_n\to1$
if $I\ne\emptyset$, $x^{(n)}-\mu_nx_0\ge0$, $\sigma(x^{(n)}-\mu_nx_0)\to0$, and
\[
  g(x^{(n)})\le\mu_ng(x_0)+g(x^{(n)}-\mu_nx_0)\le\mu_ng(x_0)+\delta^{-1}\sigma(x^{(n)}
  -\mu_nx_0)\to g(x_0).
\]
So $g$ is continuous.  Put $\tilde h=g-\sigma$.  It is continuous, convex and
positively homogeneous; $\tilde h\ge0$ as $g\ge\sigma$; $\tilde h\le h$ as
$K_1(h)\subseteq K_{\rm act}$; $K_1(\tilde h)=\{g\le1\}=K_{\rm act}$; and
$F_1(\tilde h)=U(K_{\rm act},\{e_i\})=F$.  If $\hat h\ge0$ is positively homogeneous
with $K_1(\hat h)=K_{\rm act}$, then $\sigma+\hat h$ is positively homogeneous and
positive off $0$, so it is the gauge $g$ and $\hat h=\tilde h$.  If $h$ is
symmetric, $F$, $K_{\rm act}$, $g$ and $\tilde h$ are symmetric.
\end{proof}

For $s\ge1$ let $Q_s$ and $P_s$ be the distribution functions on $[0,1]$
\[
  Q_s(r)=\frac{(s+1)^{-2}-(s+1+r)^{-2}}{(s+1)^{-2}-(s+2)^{-2}},\qquad
  P_s(r)=\frac{s^{-2}-2(s+r)^{-2}+(s+2r)^{-2}}{s^{-2}-2(s+1)^{-2}+(s+2)^{-2}} ;
\]
$Q_s$ has density proportional to $(s+1+r)^{-3}$, and $P_s$ is the distribution
function of $\max(U,V)$ when $(U,V)$ has density proportional to $(s+u+v)^{-4}$ on
$[0,1]^2$.

\begin{lemma}[Comparison of the two measures]
\label{lem:cubic-PQ}
For every $s\ge1$ and $0<r<1$, $P_s(r)<Q_s(r)$.
\end{lemma}

\begin{proof}
The densities satisfy
\[
  \frac{p_s(r)}{q_s(r)}=\frac{s^2(2s+3)}{3s^2+6s+2}\Bigl[\Bigl(\frac{s+1+r}{s+r}\Bigr)^3
  -\Bigl(\frac{s+1+r}{s+2r}\Bigr)^3\Bigr],
\]
and the derivative of the bracket is $3(s+1+r)^2(s+r)^{-4}\bigl[(s+2)((s+r)/(s+2r))^4
-1\bigr]$.  Since $(s+r)/(s+2r)$ is strictly decreasing, this derivative is positive on
$[0,1]$, or positive and then negative; so $p_s/q_s$ vanishes at $0$ and is unimodal.
With $s=1+a$, $a\ge0$,
\[
  p_s(1)-q_s(1)=\frac{6a^5+54a^4+180a^3+264a^2+150a+14}{(s+1)(s+2)(2s+3)(3s^2+6s+2)}>0 .
\]
So $p_s/q_s-1$ has a unique zero $r_s\in(0,1)$, negative before and positive after,
and $Q_s-P_s$, which vanishes at $0$ and $1$, increases on $[0,r_s]$ and decreases on
$[r_s,1]$; hence it is positive on $(0,1)$.
\end{proof}

\begin{lemma}[Nondecreasing profiles]
\label{lem:cubic-C}
Let $F_0\in(0,1]$ and $a_0=a_0(F_0)$.  Every $\phi\in\mathcal C(F_0)$ satisfies
$\mathcal K(\phi)\le\mathcal K(a_0)$, with equality if and only if $\phi\equiv a_0$.
\end{lemma}

\begin{proof}
Put $R(u,y)=\beta_y(u,y)/\alpha_y(u,y)=\bigl(\frac{2+u+y}{1+u+y}\bigr)^3-\bigl(\frac{2
+u+y}{1+2u+y}\bigr)^3$.  We use three properties of $R$.
\begin{itemize}[leftmargin=3.2em]
  \item[(P1)] For $u\in(0,1]$ and $y\ge0$, $R_y(u,y)=-3(2+u+y)^2\bigl[(1+u+y)^{-4}-
        (1-u)(1+2u+y)^{-4}\bigr]<0$.
  \item[(P2)] For $c\ge0$, with $M=1+c$, $t\mapsto R(t,c(1+t))$ is increasing on
        $[0,1]$, or increasing and then decreasing; hence
        $R(t,c(1+t))>\min\{R(t_1,c(1+t_1)),R(1,2c)\}$ for $0\le t_1<t<1$.  Indeed,
        with $A=M(1+t)$, $R(t,c(1+t))=(1+A)^3(A^{-3}-(A+t)^{-3})$, whose derivative in
        $t$ is
        \[
          \frac{3(1+M(1+t))^2}{M^3(1+t)^4}\Bigl[\Bigl(2+\frac1M\Bigr)\Bigl(\frac{M(1+t)}
          {M(1+t)+t}\Bigr)^4-1\Bigr],
        \]
        and the bracket is strictly decreasing in $t$ and equal to $1+1/M>0$ at $t=0$.
  \item[(P3)] For $s\ge1$ and $0<t_1<1$, put
        \[
          \lambda(s,t_1)=\frac{\int_0^{t_1}(-\beta_y(u,s-1))\,du}{\int_0^{t_1}(-\alpha_y(u,
          s-1))\,du}=\frac{C_KP_s(t_1)}{C_FQ_s(t_1)},\qquad
          \frac{C_K}{C_F}=\frac{3s^2+6s+2}{s^2(2s+3)},
        \]
        where $C_K=\int_0^1(-\beta_y(u,s-1))\,du$ and $C_F=\int_0^1(-\alpha_y(u,s-1))\,
        du$.  By \Cref{lem:cubic-PQ}, $\lambda(s,t_1)<C_K/C_F$.  For
        $c=(s-1)/(1+t_1)$, $R(1,2c)=\bigl(1+\frac{1+t_1}{2(s+t_1)}\bigr)^3-1\ge
        (1+\frac1{2s})^3-1$, since $(1+t_1)/(s+t_1)\ge1/s$, and
        $(1+\frac1{2s})^3-1=\frac{C_K}{C_F}+\frac{4s+3}{8s^3(2s+3)}$; so
        $R(1,2c)>\lambda(s,t_1)$.
\end{itemize}

If $F_0=1$, then $\alpha(u,\phi(u))\le\alpha(u,0)$ and $\int_0^1\alpha(u,0)\,du=1$
force $\phi=0$ almost everywhere, hence everywhere, as $\phi\in\mathcal C$ is
continuous (shown next); and equality holds.  Let $F_0\in(0,1)$, so $a_0>0$.  Every
$\phi\in\mathcal C$ satisfies, for $0\le u_1\le u_2\le1$,
\[
  0\le\phi(u_2)-\phi(u_1)\le\phi(u_1)\Bigl(\frac{1+u_2}{1+u_1}-1\Bigr)\le\phi(0)(u_2-u_1),
\]
and $\phi(0)\le\phi\le2\phi(0)$.  Since $\mathcal F$ decreases when $\phi$ increases,
$\mathcal F(2\phi(0))\le F_0=\mathcal F(a_0)\le\mathcal F(\phi(0))$, so $a_0/2\le
\phi(0)\le a_0$.  Hence $\mathcal C(F_0)$ is uniformly bounded, uniformly Lipschitz
and closed in $C([0,1])$, so compact by the Arzel\`a--Ascoli theorem, and the
continuous functional $\mathcal K$ attains its maximum on it at some $\phi^*$, with
$\phi^*\ge a_0/2>0$.

\emph{The first-order condition.}  A positive $\phi$ lies in $\mathcal C$ if and
only if $\phi(u)=\exp(c_0+\int_0^uv(t)\,dt)$ with $c_0\in\R$ and $v$ in
$\mathcal V=\{v\in L^\infty([0,1]):0\le v(t)\le1/(1+t)\text{ a.e.}\}$, because $\log
\phi$ is Lipschitz, nondecreasing, and $\log\phi(u)-\log(1+u)$ is nonincreasing.  Let
$(c_0^*,v^*)$ represent $\phi^*$, fix $v\in\mathcal V$, put
$v_\eps=(1-\eps)v^*+\eps v$, and $\Phi(c_0,\eps)=\int_0^1\alpha\bigl(u,\exp(c_0+\int_0^u
v_\eps)\bigr)\,du$.  This is continuously differentiable and
$\partial_{c_0}\Phi(c_0^*,0)=\int_0^1\phi^*\alpha_y(u,\phi^*)\,du<0$, so by the implicit
function theorem there is $c_0(\eps)$ with $\Phi(c_0(\eps),\eps)=F_0$ for small
$\lvert\eps\rvert$; for $\eps\ge0$ the corresponding $\phi_\eps$ lies in $\mathcal
C(F_0)$, so $\frac d{d\eps}\mathcal K(\phi_\eps)|_{\eps=0^+}\le0$.  Put
\[
  \lambda=\frac{\int_0^1\phi^*(-\beta_y(u,\phi^*))\,du}{\int_0^1\phi^*(-\alpha_y(u,
  \phi^*))\,du}>0,\qquad
  p(t)=\int_t^1\phi^*(u)\bigl(-\alpha_y(u,\phi^*(u))\bigr)\bigl(\lambda-R(u,\phi^*(u))
  \bigr)\,du ,
\]
using $\beta_y<0$ for $u>0$.  Eliminating $c_0'(0)$ from the derivatives of $\Phi=F_0$
and of $\mathcal K(\phi_\eps)$ via \eqref{eq:cubic-mono}, and using Fubini's theorem,
\[
  0\ge\int_0^1\phi^*\bigl(\beta_y-\lambda\alpha_y\bigr)(u,\phi^*)\int_0^u(v-v^*)\,dt\,du
  =\int_0^1p(t)\bigl(v(t)-v^*(t)\bigr)\,dt .
\]
So $p(0)=0$ by the choice of $\lambda$, $p(1)=0$, $p'(t)=\phi^*(t)(-\alpha_y)(R-\lambda)$
at $(t,\phi^*(t))$, and, choosing $v=0$ on $\{p<0\}$ and $v=v^*$ elsewhere, $v^*=0$
almost everywhere on $\{p<0\}$.  Since $R(0,y)=0<\lambda$, $p'(0)<0$.

\emph{Elimination.}  Let $t_1$ be the supremum of the $t\in(0,1]$ with $p<0$ on
$(0,t)$; it is positive.  Then $v^*=0$ almost everywhere on $(0,t_1)$, so
$\phi^*\equiv a\defeq\phi^*(0)$ on $[0,t_1]$; put $s=1+a>1$.  If $t_1=1$, then
$\phi^*\equiv a$ and $\mathcal F(a)=F_0$ gives $a=a_0$.  Suppose $t_1<1$.  Then
$p(t_1)=0$ and $p'(t_1)\ge0$.  From $p(t_1)-p(0)=0$ and $\phi^*\equiv a$ on
$[0,t_1]$, $\int_0^{t_1}(-\alpha_y(u,a))(R(u,a)-\lambda)\,du=0$, that is,
$\lambda=\lambda(s,t_1)$; and $p'(t_1)\ge0$ gives $R(t_1,a)\ge\lambda$.  Let
$c=a/(1+t_1)$.  For $t\in[t_1,1]$, $\phi^*(t)\le c(1+t)$, because $\phi^*/(1+t)$ is
nonincreasing, so by (P1) $R(t,\phi^*(t))\ge R(t,c(1+t))$.  By (P3),
$R(1,\phi^*(1))\ge R(1,2c)>\lambda$, and for $t\in(t_1,1)$, by (P2),
$R(t,\phi^*(t))\ge R(t,c(1+t))>\min\{R(t_1,a),R(1,2c)\}\ge\lambda$.  So $p'>0$ on
$(t_1,1]$ and $p(1)>p(t_1)=0$, a contradiction.  Hence every maximizer is the
constant $a_0$, which proves the lemma.
\end{proof}

\begin{lemma}[Nonincreasing profiles]
\label{lem:cubic-M}
Let $\phi:[0,1]\to[0,\infty]$ be nonincreasing and measurable, with $\mathcal
F(\phi)>0$.  Then
\[
  \mathcal K(\phi)+\mathcal F(\phi)=6\int_0^1\frac{du}{(1+2u+\phi(u))^2},\qquad
  6\mathcal K(\phi)^2\le\mathcal F(\phi)\bigl(\mathcal F(\phi)+\mathcal K(\phi)\bigr)
  \bigl(\mathcal F(\phi)+2\mathcal K(\phi)\bigr),
\]
with equality in the inequality if and only if $\phi$ is constant almost everywhere.
\end{lemma}

\begin{proof}
The identity is \eqref{eq:cubic-mono}, since $\alpha+\gamma=6(1+2u+y)^{-2}$.  Let
$F_0=\mathcal F(\phi)$ and $a_0=a_0(F_0)$.  By \Cref{lem:cubic-norm} it suffices to show
that $\mathcal K(\phi)\le\mathcal K(a_0)$ for every nonincreasing $\phi$ with $\mathcal
F(\phi)=F_0$, with equality only for $\phi=a_0$ almost everywhere.  If $F_0=1$ then
$\phi=0$ almost everywhere.  Let $F_0\in(0,1)$.  By Helly's selection theorem, applied
to the nondecreasing $[0,1]$-valued functions $e^{-\phi_n}$ of a maximizing sequence,
and dominated convergence ($0\le\alpha(u,y)\le6(2+u)^{-2}$,
$0\le\gamma(u,y)\le6(1+2u)^{-2}$), $\mathcal K$ attains its maximum on this set at
some $\phi^*$, which we take left-continuous.

\emph{Secant bounds.}  For fixed $u\in[0,1)$ write $\gamma(u,y)=G_u(\alpha(u,y))$ for
$\alpha\in(0,\alpha(u,0)]$, with $G_u(0)=0$ corresponding to $y=\infty$.  Then
$G_u'=\gamma_y/\alpha_y=\tilde R(u,y)\defeq\bigl(1+\frac{1-u}{1+2u+y}\bigr)^3-1$, which
increases with $\alpha$, so $G_u$ is convex.  Hence for $0\le y_1<y_2\le\infty$,
\begin{equation}
  S_\infty(u,y_1)\defeq\frac{\gamma(u,y_1)}{\alpha(u,y_1)}=\Bigl(\frac{2+u+y_1}{1+2u+y_1}
  \Bigr)^2-1\le\frac{\gamma(u,y_1)-\gamma(u,y_2)}{\alpha(u,y_1)-\alpha(u,y_2)}\le\tilde
  R(u,y_1)\le\tilde R(u,0) .
  \label{eq:cubic-secant}
\end{equation}
Both $S_\infty(u,y)$ and $\tilde R(u,y)$ decrease in $u$ and in $y$.

Let $r_0=\inf\{u:\phi^*(u)<\infty\}<1$, $a=\lim_{u\uparrow1}\phi^*(u)<\infty$, and
$t_1=\inf\{u\in[0,1]:\phi^*(u)=a\}$ ($\inf\emptyset=1$).

\emph{Claim 1: $t_1<1$.}  Otherwise $\phi^*>a$ on $[0,1)$.  Choose continuity points
$r_0<c_0<c_1<1$ of $\phi^*$ with $\infty>M_0=\phi^*(c_0)>\phi^*(c_1)>a$, and for
$t_0\in(c_1,1)$ with $\phi^*(t_0)<\phi^*(c_1)$ let $\hat\phi_\eps$ equal
$\max(\phi^*-\eps,\phi^*(c_1))$ on $[c_0,c_1)$, $\phi^*(t_0)$ on $[t_0,1]$, and $\phi^*$
elsewhere; it is nonincreasing.  Raising $\phi^*$ on $[t_0,1]$ lowers $\mathcal F$ by at
most $\frac32(1-t_0)$, while lowering on $[c_0,c_1)$ at $\eps=M_0$ raises it by a
positive amount independent of $t_0$; so for $t_0$ close to $1$ some $\eps\in(0,M_0)$
gives $\mathcal F(\hat\phi_\eps)=F_0$.  By \eqref{eq:cubic-mono} and
\eqref{eq:cubic-secant}, the gain in $\mathcal K$ on $[c_0,c_1)$ is at least
$S_\infty(c_1,M_0)$ times the gain in $\mathcal F$, and the loss on $[t_0,1]$ is at most
$\tilde R(t_0,0)$ times the loss in $\mathcal F$; the two changes in $\mathcal F$ are
equal, $S_\infty(c_1,M_0)>0$ does not depend on $t_0$, and $\tilde R(t_0,0)\to0$ as
$t_0\uparrow1$.  So $\mathcal K(\hat\phi_\eps)>\mathcal K(\phi^*)$ for $t_0$ close to
$1$, a contradiction.

\emph{Claim 2: $t_1=0$.}  Suppose $0<t_1<1$; then $\phi^*=a$ on $(t_1,1]$ and
$\phi^*>a$ on $[0,t_1)$.  Put $s=1+a$.  For $\eta\in(0,t_1)$ and $\delta\ge0$ let
$\tilde\phi_{\eta,\delta}$ equal $\phi^*$ on $[0,t_1-\eta)$ and $a+\delta$ on
$[t_1-\eta,1]$, and let $g(\eta)=\phi^*(t_1-\eta)-a\in(0,\infty]$.  The map
$\delta\mapsto\mathcal F(\tilde\phi_{\eta,\delta})$ is continuous and strictly
decreasing; it exceeds $F_0$ at $\delta=0$, and is below $F_0$ at $\delta=g(\eta)$ if
$g(\eta)<\infty$ (and tends to $0$ as $\delta\to\infty$ otherwise).  So there is a
unique $\delta(\eta)\in(0,g(\eta))$ with $\mathcal F(\tilde\phi_{\eta,\delta(\eta)})=
F_0$; then $\tilde\phi_\eta=\tilde\phi_{\eta,\delta(\eta)}$ is nonincreasing, and
$\delta(\eta)\to0$ as $\eta\to0$, since the change of $\mathcal F$ on $[t_1,1]$ is at
most $\int_{t_1-\eta}^{t_1}\alpha(u,a)\,du\le\frac32\eta$.  Split
$[t_1-\eta,t_1)=A\sqcup B$ with $A=\{\phi^*>a+\delta\}$ and $B=\{\phi^*\le a+\delta\}$,
and write $\Delta\mathcal F_A$, $\Delta\mathcal F_B$, $\Delta\mathcal F_C$ and
$\Delta\mathcal K_A$, $\Delta\mathcal K_B$, $\Delta\mathcal K_C$ for the absolute
changes on $A$, $B$ and $C=[t_1,1]$.  The constraint gives $\Delta\mathcal F_A=
\Delta\mathcal F_B+\Delta\mathcal F_C$.  On $C$,
$\Delta\mathcal F_C=(c_2+O(\delta))\delta$ with $c_2=\int_{t_1}^1(-\alpha_y(u,a))\,du>0$,
and $\Delta\mathcal K_C=(\lambda_R(s,t_1)+O(\delta))\Delta\mathcal F_C$, where
\[
  \lambda_R(s,t_1)=\frac{\int_{t_1}^1(-\gamma_y(u,a))\,du}{\int_{t_1}^1(-\alpha_y(u,a))\,
  du}=\frac{(1-t_1)(3s^2+6st_1+6s+2t_1^2+8t_1+2)}{(s+2t_1)^2(2s+t_1+3)} .
\]
On $B$, $\lvert B\rvert\le\eta$ and $a\le\phi^*\le a+\delta$, so $\Delta\mathcal F_B\le
\eta\cdot12(2+a)^{-3}\delta=O(\eta)\Delta\mathcal F_C$, and by \eqref{eq:cubic-secant}
$\Delta\mathcal K_B\le\tilde R(0,0)\Delta\mathcal F_B=O(\eta)\Delta\mathcal F_C$.  On
$A$, $u<t_1$ and the new value is $a+\delta$, so by \eqref{eq:cubic-secant}
$\Delta\mathcal K_A\ge S_\infty(t_1,a+\delta)\Delta\mathcal F_A\ge(S_\infty(t_1,a)-
O(\delta))\Delta\mathcal F_C$.  Since
\[
  S_\infty(t_1,a)-\lambda_R(s,t_1)=\frac{(1-t_1)(s+t_1+1)^2}{(s+2t_1)^2(2s+t_1+3)}>0,
\]
the change $\Delta\mathcal K_A-\Delta\mathcal K_B-\Delta\mathcal K_C$ is positive for small
$\eta$, a contradiction.

So $t_1=0$ and $\phi^*=a$ almost everywhere, with $a=a_0$; the same argument applies
to every maximizer, so every maximizer is constant almost everywhere, and the
inequality and its equality case follow.
\end{proof}

For $s\ge1$ and $0\le a<b\le1$ put $m=s-1$ and
\[
  \lambda_{\rm true}(s,a,b)=\frac{18\iint_{[a,b]^2}(s+u+v)^{-4}\,du\,dv}
  {12\int_a^b(s+1+u)^{-3}\,du},\qquad
  R_{\rm tan}(s,a,b)=3(s+1+a)^3\int_a^b\frac{dv}{(s+a+v)^4} .
\]
Let $\bar\phi(v)=m$ on $[a,b]$ and $\bar\phi(v)=m(1+v)/(1+b)$ on $[b,1]$, let
$y_{\rm th}=2m/(1+b)$, and for $y\in(m,\infty]$ let $v_0(y)=1$ if $y\ge y_{\rm th}$
or $m=0$, and $v_0(y)=(y/m)(1+b)-1\in(b,1)$ if $m<y<y_{\rm th}$; so $\bar\phi\le y$ on
$[a,v_0(y)]$.  Put
\[
  H_{\min}(s,a,b,y)=12\int_a^{v_0(y)}\Bigl[\frac1{(1+a+v+\bar\phi(v))^3}-
  \frac1{(1+a+v+y)^3}\Bigr]dv,
\]
\[
  S_{\min}(s,a,b,y)=\frac{H_{\min}(s,a,b,y)}{6\bigl((s+1+a)^{-2}-(2+a+y)^{-2}\bigr)},
\]
and $S_{\rm full}(s,a,b)=S_{\min}(s,a,b,\infty)$.

\begin{lemma}[An exchange inequality]
\label{lem:cubic-exchange}
For all $s\ge1$, $0\le a<b\le1$ and $y\in(s-1,\infty]$,
\[
  S_{\min}(s,a,b,y)\ge\min\bigl(R_{\rm tan}(s,a,b),S_{\rm full}(s,a,b)\bigr)
  >\lambda_{\rm true}(s,a,b).
\]
\end{lemma}

\begin{proof}
Put $\Delta\alpha(y)=6((s+1+a)^{-2}-(2+a+y)^{-2})$, which vanishes at $y=m$ and is
positive on $(m,\infty]$, and $c_0=\min(R_{\rm tan},S_{\rm full})$.

\emph{Fact 1: $R_{\rm tan}>2\lambda_{\rm true}$.}  Let
$f(u)=3(s+1+u)^3\int_a^b(s+u+v)^{-4}\,dv$.  For $u,v\in[0,1]$ and $s\ge1$,
$\partial_u\log\bigl((s+1+u)^3(s+u+v)^{-4}\bigr)=(3v-4-s-u)/((s+1+u)(s+u+v))<0$, so
$f$ is strictly decreasing, and
\[
  \lambda_{\rm true}=\frac12\,\frac{\int_a^bf(u)(s+1+u)^{-3}\,du}{\int_a^b(s+1+u)^{-3}\,
  du}<\frac12f(a)=\frac12R_{\rm tan}.
\]

\emph{Fact 2: $S_{\min}(y)\ge c_0$ on $(m,\infty]$.}  Let $\eta(y)=H_{\min}(y)-
c_0\Delta\alpha(y)$, continuous on $[m,\infty]$, with $\eta(m)=0$ (at $y=m$ the
integrand of $H_{\min}$ vanishes) and $\eta(\infty)=(S_{\rm full}-c_0)\Delta\alpha
(\infty)\ge0$.  The integrand of $H_{\min}$ vanishes at $v=v_0(y)$ when
$v_0(y)<1$, so $\eta'(y)=(R_y(y)-c_0)\Delta\alpha'(y)$ on $(m,\infty)$, with
$\Delta\alpha'>0$ and
\[
  R_y(y)=3(2+a+y)^3\int_a^{v_0(y)}\frac{dv}{(1+a+v+y)^4}
  =(2+a+y)^3\bigl[(1+2a+y)^{-3}-(1+a+v_0(y)+y)^{-3}\bigr].
\]
On $(m,y_{\rm th}]$, which is nonempty only if $m>0$ and $b<1$, $1+a+v_0(y)+y=a+\bar
cy$ with $\bar c=1+(1+b)/m>1$, and $y_{\rm th}=2/(\bar c-1)$.  Then
\[
  R_y'(y)=3(2+a+y)^2\Bigl[\frac{\bar c(2+a)-a}{(a+\bar cy)^4}-\frac{1-a}{(1+2a+y)^4}
  \Bigr].
\]
The ratio $(a+\bar cy)/(1+2a+y)$ increases in $y$, and at $y_{\rm th}$ it equals
$((2+a)\bar c-a)/((1+2a)\bar c+1-2a)\le2\bar c/(\bar c+1)$, because
$((2+a)\bar c-a)(\bar c+1)-2\bar c((1+2a)\bar c+1-2a)=-a(\bar c-1)(3\bar c-1)\le0$.
Moreover $(\bar c(2+a)-a)/(1-a)=2\bar c+a(3\bar c-1)/(1-a)\ge2\bar c$ for $a<1$, and
$2\bar c-(2\bar c/(\bar c+1))^4=2\bar c((\bar c-1)^4+8\bar c)/(\bar c+1)^4>0$.  So
$R_y'>0$ on $[m,y_{\rm th}]$, $R_y\ge R_y(m)=R_{\rm tan}\ge c_0$ there, and $\eta\ge
\eta(m)=0$ on $[m,y_{\rm th}]$; this also holds trivially when $y_{\rm th}\le m$.  On
$(y_{\rm th},\infty)$, $v_0\equiv1$ and $R_y(y)=(1+(1-a)/(1+2a+y))^3-1$ is strictly
decreasing, so $\eta'$ changes sign at most once, from $+$ to $-$; as
$\eta(y_{\rm th})\ge0$ and $\eta(\infty)\ge0$, $\eta\ge0$ on $[y_{\rm th},\infty]$.
Dividing by $\Delta\alpha>0$ gives Fact 2.

\emph{Fact 3: $S_{\rm full}>\lambda_{\rm true}$.}  Put $A=s+2a\ge1$, $d=b-a>0$,
$w=1-b\ge0$, $B=A+d$, $C=A+2d$ and $M=(s+b)/(1+b)$; then $s+1+a=A+d+w$,
$s+1+b=C+w$ and $d+w=1-a\le1\le A$.  Direct integration gives
\[
  S_{\rm full}=\frac{(A+d+w)^2}{A^2B^2}\bigl[d(2A+d)+P_1\bigr],\qquad
  \lambda_{\rm true}=\frac{d(3B^2-d^2)(A+d+w)^2(C+w)^2}{A^2B^2C^2(2C-d+2w)},
\]
and the identity
\[
  S_{\rm full}-\lambda_{\rm true}=\frac{(A+d+w)^2}{A^2B^2}\bigl(P_1+P_2-R_1-R_2\bigr),
\]
with
\[
  P_1=\frac{A^2w(2B+Mw)}{(B+Mw)^2},\quad P_2=\frac{dB^2}{2C-d+2w},\quad
  R_1=\frac{2dABw}{C(2C-d+2w)},\quad R_2=\frac{d(3B^2-d^2)w^2}{C^2(2C-d+2w)} .
\]
If $w=0$, then $P_1=R_1=R_2=0$ and the difference is positive.  Let $w>0$.  Since
$M\le s\le A<B$ (as $s-M=b(s-1)/(1+b)$) and $t\mapsto(2B+t)/(B+t)^2$ decreases,
$P_1/w\ge A^2(2+w)/(B(1+w)^2)\ge\frac34A^2/B$, as $(2+w)/(1+w)^2$ decreases and is
$\frac34$ at $w=1$.  With $x=d/A$ and $y=w/A$, which satisfy $x+y=(1-a)/(s+2a)\le1$,
\[
  \frac B{A^2}\cdot\frac{R_1+R_2}w=g(x,y)\defeq\frac{x(1+x)\bigl[2(1+x)(1+2x)+
  (3(1+x)^2-x^2)y\bigr]}{(1+2x)^2(2+3x+2y)} .
\]
Since $\partial_yg=x(1+x)(6x^3+14x^2+9x+2)/((1+2x)^2(2+3x+2y)^2)>0$,
$g(x,y)\le g(x,1-x)$, and for $0<x\le1$
\[
  \frac34-g(x,1-x)=\frac{12+7x+24x(1-x^2)+4x^2+8x^4+8x^5}{4(1+2x)^2(4+x)}>0 .
\]
So $R_1+R_2<\frac34A^2w/B\le P_1$, and $S_{\rm full}-\lambda_{\rm true}>0$.

By Facts 1 and 3, $c_0>\lambda_{\rm true}$, and Fact 2 completes the proof.
\end{proof}

\begin{theorem}[Unimodal perspective profiles]
\label{thm:cubic-profile}
For every $\phi\in\mathcal U$ with $\mathcal F(\phi)>0$,
\[
  6\mathcal K(\phi)^2\le\mathcal F(\phi)\bigl(\mathcal F(\phi)+\mathcal K(\phi)\bigr)
  \bigl(\mathcal F(\phi)+2\mathcal K(\phi)\bigr),
\]
with equality if and only if $\phi$ is constant almost everywhere on $[0,1]$.
\end{theorem}

\begin{proof}
Fix $F_0\in(0,1]$ and $a_0=a_0(F_0)$.  By \Cref{lem:cubic-norm} it suffices to show
$\mathcal K(\phi)\le\mathcal K(a_0)$ for $\phi\in\mathcal U(F_0)$, with equality only
if $\phi=a_0$ almost everywhere.  If $F_0=1$, then $(2+u+\phi)^{-2}\le(2+u)^{-2}$ with
equal integrals forces $\phi=0$ almost everywhere.  Let $F_0\in(0,1)$, so $a_0>0$.

\emph{Step 1: a maximizer.}  Let $\phi_n\in\mathcal U(F_0)$ be a maximizing sequence for
$\mathcal K$, with turning points $u_n$.  Let $f_n=\phi_n$ on $[0,u_n]$ and
$f_n=\phi_n(u_n)$ on $(u_n,1]$, and $g_n=\phi_n(u_n)$ on $[0,u_n)$ and $g_n=\phi_n$ on
$[u_n,1]$.  Then $f_n$ is nonincreasing, $g_n$ is nondecreasing,
$\phi_n=\max(f_n,g_n)$, and both $L_n=\phi_n/(1+u)$ and $g_n/(1+u)$ are nonincreasing.
As $\phi_n\ge\phi_n(u_n)$, $F_0=\mathcal F(\phi_n)\le\mathcal F(\phi_n(u_n))$, so
$g_n(0)=\phi_n(u_n)\le a_0$, and for $0\le u_1\le u_2\le1$
\[
  0\le g_n(u_2)-g_n(u_1)\le\frac{g_n(u_1)}{1+u_1}(u_2-u_1)\le a_0(u_2-u_1).
\]
By Helly's selection theorem, applied to the monotone $[0,1]$-valued functions
$e^{-f_n}$, $e^{-g_n}$ and $e^{-L_n}$, along a subsequence $f_n\to f$
(nonincreasing), $g_n\to g$ (nondecreasing, $a_0$-Lipschitz, with $g/(1+u)$
nonincreasing) and $L_n\to L$ (nonincreasing) everywhere; so $\phi_n\to\max(f,g)$
everywhere and $\max(f,g)/(1+u)=L$.  Let $u_*=\sup\{u:f(u)\ge g(u)\}$ ($0$ if the set
is empty), and $\phi^*=f$ on $[0,u_*)$, $\phi^*=g$ on $[u_*,1]$.  For $u<u_*$ there is
$v\in(u,u_*)$ with $f(v)\ge g(v)$, so $f(u)\ge f(v)\ge g(v)\ge g(u)$, and letting
$v\uparrow u_*$, $f(u)\ge g(u_*)$; for $u>u_*$, $f(u)<g(u)$.  So $\phi^*=\max(f,g)$
except possibly at $u_*$, $\phi^*$ is nonincreasing on $[0,u_*]$ and nondecreasing on
$[u_*,1]$, and $\phi^*/(1+u)$ is nonincreasing (on $[0,u_*)$ it is $L$, on $[u_*,1]$ it
is $g/(1+u)$, and $f(u)\ge g(u_*)$ joins them).  So $\phi^*\in\mathcal U$, and by
dominated convergence, with the majorants $(2+u)^{-2}$ and $(1+u+v)^{-3}$, $\mathcal
F(\phi^*)=F_0$ and $\mathcal K(\phi^*)=\sup_{\mathcal U(F_0)}\mathcal K$.

\emph{Step 2: the trough.}  Let $m=\operatorname{ess\,inf}\phi^*$, finite as $F_0>0$,
and $s=1+m$.  Let $a=\sup\{u:\phi^*>m\text{ on }[0,u)\}$ and $b=\inf\{u:\phi^*>m\text{
on }(u,1]\}$ ($\sup\emptyset=0$, $\inf\emptyset=1$).  Since $\phi^*$ attains its
minimum at $u_*$ and $\phi^*(u_*)\le m$, $a\le u_*\le b$; $\phi^*>m$ on $[0,a)\cup
(b,1]$; and on $(a,b)$ the function $\phi^*$ is at most $m$, by unimodality, and at
least $m$ almost everywhere, so $\phi^*=m$ except at most at one point, the set
$\{\phi^*<m\}$ being a null interval.  We claim
\begin{equation}
  \phi^*(v)\le m\frac{1+v}{1+b}\qquad(b<v\le1).
  \label{eq:cubic-envelope}
\end{equation}
For $u<b$ there is $w\in(u,b]$ with $\phi^*(w)\le m$ (if $b=0$, take $w=0$), and for
$v\in(b,1]$, $\phi^*(v)/(1+v)\le\phi^*(w)/(1+w)\le m/(1+w)$; letting $w\to b$ gives
the claim.  If $b<1$, then $m>0$ (otherwise $\phi^*=0$ on $(b,1]$) and
$\phi^*(v)\to m$ as $v\downarrow b$.

\emph{If $a=0$}: then $\phi^*=m$ almost everywhere on $[0,u_*]$, $\phi^*\ge m$ on
$(u_*,1]$, and $\phi^*$ coincides almost everywhere with the function $\tilde\phi$ equal
to $m$ on $[0,u_*]$ and to $\phi^*$ on $(u_*,1]$, which is nondecreasing, finite, and has
$\tilde\phi/(1+u)$ nonincreasing; so $\tilde\phi\in\mathcal C(F_0)$ and
$\mathcal K(\tilde\phi)=\mathcal K(\phi^*)\ge\mathcal K(a_0)$, and \Cref{lem:cubic-C}
gives $\tilde\phi\equiv a_0$.  \emph{If $a=b=1$}: then $u_*=1$, $\phi^*$ is
nonincreasing, and \Cref{lem:cubic-M} with \Cref{lem:cubic-norm} gives $\mathcal
K(\phi^*)\le\mathcal K(a_0)$, with equality only if $\phi^*$ is constant almost
everywhere; as $\phi^*$ is a maximizer, equality holds, so $\phi^*=m$ almost
everywhere, which contradicts $\phi^*>m$ on $[0,1)$.  It remains to exclude the cases
$0<a=b<1$ and $0<a<b\le1$.

\emph{Step 3: $0<a=b<1$.}  Here $m>0$ and $\phi^*(v)\to m$ as $v\downarrow a$.  For
$\delta>0$ the set $E_\delta=\{\phi^*<m+\delta\}$ is an interval with endpoints
$a_\delta\le a<b_\delta$, and $a_\delta\uparrow a$, $b_\delta\downarrow a$ as
$\delta\downarrow0$.  Raising $\phi^*$ to $m+\delta$ on $E_\delta$ changes
$\max(\phi^*(u),\phi^*(v))$ only for $(u,v)\in E_\delta^2$; with
$x^{-3}-y^{-3}\le3x^{-4}(y-x)$ and $x^{-2}-y^{-2}\ge2y^{-3}(y-x)$ for $0<x\le y$, the
loss of $\mathcal K$ is $\Delta\mathcal K_-\le18\lvert E_\delta\rvert\int_{E_\delta}
(m+\delta-\phi^*)$ and the loss of $\mathcal F$ is $\Delta\mathcal F_-\ge12(3+m+
\delta)^{-3}\int_{E_\delta}(m+\delta-\phi^*)>0$, so
\begin{equation}
  \frac{\Delta\mathcal K_-}{\Delta\mathcal F_-}\le\frac32(3+m+\delta)^3(b_\delta-
  a_\delta)\to0\qquad(\delta\downarrow0).
  \label{eq:cubic-loss}
\end{equation}
Let $r_0=\inf\{u\in[0,a]:\phi^*(u)<\infty\}$.

\emph{Case $r_0<a$.}  If $\phi^*$ is not constant on $(r_0,a)$, choose continuity points
$r_0<c_0<c_1<a$ with $\infty>M_0=\phi^*(c_0)>\phi^*(c_1)>m$, and replace $\phi^*$ on
$[c_0,c_1)$ by $\max(\phi^*-\eps,\phi^*(c_1))$; put $y_{\min}=\phi^*(c_1)$.  If
$\phi^*\equiv M_0\in(m,\infty)$ on $(r_0,a)$, replace it there by $M_0-\eps$, and put
$y_{\min}=(m+M_0)/2$.  In both cases the new profile is in $\mathcal U$, by
\eqref{eq:cubic-envelope} at $b=a$ in the second case, and for each small $\delta$ the
intermediate value theorem gives $\eps=\eps(\delta)\downarrow0$ such that the gain
$\Delta\mathcal F_+$ of the lowering equals $\Delta\mathcal F_-$; the lowered values
$y'$ stay above $(m+y_{\min})/2>m+\delta$.  Fix $v_1\in(a,1]$ with
$m(1+v_1)/(1+a)\le(m+y_{\min})/2$.  For $u$ in the lowered set and $v\in(a,v_1]$,
$\phi^*(v)\le y'<y=\phi^*(u)$ by \eqref{eq:cubic-envelope}, and by Cauchy's mean value
theorem on $[y',y]$
\[
  \frac{(1+u+v+y')^{-3}-(1+u+v+y)^{-3}}{(2+u+y')^{-2}-(2+u+y)^{-2}}=\frac32\,
  \frac{(2+u+\xi)^3}{(1+u+v+\xi)^4}\ge\frac{12}{(3+M_0)^4}
\]
for some $\xi\in(y',y)$.  Integrating over the two strips gives $\Delta\mathcal
K_+/\Delta\mathcal F_+\ge24(v_1-a)/(3+M_0)^4$, independent of $\delta$.  With
\eqref{eq:cubic-loss}, $\mathcal K$ increases for small $\delta$, a contradiction.

\emph{Case $r_0=a$}, so $\phi^*=\infty$ on $[0,a)$.  For small $\eta\in(0,a)$ set the
profile to $m+\delta$ on $[a-\eta,b_\delta)$ and keep it elsewhere; the gain of
$\mathcal F$ on $[a-\eta,a)$ is at most $\frac32\eta$, so the intermediate value
theorem gives $\delta=\delta(\eta)\downarrow0$ with $\mathcal F$ unchanged.  By
\eqref{eq:cubic-envelope}, on $(a,1]$ the new profile is at most $(m+\delta)(1+v)/(1+a)$,
so the pairs $(u,v)\in[a-\eta,a)\times(a,1]$ and their mirror images, which contributed
$0$ before, now contribute, and
\[
  \liminf_{\eta\downarrow0}\frac{\Delta\mathcal K_+}{\Delta\mathcal F_+}\ge
  \frac{12\int_a^1\bigl(1+a+v+m\frac{1+v}{1+a}\bigr)^{-3}dv}{6(2+a+m)^{-2}}>0,
\]
which exceeds the limit $0$ in \eqref{eq:cubic-loss}: a contradiction.

\emph{Step 4: $0<a<b\le1$.}  For $\eta\in(0,a)$ let $\tilde\phi_{\eta,\delta}$ equal
$\phi^*$ on $[0,a-\eta)$, $m+\delta$ on $[a-\eta,b]$, and $\max(\phi^*,m+\delta)$ on
$(b,1]$; it lies in $\mathcal U$.  As in Claim~2 of the proof of \Cref{lem:cubic-M},
there is a unique $\delta=\delta(\eta)\in(0,\phi^*(a-\eta)-m)$ with $\mathcal
F(\tilde\phi_{\eta,\delta})=F_0$, and $\delta(\eta)\to0$.  Split $[a-\eta,a)=A\sqcup B$
with $A=\{\phi^*>m+\delta\}$, $B=\{\phi^*\le m+\delta\}$, and let
$C=\{u\in[a,1]:\phi^*(u)<m+\delta\}$, which is $[a,b_\delta)$ up to a null set, with
$b_\delta\downarrow b$.  On $C$,
\[
  \Delta\mathcal F_C=\Bigl(12\int_a^b(s+1+u)^{-3}\,du+o(1)\Bigr)\delta,\qquad
  \Delta\mathcal K_C=\bigl(\lambda_{\rm true}(s,a,b)+o(1)\bigr)\Delta\mathcal F_C .
\]
On $B$, $\lvert B\rvert\le\eta$ and $m<\phi^*\le m+\delta$, so $\Delta\mathcal F_B$ and
$\Delta\mathcal K_B$ are $O(\eta\delta)=O(\eta)\Delta\mathcal F_C$.  On $A$,
$\Delta\mathcal F_A=\Delta\mathcal F_B+\Delta\mathcal F_C$.  Dropping the pairs in
$A\times[0,a)$ and their mirror images, which can only gain, and using that on $[a,1]$
the new profile is at most $\bar\phi$ computed with $m+\delta$ in place of $m$, by
\eqref{eq:cubic-envelope}: for $u\in A$ with old value $y=\phi^*(u)$, the gain is at least
$H_{\min}$ evaluated with $u$ in place of $a$ in the integrand.  For $0\le z_1<z_2$,
$u\mapsto(1+u+v+z_1)^{-3}-(1+u+v+z_2)^{-3}$ is decreasing, so $u\le a$ may be replaced
by $a$; and the gain of $\mathcal F$ at $u$, $12\int_{m+\delta}^y(2+u+\tau)^{-3}d\tau$,
is at most $(1+O(\eta))$ times its value at $u=a$, uniformly in $y\in(m+\delta,\infty]$.
So by \Cref{lem:cubic-exchange} at $s+\delta$,
\[
  \frac{\Delta\mathcal K_A}{\Delta\mathcal F_A}\ge\bigl(1-O(\eta)\bigr)\min\bigl(R_{\rm
  tan}(s+\delta,a,b),S_{\rm full}(s+\delta,a,b)\bigr).
\]
The minimum is continuous in $s$ and exceeds $\lambda_{\rm true}(s,a,b)$ at $\delta=0$,
so $\Delta\mathcal K_A-\Delta\mathcal K_B-\Delta\mathcal K_C>0$ for small $\eta$: a
contradiction.

So $a=0$ in Step 2, and every maximizer equals $a_0$ almost everywhere.
\end{proof}

\begin{theorem}[The cubic inequality on one chart]
\label{thm:cubic}
Let $h:\R^3_{\ge0}\to[0,\infty)$ be continuous, symmetric, convex and positively
homogeneous; monotonicity is not assumed.  Put $K=K_1(h)$,
$F=F_1(h)=U(K,\{e_0,e_1,e_2,e_3\})$, $C=\mathbf\Delta_3$, and let $K_{\rm act}=K(F)$ be
the kernel of $F$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item The cubic inequality holds in both forms:
        \[
          6\area K^2\area C\le6\area{K_{\rm act}}^2\area C\le\area F\bigl(\area F+
          \area{K_{\rm act}}\bigr)\bigl(\area F+2\area{K_{\rm act}}\bigr),
        \]
        and hence also $6\area K^2\area C\le\area F(\area F+\area K)(\area F+2\area
        K)$.
  \item Equality holds in the form with the prescribed guard $K$ if and only if
        $h=a\max_ix_i$ for some $a\ge0$, and in the form with the kernel $K_{\rm act}$
        if and only if $\Dop h(x)=a\,x_{(2)}$ on $\R^3_{\ge0}$ for some $a\ge0$
        \textup(equivalently, $F=F_1(a\max_ix_i)$ and $K_{\rm act}=K_1(a\max_ix_i)$\textup).
\end{enumerate}
\end{theorem}

\begin{proof}
By \Cref{lem:cubic-kernel}, $K_{\rm act}=K_1(\tilde h)$ and $F=F_1(\tilde h)$ for a
continuous, symmetric, convex, positively homogeneous $\tilde h\ge0$.  The first
inequality in (1) holds because $K\subseteq K_{\rm act}$.  So it suffices to prove
the inequality $6\mathsf k(h)^2\le\mathsf f(h)(\mathsf f(h)+\mathsf k(h))(\mathsf
f(h)+2\mathsf k(h))$ and its equality case for every $h$ in the class: applied to
$\tilde h$ it gives the form with the kernel, and applied to $h$ the last inequality
of (1).

Let $g(x,y)=\inf_{z\ge0}h(x,y,z)$ and $\phi(u)=g(1,u)$ for $u\in[0,1]$.  As in the
proof of \Cref{thm:highdim-bound} (with $d=3$, $r=1$), the infimum is attained at
some $z\le\max(x,y)$, so $\phi(u)=\min_{0\le v\le1}h(1,u,v)$; this is the function
$\phi$ of \Cref{sec:rank3}, and $\phi(u)/(1+u)$ is nonincreasing by
\Cref{lem:perspective}.  Since $(u,v)\mapsto h(1,u,v)$ is jointly convex, $\phi$ is
convex and continuous, hence unimodal, so $\phi\in\mathcal U$.

On $[0,1]^2$, symmetry gives $h(1,u,v)\ge\max(\phi(u),\phi(v))$.  Writing points of
the chamber where $x_i$ is largest as $r(1,u,v)$ after a permutation, and integrating
$r$, $\mathsf k(h)=\int e^{-(\sigma+h)}=6\iint_{[0,1]^2}(1+u+v+h(1,u,v))^{-3}\le
\mathcal K(\phi)$.  On the chamber $x_1\ge x_2\ge x_3$, deleting $x_1$ down to
$wx_2$ with $w\in[0,1]$ gives $\Dop h(x)\le\min_{0\le w\le1}h(wx_2,x_2,x_3)=
x_2\phi(x_3/x_2)$ for $x_2>0$.  With $x_2=ux_1$, $x_3=vx_1$ and then $v=uw$, and
$\int_0^1u(1+Au)^{-3}du=\frac1{2(1+A)^2}$,
\[
  \begin{aligned}
  \mathsf f(h)=\int e^{-(\sigma+\Dop h)}&\ge12\iint_{0\le v\le u\le1}
  \frac{du\,dv}{(1+u+v+u\phi(v/u))^3}\\
  &=12\int_0^1\!\!\int_0^1\frac{u\,du\,dw}{(1+u(1+w+\phi(w)))^3}=\mathcal F(\phi)>0 .
  \end{aligned}
\]
By \Cref{thm:cubic-profile} and \Cref{lem:cubic-norm}, $\mathcal K(\phi)\le\Psi(\mathcal
F(\phi))$, and as $\Psi$ is increasing and $\mathcal F(\phi)\le\mathsf f(h)\le1$,
\[
  \mathsf k(h)\le\mathcal K(\phi)\le\Psi(\mathcal F(\phi))\le\Psi(\mathsf f(h)),
\]
which is the inequality, by \Cref{lem:cubic-norm}.

If equality holds, every step is an equality.  So $\mathcal K(\phi)=\Psi(\mathcal
F(\phi))$, and $\phi$ is constant, equal to some $a\ge0$, by \Cref{thm:cubic-profile} and
continuity; and $h(1,u,v)=\max(\phi(u),\phi(v))=a$ almost everywhere on $[0,1]^2$,
hence everywhere, so $h=a\max_ix_i$ by symmetry and homogeneity.  Conversely, for
$h=a\max_ix_i$, $\Dop h=ax_{(2)}$, $\phi\equiv a$, $\mathsf k(h)=\mathcal K(a)$ and
$\mathsf f(h)=\mathcal F(a)$, and \Cref{lem:cubic-norm} gives equality.

For the kernel form, equality holds if and only if $\tilde h=a\max_ix_i$.  If so, then
$F=F_1(\tilde h)=F_1(a\max_ix_i)$, and comparing the gauges $\sigma+\Dop h$ and
$\sigma+ax_{(2)}$ of $F$ on the orthant (\Cref{lem:chart}(2)) gives $\Dop h=ax_{(2)}$.
Conversely, if $\Dop h=ax_{(2)}$, then $F=F_1(a\max_ix_i)$, whose kernel is
$K_1(a\max_ix_i)$ by \Cref{lem:chart}(3) for $a>0$ (for $a=0$, $F=\mathbf\Delta_3$ is
convex); so $K_1(\tilde h)=K_1(a\max_ix_i)$ and $\tilde h=a\max_ix_i$ by the uniqueness
in \Cref{lem:cubic-kernel}.
\end{proof}

\section{Deleted moments in every dimension}
\label{sec:dm}

In this section $d\ge2$, $X=(X_1,\ldots,X_d)$ is a vector of independent standard
exponential variables with decreasing order statistics $X_{(1)}\ge\cdots\ge
X_{(d)}$, and $X_{(d+1)}=0$.  By~\cite{Renyi}, as recalled in \Cref{sec:highdim},
the gaps $G_k=X_{(k)}-X_{(k+1)}$, $1\le k\le d$, are independent, $G_k$ exponential
with rate $k$, and, the $X_l$ being i.i.d.\ with a continuous law, the labels of the
order statistics form a uniformly random permutation independent of the values.  For $0\le j\le d-1$ and a function $h\ge0$
on $\R^d_{\ge0}$ let
\[
  \Dop_jh(x)=\inf\bigl\{h(y):\ y\in\R^d_{\ge0},\ y\le x,\ \#\{l:y_l\ne x_l\}\le j\bigr\},
\]
the least value of $h$ after lowering at most $j$ coordinates, each to any smaller
nonnegative value; $\Dop_1=\Dop$.  We write $M(x)=\max_lx_l$ and
$\mathcal I_d$ for the set of nonzero continuous, nonnegative, positively homogeneous
functions on $\R^d_{\ge0}$; no convexity is assumed.  For $h\in\mathcal I_d$,
$0<\E h(X)^r<\infty$, since $h$ is positive on a nonempty open set and $h\le
(\max_{\sigma(x)=1}h)\,\sigma$.  For $1\le i\le d$, $r\ge0$ and $a\ge0$ put
\[
  A_i(r,a)=\E\bigl[X_{(i)}^re^{-aX_{(i)}}\bigr],\qquad A_{d+1}(r,a)=0,\qquad
  L_i(r,a)=(i+a)\frac{A_i(r+1,a)}{A_i(r,a)},
\]
\[
  J_i(d;r,a)=L_i(r,a)-L_1(r,a).
\]

\subsection{The box phase}

\begin{lemma}[Integration by parts]
\label{lem:dm-ibp}
For $1\le i\le d$, $r\ge0$ and $a\ge0$,
\[
  i\,A_{i+1}(r+1,a)=(i+a)A_i(r+1,a)-(r+1)A_i(r,a);
\]
in particular $L_i(r,a)-(r+1)=iA_{i+1}(r+1,a)/A_i(r,a)\ge0$.
\end{lemma}

\begin{proof}
Let $\varphi(y)=y^{r+1}e^{-ay}$.  Since $X_{(i)}=X_{(i+1)}+G_i$ with $G_i$
independent of $X_{(i+1)}$ and of rate $i$, an integration by parts in $G_i$ gives,
for every $v\ge0$, $\int_0^\infty\varphi(v+g)\,ie^{-ig}\,dg=\varphi(v)+\int_0^\infty
\varphi'(v+g)e^{-ig}\,dg$, so $\E\varphi(X_{(i)})=\E\varphi(X_{(i+1)})+i^{-1}\E
\varphi'(X_{(i)})$.  As $\varphi'(y)=(r+1)y^re^{-ay}-ay^{r+1}e^{-ay}$, this is
$iA_i(r+1,a)=iA_{i+1}(r+1,a)+(r+1)A_i(r,a)-aA_i(r+1,a)$.  For $i=d$ both sides use
$X_{(d+1)}=0$ and $\varphi(0)=0$.
\end{proof}

\begin{lemma}[The pair facet]
\label{lem:dm-pair}
Let $1\le i\le d$, $r>0$, $a\ge0$, and let $\psi$ be a $C^1$ function on
$(0,\infty)$ with $\psi'(y)=y^{r-1}e^{-ay}$.  For $0<\eps<\frac12$ put
$Z_i^\eps=\max\{X_{(i)},(X_{(i)}+X_{(i+1)})/(2-\eps)\}$.  Then
\[
  \E\bigl[\psi(Z_i^\eps)-\psi(X_{(i)})\bigr]=\frac{\eps^2}4\,i\,A_{i+1}(r+1,a)+o(\eps^2)
  \qquad(\eps\downarrow0).
\]
\end{lemma}

\begin{proof}
For $i=d$, $Z_d^\eps=X_{(d)}$ and both sides vanish.  Let $i<d$, condition on
$X_{(i+1)}=v>0$ and write $G=G_i$.  Then $Z_i^\eps-X_{(i)}=\Delta$ with
$\Delta=(\eps v-(1-\eps)G)_+/(2-\eps)$, which is positive only for
$G<\eps v/(1-\eps)\le2\eps v$.  Substituting $G=\eps vw/(1-\eps)$, $0\le w\le1$, so that
$\Delta=\eps v(1-w)/(2-\eps)$,
\[
  \eps^{-2}\E\bigl[\psi(Z_i^\eps)-\psi(X_{(i)})\bigm|v\bigr]
  =\frac v{1-\eps}\int_0^1ie^{-iG}\,
  \frac{\psi(v+G+\Delta)-\psi(v+G)}{\eps}\,dw .
\]
As $\eps\downarrow0$ the integrand tends to $i\psi'(v)v(1-w)/2$, so the right side
tends to $iv^2\psi'(v)/4=\frac i4v^{r+1}e^{-av}$.  The arguments of $\psi'$ lie in
$[v,3v]$, where $\psi'\le3^{\lvert r-1\rvert}v^{r-1}e^{-av}$, and $\Delta\le\eps v$;
so the integrand is at most $i3^{\lvert r-1\rvert}v^re^{-av}$, and the conditional
quantities are dominated by $2i3^{\lvert r-1\rvert}v^{r+1}e^{-av}$, which is integrable
in $v=X_{(i+1)}$.  Dominated convergence, first in $w$ and then in $v$, gives the
claim.
\end{proof}

\begin{theorem}[The box phase of the deleted moments]
\label{thm:box-all}
Let $d\ge2$, $2\le i\le d$, $j=i-1$ and $r>0$.  Then $\Dop_jM(x)=x_{(i)}$, so
\[
  \sup_{h\in\mathcal I_d}\frac{\E(\Dop_jh(X))^r}{\E h(X)^r}\ \ge\
  \frac{\E X_{(i)}^r}{\E X_{(1)}^r},
\]
and:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item if $J_i(d;r,0)\le0$, that is, if
        \[
          i\,\frac{\E X_{(i)}^{r+1}}{\E X_{(i)}^r}\le
          \frac{\E X_{(1)}^{r+1}}{\E X_{(1)}^r},
        \]
        then equality holds, and the $h\in\mathcal I_d$ attaining it are exactly the
        functions $cM$, $c>0$;
  \item if $J_i(d;r,0)>0$, then for all sufficiently small $\eps>0$ the symmetric,
        convex, coordinatewise nondecreasing function
        $h_\eps(x)=\max\{x_{(1)},(x_{(1)}+x_{(2)})/(2-\eps)\}$ has
        $\E(\Dop_jh_\eps(X))^r/\E h_\eps(X)^r>\E X_{(i)}^r/\E X_{(1)}^r$.
\end{enumerate}
In particular the maximum coordinate is optimal for the deleted $r$-th moment
after $i-1$ deletions, among all of $\mathcal I_d$ and among its convex members
alike, if and only if $J_i(d;r,0)\le0$.
\end{theorem}

For $i=2$ the deletion is $\Dop$, and the convex members of $\mathcal I_d$ are the
functions of \eqref{eq:Rnr}.

\begin{remark}
\label{rem:box-calib}
(a) For $d=3$, $i=2$ and $p=r+1$, the densities $3e^{-y}(1-e^{-y})^2$ and
$6e^{-2y}(1-e^{-y})$ of $X_{(1)}$ and $X_{(2)}$ give $A_1(r,0)=3\Gamma(p)(1-2^{1-p}+3^{-p})$
and $A_2(r,0)=6\Gamma(p)(2^{-p}-3^{-p})$, and a direct computation gives
\[
  J_2(3;r,0)=-\frac{(r+1)\,3^{-p}\bigl(3(3/4)^p-3(1/2)^p+(1/3)^p-1\bigr)}
  {3(2^{-p}-3^{-p})(1-2^{1-p}+3^{-p})} .
\]
So $J_2(3;r,0)=0$ is the equation defining $r^*$ in \Cref{thm:rank3}, and by
\Cref{thm:rank3} and \Cref{thm:box-all}, $J_2(3;r,0)\le0$ exactly when $0<r\le r^*$.
(b) For $d=4$, $i=2$, the densities of $X_{(1)}$ and $X_{(2)}$ give $\E X_{(2)}^r/\E
X_{(1)}^r=R_{\rm box}(r)$ of \Cref{thm:rank4-box}; so \Cref{thm:rank4-box} and
\Cref{thm:box-all}(i) give $J_2(4;r,0)>0$ for every $r>0$.  (c) At $r=1$, $i=2$,
with $\Hn_d$ and $\Hn^{(2)}_d=\sum_{k\le d}k^{-2}$, the gap representation gives
$\E X_{(1)}=\Hn_d$, $\E X_{(1)}^2=\Hn^{(2)}_d+\Hn_d^2$, $\E X_{(2)}=\Hn_d-1$ and $\E
X_{(2)}^2=\Hn^{(2)}_d-1+(\Hn_d-1)^2$, hence
\begin{equation}
  J_2(d;1,0)=\frac{\Hn^{(2)}_d(\Hn_d+1)+\Hn_d^2(\Hn_d-3)}{\Hn_d(\Hn_d-1)} .
  \label{eq:J2d1}
\end{equation}
This is $-\frac13$ at $d=2$ and $-\frac7{165}$ at $d=3$, so \Cref{thm:box-all} gives
$R_{2,1}=\E X_{(2)}/\E X_{(1)}=\frac13$ and $R_{3,1}=\frac5{11}$, the values of
\Cref{thm:local}, now over all of $\mathcal I_d$.
\end{remark}

The proof of \Cref{thm:box-all}(i) compares two families of probability laws on
cubes.  For $n\ge0$, $A>0$ and $p\ge1$ let $\bP_{n,A,p}$ be the probability on
$[0,1]^n$ with density proportional to $(A+x_1+\cdots+x_n)^{-p-n}$ (the point mass
if $n=0$), and put $\eta(x)=x/(e^x-1)$, $\eta(0)=1$, a strictly decreasing
function.

\begin{lemma}[Cube laws]
\label{lem:cube-law}
Let $n\ge0$, $A>0$, $p\ge1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Let $\Xi$ have density proportional to $x^{p-1}e^{-Ax}(1-e^{-x})^n$ on
        $(0,\infty)$, and given $\Xi=x$ let the $n$ coordinates be independent with
        density $xe^{-xv}/(1-e^{-x})$ on $[0,1]$.  The coordinates then have law
        $\bP_{n,A,p}$.  We call $\Xi$ the latent variable of $\bP_{n,A,p}$.
  \item $\sfb(n,A,p)\defeq A\,\E\Xi-p=n\,\E\eta(\Xi)$; it is $0$ for $n=0$, and for
        $n\ge1$ it is continuous and strictly increasing in $A$, with
        $\sfb(n,A,p)\to0$ as $A\downarrow0$.
  \item The latent law of $\bP_{n-1,A+1,p+1}$ is that of $\bP_{n,A,p}$ tilted by
        $\eta$ \textup($n\ge1$\textup); hence
        $\sfb(n-1,A+1,p+1)=\frac{n-1}n\,\E[(n\eta(\Xi))^2]/\E[n\eta(\Xi)]$.
  \item For $n\ge1$ and $0<u\le1$, under $\bP_{n,A,p}$, conditionally on the
        largest coordinate having a given label and the value $u$, the other $n-1$
        coordinates divided by $u$ have law $\bP_{n-1,A/u+1,p+1}$; and the
        distribution function $F_{n,A,p}$ of the largest coordinate satisfies
        $u\,\frac d{du}\log F_{n,A,p}(u)=\sfb(n,A/u,p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\int_0^\infty x^{p-1}e^{-Ax}(1-e^{-x})^n\prod_{k\le n}\frac{xe^{-xv_k}}{1-e^{-x}}\,dx
=\Gamma(p+n)(A+\sum_kv_k)^{-p-n}$.  (b) The derivative of
$x^pe^{-Ax}(1-e^{-x})^n$ is $x^{p-1}e^{-Ax}(1-e^{-x})^n\,(p-Ax+n\eta(x))$, and its
integral over $(0,\infty)$ vanishes, as the function vanishes at both ends; this
gives the identity, and $\Xi$ is a gamma variable when $n=0$.  Raising $A$
multiplies the density of $\Xi$ by a decreasing function, which lowers $\Xi$ in
the likelihood-ratio order and so raises $\E\eta(\Xi)$ strictly, $\eta$ being
strictly decreasing.  As $A\downarrow0$ the total mass $\int x^{p-1}e^{-Ax}
(1-e^{-x})^ndx$ tends to $\infty$ while the mass of every $[0,N]$ stays bounded, so
$\Xi\to\infty$ in probability and $\E\eta(\Xi)\to0$.  Continuity is dominated
convergence.  (c) $x^pe^{-(A+1)x}(1-e^{-x})^{n-1}=x^{p-1}e^{-Ax}(1-e^{-x})^n\,\eta(x)$.
(d) On the cell where coordinate $k$ is largest write $x=(u,uv)$ with
$v\in[0,1]^{n-1}$; the density becomes $u^{n-1}(A+u+u\sum v)^{-p-n}\propto
(A/u+1+\sum v)^{-(p+1)-(n-1)}$ at fixed $u$.  By (a),
$F_{n,A,p}(u)=\int x^{p-1}e^{-Ax}(1-e^{-ux})^n\,dx/\int x^{p-1}e^{-Ax}(1-e^{-x})^n\,dx$;
substituting $y=ux$ in the numerator gives $u^{-p}N(A/u)$ with
$N(A)=\int y^{p-1}e^{-Ay}(1-e^{-y})^n\,dy$, and $-N'/N$ is the mean of the latent
variable, so $u\frac d{du}\log F=-p+(A/u)\E_{A/u}\Xi=\sfb(n,A/u,p)$.
\end{proof}

\begin{lemma}[A valley]
\label{lem:valley}
Let $0\le n<m$, $A>B>0$, $p>0$, $c>0$, and let $Z$, $W$ have densities proportional to
$z^{p-1}e^{-cz}(1-e^{-z/A})^n$ and $z^{p-1}e^{-cz}(1-e^{-z/B})^m$ on $(0,\infty)$.
If $n=0$, $Z$ is smaller than $W$ in the likelihood-ratio order.  If $n\ge1$ and
$\E Z=\E W$, then $\E\kappa(Z)>\E\kappa(W)$ for every strictly convex $\kappa$ with
$\kappa(Z),\kappa(W)$ integrable; in particular $\operatorname{Var}Z>\operatorname{Var}W$.
\end{lemma}

\begin{proof}
The density ratio is a constant times $\varrho(z)=(1-e^{-z/A})^n/(1-e^{-z/B})^m$.  For
$n=0$ it is decreasing.  For $n\ge1$,
$\frac d{dz}\log\varrho=\frac{n/A}{e^{z/A}-1}-\frac{m/B}{e^{z/B}-1}$ vanishes exactly
when $(e^{z/B}-1)/(e^{z/A}-1)=mA/(nB)$.  With $\phi(y)=(e^y-1)/y=\int_0^1e^{ty}dt$,
which is increasing and strictly log-convex, the left side is
$\frac AB\phi(z/B)/\phi(z/A)$, and $\frac d{dz}\log$ of it is
$z^{-1}(\chi(z/B)-\chi(z/A))>0$, where $\chi(y)=y(\log\phi)'(y)$ is strictly
increasing; it increases from $A/B<mA/(nB)$ to $\infty$.  So $\log\varrho$ has one
critical point, is decreasing before it (near $0$ the derivative is $(n-m)/z+O(1)$)
and increasing after it (at infinity the first term dominates).  With equal masses
and equal means the difference of the two densities therefore changes sign exactly
twice, with signs $+,-,+$: one sign change would order the two laws stochastically
and make the means unequal.  Let $\ell$ be the affine function agreeing with $\kappa$
at the two sign changes; then $\kappa-\ell$ has the same signs as the density
difference, and since affine functions integrate to zero against it, $\E\kappa(Z)-
\E\kappa(W)=\int(\kappa-\ell)(f_Z-f_W)>0$.
\end{proof}

\begin{lemma}[A shift crossing]
\label{lem:shift}
Let $1\le n<m$, $A>B>0$, $p\ge1$, let $\Xi_n,\Xi_m$ be the latent variables of
$\bP_{n,A,p}$ and $\bP_{m,B,p}$, with continuous increasing quantile functions
$x(v),y(v)$, $0<v<1$.  For every $c\ge\log(m/n)$ there is $v_c\in[0,1]$ with
$y(v)-x(v)\le c$ for $v<v_c$ and $y(v)-x(v)>c$ for $v>v_c$.
\end{lemma}

\begin{proof}
Let $f_n,f_m$ be the densities and $\psi_c(z)=\log f_m(z+c)-\log f_n(z)$.  Then
\[
  \psi_c'(z)=(A-B)-\frac{(p-1)c}{z(z+c)}+\frac m{e^{z+c}-1}-\frac n{e^z-1}.
\]
The second term is nondecreasing as $p\ge1$.  The derivative of the last two terms is
$ne^z(e^z-1)^{-2}-me^{-c}e^z(e^z-e^{-c})^{-2}>0$, since $me^{-c}\le n$ and
$0<e^z-1<e^z-e^{-c}$.  So $\psi_c'$ increases strictly, from $-\infty$ at $0$ to
$A-B>0$ at $\infty$, and $f_m(z+c)/f_n(z)$ decreases and then increases, with
limit $\infty$ at both ends.  As $\int_0^\infty f_m(z+c)\,dz=\Pr(\Xi_m>c)<1$, the
ratio minus $1$ has signs $+,-,+$.  Hence
$\Gamma(z)=\Pr(\Xi_m\le z+c)-\Pr(\Xi_n\le z)$, with $\Gamma(0)>0$ and
$\Gamma(\infty)=0$, increases, decreases and then increases to $0$; so it is
positive before a single point $z_*$ and negative after it.  Since
$y(v)>x(v)+c$ exactly when $\Gamma(x(v))<0$, the claim holds with $v_c=\Pr(\Xi_n\le
z_*)$.
\end{proof}

\begin{lemma}[Persistence and inheritance]
\label{lem:inherit}
Let $0\le n<m$, $A>B>0$, $p\ge1$, and $\sfb(n,A,p)\le\sfb(m,B,p)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item $\sfb(n,cA,p)\le\sfb(m,cB,p)$ for every $c\ge1$, strictly for $c>1$ if
        $n\ge1$.
  \item $F_{n,A,p}(u)\ge F_{m,B,p}(u)$ for $0<u\le1$, strictly for $0<u<1$ if $n\ge1$.
  \item If $n\ge1$, then $\sfb(n-1,A+1,p+1)<\sfb(m-1,B+1,p+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $n=0$ the left side is $0<\sfb(m,cB,p)$.  Let $n\ge1$.  Let $Z_c=A\,\Xi$
with $\Xi$ the latent variable of $\bP_{n,cA,p}$, and $W_c=B\,\Xi'$ with $\Xi'$ that of
$\bP_{m,cB,p}$; their densities are proportional to $z^{p-1}e^{-cz}(1-e^{-z/A})^n$ and
$z^{p-1}e^{-cz}(1-e^{-z/B})^m$, and $\sfb(n,cA,p)-\sfb(m,cB,p)=c\,\delta(c)$ with
$\delta(c)=\E Z_c-\E W_c$.  In this exponential family $\frac d{dc}\E Z_c=
-\operatorname{Var}Z_c$, so at every zero of $\delta$, \Cref{lem:valley} gives
$\delta'<0$.  A $C^1$ function that is $\le0$ at $1$ and has negative derivative at
each of its zeros is negative on $(1,\infty)$.  (b) By \Cref{lem:cube-law}(d) and
(a) with $c=1/u$, $\frac d{du}\log F_{n,A,p}\le\frac d{du}\log F_{m,B,p}$ on
$(0,1]$, strictly on $(0,1)$ if $n\ge1$; integrate from $u$ to $1$, where both
functions equal $1$.  (c) As $\sfb(m,\cdot,p)$ is continuous, increasing and tends
to $0$, and $\sfb(n,A,p)>0$, there is $B'\in(0,B]$ with $\sfb(m,B',p)=\sfb(n,A,p)$;
since $\sfb(m-1,B+1,p+1)\ge\sfb(m-1,B'+1,p+1)$ by \Cref{lem:cube-law}(b), we may
assume $\sfb(m,B,p)=\sfb(n,A,p)$, that is, $\E\,m\eta(\Xi_m)=\E\,n\eta(\Xi_n)$.
Put $\Phi(v)=\log(m\eta(y(v)))-\log(n\eta(x(v)))$ in the notation of
\Cref{lem:shift}.  At a zero $v_0$ of $\Phi$: $y_0>x_0$, as $\eta$ decreases and
$m>n$; and $c_0=y_0-x_0>\log(m/n)$, as $e^x\eta(x)=x/(1-e^{-x})$ increases strictly.
By \Cref{lem:shift} at the levels $c\in(\log(m/n),c_0]$, $y-x$ cannot exceed $c_0$
before $v_0$, nor drop below any such $c$ after $v_0$; so $y(v)\ge x(v)+c_0$ and
$x(v)\ge x_0$ for $v>v_0$, and $y(v)\le x(v)+c_0$ for $v<v_0$.  As $\eta$ decreases and $\log\eta$ is strictly concave
($(\log\eta)''=-x^{-2}+\frac14\sinh^{-2}(x/2)<0$),
$\Phi(v)\le\log(m/n)+\log\eta(x_0+c_0)-\log\eta(x_0)=0$; similarly $\Phi\ge0$ for
$v<v_0$.  So the decreasing functions $\varphi=m\eta(y(v))$ and $\vartheta=n\eta(x(v))$
satisfy $\varphi\ge\vartheta$ before some $v_0$ and $\varphi\le\vartheta$ after it, and
$\int_0^1(\varphi-\vartheta)\,dv=0$.  With $\kappa_0=\varphi(v_0)+\vartheta(v_0)$, the
factors $\varphi-\vartheta$ and $\varphi+\vartheta-\kappa_0$ have the same sign, so
$\int(\varphi^2-\vartheta^2)=\int(\varphi-\vartheta)(\varphi+\vartheta-\kappa_0)\ge0$.
By \Cref{lem:cube-law}(c),
$\sfb(m-1,B+1,p+1)\ge\frac{m-1}m\frac{\E\vartheta^2}{\E\vartheta}
>\frac{n-1}n\frac{\E\vartheta^2}{\E\vartheta}=\sfb(n-1,A+1,p+1)$.
\end{proof}

\begin{lemma}[Ordered comparison]
\label{lem:ordered}
Let $0\le n<m$, $A>B>0$, $p\ge1$, $\sfb(n,A,p)\le\sfb(m,B,p)$.  Let $U$ be the
decreasingly ordered sample of $\bP_{n,A,p}$ and $W$ the $n$ largest coordinates,
decreasingly ordered, of a sample of $\bP_{m,B,p}$.  For every bounded measurable $f$
on $\{1\ge w_1\ge\cdots\ge w_n\ge0\}$ that is nondecreasing in each coordinate,
$\E f(U)\le\E f(W)$; if $n\ge1$ and $f$ is not almost everywhere constant, the
inequality is strict.
\end{lemma}

\begin{proof}
Induction on $n$; $n=0$ is trivial.  Let $n\ge1$.  By \Cref{lem:cube-law}(d), given
that the largest coordinate equals $u$, the other coordinates are $u$ times a sample
of $\bP_{n-1,A/u+1,p+1}$, respectively $\bP_{m-1,B/u+1,p+1}$, and
\Cref{lem:inherit}(a) with $c=1/u$ and then (c) give
$\sfb(n-1,A/u+1,p+1)\le\sfb(m-1,B/u+1,p+1)$.  Let $\varphi_n(u)$, $\varphi_m(u)$ be
the conditional expectations of $f(U)$, $f(W)$ given the largest coordinate $u$.
The induction hypothesis, applied to $w'\mapsto f(u,uw')$, gives
$\varphi_n\le\varphi_m$.  Moreover $\varphi_m$ is nondecreasing: given the maximum
$u$, the latent rate $\lambda$ of the other coordinates (taken absolutely, on
$[0,u]$) has density proportional to $\lambda^pe^{-(B+u)\lambda}(1-e^{-u\lambda})^{m-1}$,
and for $u<u'$ the ratio of these densities,
$e^{-(u'-u)\lambda}\bigl((1-e^{-u'\lambda})/(1-e^{-u\lambda})\bigr)^{m-1}$, decreases in
$\lambda$, because $t\mapsto t/(e^t-1)$ decreases; and given $\lambda$ the coordinates
are independent with distribution function $(1-e^{-\lambda w})/(1-e^{-\lambda u})$
on $[0,u]$, which increases in $\lambda$ and decreases in $u$.  Quantile coupling of
$\lambda$ and of each coordinate raises every coordinate when $u$ is raised.  Hence,
by \Cref{lem:inherit}(b),
\[
  \E f(U)=\E\varphi_n(U_1)\le\E\varphi_m(U_1)\le\E\varphi_m(W_1)=\E f(W).
\]
If $f$ is not a.e.\ constant, $\varphi_m$ is not constant on $(0,1)$: otherwise,
with $f_0=\lim_{u\downarrow0}f(u,\ldots,u)$, we would have $\E f(W)=\varphi_m(u)\le
f(u,\ldots,u)$ for all $u$, so $\E f(W)\le f_0\le f(W)$ almost surely, and $f=f_0$
a.e., since $W$ has a positive density on the chamber.  Then
$\E\varphi_m(W_1)-\E\varphi_m(U_1)=\int_{(0,1)}(F_{n,A,p}-F_{m,B,p})\,d\varphi_m>0$ by
the strict part of \Cref{lem:inherit}(b).
\end{proof}

\begin{lemma}[A projection inequality]
\label{lem:projection}
Let $0\le n<m$, $B>0$, $A\ge B+m-n$, $p\ge1$, and $\sfb(n,A,p)\le\sfb(m,B,p)$.  For
each $n$-element subset $S\subseteq\{1,\ldots,m\}$ let $D_S\subseteq[0,1]^S$ be
measurable.  Then
\[
  \bP_{m,B,p}\{x:\ x_S\in D_S\text{ for every }S\}\le\binom mn^{-1}\sum_S\bP_{n,A,p}(D_S),
\]
where $\bP_{n,A,p}$ is placed on the coordinates $S$.
\end{lemma}

\begin{proof}
For $n=0$ the right side is $1$ unless $D_\emptyset=\emptyset$, when both sides
vanish.  Let $n\ge1$, write $\bP_m,\bP_n$, and let $a_S=\bP_n(D_S)$.  Let $\mathcal
F$ be the set of tuples $f=(f_S)_S$ of measurable $0\le f_S\le1$ on $[0,1]^S$ with
$\int f_S\,d\bP_n=a_S$, a weak-$*$ compact subset of $\prod_SL^\infty([0,1]^S)$, and
\[
  \Omega(f)=\int\min_Sf_S(x_S)\,d\bP_m(x),\qquad
  T(f)=\sum_S\int\Bigl(\sum_{l\in S}x_l\Bigr)f_S(x)\,d\bP_n(x).
\]
$\Omega$ is the infimum over measurable partitions $(\Pi_S)$ of $[0,1]^m$ of the
weak-$*$ continuous linear functionals $\sum_S\int_{\Pi_S}f_S(x_S)\,d\bP_m$ (the
image of $\bP_m$ restricted to $\Pi_S$ under $x\mapsto x_S$ is absolutely
continuous), so it is upper semicontinuous; $T$ is continuous.  So $\Omega$ attains its
maximum on $\mathcal F$, and $T$ attains its minimum on the compact set of
maximizers, at some $f$.

\emph{Compression.}  Fix a coordinate $l$.  For $S\ni l$ and fixed $x_{S\setminus
l}$, the conditional law $\mu$ of $x_l$ under $\bP_n$ has density proportional to
$(A+\sum_{S\setminus l}x+x_l)^{-p-n}$, and for fixed $x_{-l}$ the conditional law $\nu$
of $x_l$ under $\bP_m$ has density proportional to $(B+\sum_{k\ne l}x_k+x_l)^{-p-m}$.
The logarithmic derivative of $d\nu/d\mu$ is
$-\frac{p+m}{B+\sum_kx_k}+\frac{p+n}{A+\sum_{S}x}<0$, because the $m-n$ coordinates
outside $S$ sum to at most $m-n\le A-B$.  So among sets of given $\mu$-mass, an
initial interval has the largest $\nu$-mass, strictly unless the set is an initial
interval up to null sets.  Replace each section $x_l\mapsto f_S(x)$, $S\ni l$, by its
nonincreasing rearrangement with respect to $\mu$; this keeps $\int f_S\,d\bP_n$.  For
each level $\lambda$ the $x_l$-section of $\{\min_Sf_S>\lambda\}$ is the intersection
of the sections of $\{f_S>\lambda\}$, $S\ni l$, with a condition not involving $x_l$;
after the rearrangement these sections are nested initial intervals whose
$\nu$-masses are at least those before, so the $\nu$-mass of the intersection does not
decrease.  By the layer-cake formula $\Omega$ does not decrease.  By the
rearrangement inequality $\int x_lf_S\,d\mu$ decreases strictly unless the section was
already nonincreasing $\mu$-a.e., and the rest of $T$ is unchanged.  So the chosen $f$
has every section nonincreasing a.e., in every coordinate.  Extending $f_S$ by $0$
outside $[0,1]^S$, the averages of $f_S$ over $x+[0,\delta]^S$ are nonincreasing in
each coordinate of $x$, and their upper limit as $\delta\downarrow0$ is a coordinatewise
nonincreasing function equal to $f_S$ almost everywhere, by Lebesgue's differentiation
theorem.  So we may take each $f_S$ coordinatewise nonincreasing.

\emph{Comparison.}  For $x$ with distinct coordinates let $S_*(x)$ be the set of
labels of its $n$ largest coordinates.  Then $\min_Sf_S(x_S)\le f_{S_*}(x_{S_*})$.
Under $\bP_m$ the pair $(S_*,\pi)$, with $\pi$ the bijection placing the decreasingly
ordered top values $W$ on the labels of $S_*$, is uniform and independent of $W$,
since $\bP_m$ is exchangeable.  For each $S$ and $\pi$, $w\mapsto f_S(\pi w)$ is
nonincreasing on the chamber, so \Cref{lem:ordered} (applied to $1-f_S(\pi\,\cdot)$)
gives $\E f_S(\pi W)\le\E f_S(\pi U)$, and averaging over $\pi$ gives $\int f_S\,d\bP_n$
by exchangeability of $\bP_n$.  Hence $\Omega(f)\le\binom mn^{-1}\sum_Sa_S$, and the
indicator tuple $(\mathbf 1_{D_S})$ lies in $\mathcal F$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:box-all}]
Lowering at most $j$ coordinates of $x$ leaves at least one of the labels of its $i$
largest coordinates unchanged, so $\Dop_jM(x)\ge x_{(i)}$, with equality after
zeroing the $j$ largest.  This gives the lower bound.

(ii) $h_\eps$ is symmetric, convex, nondecreasing and depends only on the two largest
coordinates; so, as in the proof of \Cref{lem:kyfan}, zeroing the $j$ largest
coordinates minimizes it, and $h_\eps(X)=Z_1^\eps$, $\Dop_jh_\eps(X)=Z_i^\eps$ in
the notation of \Cref{lem:dm-pair}.  With $\psi(y)=y^r/r$ and $a=0$, \Cref{lem:dm-pair}
gives $\E h_\eps^r=A_1+\frac{r\eps^2}4A_2(r+1,0)+o(\eps^2)$ and
$\E(\Dop_jh_\eps)^r=A_i+\frac{r\eps^2}4\,iA_{i+1}(r+1,0)+o(\eps^2)$, with $A_l=A_l(r,0)$.
By \Cref{lem:dm-ibp} the ratio exceeds $A_i/A_1$ for small $\eps$ exactly when
$iA_{i+1}(r+1,0)/A_i>A_2(r+1,0)/A_1$, that is, when $L_i(r,0)-(r+1)>L_1(r,0)-(r+1)$.

(i) \emph{Pivot laws.}  Let $\Pr_1$ and $\Pr_i$ be the laws with densities
$X_{(1)}^r/A_1$ and $X_{(i)}^r/A_i$ with respect to the law of $X$.  Under $\Pr_1$
the label $k$ of the largest coordinate is uniform and, given it, $u=(X_l/X_{(1)})_{l\ne
k}$ has law $\bP_{d-1,1,r+1}$: on the cell where $x_k$ is largest, $x=y(e_k+\sum_{l\ne
k}u_le_l)$ has Jacobian $y^{d-1}$, and $\int_0^\infty y^re^{-y(1+\sum u)}y^{d-1}dy\propto
(1+\sum u)^{-(r+1)-(d-1)}$.  Under $\Pr_i$ the label $k$ of the $i$-th largest
coordinate is uniform, the set $S$ of the labels of the $n=d-i$ smaller coordinates
is a uniform $n$-subset of the other labels, and given them $(X_l/X_{(i)})_{l\in S}$
has law $\bP_{n,i,r+1}$: integrating each of the $i-1$ larger coordinates over
$(y,\infty)$ contributes $e^{-y}$, and $\int y^re^{-iy}e^{-y\sum u}y^n\,dy\propto
(i+\sum u)^{-(r+1)-n}$.  The latent variable of $\bP_{n,i,r+1}$ has density
proportional to $y^re^{-iy}(1-e^{-y})^{d-i}$, which is the density of $X_{(i)}$ under
$\Pr_i$; so $\sfb(n,i,r+1)=L_i(r,0)-(r+1)$, and likewise $\sfb(d-1,1,r+1)=L_1(r,0)-(r+1)$.
So $J_i(d;r,0)\le0$ is the hypothesis of \Cref{lem:projection} with $m=d-1$,
$B=1$, $A=i=B+m-n$ and $p=r+1$.

\emph{Comparison.}  Let $h\in\mathcal I_d$, $\rho_1=h(X)/X_{(1)}$ and
$\rho_i=\Dop_jh(X)/X_{(i)}$.  Fix $t\ge0$, a pivot label $k$, and let
$L_t^{(k)}=\{u\in[0,1]^{[d]\setminus k}:h(e_k+u)\le t\}$, a compact set, with compact
projections $D^{(k)}_S$ onto the $n$-subsets $S$.  Then $\Pr_1(\rho_1\le t\mid k)=
\bP_{d-1,1,r+1}(L^{(k)}_t)$, and $L_t^{(k)}\subseteq\{u:u_S\in D_S^{(k)}\ \forall S\}$.
At the $i$-th pivot $k$ with smaller set $S$, if $(X_l/X_{(i)})_{l\in S}\in
D^{(k)}_S$, choose $u'\in L^{(k)}_t$ agreeing with it on $S$; lowering the $j$ larger
coordinates, all above $X_{(i)}$, to $X_{(i)}u'_l\le X_{(i)}$ turns $X$ into
$X_{(i)}(e_k+u')$, so $\Dop_jh(X)\le tX_{(i)}$.  Averaging over $S$ and $k$ and
applying \Cref{lem:projection},
\begin{equation}
  \Pr_1(\rho_1\le t)\le\frac1d\sum_k\binom{d-1}n^{-1}\sum_S\bP_{n,i,r+1}(D_S^{(k)})
  \le\Pr_i(\rho_i\le t)\qquad(t\ge0).
  \label{eq:box-chain}
\end{equation}
So $\rho_1$ under $\Pr_1$ stochastically dominates $\rho_i$ under $\Pr_i$, and as
$\E_{\Pr_1}\rho_1^r=\E h^r/A_1$ and $\E_{\Pr_i}\rho_i^r=\E(\Dop_jh)^r/A_i$, we get
$\E(\Dop_jh)^r/\E h^r\le A_i/A_1$.

\emph{Uniqueness.}  Let $h$ attain the bound.  Since $z\mapsto z^r$ is strictly
increasing, the two laws agree, so every inequality in \eqref{eq:box-chain} is an
equality for every $t$ and, termwise, for every $k$.  Fix $k$ and put
$\Theta(u)=h(e_k+u)$, a continuous function on $[0,1]^{d-1}$.  If $n=0$, equality reads
$\bP_{d-1,1,r+1}(L^{(k)}_t)=\mathbf 1[L_t^{(k)}\ne\emptyset]$ for every $t$, so each
nonempty $L^{(k)}_t$ is the whole cube, and $\Theta$ is constant.  Let $n\ge1$.  The
indicator tuple $(\mathbf 1_{D^{(k)}_S})$ then attains the bound of
\Cref{lem:projection}, so it maximizes $\Omega$, and $L^{(k)}_t$ agrees a.e.\ with
$L^*=\{u:u_S\in D^{(k)}_S\ \forall S\}$.  First, $\Theta$ is nondecreasing in each
coordinate.  Otherwise there are $u$ and $u'=u+\tau e_l$, $\tau>0$, with
$\Theta(u)>t>\Theta(u')$ for some $t$, and by continuity, for all $u_{-l}$ in a set of
positive measure the $x_l$-section of $L^{(k)}_t$, hence of $L^*$, contains an
interval around $u'_l$ and misses one around $u_l$.  On such a section, each section
of $D_S^{(k)}$, $S\ni l$, either is not an initial interval, and gains $\nu$-mass
strictly under the compression in the proof of \Cref{lem:projection}, or is an
initial interval strictly larger in $\nu$-mass than the section of $L^*$; so the
compressed sections all have $\nu$-mass strictly above that of the section of
$L^*$, the compression raises $\Omega$ strictly, and the tuple was not a maximizer.
So $\Theta$ is nondecreasing, $L^{(k)}_t$ is a down-set and each $D^{(k)}_S$ is a
down-set.  Now, writing $\bP_{d-1}=\bP_{d-1,1,r+1}$ and $\bP_n=\bP_{n,i,r+1}$,
$\bP_{d-1}(L^{(k)}_t)\le\int\mathbf 1_{D_{S_*}}(u_{S_*})\,d\bP_{d-1}\le
\binom{d-1}n^{-1}\sum_S\bP_n(D_S^{(k)})$ as in the proof of \Cref{lem:projection},
equality holds throughout, and the strict part of \Cref{lem:ordered},
applied to the monotone functions $1-\mathbf 1_{D_S}(\pi\,\cdot)$, forces every
$\mathbf 1_{D_S^{(k)}}$ to be a.e.\ constant.  If some $D_S^{(k)}$ is null, the
cylinder over it is $\bP_{d-1}$-null and so is $L^{(k)}_t$, and then all $D_S^{(k)}$
are null; otherwise all are full.  So $\bP_{d-1}(L^{(k)}_t)\in\{0,1\}$ for every $t$,
and $\Theta$ is constant, equal to $h(e_k)$.  Thus $h(x)=h(e_k)x_k$ on the cell where
$x_k$ is largest; continuity at $e_k+e_l$ gives $h(e_k)=h(e_l)$, and $h=cM$.
\end{proof}

\subsection{Pair widths}

For a width array $w=(w_{uv})_{u<v}\in[0,\infty)^{\binom d2}$ on the unordered pairs of
labels, with $\omega=\max w$, and $0<\eps\le1/(4\omega)$ \textup(any $\eps>0$ if
$\omega=0$\textup), put
\[
  H_\eps^w(x)=\max\Bigl\{M(x),\ \max_{u<v}\frac{x_u+x_v}{2-\eps w_{uv}}\Bigr\},
  \qquad \overline{w^2}=\binom d2^{-1}\sum_{u<v}w_{uv}^2 .
\]
$H_\eps^w$ is convex, positively homogeneous and coordinatewise nondecreasing; it is
symmetric when $w$ is constant, and for $w\equiv1$ it is the function $h_\eps$ of
\Cref{thm:box-all}(ii).

\begin{theorem}[Second variation in the pair widths]
\label{thm:pair-widths}
Let $d\ge2$, $2\le i\le d$, $j=i-1$, $r>0$, $a\ge0$, and let $\psi$ be $C^1$ on
$(0,\infty)$ with $\psi'(y)=y^{r-1}e^{-ay}$.  As $\eps\downarrow0$,
\[
  \E\bigl[\psi(H^w_\eps(X))-\psi(X_{(1)})\bigr]=\frac{\eps^2}4\,\overline{w^2}\,A_2(r+1,a)+o(\eps^2),
\]
\[
  \E\bigl[\psi(\Dop_jH^w_\eps(X))-\psi(X_{(i)})\bigr]=\frac{\eps^2}4\,\overline{w^2}\,i\,A_{i+1}(r+1,a)+o(\eps^2),
\]
and therefore
\[
  \E\bigl[\psi(H^w_\eps)-\psi(X_{(1)})\bigr]-\frac{A_1(r,a)}{A_i(r,a)}\,
  \E\bigl[\psi(\Dop_jH^w_\eps)-\psi(X_{(i)})\bigr]
  =-\frac{\eps^2}4\,\overline{w^2}\,A_1(r,a)\,J_i(d;r,a)+o(\eps^2).
\]
In particular, for the powers, with $A_l=A_l(r,0)$,
\begin{equation}
  \frac{\E H^w_\eps(X)^r}{A_1}-\frac{\E(\Dop_jH^w_\eps(X))^r}{A_i}
  =-\frac{r\eps^2}4\,\overline{w^2}\,J_i(d;r,0)+o(\eps^2),
  \label{eq:pair-power}
\end{equation}
and, for $b>0$, with $U_l(b)=\E e^{-bX_{(l)}}$ and $\tau_b=A_1(1,b)/A_i(1,b)$,
\begin{equation}
  \bigl(U_1(b)-\E e^{-bH^w_\eps(X)}\bigr)-\tau_b\bigl(U_i(b)-\E e^{-b\Dop_jH^w_\eps(X)}\bigr)
  =-\frac{b\eps^2}4\,\overline{w^2}\,A_1(1,b)\,J_i(d;1,b)+o(\eps^2).
  \label{eq:pair-exp}
\end{equation}
\end{theorem}

\begin{proof}
Let $\pi(l)$ denote the label of $X_{(l)}$; the pairs $\{\pi(1),\pi(2)\}$ and
$\{\pi(i),\pi(i+1)\}$ are uniform among the $\binom d2$ pairs and independent of the
order statistics.  Write $s=\eps\omega\le\frac14$ and note that
$\frac2{2-s}-1\le s$, so every term $(x_u+x_v)/(2-\eps w_{uv})$ is at most
$(1+s)M(x)$.  Throughout, $C$ denotes constants depending on $d,r,a$ only.  For
$y\le y'\le2y$ we have $\lvert\psi(y')-\psi(y)\rvert\le2^{\lvert r-1\rvert}y^{r-1}(y'-y)$.

\emph{The function.}  Let $\Delta_1=\bigl((X_{(1)}+X_{(2)})/(2-\eps w_{\pi(1)\pi(2)})-
X_{(1)}\bigr)_+$.  Every other pair contains a label of rank at least $3$, and its term
exceeds $X_{(1)}$ only on $E_1=\{X_{(3)}>(1-s)X_{(1)}\}$.  So $H^w_\eps(X)=X_{(1)}+
\Delta_1$ off $E_1$, while on $E_1$ both $H^w_\eps(X)-X_{(1)}$ and $\Delta_1$ lie in
$[0,sX_{(1)}]$.  On $E_1$, $X_{(1)}\le2X_{(3)}$, and $G_1,G_2<2sX_{(3)}$; as $G_1,G_2$
are independent of $X_{(3)}$, with rates $1,2$, $\Pr(E_1\mid X_{(3)})\le8s^2X_{(3)}^2$.
Hence
\[
  \bigl\lvert\E[\psi(H^w_\eps)-\psi(X_{(1)}+\Delta_1)]\bigr\rvert\le
  C\eps\,\E\bigl[X_{(1)}^r\mathbf 1_{E_1}\bigr]\le C\eps^3\E\bigl[X_{(3)}^{r+2}\bigr]=O(\eps^3).
\]
Given $\{\pi(1),\pi(2)\}=\{u,v\}$, $X_{(1)}+\Delta_1$ is the variable $Z_1$ of
\Cref{lem:dm-pair} with $\eps w_{uv}$ in place of $\eps$, so
$\E[\psi(X_{(1)}+\Delta_1)-\psi(X_{(1)})]=\frac{\eps^2}4\overline{w^2}A_2(r+1,a)+o(\eps^2)$.
For $d=2$ there is no $E_1$.

\emph{The deletion.}  As $H^w_\eps$ is nondecreasing, $\Dop_jH^w_\eps(X)$ is the least
value of $H^w_\eps$ after zeroing at most $j$ coordinates, and every such value is at
least $X_{(i)}$.  Zeroing the labels of the $j$ largest coordinates gives
$V=\max\{X_{(i)},\max(X_u+X_v)/(2-\eps w_{uv})\}$, the inner maximum over pairs of the
remaining labels, and $V\le(1+s)X_{(i)}$.  For $i=d$ only one label remains and $V=
X_{(d)}$, so $\Dop_jH^w_\eps(X)=X_{(d)}$, as claimed.  Let $i<d$ and
$\Delta_i=\bigl((X_{(i)}+X_{(i+1)})/(2-\eps w_{\pi(i)\pi(i+1)})-X_{(i)}\bigr)_+$.  Then
$\Dop_jH^w_\eps(X)=X_{(i)}+\Delta_i$ except on two events.  On
$E_2=\{G_{i-1}<sX_{(i)},\,G_i<sX_{(i)}\}$ another zeroing may do better (it leaves a
label of rank at most $j$, hence a value at least $X_{(i-1)}$, which is below $V$ only
if $G_{i-1}<sX_{(i)}$, while $V>X_{(i)}$ needs $G_i<sX_{(i)}$).  On
$E_3=\{G_i+G_{i+1}<sX_{(i)}\}$, empty if $i+1=d$, a pair among the remaining labels other
than $\{\pi(i),\pi(i+1)\}$, which contains a label of rank at least $i+2$, may exceed
$X_{(i)}$.  On $E_2$, $X_{(i)}\le2X_{(i+1)}$ and the two gaps are below
$2sX_{(i+1)}$; on $E_3$, $X_{(i)}\le2X_{(i+2)}$ and $G_i,G_{i+1}<2sX_{(i+2)}$; in both
cases the gaps are independent of the order statistic used, and the probability given
it is $O(s^2)$ times its square.  On $E_2\cup E_3$ both $\Dop_jH^w_\eps(X)-X_{(i)}$ and
$\Delta_i$ lie in $[0,sX_{(i)}]$.  As before the exceptional contribution is
$O(\eps^3)$, and \Cref{lem:dm-pair} with $\eps w_{uv}$ gives the main term
$\frac{\eps^2}4\overline{w^2}\,iA_{i+1}(r+1,a)+o(\eps^2)$.

\emph{The combination.}  By \Cref{lem:dm-ibp},
\[
  \begin{aligned}
  A_2(r+1,a)-\frac{A_1(r,a)}{A_i(r,a)}\,iA_{i+1}(r+1,a)
  &=(1+a)A_1(r+1,a)-\frac{A_1(r,a)}{A_i(r,a)}(i+a)A_i(r+1,a)\\
  &=-A_1(r,a)J_i(d;r,a),
  \end{aligned}
\]
the terms $(r+1)A_1(r,a)$ cancelling.  For \eqref{eq:pair-power} take $\psi(y)=y^r/r$ and
$a=0$, so that $\E[\psi(h)-\psi(X_{(l)})]=(\E h^r-A_l)/r$.  For \eqref{eq:pair-exp}
take $r=1$, $a=b$ and $\psi(y)=-e^{-by}/b$, so that $\E[\psi(h)-\psi(X_{(l)})]=(U_l(b)-
\E e^{-bh})/b$.
\end{proof}

\begin{proposition}[Pair variations with fixed label sums]
\label{prop:four-label}
For $d\ge2$ let $\mathcal W_0$ be the space of $\delta w\in\R^{\binom d2}$ with
$\sum_{v\ne u}\delta w_{uv}=0$ for every label $u$.  Then $\dim\mathcal W_0=d(d-3)/2$ for
$d\ge3$ and $\mathcal W_0=0$ for $d=2$; so $\mathcal W_0\ne0$ exactly when $d\ge4$.  If
$w=w_0\mathbf 1+\delta w$ with $w_0\in\R$ and $\delta w\in\mathcal W_0$, then
$\overline{w^2}=w_0^2+\binom d2^{-1}\sum_{u<v}\delta w_{uv}^2$.  Consequently, among width
arrays whose label sums $\sum_{v\ne u}w_{uv}$ all equal $(d-1)w_0$, the constant array
$w_0\mathbf 1$ is the unique minimizer of $\overline{w^2}$, and other such arrays exist,
for $w_0>0$, exactly when $d\ge4$.
\end{proposition}

\begin{proof}
The map $\delta w\mapsto(\sum_{v\ne u}\delta w_{uv})_u$ has transpose
$x\mapsto(x_u+x_v)_{u<v}$, which is injective for $d\ge3$: if $x_u+x_v=x_u+x_l=x_v+x_l=0$
for three distinct labels then $x_u=x_v=x_l=0$.  So the map has rank $d$ and
$\dim\mathcal W_0=\binom d2-d$.  For $d=2$ the map $\delta w\mapsto(\delta w,\delta w)$ is
injective.  For $d=4$, $\delta w=+1,-1,+1,-1$ on the pairs $12,23,34,41$ and $0$ on $13,24$
is in $\mathcal W_0$; extending by zero gives nonzero elements for every $d\ge4$, and for
$w_0>0$ small multiples keep $w\ge0$.  Finally
$\sum_{u<v}\delta w_{uv}=\frac12\sum_u\sum_{v\ne u}\delta w_{uv}=0$, so the cross term in
$\sum_{u<v}(w_0+\delta w_{uv})^2$ vanishes.
\end{proof}

\subsection{The local constant in high dimension}

Let $S_k(x)=x_{(1)}+\cdots+x_{(k)}$ and
\[
  \Lambda^{\rm KF}_d=\max_{1\le k\le d-1}\frac{k(\Hn_d-\Hn_k+1)}{\Hn_k},
\]
the best lower bound of \Cref{lem:kyfan}.  Write $\gamma$ for Euler's constant,
$\ell_d=\log d+\gamma$, and, for $d\ge12$ (so that $\ell_d>3$), let $u_d$ be the
smaller root of $t^2-(\ell_d-1)t+1=0$, that is, the root of $u+1/u=\ell_d-1$ in
$(0,1)$.

\begin{theorem}[The local constant up to relative error $d^{-1/2}$]
\label{thm:lambda-asym}
There is an absolute constant $C$ such that for every $d\ge2$
\[
  \Lambda^{\rm KF}_d\le\Lambda_d\le\Lambda^{\rm KF}_d\bigl(1+Cd^{-1/2}\bigr).
\]
Moreover $\Lambda^{\rm KF}_d=du_de^{-u_d}\bigl(1+O(d^{-1/2})\bigr)$ as $d\to\infty$.
Hence $\Lambda_d=du_de^{-u_d}(1+O(d^{-1/2}))$; since $d^{-1/2}=o(\ell_d^{-N})$ for every
$N$, the expansion of $\Lambda_d/d$ in powers of $1/\ell_d$ to any fixed order is that
of $u_de^{-u_d}$, and in particular
\[
  \Lambda_d=d\Bigl(\frac1{\ell_d}+\frac1{2\ell_d^3}+\frac1{3\ell_d^4}+O(\ell_d^{-5})\Bigr).
\]
\end{theorem}

This sharpens the asymptotic $\Lambda_d=(1+o(1))d/\log d$ of
\Cref{thm:highdim-bound}(b).

\begin{proof}
The lower bound is \Cref{lem:kyfan}.  By \Cref{lem:moment-bound} and \Cref{thm:local}
it suffices to bound $\E h/(\E h-\E\Dop h)$ for symmetric, continuous, convex,
positively homogeneous $h\ge0$ with $\E\Dop h<\E h$.  Let $n=d-1$,
$Y=(X_{(2)},\ldots,X_{(d)})$, and $g(y)=\min_{v\ge0}h(y,v)$, which, as in the proof of
\Cref{thm:highdim-bound}, is continuous, symmetric, convex, positively homogeneous and
nonnegative, with $\Dop h(X)\le g(Y)$ and $h(X)\ge g(X^{(-k)})$ for every $k$.  Put
$\mathfrak a=\E g(Y)$, $\mathfrak b=\E h(X)$ and $D=\mathfrak b-\mathfrak a$; then
$\E h/(\E h-\E\Dop h)\le\mathfrak b/D$ whenever $D>0$.  If $\mathfrak a=0$ the ratio is
$1$.  Since $\E S_k(X)=k(\Hn_d-\Hn_k+1)$ and $\E S_k(Y)=\E S_k(X)-\E(X_{(1)}-X_{(k+1)})
=k(\Hn_d-\Hn_k+1)-\Hn_k$,
\[
  \rho\defeq\frac1{\Lambda^{\rm KF}_d-1}=\min_{1\le k\le n}\frac{\Hn_k}{\E S_k(Y)},
\]
and $k=n$ gives $\rho\le\Hn_{d-1}/(d-\Hn_d)\le2\log d/d$ for large $d$, while
$\Lambda^{\rm KF}_d\le\Lambda_d\le d$ (the remark after \Cref{thm:local}) gives $\rho\ge
1/d$.  If $D\ge\rho\mathfrak a$, then $\mathfrak b/D\le1+1/\rho=\Lambda^{\rm KF}_d$.  So
assume $D<\rho\mathfrak a$; we show $D\ge\rho\mathfrak a(1-O(d^{-1/2}))$, which gives
$\mathfrak b/D=1+\mathfrak a/D\le\Lambda^{\rm KF}_d(1+O(d^{-1/2}))$.  For $d$ below a fixed
$d_0$ the theorem holds with $C=d_0^{3/2}$, since $\Lambda_d\le d$ and $\Lambda^{\rm
KF}_d\ge\Hn_d\ge1$; so $d$ may be taken large.

\emph{The slopes.}  Almost surely $Y$ has distinct coordinates and $g$ is
differentiable at $Y$; let $c=\nabla g(Y)$.  Swapping two coordinates and using
monotonicity of the gradient of the symmetric convex $g$ gives $c_1\ge\cdots\ge c_n$;
Euler's identity gives $g(Y)=\sum_ic_iY_i$, so $c_1\ge0$.  Since
$X^{(-2)}=Y+(X_{(1)}-X_{(2)})e_1$ and $g$ is convex,
$h(X)\ge g(Y)+c_1(X_{(1)}-X_{(2)})$; the gap $X_{(1)}-X_{(2)}$ is a standard exponential
independent of $Y$, so
\begin{equation}
  D\ge\E c_1 .
  \label{eq:asym-c1}
\end{equation}

\emph{A coupling.}  Write $Y_i=\sum_{l=i}^nZ_l/(l+1)$ with independent standard
exponentials $Z_l$ \cite{Renyi}, so that $T\defeq\sum_lZ_l=Y_1+\sum_iY_i$.  Let
$m=\lfloor d/(1000\log d)\rfloor$, $\delta_i=1/i$ for $i\le m+1$ and
$\delta_i=Z_{i-1}/i$ for $i>m+1$.  We claim
\begin{equation}
  \mathfrak b\ge\E\max_{m\le k\le n}g\bigl(Y+(\delta_i\mathbf 1_{i\le k})_{i=1}^n\bigr).
  \label{eq:asym-coupling}
\end{equation}
Let $X'$ be the ordered sample of size $d$ whose normalized gaps $k(X'_k-X'_{k+1})$ are
\[
  Z_1,\ldots,Z_m,\ W,\ Z_{m+1},\ldots,Z_n,
\]
with $W$ a further independent standard exponential.  Then $X'$ has the law of the order
statistics of $X$, and $h(X')\ge\max_{m\le k\le n}g\bigl(X'^{(-(k+1))}\bigr)$, which is a
convex function of these gaps.  By
Jensen's inequality applied to one gap at a time, replacing $W$ by its mean $1$, and,
for $l\le m$, the gap $Z_l/l$ by the convex combination
$\frac l{l+1}(Z_l/l)+\frac1{l+1}(1/l)$ of the gap and its mean, does not increase the
expectation.  After the replacements the $i$-th coordinate is $Y_i+1/i$ for $i\le m+1$
and $Y_{i-1}=Y_i+Z_{i-1}/i$ for $i\ge m+2$, and omitting the coordinate $k+1$ leaves
$Y+(\delta_i\mathbf 1_{i\le k})_i$.  This proves \eqref{eq:asym-coupling}.

\emph{Concentration.}  Let $F=g(Y)$ and $U=\max_{0\le l\le n}\lvert\sum_{i\le l}(Z_i-1)
\rvert$.  We show
\begin{equation}
  \E(FU)\le C\sqrt d\,\mathfrak a+Cn\,\E c_1 .
  \label{eq:asym-conc}
\end{equation}
For a standard exponential $Z$, a nondecreasing $1$-Lipschitz $b$ and an absolutely
continuous $f$ of linear growth, $\operatorname{Cov}(b(Z),f(Z))=\int_0^\infty
f'(t)\operatorname{Cov}(b(Z),\mathbf 1_{Z>t})\,dt$, and
$0\le\operatorname{Cov}(b(Z),\mathbf 1_{Z>t})\le\operatorname{Cov}(Z,\mathbf 1_{Z>t})=te^{-t}$,
because $b$ and $z-b(z)$ are nondecreasing; hence
$\operatorname{Cov}(b(Z),f(Z))\le\E[Z(f'(Z))_+]$.  Let $J$ be the maximum of the centred
prefix sums $\sum_{i\le l}(Z_i-1)$, $0\le l\le n$, and $J'$ that of the centred suffix
sums; both are nondecreasing and $1$-Lipschitz in each $Z_i$, and $\E J,\E J'\le2\sqrt n$
by Doob's $L^2$ inequality.  Write $\operatorname{Cov}(F,J)$ as the sum over $i$ of the
expected conditional covariances, given $Z_1,\ldots,Z_{i-1}$, of the conditional
expectations of $F$ and $J$ given $Z_1,\ldots,Z_i$.  As functions of $Z_i$ the first is
convex and the second nondecreasing and $1$-Lipschitz, and the derivative of the first
is the conditional mean of $\partial_{Z_i}F=\sum_{l\le i}c_l/(i+1)\le c_1$, by monotone
convergence of difference quotients.  So $\operatorname{Cov}(F,J)\le\E[c_1T]$.  As $c_1$
is a function of $Y/T$, which is independent of $T$, $\E[c_1T]=n\E c_1$.  Thus
$\E(FJ)\le\mathfrak a\E J+n\E c_1$, and likewise for $J'$.  Finally a negative centred
prefix sum equals the complementary centred suffix sum minus $T-n$, so $U\le
J+J'+\lvert T-n\rvert$, and $\E[F\lvert T-n\rvert]=\mathfrak a\,\E[T\lvert T-n\rvert]/n\le
2\sqrt n\,\mathfrak a$, since $F=T\,g(Y/T)$ with $g(Y/T)$ independent of $T$.  This proves
\eqref{eq:asym-conc}.  With \eqref{eq:asym-c1} and $D<\rho\mathfrak a\le
2\mathfrak a\log d/d$, it gives $\E(FU)\le C\sqrt d\,\mathfrak a$.

\emph{The extreme region.}  Let $\beta=10\log d/d$.  Relative to an ordered sample
$\tilde Y$ of $n$ independent standard exponentials, $Y$ has density $de^{-\max y}$.
Writing $\tilde Y=RV$ with $R=\sum\tilde Y_i$ and $V$ on the simplex, $\tilde M=\max V$,
the event $Y_1/T>\beta$ is $\tilde M/(1+\tilde M)>\beta$, and $\E[Re^{-R\tilde M}]=
n(1+\tilde M)^{-d}$; so
\[
  \E[F;\,Y_1/T>\beta]=d\,\E\bigl[ng(V)(1+\tilde M)^{-d};\ \tilde M/(1+\tilde M)>\beta\bigr]
  \le d(1-\beta)^d\,\E g(\tilde Y)\le d^{-9}\mathfrak b,
\]
because $\E g(\tilde Y)=\E g(X^{(-1)})\le\mathfrak b$.  Also $\E[F;\,T\notin[d/2,2d]]=
\mathfrak a\,\E[T;\,T\notin[d/2,2d]]/n\le e^{-c_0d}\mathfrak a$ for an absolute $c_0>0$.
Let $\Omega_0=\{Y_1\le\beta T,\ d/2\le T\le2d\}$.

\emph{The gain.}  By \eqref{eq:asym-coupling} and the supporting plane at $Y$, for every
$m\le k\le n$, $\mathfrak b\ge\E[(F+\Gamma_k)\mathbf 1_{\Omega_0}]$ with
$\Gamma_k=\sum_{i\le k}c_i\delta_i$, the maximum in \eqref{eq:asym-coupling} being
nonnegative.  We choose $k$ depending on $Y$ and show
\begin{equation}
  \Gamma_k\ge\rho F\bigl(1-CU/d\bigr)\qquad\text{on }\Omega_0 .
  \label{eq:asym-gain}
\end{equation}
Let $K$ be the last index with $c_K>0$ (if $c_1=0$ then $F=0$).

\emph{Case $K<m$.}  Put $P=\sum_{i\le K}c_iY_i\ge F$.  As $F\ge0$ and $c_i\le c_m\le0$ for
$i\ge m$, $0\le P+c_m\sum_{i\ge m}Y_i$, and $\sum_{i\ge m}Y_i\ge T-mY_1\ge(1-m\beta)T$;
so $\lvert c_m\rvert\le P/((1-m\beta)T)$.  Take $k=m$.  Chebyshev's sum inequality for
the decreasing sequences $c_i$ and $1/i$, and $Y_i\le\beta T$, give
$\sum_{i\le K}c_i/i\ge(\Hn_K/K)\sum_{i\le K}c_i\ge\Hn_KP/(K\beta T)$; and $\lvert
c_i\rvert\le\lvert c_m\rvert$ for $K<i\le m$.  So
\[
  \Gamma_m\ge\frac PT\Bigl(\frac{\Hn_K}{K\beta}-\frac{\log(m/K)}{1-m\beta}\Bigr)
  \ge\frac F{2d}\bigl(100\Hn_m-1.02\log m\bigr)\ge\rho F,
\]
using $\Hn_K/K\ge\Hn_m/m$, $m\beta\le\frac1{100}$, $T\le2d$, and $\rho\le2\log d/d$.

\emph{Case $K\ge m$.}  Take $k=K$.  Writing $c_i=\sum_{l=i}^K\alpha_l$ with
$\alpha_l=c_l-c_{l+1}\ge0$ ($l<K$) and $\alpha_K=c_K$, $\Gamma_K=\sum_l\alpha_l\sum_{i\le
l}\delta_i$ and $F\le\sum_{i\le K}c_iY_i=\sum_l\alpha_lS_l(Y)$, so
$\Gamma_K/F\ge\min_{l\le K}\sum_{i\le l}\delta_i/S_l(Y)$.  For $l\le m$ this is at least
$\Hn_l/(l\beta T)\ge\Hn_m/(2m\beta d)\ge\rho$.  For $l>m$, Abel summation with the
decreasing weights $1/i$ gives $\sum_{i\le l}\delta_i\ge\Hn_l-2U/(m+2)$; and
$S_l(Y)-\E S_l(Y)=\sum_q a_q(Z_q-1)$ with $a_q=\min(q,l)/(q+1)\in(0,1)$ unimodal in $q$,
so Abel summation gives $\lvert S_l(Y)-\E S_l(Y)\rvert\le2U$.  As $\E S_l(Y)\le\Hn_l/\rho$,
\[
  \frac{\sum_{i\le l}\delta_i}{S_l(Y)}\ge\frac{\Hn_l-2U/(m+2)}{\Hn_l/\rho+2U}
  \ge\rho\Bigl(1-\frac{2U}{\Hn_m}\Bigl(\frac1{m+2}+\rho\Bigr)\Bigr)\ge\rho\Bigl(1-\frac{CU}d\Bigr),
\]
since $(1/m+\rho)/\Hn_m=O(1/d)$.  This proves \eqref{eq:asym-gain}.

\emph{Conclusion.}  Subtracting $\mathfrak a$,
$D\ge\rho\,\E[F\mathbf 1_{\Omega_0}]-\rho(C/d)\E(FU)-\E[F\mathbf 1_{\Omega_0^c}]
\ge\rho\mathfrak a(1-Cd^{-1/2})-(1+\rho)\bigl(d^{-9}\mathfrak b+e^{-c_0d}\mathfrak a\bigr)$, and
$\mathfrak b\le(1+\rho)\mathfrak a$, $\rho\ge1/d$; so $D\ge\rho\mathfrak a(1-O(d^{-1/2}))$.

\emph{The trial values.}  For $k\le\sqrt d$ the trial is at most $k(\Hn_d+1)=O(\sqrt d\log
d)$, which is not maximal since $k=d-1$ gives $(1+o(1))d/\log d$.  For $k>\sqrt d$ put
$t=\log(d/k)\in[0,\frac12\log d)$; then $\Hn_d-\Hn_k=t+O(d^{-1/2})$ and
$\Hn_k=\ell_d-t+O(d^{-1/2})$, so the trial equals
$d\,\Phi(t)(1+O(d^{-1/2}))$ uniformly, with $\Phi(t)=e^{-t}(1+t)/(\ell_d-t)$.  The
logarithmic derivative of $\Phi$ is $-t/(1+t)+1/(\ell_d-t)$, which vanishes exactly at
the roots $u_d<1<1/u_d$ of $t^2-(\ell_d-1)t+1$; it is positive on $[0,u_d)$ and negative
on $(u_d,\frac12\log d)$ for large $d$, as $1/u_d>\ell_d-2$.  At $u_d$,
$(1+u_d)/(\ell_d-u_d)=u_d$, so $\Phi(u_d)=u_de^{-u_d}$.  Taking $k$ nearest to
$de^{-u_d}$ changes $t$ by $O(1/d)$ and $\Phi$ by a relative $O(d^{-2})$, since
$\Phi'(u_d)=0$.  So $\Lambda^{\rm KF}_d=du_de^{-u_d}(1+O(d^{-1/2}))$.  Finally, with
$\epsilon=1/\ell_d$, $u+1/u=1/\epsilon-1$ gives
$u_d=\epsilon+\epsilon^2+2\epsilon^3+4\epsilon^4+O(\epsilon^5)$, and
$u_de^{-u_d}=\epsilon+\frac12\epsilon^3+\frac13\epsilon^4+O(\epsilon^5)$.
\end{proof}

\begin{theorem}[A gain over the best Ky Fan sum]
\label{thm:lambda-gain}
As $d\to\infty$, $\Lambda^{\rm KF}_d=du_de^{-u_d}-(1+o(1))\ell_d^{-2}$, and
\[
  \liminf_{d\to\infty}\ell_d^2\bigl(\Lambda_d-\Lambda^{\rm KF}_d\bigr)\ge\frac18,
  \qquad\text{hence}\qquad
  \liminf_{d\to\infty}\ell_d^2\bigl(\Lambda_d-du_de^{-u_d}\bigr)\ge-\frac78 .
\]
\end{theorem}

\begin{proof}
Write $\ell=\ell_d$, $u=u_d$, and let $T_j=j(1+\Hn_d-\Hn_j)/\Hn_j$ be the trial values.

\emph{The trials.}  By $\Hn_q=\log q+\gamma+\frac1{2q}+O(q^{-2})$, uniformly for $t=\log(d/j)$
in a bounded interval,
\[
  T_j=d\Phi(t)+\frac{e^{-t}-1-(1+t)/(\ell-t)}{2(\ell-t)}+O\Bigl(\frac1{d\ell}\Bigr),
  \qquad\Phi(t)=\frac{e^{-t}(1+t)}{\ell-t}.
\]
By the proof of \Cref{thm:lambda-asym}, the maximizing $j$ has $t=u+o(1)$ and $u\to0$.
Near $u$, $d\Phi''\le-cd/\ell$ while the correction has derivative $O(1/\ell)$, and
consecutive integers $j$ change $t$ by $O(1/d)$; completing the square, the maximum of
the $T_j$ differs from the value of the main term and the correction at $t=u$ by
$O(1/(d\ell))$.  As $(1+u)/(\ell-u)=u$, the correction at $u$ is
$(e^{-u}-1-u)/(2(\ell-u))=-(1+o(1))\ell^{-2}$.  So $\Lambda^{\rm
KF}_d=du e^{-u}-(1+o(1))\ell^{-2}$; and if $k$ is the integer nearest to $de^{-u}$ and
$\lambda=T_k$, then $\Lambda^{\rm KF}_d-\lambda=O(1/(d\ell))$.  It remains to show
$\liminf\ell^2(\Lambda_d-\lambda)\ge\frac18$.

\emph{The window gauge.}  Fix $M>0$; let $N=d/\ell$, $s=\sqrt N/d$, and let the window be
$k-\lfloor M\sqrt N\rfloor\le j\le k+\lfloor M\sqrt N\rfloor$, which lies in $[1,d-1]$ for
large $d$, as $d-k\sim N$.  Put
\[
  \alpha_j=\frac1{k\Hn_k}+\frac{j-k}{d^2}>0,\qquad B'_k=1,\qquad B'_{j+1}=(1+\alpha_j)B'_j,
\]
so $B'_j=1+o(1)$ uniformly on the window, and let $G=\max_jS_j/B'_j$ over the window.
For a decreasing $x$, $S_{j+1}/B'_{j+1}>S_j/B'_j$ exactly when $x_{j+1}>\alpha_jS_j$;
since $\alpha_j$ and $S_j$ increase and $x_{j+1}$ decreases in $j$, once this fails it
fails for all larger $j$, so $j\mapsto S_j/B'_j$ is unimodal and
\[
  G(x)=S_k(x)+\sum_{j\ge k}\frac{(x_{j+1}-\alpha_jS_j(x))_+}{B'_{j+1}}
  +\sum_{j<k}\frac{(\alpha_jS_j(x)-x_{j+1})_+}{B'_{j+1}},
\]
the sums over the edges $(j,j+1)$ of the window.  $G$ is symmetric, convex,
nondecreasing and depends on at most $d-1$ coordinates, so $\Dop G(X)=G(Y)$ with
$Y=(X_{(2)},\ldots,X_{(d)})$, as in the proof of \Cref{lem:kyfan}.  Let $\mathfrak a=\E
G(X)$, $\mathfrak e=\E G(Y)$, $\rho_0=1/\lambda$.  By \Cref{thm:local},
$\Lambda_d\ge\mathfrak a/(\mathfrak a-\mathfrak e)$, and
\[
  \frac{\mathfrak a}{\mathfrak a-\mathfrak e}-\lambda
  =\frac{\mathfrak e-(1-\rho_0)\mathfrak a}{(\mathfrak a-\mathfrak e)\rho_0}.
\]
For $S_k$ alone the numerator is $\E S_k(Y)-(1-\rho_0)\E S_k(X)=-\Hn_k+\rho_0\E S_k(X)=0$.

\emph{The edge variables.}  With the representation $X_{(l)}=\sum_{q\ge l}Z'_q/q$ by
independent standard exponentials $Z'_1,\ldots,Z'_d$ \cite{Renyi}, put
$W_X=(X_{(j+1)}-\alpha_jS_j(X))/s$ and $W_Y=(Y_{j+1}-\alpha_jS_j(Y))/s$.  The coefficient
of $Z'_q$ is $-\alpha_j/s$ in $W_X$ for $q\le j$, $(1-j\alpha_j)/((j+1)s)$ in $W_X$ for
$q=j+1$, $-\alpha_j(q-1)/(qs)$ in $W_Y$ for $q\le j+1$, and $(1-j\alpha_j)/(qs)$ in both for
$q\ge j+2$.  The common tail $q\ge j+2$ has $(1+o(1))N$ coefficients, each
$(1+o(1))N^{-1/2}$, with total variance $1+o(1)$; the extra term of $W_X$ has coefficient
$c_\dagger$ with $Nc_\dagger^2\to1$; the remaining (bulk) terms have coefficients
$O(1/(\ell\sqrt N))$ and total variance $O(1/\ell)$.  For the means: at $j=k$,
$\E X_{(k+1)}-\alpha_k\E S_k(X)=(\Hn_d-\Hn_k)-(1+\Hn_d-\Hn_k)/\Hn_k=O(1/d)$, because
$(1+u)/(\ell-u)=u$; moving $j$ by $j-k$ changes $\E X_{(j+1)}$ by $-(j-k)/d+o(s)$ and
$\alpha_j\E S_j(X)$ by $(j-k)/d+o(s)$.  So along any sequence of windows and edges with
$(j-k)/\sqrt N\to z$, $\E W_X\to-2z$ and $\E W_Y\to-2z$, and, since $\E S_j(X)-\E
S_j(Y)=\Hn_j$,
\[
  N(\E W_X-\E W_Y)=\frac Ns\Bigl(\frac1{j+1}-\alpha_j\Hn_j\Bigr)\to-z,
\]
the terms from $1/(j+1)-\Hn_j/(k\Hn_k)$ being $O((1+M)/\ell)=o(1)$ after scaling and the term
$-(j-k)\Hn_j/d^2$ contributing $-z$.

\emph{A local limit.}  Let $\tau$ be the common tail, centred.  Its characteristic
function is the product of $\E e^{i\xi c_q(Z'_q-1)}$ with $c_q\in[\frac1{2\sqrt N},\frac2{\sqrt N}]$;
it converges pointwise to $e^{-\xi^2/2}$, and $\lvert\E e^{i\xi c(Z'-1)}\rvert=(1+\xi^2c^2)^{-1/2}$
gives, for large $N$, the bound $(1+\xi^2/(4N))^{-N/4}\le(1+\xi^2/128)^{-8}$, integrable
against $1+\lvert\xi\rvert$.  By Fourier inversion the density of $\tau$ and its
derivative converge uniformly to those of the standard normal law, $\phi$ and $\phi'$, and
are uniformly bounded.  For a hinge $f(v)=v_+$ or $f(v)=(-v)_+$ and $\mu\in\R$, the
function $\bar f(\mu)=\E f(\mu+\tau)$ is $C^2$ with $\bar f''(\mu)$ the density of $\tau$
at $-\mu$, and $\bar f'''$ is uniformly bounded.  Replacing the bulk coefficients of $W_Y$
by those of $W_X$ one at a time changes $\E f$ by at most $C(\alpha_j/s)^2\sum_{i\le
j}(i+1)^{-1}=O(\log d/(\ell^2N))=o(1/N)$: for an independent centred term $c\,\xi$,
$\frac{d}{dc}\E\bar f(\mu+c\xi)$ vanishes at $c=0$ and has $c$-derivative bounded by
$\sup\lvert\bar f''\rvert\E\xi^2$.  The extra term of $W_X$ contributes, by Taylor's
theorem with the bounded third derivative, $\frac{c_\dagger^2}2\E\bar f''+o(1/N)=
\frac{\phi(2z)}{2N}+o(1/N)$; and the change of mean contributes
$-\frac zN\E f'(Z-2z)+o(1/N)$, $Z$ standard normal.  Since $N\rho_0\to1$ and
$\E f(W_X)\to\E f(Z-2z)$ (the second moments are bounded), it follows that
\[
  \begin{aligned}
  N\bigl\{\E f(W_Y)-(1-\rho_0)\E f(W_X)\bigr\}
  &=-N\bigl\{\E f(W_X)-\E f(W_Y)\bigr\}+N\rho_0\E f(W_X)\\
  &\to z\E f'(Z-2z)-\frac{\phi(2z)}2+\E f(Z-2z).
  \end{aligned}
\]
For $f(v)=v_+$ (edges with $j\ge k$) and for $f(v)=(-v)_+$ (edges with $j<k$), using
$\E(Z-c)_+=\phi(c)-c\Pr(Z>c)$, the limit is in both cases
\begin{equation}
  \psi(z)=\tfrac12\phi(2z)-\lvert z\rvert\Pr(Z>2\lvert z\rvert).
  \label{eq:gain-psi}
\end{equation}
Since every sequence of indices in the compact window has a convergent subsequence of
$z$, the convergence is uniform over the window.

\emph{Summation.}  Each edge term equals $s/B'_{j+1}$ times the bracket above, and
$ds/N=N^{-1/2}$ is the spacing of $z=(j-k)/\sqrt N$; so the Riemann sums give
$d(\mathfrak e-(1-\rho_0)\mathfrak a)\to I_M=\int_{-M}^M\psi$.  The edge terms add
$O(M\sqrt N s)=O(M/\ell)$ to $\mathfrak a-\mathfrak e=\Hn_k+O(M/\ell)$, so
$(\mathfrak a-\mathfrak e)\rho_0=(1+o(1))\ell^2/d$, and
$\liminf\ell^2(\Lambda_d-\lambda)\ge I_M$.  Finally
$\int_\R\frac12\phi(2z)\,dz=\frac14$ and $2\int_0^\infty z\Pr(Z>2z)\,dz=\frac12\int_0^\infty
y\Pr(Z>y)\,dy=\frac14\E Z_+^2=\frac18$, so $I_M\to\frac18$ as $M\to\infty$.
\end{proof}

\subsection{Rank five at the first moment}

In this subsection $d=5$, $r=1$, and $x\in\R^5_{\ge0}$ is written with its coordinates in
decreasing order, $x_1\ge\cdots\ge x_5$, when a function of $x$ is symmetric.  For
$0<s<t<\frac12$ with $s/(1+s)<t$ put
\[
  G_{s,t}(x)=\max\Bigl\{S_1(x),\ \frac{S_2(x)}{1+s},\ \frac{S_3(x)}{(1+s)(1+t)}\Bigr\},
\]
a symmetric, convex, nondecreasing function, and its three cells
\[
  \mathcal C_1=\{x_2\le sx_1\},\qquad\mathcal C_2=\{x_2>sx_1,\ x_3\le tS_2\},\qquad
  \mathcal C_3=\{x_3>tS_2\},
\]
on which $G_{s,t}$ equals $S_1$, $S_2/(1+s)$ and $S_3/((1+s)(1+t))$; on $\mathcal C_3$,
$x_2\ge x_3>t(x_1+x_2)$ gives $x_2>\frac t{1-t}x_1>sx_1$, so the three cells cover the
chamber.  Let $Y=(X_{(2)},\ldots,X_{(5)},0)$ and
\[
  P_k=\E\bigl[S_k(X);\ X\in\mathcal C_k\bigr],\qquad Q_k=\E\bigl[S_k(Y);\ Y\in\mathcal C_k\bigr],
\]
so that $\E G_{s,t}(X)=P_1+\frac{P_2}{1+s}+\frac{P_3}{(1+s)(1+t)}$ and $\E G_{s,t}(Y)$ is the
same expression in the $Q_k$.  Let
\[
  \begin{aligned}
  s_0&=7287153686399172032406827684272\cdot10^{-32},\\
  t_0&=21440472729076143035164519280777\cdot10^{-32},
  \end{aligned}
\]
and let $\mathcal Q$ be the square of side $4\cdot10^{-32}$ centred at $(s_0,t_0)$.

\begin{theorem}[Rank five at the first moment]
\label{thm:R5one}
There is exactly one $(s,t)\in\mathcal Q$ with $Q_1/P_1=Q_2/P_2=Q_3/P_3$.  With $A$ this
common value, over all nonzero continuous, convex, positively homogeneous, nonnegative $h$
on $\R^5_{\ge0}$, with no symmetry or monotonicity assumed,
\[
  R_{5,1}=A=0.5806433100733609269726131652\ldots,\qquad\Lambda_5=\frac1{1-A},
\]
\[
  2.3846048579192496555625538408<\Lambda_5<2.3846048579192496555625538409,
\]
and $G_{s,t}$ is the unique optimizer up to a positive factor; here
$s=0.07287153686399172032\ldots$ and $t=0.21440472729076143035\ldots$.
\end{theorem}

The proof is computer-assisted in the following sense.  The closed forms of the cell
masses below and the identity \eqref{eq:R5-interface} are computer-algebra identities;
the signs and ranges at the four corners of $\mathcal Q$ and the bracket of $\Lambda_5$
are exact rational evaluations; the inequalities \eqref{eq:R5-ineq} are reduced to
polynomials whose coefficients, after a M\"obius substitution of the interval, are all
positive; and \eqref{eq:R5-eval} consists of four exact rational evaluations.  The
ancillary script \texttt{rank5\_first\_moment.py} carries out all of these in exact
rational arithmetic, and checks the closed forms of the cell masses against an
independent evaluation of $\E G_{s,t}(X)$ and $\E G_{s,t}(Y)$ through the gap
representation.  The decimal values in \Cref{thm:R5one} are printed by the script and
not used by the proof.

\emph{Cell coordinates.}  In the cell $\mathcal C_k$ write the $k$ largest coordinates of
a vector as $\varsigma v$, with $\varsigma=S_k$ and proportions $v$ in the ordered
simplex, $m=\min v$ and $M=\max v$, and the remaining coordinates as $\varsigma b$, with
$b$ unordered.  For $X$ there are $n=5-k$ such bottom coordinates and for $Y$ there are
$n-1$.  The cell conditions read: $k=1$, $b\in[0,s]^4$; $k=2$, $m\ge a\defeq s/(1+s)$ and
$b\in[0,\min(m,t)]^{n}$; $k=3$, $m\ge c\defeq t/(1+t)$ and $b\in[0,m]^n$.  We write
$\ell_k(m)$ for this cap.  The ordered sample has density $5!\,e^{-\sum x}$ and the
ordered vector $Y$ has density $5!\,e^{-y_1-\sum y}$; integrating $\varsigma$ against the
weight $S_k=\varsigma$ shows that, up to a factor common to $P_k$ and $Q_k$, the top
proportions are uniform on their simplex, the full bottom vector has density
proportional to $(1+\sum b)^{-6}$ and the deleted one to $(1+M+\sum b)^{-5}$, both on
the cube of side $\ell_k(m)$.  In cell $2$, $m$ has density $2$ on $[0,\frac12]$ and
$M=1-m$; in cell $3$, $m$ has density $6(1-3m)$ on $[0,\frac13]$ and, given $m$, $M$ is
uniform on $[\frac{1-m}2,1-2m]$.  Accordingly, for $k=2,3$ and a cap $x$, let
\[
  P^{(k)}(x)=\sum_{l=0}^n(-1)^l\binom nl(1+lx)^{-k-1},\qquad
  Q^{(k)}_M(x)=n\sum_{l=0}^{n-1}(-1)^l\binom{n-1}l(1+M+lx)^{-k-1},
\]
the two cube masses up to the common factor, and
$R_k(m,x)=\E[Q^{(k)}_M(x)\mid m]/P^{(k)}(x)$,
$r_k(m,x)=\E[\partial_xQ^{(k)}_M(x)\mid m]/\partial_xP^{(k)}(x)$, the cumulative and shell
ratios.

\emph{The cell masses.}  For integers $N\ge0$ and $u>0$ let
$H_{N,u}(z)=\sum_{l=0}^N(-1)^l\binom Nl(u+lz)^{-2}$ and
$D_{N,u}(z)=(1+z)H_{N,u}(z)-\sum_{l=0}^N(-1)^l\binom Nl\frac z{u(u+lz)}$.  Radial
integration in the cell coordinates gives, with $w=t/(1-t)$,
\[
  P_1=5H_{4,1}(s),\qquad Q_1=20H_{3,2}(s),
\]
\[
  P_2=5\bigl[D_{4,1}\bigr]_s^w+20(1-2t)P^{(2)}(t),\qquad
  Q_2=20\bigl[D_{3,2}\bigr]_s^w+60\sum_{l=0}^2(-1)^l\binom2l\bigl[(\tfrac32+lt)^{-2}-(2+(l-1)t)^{-2}\bigr],
\]
\[
  P_3=180\int_c^{1/3}(1-3m)P^{(3)}(m)\,dm,
\]
\[
  Q_3=240\int_c^{1/3}\sum_{l=0}^1(-1)^l\bigl[(\tfrac32+(l-\tfrac12)m)^{-3}-(2+(l-2)m)^{-3}\bigr]dm .
\]
For instance $P_1=5\,\Gamma(6)\int_0^\infty\!\!\int_{[0,s]^4}x_1^5e^{-x_1(1+\sum
b)}\,db\,dx_1/\Gamma(6)=5\,\Gamma(6)\int_{[0,s]^4}(1+\sum b)^{-6}db$, which is
$5H_{4,1}(s)$ by integrating one coordinate at a time.  In cell $2$ the first terms are the
rows $a\le m\le t$, integrated in $z=x_2/x_1$, and the second the rows $m\ge t$, with the
common cap $t$.  The script checks these closed forms against $\E G_{s,t}(X)$ and $\E
G_{s,t}(Y)$, computed independently: in the telescoped form $G_{s,t}=S_1+\frac{(x_2-sx_1)_+}
{1+s}+\frac{(x_3-tS_2)_+}{(1+s)(1+t)}$ each hinge is the positive part of a linear form
in the independent gaps, whose mean is explicit.

\begin{lemma}[A cube estimate]
\label{lem:R5-cube}
Let $j\ge1$, $q>0$, $B>0$, and let $\mu$ be a probability on $[0,\infty)$.  On cubes
$[0,x]^j$ and $[0,x]^{j-1}$ consider the masses $\Psi_{\rm f}(x)=\int_{[0,x]^j}(B+\sum
v)^{-q-1}dv$ and $\Psi_{\rm d}(x)=\int\!\int_{[0,x]^{j-1}}(B+M'+\sum v)^{-q}dv\,d\mu(M')$.
Then $\Psi_{\rm d}/\Psi_{\rm f}$ is strictly decreasing on $\{x>0:\ qjx<2B\}$.
\end{lemma}

\begin{proof}
Scaling the cubes to unit side, $\Psi_{\rm f}(x)=x^jI_{\rm f}(x)$ and $\Psi_{\rm
d}(x)=x^{j-1}I_{\rm d}(x)$ with $I_{\rm f}(x)=\int_{[0,1]^j}(B+x\Sigma)^{-q-1}$, $\Sigma=\sum
v$, and $I_{\rm d}$ decreasing.  So $\frac d{dx}\log(\Psi_{\rm d}/\Psi_{\rm
f})\le-\frac1x+(q+1)\E_\nu[\Sigma/(B+x\Sigma)]$, $\nu$ the probability on $[0,1]^j$ with
density proportional to $(B+x\Sigma)^{-q-1}$.  This density is decreasing in $\Sigma$ and
$\Sigma/(B+x\Sigma)$ is increasing, so by Chebyshev's inequality the $\nu$-mean is at most
the uniform mean, and by Jensen's inequality for the concave $z\mapsto z/(B+xz)$ this is at
most $(j/2)/(B+xj/2)$.  The bound is negative exactly when $qjx<2B$.
\end{proof}

With $q=5$ \Cref{lem:R5-cube} applies to the cube masses of each cell.  The finite facts
used below are
\begin{equation}
  \begin{array}{ll}
  \text{(i)}& r_2(0.215,x)<0.58\quad(0.1\le x\le0.215),\\
  \text{(ii)}& r_3(\tfrac13,x)<0.58\quad(0.176\le x\le\tfrac13),\\
  \text{(iii)}& R_3(x,x)<0.58\quad(\tfrac1{11}\le x\le0.18),\\
  \text{(iv)}& \frac d{dx}R_3(x,x)>0\quad(0.176\le x\le\tfrac13),
  \end{array}
  \label{eq:R5-ineq}
\end{equation}
\begin{equation}
  R_2(0.1,0.067)<0.54,\quad R_2(0.215,0.1)<0.57,\quad R_2(0.067,0.1)>0.38,\quad
  R_2(0.35,0.1)>0.81,
  \label{eq:R5-eval}
\end{equation}
where decimals denote rationals, and the identity: for $0<x<\frac12$, the cell-$2$ shell
ratio pooled over the rows $x\le m\le\frac12$ is
\begin{equation}
  \frac{\int_x^{1/2}\partial_xQ^{(2)}_{1-m}(x)\,dm}{(\frac12-x)\,\partial_xP^{(2)}(x)}
  =R_3\Bigl(\frac x{1+x},\frac x{1+x}\Bigr).
  \label{eq:R5-interface}
\end{equation}
Geometrically, both sides are the ratio of the deleted and full weighted masses of the
interface $\{x_3=xS_2\}$ between the cells, computed in the coordinates of cell $2$ and of
cell $3$; the weights $S_2$ and $S_3=(1+x)S_2$ differ by a factor common to both sides.  In
closed form, with $X=1+x$, $Y=1+2x$, $Z=1+3x$ and $J(\alpha,\beta)=(\alpha^2+\alpha\beta+
\beta^2)/(\alpha\beta)^3$,
\[
  r_2(m,x)=\frac{2\bigl((2-m+x)^{-4}-(2-m+2x)^{-4}\bigr)}{X^{-4}-2Y^{-4}+Z^{-4}},\qquad
  r_3(\tfrac13,x)=\frac{(\frac43+x)^{-5}}{X^{-5}-Y^{-5}},
\]
\[
  R_3(x,x)=\frac{32}3\,\frac{J(3-x,4-4x)-J(3+x,4-2x)}{1-2X^{-4}+Y^{-4}} .
\]
For \eqref{eq:R5-ineq} we clear the positive denominators (in (iv) we use the quotient rule),
substitute $x=(\alpha+\gamma z)/(\beta+\delta z)$ on the rational interval
$[\alpha/\beta,\gamma/\delta]$, and multiply by $(\beta+\delta z)^{\deg}$: the four resulting
polynomials in $z$, of degrees $16$, $10$, $20$ and $35$, have only positive coefficients.

\begin{proof}[Proof of \Cref{thm:R5one}: existence and the bracket]
Let $f_1=Q_1/P_1-Q_2/P_2$ and $f_2=Q_2/P_2-Q_3/P_3$ on $\mathcal Q$.  At the four corners
exact evaluation gives all three ratios in $(0.58,0.581)$, $f_1$ of the sign opposite to
the $s$-offset and $f_2$ of the sign opposite to the $t$-offset.  On each face of fixed
$s$, $(Q_1/P_1)P_2-Q_2=P_2f_1$ increases with $t$: $Q_1/P_1$ does not depend on $t$, and
raising $t$ adds to cell $2$ shells of the interface whose ratio of deleted to full mass is
$R_3(c',c')<0.58<Q_1/P_1$ with $c'\in[\frac1{11},0.18]$, by \eqref{eq:R5-interface} and
\eqref{eq:R5-ineq}(iii).  So $f_1$ keeps on each such face the common sign of its corners.
On each face of fixed $t$, $Q_2-(Q_3/P_3)P_2$ increases with $s$: $Q_3/P_3$ does not depend
on $s$, and raising $s$ removes from cell $2$ the rows at $m=a$, of ratio $R_2(a,a)\le
R_2(0.1,0.067)<0.54$, using that $R_2$ increases in $m$ (the deleted kernel increases as $M=1-m$
decreases) and decreases in the cap on $[0,\frac2{15})$ (\Cref{lem:R5-cube} with $q=5$, $j=3$, $B=1$).  By the
Poincar\'e--Miranda theorem, $f_1=f_2=0$ somewhere in $\mathcal Q$.  Finally $Q_1/P_1=R_1(s)$,
the cell-$1$ cumulative ratio at the cap $s$, decreases in $s$ by \Cref{lem:R5-cube}
($q=5$, $j=4$, $20s<2$), and its values at the two $s$-faces give the bracket of $1/(1-A)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:R5one}: the upper bound]
Fix $(s,t)\in\mathcal Q$ with $Q_k=AP_k$, $k=1,2,3$.  By \Cref{lem:moment-bound} we may
take $h$ symmetric, and with $g(y)=\min_{v\ge0}h(y,v)$ as in the proof of
\Cref{thm:highdim-bound}, $\Dop h(X)\le g(Y)$ and $h(X)\ge g(X^{(-l)})$ for every label
$l$.  We show
\begin{equation}
  \E g(Y)\le A\,\E\max_l g(X^{(-l)})\le A\,\E h(X),
  \label{eq:R5-goal}
\end{equation}
the maximum over the labels of the bottom coordinates of the cell of $X$.  Fix a cell
$\mathcal C_k$, and let $\mathcal P$ and $\mathcal Q'$ be the measures on cell coordinates
with total masses $P_k$ and $Q_k$ described above.  By homogeneity, $g(Y)=\varsigma\,g(v,b')$
and $g(X^{(-l)})=\varsigma\,g(v,b_{-l})$, and the weight $S_k=\varsigma$ is built into the
measures; so by the layer-cake formula it suffices to show, for every level $\theta$,
\begin{equation}
  \mathcal Q'(\mathsf D)\ge A\,\mathcal P\Bigl(\bigcap_{l=1}^n\mathsf D_l\Bigr),\qquad
  \mathsf D=\{g(v,b')\le\theta\},\quad\mathsf D_l=\{g(v,b_{-l})\le\theta\},
  \label{eq:R5-level}
\end{equation}
since the total masses are in ratio $A$ and complements reverse the inequality.  Here
$b_{-l}$ omits the $l$-th of the $n$ full bottom coordinates.

\emph{Labels.}  Identify the $n-1$ deleted bottom coordinates with the full labels other
than a missing label $l$, chosen uniformly; let $\tilde{\mathcal Q}_l$ be the resulting
measure, with density proportional to $(1+M+\sum_{i\ne l}b_i)^{-5}$ in $b_{-l}$.  As
$\mathsf D$ is symmetric, $\mathcal Q'(\mathsf D)=\frac1n\sum_l\tilde{\mathcal Q}_l(\mathsf
D_l)$, and it suffices to prove $\frac1n\sum_l\tilde{\mathcal Q}_l(\mathsf D_l)\ge
A\,\mathcal P(\bigcap_l\mathsf D_l)$, which no longer needs symmetry of the sets.

\emph{Compression.}  Compress $b_1,\ldots,b_n$ in turn: at the $i$-th step replace every
$b_i$-slice of every $\mathsf D_l$, $l\ne i$, by the initial interval of the same measure
for the reference density $(1+1/k+v)^{-5}dv$ ($\mathsf D_i$ does not depend on $b_i$).
Relative to this reference, the deleted density is nondecreasing in $b_i$, since its
remaining sum $M+\sum_{j\ne i,l}b_j\ge M\ge1/k$, so $\tilde{\mathcal Q}_l(\mathsf D_l)$
does not increase.  The full density relative to the reference is decreasing in $b_i$,
because $6(1+1/k)>5(1+(n-1)\ell_k)$ in each cell ($k=1$: $\ell_1=s$; $k=2$: $\ell_2\le t$;
$k=3$: $n-1=1$, $\ell_3\le\frac13$); and the $b_i$-slice of the intersection becomes the
smallest of the compressed slices, whose reference measure is at least that of the old
intersection, so $\mathcal P(\bigcap\mathsf D_l)$ does not decrease.  Since the reference
is a fixed product measure, compression in $b_i$ preserves initial slices in the
coordinates already compressed.  It also preserves inclusions between the families for
different top vectors: by Schur convexity of $g$, $\mathsf D$ and the $\mathsf D_l$ grow
when the top vector $v$ becomes more balanced in the majorization order, and the cap grows
with $m$.  After all $n$ steps every $\mathsf D_l$ is a down-set.

\emph{Conditioning on the bottom maximum.}  Condition, in both samples, on the largest bottom
coordinate $x$, with uniformly random labels.  Let $p(v,x)$ be the conditional full
probability that all compressed tests pass.  In cell $2$ the top is determined by $m$; in
cell $3$ parametrize it by $m$ and $\mu\in[\frac12,1]$ as $(m+(1-3m)\mu,\,m+(1-3m)(1-\mu),
\,m)$, which becomes more balanced as $m$ increases or $\mu$ decreases.  So $p$ is
nondecreasing in $m$ and nonincreasing in $\mu$; it is nonincreasing in $x$ because the
compressed passing event is a down-set and the remaining full bottom coordinates, with
density proportional to $(1+x+\sum b)^{-6}$ on $[0,x]^{n-1}$, increase stochastically with
$x$.  Indeed, by \Cref{lem:cube-law}(a) applied to the coordinates divided by $x$, this law
is the mixture, over a rate $\lambda$ with density proportional to
$\lambda^{6-n}e^{-(1+x)\lambda}(1-e^{-x\lambda})^{n-1}$, of independent coordinates with
distribution function $(1-e^{-\lambda b})/(1-e^{-\lambda x})$ on $[0,x]$.  For $x<x'$ the
ratio of the mixing densities decreases in $\lambda$, as
$\frac d{d\lambda}\log\frac{1-e^{-x'\lambda}}{1-e^{-x\lambda}}=\lambda^{-1}(\eta(x'\lambda)-
\eta(x\lambda))\le0$.  The distribution function increases in $\lambda$, its logarithmic
derivative being $\lambda^{-1}(\eta(\lambda b)-\eta(\lambda x))\ge0$, and it decreases in the
cap.  So the quantile coupling of $\lambda$ and then of each coordinate raises every
coordinate when $x$ is raised, as in the proof of \Cref{lem:ordered} with $B=1$ and $u=x$.
The same argument shows that the law on $[0,c]^j$ with density proportional to
$(B+\sum v)^{-6}$ increases stochastically, coordinatewise, in $B$ and in $c$ separately.
At fixed $v$ and $x$ the deleted conditional passing probability is at least $p(v,x)$: couple
the ordered remaining lists by successive maxima, matching the $n-1$ largest full labels with
the deleted list, the missing label being the label of the smallest full coordinate, which is
uniform.  At each step, given equal preceding values, the next full maximum dominates the next
deleted one by \Cref{lem:R5-cube} with $q=5$: in cell $1$, $5\cdot3\cdot s<2$; in cell $2$,
after the common maximum $x$ two full coordinates remain and $5\cdot2\cdot x<2(1+x)$; in cell
$3$ no pairing is needed.  If the preceding full values dominate, raising the base and the cap
from the deleted values to the full ones raises the full maximum further, by the same
stochastic monotonicity.  As the compressed sets are down-sets, a full vector passing all tests
gives a passing deleted vector.

\emph{The signed shell integral.}  In cells $2$ and $3$ the deleted shell weight at fixed
$m,x$ decreases in $\mu$ (it is a mixture of $(1+M+\cdots)^{-5}$ with $M=m+(1-3m)\mu$), while
the full shell weight does not depend on $\mu$; as $p$ is nonincreasing in $\mu$,
Chebyshev's inequality replaces $p$ by its average $\bar p(m,x)$ over $\mu$ at no gain.
So $\frac1n\sum_l\tilde{\mathcal Q}_l(\mathsf D_l)-A\mathcal P(\bigcap\mathsf D_l)$ is at
least, up to a positive factor,
\begin{equation}
  \int w_k(m)\int_0^{\ell_k(m)}\bar p(m,x)\bigl(r_k(m,x)-A\bigr)\partial_xP^{(k)}(x)\,dx\,dm,
  \label{eq:R5-shell}
\end{equation}
with $w_2=2$ on $[a,\frac12]$ and $w_3=6(1-3m)$ on $[c,\frac13]$.  Since $\bar p\in[0,1]$
is nondecreasing in $m$ and nonincreasing in $x$, its superlevel sets are
$\{x<v(m)\}$ with $v$ nondecreasing and $v\le\ell_k$; by the layer-cake formula it
suffices that every such level contributes $\int w_k(m)F_k(m,v(m))\,dm\ge0$, where
$F_k(m,y)=P^{(k)}(y)(R_k(m,y)-A)$.  By the mass balance $Q_k=AP_k$,
$\int w_kF_k(m,\ell_k(m))\,dm=0$.

\emph{Cell 1.}  Here the top is a single coordinate, $\ell_1=s$, and the cumulative ratio
decreases in the cap (\Cref{lem:R5-cube}, $20s<2$) to the value $A$ at $s$; so $F_1\ge0$ on
$[0,s]$, strictly inside.

\emph{Cell 2.}  The function $r_2(m,x)$ increases in $m$.  So replacing $\bar p$ on the rows
$m\in[t,\frac12]$, which share the cap $t$, by its average over these rows lowers
\eqref{eq:R5-shell} by Chebyshev's inequality; the average still dominates $\bar p(m,x)$
for $m<t$.  Let $v$ be the cutoff of a level on the pooled rows, so $v(m)\le\min(m,v)$
for $m<t$.  If $0<v\le0.1$: for $a\le m<t$ and $y\le0.1$, $R_2(m,y)\ge R_2(0.067,0.1)>0.38$
by \eqref{eq:R5-eval} and the monotonicity in $m$ and in the cap, so the rows below $t$
contribute at least $-2(0.581-0.38)(t-a)P^{(2)}(v)$; on the pooled rows, $\E Q^{(2)}_{1-m}$
is increasing and convex in $m$, so by Jensen's inequality at the mean
$\frac12(t+\frac12)>0.35$ and \eqref{eq:R5-eval} they contribute at least
$2(0.81-0.581)(\frac12-t)P^{(2)}(v)$; the sum is positive, as $0.229(\frac12-t)>0.201(t-a)$.
If $0.1\le v\le t$: for $a\le m<t$, $F_2(m,\min(m,v))<0$ (for $m\le0.1$ by
$R_2(0.1,0.067)<0.54$; otherwise $F_2(m,0.1)<0$ by $R_2(0.215,0.1)<0.57$ and
$\partial_yF_2(m,y)<0$ on $[0.1,m]$ by \eqref{eq:R5-ineq}(i)); and $F_2(m,\cdot)$ is
minimized on $[0,\min(m,v)]$ at the right end, strictly elsewhere, by the decrease of $R_2$
in the cap up to $0.1$ and the negative derivative after.  So the level contributes at least
$\Phi(v)=\int_a^{1/2}2F_2(m,\min(m,v,t))\,dm$.  Now $\Phi(t)=0$, and for $0.1\le v<t$,
$\Phi'(v)=2\partial_xP^{(2)}(v)\int_v^{1/2}(r_2(m,v)-A)\,dm<0$, because by
\eqref{eq:R5-interface} the pooled shell ratio is $R_3(c',c')$ with $c'=v/(1+v)\in[\frac1{11},
0.18]$, which is below $0.58$ by \eqref{eq:R5-ineq}(iii); the left end $\frac1{11}$ is forced
by $v=0.1$.  Hence $\Phi(v)>0$ for $0.1\le v<t$.

\emph{Cell 3.}  Let $b\in[c,\frac13]$ be where the nondecreasing cutoff $v(m)$ first reaches
$c$.  For $m\ge b$ and $x\ge c$, $r_3(m,x)\le r_3(\frac13,x)<0.58<A$ by
\eqref{eq:R5-ineq}(ii) and the monotonicity in $m$, so $F_3(m,v(m))\ge F_3(m,m)$.  For
$m<b$ all cutoffs lie below $c$; pooling these rows with the weight $w_3$, which lowers the
integral by Chebyshev's inequality as $r_3$ increases in $m$, the pooled cumulative ratio
decreases in the cap by \Cref{lem:R5-cube} ($5\cdot2\cdot c<2$), so these rows contribute at
least $\min\bigl(0,\int_c^bw_3F_3(m,c)\,dm\bigr)$.  In the first case the level contributes at
least $\int_b^{1/3}w_3F_3(m,m)\,dm\ge0$, because $F_3(m,m)=P^{(3)}(m)(R_3(m,m)-A)$ changes sign
only once, from negative to positive, by \eqref{eq:R5-ineq}(iv) ($c>0.176$), and its
integral over $[c,\frac13]$ vanishes.  In the second case it contributes at least
$\int_c^bw_3F_3(m,c)\,dm+\int_b^{1/3}w_3F_3(m,m)\,dm\ge\int_c^{1/3}w_3F_3(m,m)\,dm=0$, since
$F_3(m,c)\ge F_3(m,m)$ by \eqref{eq:R5-ineq}(ii).

This proves \eqref{eq:R5-level} in every cell, hence \eqref{eq:R5-goal}, $\E\Dop h\le
A\,\E h$, and $R_{5,1}\le A$.  Conversely $G_{s,t}$ is symmetric, nondecreasing and depends on
the three largest coordinates, so $\Dop G_{s,t}(X)=G_{s,t}(Y)$ and $\E\Dop G_{s,t}=\sum_k
Q_k/B_k=A\sum_kP_k/B_k=A\,\E G_{s,t}$, with $B_1=1$, $B_2=1+s$, $B_3=(1+s)(1+t)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:R5one}: uniqueness]
Let $h$ be symmetric with $\E\Dop h=A\,\E h$.  Every inequality above is then an equality, for
almost every level in every cell.  In cell $1$, $F_1>0$ inside $(0,s)$ forces $\bar p$ to be
constant in $x$.  In cell $2$, after the pooling, a level whose cutoff $v$ on the pooled rows lies in
$(0,0.1]$ costs at least $2(0.229(\frac12-t)-0.201(t-a))P^{(2)}(v)>0$, and one with
$v\in[0.1,t)$ costs at least $\Phi(v)>0$.  So, for almost every level, $v\in\{0,t\}$.  If
$v=0$, the cutoffs on the rows $m<t$ vanish as well.  If $v=t$, the level costs
$\int_a^t2(F_2(m,v(m))-F_2(m,m))\,dm$, which is positive unless $v(m)=m$ for almost every
$m<t$, by the strict endpoint minimization.  So every level is empty or full; with equality in the Chebyshev pooling, $\bar p$ is constant in $(m,x)$.  In cell
$3$, a level with $c<b<\frac13$ costs at least $\int_b^{1/3}w_3F_3(m,m)\,dm>0$ or
$\int_c^bw_3(F_3(m,c)-F_3(m,m))\,dm>0$; a nonempty level with $b=\frac13$ costs a positive
amount, since $\int_c^{1/3}w_3F_3(m,c)\,dm>0$ puts the pooled cumulative ratio above $A$ on
$(0,c]$; and a level with $b=c$ is full.  So every level is empty or full, and equality in the Chebyshev step in $\mu$, whose deleted weight is
strictly decreasing, makes $p$ constant in $\mu$ almost everywhere.  Each constant is $0$ or
$1$: a compressed passing event of positive measure is a down-set, so it contains a box
$[0,y]$ with $y>0$ and passes with conditional probability $1$ for all small bottom maxima.
As compression and the containments are equalities, the original full sublevel probability
in each cell is $0$ or $1$ for almost every level, and equality in
$\E\max_lg(X^{(-l)})\le\E h(X)$ gives $h(X)=\max_lg(X^{(-l)})$ almost surely; so $h(X)/S_k(X)$ is a.s.\ constant on each
cell, $h$ is a constant multiple of $S_k$ on the open cell $\mathcal C_k$ by continuity, and
continuity across the interfaces gives $h=\kappa G_{s,t}$.

Now let $h$ be any optimizer and $\bar h=\frac1{120}\sum_\pi h\circ\pi$.  Then $\E\bar h=\E h$
and $\Dop\bar h\ge\frac1{120}\sum_\pi\Dop(h\circ\pi)$, so $\bar h$ is optimal, hence
$\bar h=\kappa G_{s,t}$, say $\kappa=1$, and $\Dop\bar h=\frac1{120}\sum_\pi\Dop(h\circ\pi)$
everywhere, by continuity.  So every point $y^*$ at which $G_{s,t}$ attains its deletion
minimum at $x$ minimizes every $h\circ\pi$ over the same deletions.  At $x=e_i+e_j$ both
$e_i$ and $e_j$ are such points, so $h(e_i)=h(e_j)$, and averaging gives $h(e_i)=1$.  On an
open cone on which the labelled set $T$ of the active Ky Fan term of $G_{s,t}$ is fixed,
$\bar h=G_{s,t}$ is linear and each $h\circ\pi$ is convex, so each is linear there.  A label
$l\notin T$ has coefficient $\beta_l\ge0$ in $h$: raise $x_l$ until it is the largest
coordinate; deleting it fully is then optimal for $G_{s,t}$, hence for $h$, so $\tau\mapsto
h(x+(\tau-x_l)e_l)$ is minimal at $\tau=0$ on $[0,x_l]$, and lowering $x_l$ keeps the point
in the cone.  These coefficients average to the coefficient $0$ of $G_{s,t}$, so they vanish.
Hence $h=x_i=G_{s,t}$ on the cones of cell $1$.  On a cone of cell $2$ with $T=\{i,j\}$, $h-G_{s,t}$
is a linear form in $x_i,x_j$ vanishing, by continuity, on the facets $x_j=sx_i$ and
$x_i=sx_j$ shared with cell-$1$ cones; these are distinct lines as $s<1$, so $h=G_{s,t}$
there.  On a cone of cell $3$ with $T=\{i,j,l\}$ the same argument uses two of the facets
$x_l=t(x_i+x_j)$, $x_j=t(x_i+x_l)$, $x_i=t(x_j+x_l)$ shared with cell-$2$ cones, which are
distinct planes with relatively open facets as $0<a<t<\frac12$.  So $h=G_{s,t}$.  Finally, if
two points of $\mathcal Q$ solved the equations, both $G_{s,t}$ would be optimizers, and the
interfaces $x_2=sx_1$, $x_3=tS_2$ of the unique optimizer determine $(s,t)$.
\end{proof}

\subsection{The last Ky Fan term}

In this subsection $d\ge3$, $D=d-1$, $r>0$ and $p=D+r$.  For $2\le k\le D$ and
$m\in(0,1/k]$, let $U_{k-1}$ be the largest coordinate of a uniform point of the simplex
$\{v\in\R^{k-1}_{\ge0}:\sum v=1\}$ (so $U_1=1$), put $n=d-k$, $M=m+(1-km)U_{k-1}$, and
\[
  \varrho_k(m)=\frac{\E\int_{[0,m]^{n-1}}(1+M+\sum b)^{-(d-1+r)}\,db}{\int_{[0,m]^n}(1+\sum
  b)^{-(d+r)}\,db} .
\]
In the coordinates of a cell of $\max_kS_k/B_k$, with the weight $S_k^r$, this is the
ratio of the deleted and the full cube masses on the row of top minimum $m$, with the
whole bottom cube of side $m$.

\begin{proposition}[Minimum slices]
\label{prop:min-slice}
For $2\le k\le D$ and every $r>0$ and $\lambda\in\R$, the set
$\{m\in(0,1/k]:\varrho_k(m)\le\lambda\}$ is an interval.
\end{proposition}

\begin{proof}
Let $a=k+r$ and $z=1/m\ge k$.  Writing $(c+\sum b)^{-q}=\Gamma(q)^{-1}\int_0^\infty
\tau^{q-1}e^{-\tau(c+\sum b)}d\tau$, integrating the cube and substituting $\tau=t/m$,
$\varrho_k(m)$ is a positive constant times
\[
  \frac{\E\int_0^\infty t^{a-1}e^{-[(1+U)z+1-kU]t}(1-e^{-t})^{n-1}\,dt}
  {\int_0^\infty t^{a-1}e^{-zt}(1-e^{-t})^n\,dt},\qquad U=U_{k-1},
\]
because $(1+M)/m=(1+U)z+1-kU$.  Substituting $y=(1+U)t$ in the numerator, it becomes
$\int_0^\infty e^{-zy}y^{a-1}(1-e^{-y})^nK(y)\,dy$ with $K=\E K_U$ and
\[
  K_U(y)=(1+U)^{-a}e^{(kU-1)y/(1+U)}\,\frac{(1-e^{-y/(1+U)})^{n-1}}{(1-e^{-y})^n} .
\]
In the variable $\varpi=\log(1-e^{-y})$, $d\log K_U/d\varpi$ equals
\[
  \frac{kU-1}{1+U}(e^y-1)+\frac{n-1}{1+U}\,\frac{e^y-1}{e^{y/(1+U)}-1}-n,
\]
which increases strictly in $y$, because $kU\ge k/(k-1)>1$ and, as in the proof of
\Cref{lem:valley}, $(e^y-1)/(e^{y/(1+U)}-1)$ increases.  So each $K_U$ is log-convex in
$\varpi$, and so is the mixture $K$, by H\"older's inequality.  Hence $\{K\le\lambda'\}$ is
an interval in $y$ for each $\lambda'$, and $K-\lambda'$ has the sign pattern $+,-,+$ or a
degeneration of it.  Let $z_1<z<z_2$ with $\int e^{-z_iy}\omega(K-\lambda')\le0$, where
$\omega=y^{a-1}(1-e^{-y})^n$.  If $K-\lambda'$ changes sign at $y_1<y_2$, choose
$\alpha,\beta$ with $e^{-zy}=\alpha e^{-z_1y}+\beta e^{-z_2y}$ at $y_1$ and $y_2$; in the
variable $\xi=e^{-(z_2-z_1)y}$ this compares the concave increasing power
$\xi^{(z-z_1)/(z_2-z_1)}$, vanishing at $\xi=0$, with its secant, so $\alpha,\beta>0$ and
$e^{-zy}-\alpha e^{-z_1y}-\beta e^{-z_2y}$ is nonnegative between $y_1,y_2$ and nonpositive
outside.  Its product with $K-\lambda'$ is therefore nonpositive, and
$\int e^{-zy}\omega(K-\lambda')\le0$.  With one sign change, compare $e^{-zy}$ with a multiple
of $e^{-z_1y}$ or of $e^{-z_2y}$ agreeing at the change; with none, the sign is constant.
So $\{z:\varrho_k\le\lambda\}$ is an interval, and so is its image under $m=1/z$.
\end{proof}

\begin{theorem}[The last Ky Fan term]
\label{thm:terminal}
Let $d\ge3$, $r>0$, $A=R_{d,r}$ and $E_*=1/((1+1/D)^{p}-1)$.  Both parts concern
optimizers, that is, functions attaining $R_{d,r}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item If $A<E_*$, then for every symmetric continuous optimizer $h$ the function
        $g(y)=\min_{v\ge0}h(y,v)$ is constant on a relative neighbourhood of the centre
        of the simplex $\{y\in\R^D_{\ge0}:\sum y=1\}$.  In particular no optimizer has
        the form $\max_{k<D}S_k/B_k$ with $B_k>0$.
  \item If an optimizer has the form $\max_{1\le k\le D}S_k/B_k$ with every rank active
        and $B_{k+1}-B_k$ strictly increasing in $k\ge1$, then $A<E_*$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $c>0$ and $h_c=\max(h,cS_D)$, every deletion $y$ of $x$ has $h_c(y)\ge\max(\Dop h(x),
c\,\Dop S_D(x))$, and $\Dop S_D(X)=S_D(Y)$ with $Y=(X_{(2)},\ldots,X_{(d)})$; since $\Dop
h(X)\le g(Y)$,
$\E(\Dop h_c)^r-\E(\Dop h)^r\ge\E\bigl(c^rS_D(Y)^r-g(Y)^r\bigr)_+$.  Since $h(X)\ge
g(X_{(1)},\ldots,X_{(D)})$, $\E h_c^r-\E h^r\le\E\bigl(c^rS_D(X')^r-g(X')^r\bigr)_+$ with
$X'=(X_{(1)},\ldots,X_{(D)})$.  Relative to an ordered sample of $D$ independent standard
exponentials, $Y$ has density $de^{-\max y}$ and $X'$ has density $d(1-e^{-\min y})$.
Writing such a sample as $Rv$, with $R$ of law $\mathrm{Gamma}(D)$ independent of $v$
uniform on the simplex, and using $\E R^re^{-\kappa R}=\frac{\Gamma(p)}{\Gamma(D)}
(1+\kappa)^{-p}$, the signed gain $\Delta(c)=[\E(\Dop h_c)^r-\E(\Dop h)^r]-A[\E h_c^r-\E
h^r]$ is at least $d\frac{\Gamma(p)}{\Gamma(D)}$ times
\begin{equation}
  \E\Bigl[\bigl(c^r-g(v)^r\bigr)_+\Bigl((1+\max v)^{-p}-A\bigl(1-(1+\min v)^{-p}\bigr)\Bigr)\Bigr].
  \label{eq:terminal-gain}
\end{equation}
As $h$ is optimal, $\E(\Dop h)^r=A\E h^r$ and $\E(\Dop h_c)^r\le A\E h_c^r$, so $\Delta(c)\le0$.

(1) At the centre $v_0$ the second factor is $(1+1/D)^{-p}(1-A((1+1/D)^p-1))>0$; by
continuity it is positive near $v_0$.  As $g$ is symmetric and convex, $v_0$ minimizes $g$
on the simplex.  If $v_0$ were the only minimizer, then for $c$ slightly above $g(v_0)$
the first factor would be supported in a small neighbourhood of $v_0$, by compactness,
and \eqref{eq:terminal-gain} would be positive.  So there is another minimizer $v'$.  Its
decreasing partial sums exceed those of $v_0$ strictly (equality at some $j<D$ would
force $v'=v_0$), so every point near $v_0$ is majorized by $v'$ and is a convex
combination of permutations of $v'$~\cite[Chapters~1--2 and Theorem~2.B.2]{MOA}; these are
minimizers, and $g$ is constant near $v_0$.  For $h=\max_{k<D}S_k/B_k$, which is
nondecreasing and depends on at most $D-1$ coordinates, $g(y)=\max_{k<D}S_k(y)/B_k$, and
each $S_k(v)$, $k<D$, attains its minimum $k/D$ on the simplex only at $v_0$; so $g$ has the
unique minimizer $v_0$, and $h$ is not optimal.

(2) Let $G=\max_kS_k/B_k$ be such an optimizer.  As the increments $B_{k+1}-B_k$ increase,
the comparisons of consecutive terms change sign at most once along the ordered
coordinates (after a step that does not increase $S_k/B_k$, the next added coordinate is
at most its previous value while the denominator increment grows), so the cell of the last
term, in the coordinates of the $D$ largest coordinates with proportions $v$, is
$\{\min v\ge\mathfrak a\}$, $\mathfrak a=1-B_{D-1}/B_D$.  Given $m=\min v$, the
other $D-1$ proportions are $m+(1-Dm)$ times a uniform point of a simplex, so $\max
v=m+(1-Dm)U_{D-1}$, and $m$ has density $w_D(m)=D(D-1)(1-Dm)^{D-2}$ on $[0,1/D]$.  Let
\[
  f(m)=\E\bigl(1+m+(1-Dm)U_{D-1}\bigr)^{-p}-A\bigl(1-(1+m)^{-p}\bigr),
\]
strictly convex in $m$, as an average of powers $-p$ of affine functions plus
$A(1+m)^{-p}$.  Vary the coefficient $\vartheta=B_D^{-r}$ of $S_D^r$ in $G^r$; the signed
moment $\Psi(\vartheta)=\E(\Dop G_\vartheta)^r-A\E G_\vartheta^r$ is $\le0$, with equality at the
given $\vartheta$.  Since $\Dop G_\vartheta(X)=G_\vartheta(Y)$, ties are null, and the cell
structure persists for small changes of $\vartheta$, the radial computation above gives
$\Psi'(\vartheta)$ as a positive constant times $\int_{\mathfrak a}^{1/D}w_Df\,dm$, and
$\Psi''=w_D(\mathfrak a)f(\mathfrak a)\lvert\mathfrak a'(\vartheta)\rvert$ times the same
constant, as $\mathfrak a=1-B_{D-1}\vartheta^{1/r}$ decreases in $\vartheta$.  At the maximum
$\Psi'=0$ and $\Psi''\le0$, so $f(\mathfrak a)\le0$; by strict convexity and the vanishing
integral, $f(1/D)>0$, which is $A<E_*$.
\end{proof}

At $r=1$ the hypothesis of (2) fails in every dimension: the Ky Fan sum $S_D$ gives
$A\ge1-\Hn_D/(D+D/(D+1))$, which is $\frac7{16},\frac{23}{45},\frac{163}{288},\frac{213}{350}$ for
$D=2,3,4,5$, above $E_*=\frac8{19},\frac{81}{175},\frac{1024}{2101},\frac{15625}{31031}$;
and for $D\ge6$ it is at least $1-\Hn_6/6>1/(e-1)>E_*$, as $(1+1/D)^{D+1}>e$.  So no optimizer
of the form in (2) exists at $r=1$; this agrees with \Cref{thm:local}, \Cref{thm:R4one} and
\Cref{thm:R5one}, whose optimizers do not use the rank $D$.

\begin{theorem}[The scale of the last term]
\label{thm:terminal-scale}
Let $c_{\rm T}=\log(e-1)$ and $E_*(D,r)=1/((1+1/D)^{D+r}-1)$.  For every $\delta>0$ there is
$D_0$ such that for all $D\ge D_0$, with $d=D+1$,
\[
  R_{d,r}>E_*(D,r)\quad\Bigl(1\le r\le(c_{\rm T}-\delta)\frac D{\log D}\Bigr),\qquad
  R_{d,r}<E_*(D,r)\quad\Bigl(r\ge(c_{\rm T}+\delta)\frac D{\log D}\Bigr).
\]
\end{theorem}

\begin{proof}
Let $\theta=\theta_{d,r}=\E\,d(1+T)^{-(D+r)}$ as in \Cref{sec:highdim}, $T$ the largest
coordinate of a uniform point of the simplex in $\R^D$.  By \Cref{thm:highdim-bound}(a),
$R_{d,r}\le(d-1)\theta/(d-\theta)\le\theta$, and the trial $S_D$, with $\E S_D(X)^r\le\E
(\sum_iX_i)^r=\Gamma(d+r)/\Gamma(d)$, gives $R_{d,r}\ge\theta D/(D+r)$.  Since
$\E\,d(1+T)^{-D}=1$, $\theta=\E_*(1+T)^{-r}$ for the probability $\E_*$ with density
$d(1+T)^{-D}$, which is the law of the proportions of $Y=(X_{(2)},\ldots,X_{(d)})$; under it
$T=X_{(2)}/\sum_{i\ge2}X_{(i)}=(1+o_P(1))\log D/D$, because $X_{(2)}/\log D\to1$ in
probability and $\sum_{i\ge2}X_{(i)}/D\to1$.  So $\theta\to e^{-c}$ when $r\sim cD/\log D$,
while $E_*\to1/(e-1)$ for $r=o(D)$, and $E_*<1/(e-1)$ for $r\ge1$.  For the first range,
$\theta D/(D+r)$ decreases in $r$, and at $r=(c_{\rm T}-\delta)D/\log D$ it tends to
$e^{\delta}/(e-1)$.  For the second, fix $C>c_{\rm T}+\delta$ with $C>1$: on
$[(c_{\rm T}+\delta)D/\log D,CD/\log D]$, $\theta$ is at most its value at the left end, which
tends to $e^{-\delta}/(e-1)$, and $E_*$ tends to $1/(e-1)$ uniformly; for larger $r$,
$\theta/E_*<\theta(1+1/D)^{D+r}=\E\,d\bigl((1+1/D)/(1+T)\bigr)^{D+r}$, which decreases in $r$
because $T\ge1/D$, and tends to $e^{1-C}<1$ at $r=CD/\log D$.
\end{proof}

\begin{proposition}[Rank two at every moment]
\label{prop:rank2-all}
For every $r>0$, $\sup_{h\in\mathcal I_2}\E(\Dop h)^r/\E h^r=(2^{r+1}-1)^{-1}$, attained
exactly by the multiples of $\max(x_1,x_2)$.
\end{proposition}

For $r\ge1$ and convex $h$ the value is \Cref{thm:highdim-bound}(a); for all $r>0$ the
statement, with its class $\mathcal I_2$ and the uniqueness, is the case $d=i=2$ of
\Cref{thm:box-all}, since $L_2(r,0)=r+1<L_1(r,0)$; the direct proof is short.

\begin{proof}
Let $c_i=\min_{0\le\tau\le1}h(e_i+\tau e_j)$, $\{i,j\}=\{1,2\}$.  Where $x_i\ge x_j$,
$h(x)=x_ih(e_i+(x_j/x_i)e_j)\ge c_ix_i$, and lowering $x_i$ to $\tau x_j$ gives $\Dop h(x)\le
x_jh(\tau e_i+e_j)$, so $\Dop h(x)\le c_jx_j$.  The label of the larger coordinate is uniform
and independent of the order statistics, so $\E h^r\ge\frac12(c_1^r+c_2^r)\E X_{(1)}^r$ and
$\E(\Dop h)^r\le\frac12(c_1^r+c_2^r)\E X_{(2)}^r$; if $c_1=c_2=0$ the deleted moment
vanishes.  The ratio is at most $\E X_{(2)}^r/\E X_{(1)}^r=(2^{r+1}-1)^{-1}$, computed as in
the proof of \Cref{thm:highdim-bound}.  Equality forces $h=c_ix_i$ where $x_i$ is larger, for
both $i$, and continuity on the diagonal gives $c_1=c_2$.
\end{proof}

\section{Kernel--hull inequalities in higher dimensions, continued}
\label{sec:higher2}

We keep the notation of \Cref{sec:higher}.  For a continuous, positively homogeneous
$g\ge0$ on $\R^d_{\ge0}$ the set $\{x\in\R^d_{\ge0}:\sigma(x)+g(x)\le1\}$ has volume
$\frac1{d!}\E e^{-g(X)}$, by the layer-cake computation in the proof of \Cref{thm:local},
with $X$ a vector of $d$ independent standard exponential variables.

\subsection{The rising factorial fails with one exceptional pair}

\begin{theorem}[One exceptional pair]
\label{thm:RF-pair}
Let $d\ge4$.  There is $b_0>0$ such that for every $0<b<b_0$ and every pair of labels
$u\ne v$ there is $\eps_0>0$ with the following property.  For $0<\eps<\eps_0$ let
\[
  H(x)=\max\Bigl\{\max_lx_l,\ \frac{x_u+x_v}{2-\eps}\Bigr\},\qquad
  K=\{x\in\R^d_{\ge0}:\sigma(x)+bH(x)\le1\},
\]
and $F=U(K,\{e_0,\ldots,e_d\})$.
Then $K$ is a convex polytope with nonempty interior, $F$ is a finite union of convex
polytopes with $\conv F=\mathbf\Delta_d$, and
\[
  d!\,k^{d-1}c>\prod_{j=0}^{d-1}(f+jk)
\]
both for $k=\area K$ and for $k=\area{K(F)}$, where $f=\area F$ and $c=\area{\conv F}$.
\end{theorem}

\Cref{thm:RF} already gives the failure of $\mathrm{RF}_d$ for every $d\ge4$; here the
perturbation of the box core $\{\sigma+b\max_lx_l\le1\}$ is supported on a single pair of
coordinates.

\begin{proof}
$K$ is cut out by $x\ge0$ and finitely many linear inequalities, and by \Cref{lem:chart}(1)
and (2), which need no symmetry, it has nonempty interior, $F=\{\sigma+b\,\Dop H\le1\}$ and
$\conv F=\mathbf\Delta_d$, so $c=1/d!$.  By the remark at the start of this section,
$K_\eps\defeq k/c=\E e^{-bH(X)}$ and $F_\eps\defeq f/c=\E e^{-b\Dop H(X)}$, with
$k=\area K$; $H$ is the function $H^w_\eps$ of \Cref{thm:pair-widths} for the width array
equal to $1$ on $\{u,v\}$ and $0$ elsewhere, so $\overline{w^2}=\binom d2^{-1}$.  For
$\eps=0$, $K_0=U_1(b)=\prod_{l=1}^d\frac l{l+b}$ and $F_0=U_2(b)=\prod_{l=2}^d\frac l{l+b}$
by the gap representation.  Put
\[
  \Phi(K,F)=\frac1{d!}K^{1-d}\prod_{j=0}^{d-1}(F+jK)-1,
\]
so that $\mathrm{RF}_d$ for $(k,f,c)$ is $\Phi(K,F)\ge0$; $\Phi_F>0$, and $\Phi_K<0$
because $K^{1-d}\prod_j(F+jK)=F\prod_{j=1}^{d-1}(F/K+j)$.  On the box curve
$b\mapsto(U_1(b),U_2(b))$, $F/K=1+b$ and $\frac1{d!}K^{1-d}\prod_j(F+jK)=U_1(b)
\prod_{l=1}^d\frac{l+b}l=1$, so $\Phi\equiv0$ there; differentiating, with
$U_l'(b)=-A_l(1,b)$, gives $\Phi_F/\lvert\Phi_K\rvert=A_1(1,b)/A_2(1,b)=\tau_b$ at the box
point.  As $U_1-K_\eps$ and $U_2-F_\eps$ are $O(\eps^2)$ by \Cref{thm:pair-widths},
Taylor's theorem and \eqref{eq:pair-exp} with $i=2$ give
\[
  \Phi(K_\eps,F_\eps)=\lvert\Phi_K\rvert\bigl[(U_1-K_\eps)-\tau_b(U_2-F_\eps)\bigr]+O(\eps^4)
  =-\lvert\Phi_K\rvert\,\frac{b\eps^2}{4\binom d2}\,A_1(1,b)\,J_2(d;1,b)+o(\eps^2).
\]
It remains to see that $J_2(d;1,b)>0$ for small $b\ge0$; by continuity in $b$ it suffices
to take $b=0$.  By \eqref{eq:J2d1} the sign of $J_2(d;1,0)$ is that of
$\Hn^{(2)}_d(\Hn_d+1)+\Hn_d^2(\Hn_d-3)$.  For $d\ge4$, $\Hn_d\ge\frac{25}{12}$ and
$\Hn^{(2)}_d\ge\frac{205}{144}$.  If $\Hn_d\ge3$ the expression is positive.  Otherwise
$\Hn_d^2(3-\Hn_d)/(\Hn_d+1)$ is decreasing on $[\sqrt3,3]$ (its derivative is
$2H(3-H^2)/(H+1)^2$), so it is at most its value $\frac{6875}{5328}<\frac{205}{144}$ at
$\frac{25}{12}$, and the expression is again positive.  This proves the inequality for
$k=\area K$.  Since $F$ is a $K$-ideal, $K\subseteq K(F)$; and at fixed $f$ and $c$ the
function $k\mapsto k^{1-d}\prod_j(f+jk)=f\prod_{j=1}^{d-1}(f/k+j)$ decreases, so the strict
inequality persists with $k=\area{K(F)}$.
\end{proof}

\subsection{Three groups of caps}

In this subsection $K\subset\R^3$ is a convex body, $F$ a compact $K$-ideal, $C=\conv F$,
$k=\area K$, $f=\area F$, $c=\area C$, $t=f/k$, and, with $F_3(t)=t(t+1)(t+2)/6$ as in
\Cref{sec:higher}, the cubic inequality $6k^2c\le f(f+k)(f+2k)$ reads $c/k\le F_3(t)$.
Let $t_{\rm h}=(28+2\sqrt{236})/5=11.7449\ldots$, the largest root of $5t^2-56t-32$.

\begin{theorem}[Three groups of caps]
\label{thm:three-groups}
Suppose there are finite sets $X_1,X_2,X_3\subseteq F$, some possibly empty, with
$C=\conv(K\cup X_1\cup X_2\cup X_3)$, such that every segment joining two distinct points of the same
$X_i$ meets $K$.  Let $H_i=\conv(K\cup X_i)$ and let $S=H_1+H_2+H_3$ be their Minkowski sum.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item For every $L\ge\max(\frac92,t)$,
        \[
          \frac{6c}k\le t\,(L+1)(L+2);
        \]
        in particular, if $t\ge\frac92$, then $6k^2c\le f(f+k)(f+2k)$.
  \item If $t\ge\frac92$, equality holds in the cubic inequality if and only if
        $F=H_1\cup H_2\cup H_3$, $H_i\cap H_j=K$ for $i\ne j$, and $S$ is a translate of
        $(t+2)K$.  For every $t\ge1$ these three conditions imply equality.
\end{enumerate}
For $L>t_{\rm h}$ the proof of \textup{(1)} is by hand; for $\frac92\le L\le12$ it uses a
finite comparison done by computer in exact integer arithmetic, described after the proof.
\end{theorem}

When the guard contains a vertex of the hull and the three tips are the other vertices,
this contains the setting of \Cref{thm:cubic} without its symmetry hypothesis, for
$t\ge\frac92$: if $0\in K$ and $C=\mathbf\Delta_3$, take $X_i=\{e_i\}$.

We use mixed volumes in $\R^3$, normalized by $V(A,A,A)=\area A$, with the notation of
\Cref{sec:mixed}.  For convex bodies $A,B,P$, $V(A,B,P)=\frac13\int h_P\,dS(A,B,\cdot)$,
where $S(A,B,\cdot)$ is the mixed area measure~\cite[Theorem~5.1.7 and \S5.1]{Schneider};
for polytopes $A,B$ it is $\sum_uv(F(A,u),F(B,u))\,\delta_u$, the sum over unit vectors $u$
with $v$ the two-dimensional mixed area of the faces $F(A,u),F(B,u)$, which vanishes when
either face is a point.  Hence: if $h_P=h_{P'}$ at every $u$ at which neither $F(A,u)$
nor $F(B,u)$ is a point, then $V(A,B,P)=V(A,B,P')$.  We call this the face rule.

\begin{lemma}[A Lorentzian form]
\label{lem:lorentz3}
Let $S,A_1,\ldots,A_N$ be convex bodies in $\R^3$ with nonempty interiors, and
$\mathsf Q(x,y)=\sum_{a,b}x_ay_bV(S,A_a,A_b)$ on $\R^N$.  If $\mathsf Q(e,e)>0$, then
$\mathsf Q(y,y)\le0$ for every $y$ with $\mathsf Q(e,y)=0$, and
$\mathsf Q(y,z)^2\le\mathsf Q(y,y)\mathsf Q(z,z)$ for all such $y,z$.
\end{lemma}

\begin{proof}
For $x,y$ in the open positive orthant, $\mathsf Q(x,y)=V(S,\sum x_aA_a,\sum y_bA_b)$, and
the Aleksandrov--Fenchel inequality~\cite[Theorem~7.3.1]{Schneider} gives
$\mathsf Q(x,y)^2\ge\mathsf Q(x,x)\mathsf Q(y,y)$, with $\mathsf Q(x,x)>0$.  Fix such an
$x$.  If $\mathsf Q(x,y)=0$, then $x+\tau y$ is in the orthant for small $\lvert\tau\rvert$,
and $\mathsf Q(x,x)^2=\mathsf Q(x+\tau y,x)^2\ge(\mathsf Q(x,x)+\tau^2\mathsf
Q(y,y))\mathsf Q(x,x)$ gives $\mathsf Q(y,y)\le0$.  So $\mathsf Q$ is negative semidefinite
on a subspace of codimension at most one and has at most one positive eigenvalue.  If
$\mathsf Q(e,e)>0$ and $\mathsf Q(e,y)=0$ with $\mathsf Q(y,y)>0$, then $\mathsf Q$ would be
positive definite on the plane spanned by $e,y$.  The last claim is the Cauchy--Schwarz
inequality for the positive semidefinite form $-\mathsf Q$ on $\{\mathsf Q(e,\cdot)=0\}$.
\end{proof}

\emph{Reductions.}  (a) $H_i\subseteq F$: in a convex combination of a point of $K$ and points
of $X_i$, two tips $x,x'$ of positive weight can be traded for a point $z\in[x,x']\cap K$,
reducing the number of tips; at the end the point lies on a segment from $K$ to one tip,
which lies in $F$.  (b) A $K$-ideal is the closure of its interior, since it contains the
cone from each of its points over an interior ball of $K$; so a $K$-ideal containing a
compact set of the same volume equals it.  (c) Let $I=H_1\cap H_2\cap H_3\supseteq K$.  Then
$H_i=\conv(I\cup X_i)$, and every segment within $X_i$ meets $I$.  Below we work with $I$ as
the guard, in units with $\area I=1$; let
\[
  u=\area{H_1\cup H_2\cup H_3},\quad h_i=\area{H_i},\quad s=\sum h_i,\quad L_i=H_j\cap H_k,\quad
  b_i=\area{L_i}-1,\quad\omega=\sum b_i,
\]
\[
  C_{jk}=\conv(H_j\cup H_k),\quad x_i=\area{C_{jk}},\quad y=2\sum x_i,\quad T=s+y,\quad
  \mathsf M=C_{12}\cap C_{13}\cap C_{23},\quad c'=\area C,
\]
with $\{i,j,k\}=\{1,2,3\}$.  As $L_i\cap L_j=I$, inclusion--exclusion gives
$u=s-2-\omega$; the sets $L_i\setminus I$ are disjoint, so $1+\omega=\area{L_1\cup L_2\cup
L_3}\le u$, and $u\le f/\area I\le t$.  Every $C_{jk}$ and $\mathsf M$ contain all the $L_i$,
so $x_i\ge1+\omega$ and $\area{\mathsf M}\ge1+\omega$.

\begin{lemma}[Mixed volumes of the caps]
\label{lem:caps-mv}
With $q=V(S,I,\mathsf M)$ and $\ell_i=V(I,H_i,L_i)-h_i\ge0$:
\[
  V(I,I,S)=s,\quad V(I,S,S)=T,\quad\area S=s+3y+6c',\quad V(I,\mathsf M,\mathsf M)=\area{\mathsf M},\quad
  V(S,S,\mathsf M)=q+y,
\]
\[
  V(I,H_i,S)=h_i+x_j+x_k,\qquad V(I,L_i,L_i)=1+b_i,\qquad V(I,S,L_i)=s+\ell_i,\qquad q\ge s+\sum_i\ell_i .
\]
\end{lemma}

\begin{proof}
By continuity of mixed volumes and of the finitely many intersections involved, we may
approximate $I$ from outside by polytopes, keeping the tips; so let $I$ be a polytope.  If
$h_{H_i}(u)>h_I(u)$, the face $F(H_i,u)$ is a single tip, since two maximizing tips of $X_i$
would span a segment meeting $I$.  By the face rule, $V(H_i,H_i,P)=V(I,H_i,P)$ for every $P$
(replace one $H_i$ by $I$: where the supports differ, $F(H_i,u)$ is a point), so
$V(I,I,H_i)=V(I,H_i,H_i)=h_i$.  For $V(I,H_j,H_k)=x_i$ replace in $V(C_{jk},C_{jk},C_{jk})$
first one slot by $I$ (where $h_{C_{jk}}>h_I$, $F(C_{jk},u)$ has at most one tip of each group,
so it is at most a segment and has zero area), then one by $H_j$ (where $h_{C_{jk}}>h_{H_j}$,
$F(C_{jk},u)$ is a single tip of $X_k$), then the last by $H_k$ (where $h_{C_{jk}}>h_{H_k}$,
$h_{H_j}=h_{C_{jk}}>h_I$ and $F(H_j,u)$ is a point).  Similarly $V(H_1,H_2,H_3)=c'$: in
$V(C,C,C)$ replace a slot by $H_1$ (faces beyond $H_1$ carry at most one tip of $X_2$ and
one of $X_3$), then one by $H_2$ (either $F(H_1,u)$ is a point or $F(C,u)$ is a single tip of
$X_3$), then the last by $H_3$ (the group attaining $h_C>h_I$ among $H_1,H_2$ has a point
face).  Expanding the trilinear forms gives the first line except the claims on $\mathsf M$;
for instance $\area S=\sum_ah_a+3\sum_{a\ne b}V(H_a,H_a,H_b)+6V(H_1,H_2,H_3)$.

Every facet of $C_{jk}$ or of $H_j$ lies in a supporting plane with $h=h_I$, as the faces
beyond $I$ have dimension at most one.  Every facet of $\mathsf M$, or of $L_i$, lies in a
facet of one of these bodies, so $h_{\mathsf M}=h_I$ on the facet normals of $\mathsf M$,
and $V(I,\mathsf M,\mathsf M)=\frac13\int h_I\,dS_2(\mathsf M,\cdot)=\area{\mathsf M}$;
likewise $V(I,L_i,L_i)=\area{L_i}$.  From $I\subseteq\mathsf M\subseteq C_{jk}$ and
$V(H_j,H_k,I)=x_i=V(H_j,H_k,C_{jk})$ (face rule: where $h_{C_{jk}}>h_I$ one of $F(H_j,u)$,
$F(H_k,u)$ is a point) we get $V(H_j,H_k,\mathsf M)=x_i$; with $V(H_a,H_a,\mathsf
M)=V(I,H_a,\mathsf M)$ this gives $V(S,S,\mathsf M)=q+y$.  $V(I,H_i,S)=h_i+x_j+x_k$ by
expansion.  For $a\ne i$, $I\subseteq L_i\subseteq H_a$ squeezes $V(I,H_a,L_i)=h_a$, so
$V(I,S,L_i)=s+\ell_i$; this also says that $(h_{L_i}-h_I)\,dS(I,H_a,\cdot)=0$ for $a\ne i$.
Finally $q-s=\frac13\sum_a\int(h_{\mathsf M}-h_I)\,dS(I,H_a,\cdot)\ge\frac13\sum_a\int
(h_{L_a}-h_I)\,dS(I,H_a,\cdot)=\sum_a\ell_a$, since $h_{\mathsf M}\ge h_{L_a}$.
\end{proof}

Let $m_i=\ell_i/s$, $m=\sum m_i$, and
\[
  w=T/s^2=1-\lambda^2\ (\lambda\ge0),\quad v_i=\frac{h_i+x_j+x_k}T,\quad\Delta_i=\frac{h_i}s-v_i,\quad
  g_i=v_i^2-\frac{h_i}T,\quad E_i=1-2v_i+\frac{h_i}T .
\]
Then $\sum v_i=1$, $\sum\Delta_i=0$, $E_i=(s-h_i+2x_i)/T>0$ and $(1-v_i)^2=g_i+E_i$.

\begin{lemma}[The basic estimates]
\label{lem:caps-est}
\[
  q\ge s(1+m),\qquad T\le s^2,\qquad q^2\ge T(1+\omega),\qquad 6c'\le\frac{y^2}q-y,
\]
and for each $i$, $\lvert\Delta_i\rvert\le\lambda\sqrt{g_i}$ and
\begin{equation}
  w(1+b_i)\le(1+m_i)^2-\frac{((1-v_i)m_i+\Delta_i)^2}{g_i},
  \label{eq:caps-9}
\end{equation}
the quotient being omitted when $g_i=0$, in which case $\Delta_i=m_i=0$.  Consequently
\begin{equation}
  w\omega\le2(1+\lambda)m+3\lambda^2 .
  \label{eq:caps-10}
\end{equation}
\end{lemma}

\begin{proof}
The first inequality is in \Cref{lem:caps-mv}.  The Aleksandrov--Fenchel inequality gives
$V(I,I,S)^2\ge V(I,I,I)V(I,S,S)$, that is $T\le s^2$, and $V(I,S,\mathsf M)^2\ge V(I,S,S)
V(I,\mathsf M,\mathsf M)$, that is $q^2\ge T\area{\mathsf M}\ge T(1+\omega)$.  For the fourth,
apply \Cref{lem:lorentz3} to $\mathsf Q(A,B)=V(S,A,B)$ on the bodies $I,H_1,H_2,H_3,\mathsf M$
with $e=I$, $\mathsf Q(I,I)=s$, and the projections $S'=S-\frac TsI$, $\mathsf M'=\mathsf
M-\frac qsI$: $\mathsf Q(S',\mathsf M')=q+y-\frac{Tq}s=-\frac{y(q-s)}s$,
$-\mathsf Q(S',S')=\frac{T^2}s-\area S$, and $-\mathsf Q(\mathsf M',\mathsf
M')=\frac{q^2}s-V(S,\mathsf M,\mathsf M)\le\frac{q^2}s-q$, as $V(S,\mathsf M,\mathsf M)\ge
V(S,I,\mathsf M)$.  So $\frac{y^2(q-s)^2}{s^2}\le(\frac{T^2}s-\area S)\frac{q(q-s)}s$; for
$q>s$ divide by $q(q-s)/s$ and insert $\area S=s+3y+6c'$, $T=s+y$; for $q=s$ the claim is
$T^2\ge s\area S$, again Aleksandrov--Fenchel.

Next apply \Cref{lem:lorentz3} to $\mathsf R(A,B)=V(I,A,B)$ on $I,H_1,H_2,H_3,L_i$ with $e=S$,
$\mathsf R(S,S)=T$, and the projections $H_i'=H_i-v_iS$, $I'=I-\frac sTS$,
$L_i'=L_i-\frac{s+\ell_i}TS$.  Then $-\mathsf R(H_i',H_i')=Tg_i$, $-\mathsf
R(I',I')=\frac1w-1=\frac{\lambda^2}w$, $-\mathsf R(L_i',L_i')=\frac{(1+m_i)^2}w-(1+b_i)$,
$\mathsf R(H_i',I')=s\Delta_i$ and $\mathsf R(H_i',L_i')=s((1-v_i)m_i+\Delta_i)$, by
\Cref{lem:caps-mv}.  Cauchy--Schwarz gives $s^2\Delta_i^2\le Tg_i\lambda^2/w=s^2g_i\lambda^2$
and \eqref{eq:caps-9}.  If $g_i=0$ both cross terms vanish; as $v_i<1$, $m_i=0$.  Since
$1-v_i\ge\sqrt{g_i}$, $(1-v_i)m_i+\Delta_i\ge\sqrt{g_i}(m_i-\lambda)$, so the quotient is at
least $(m_i-\lambda)_+^2$, and $w(1+b_i)\le1+2(1+\lambda)m_i$ in both cases $m_i\ge\lambda$ and
$m_i<\lambda$.  Summing over $i$ gives \eqref{eq:caps-10}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:three-groups}(1) for $L>t_{\rm h}$]
Let $\beta=\frac5{13}$.  By \Cref{lem:caps-est}, $q/s\ge1+m\ge1-\frac{3\lambda^2}{2(1+\lambda)}+
\frac{1-\lambda}2\omega$.  We claim $q/s\ge w^{3/2}(1+\beta\omega)$.  For the constant term,
$1-\frac{3\lambda^2}{2(1+\lambda)}-(1-\lambda^2)(1-\frac{\lambda^2}2)=\frac{\lambda^3(3-\lambda-
\lambda^2)}{2(1+\lambda)}\ge0$ and $(1-\frac{\lambda^2}2)^2\ge1-\lambda^2$ on $[0,1]$.  For the
coefficient of $\omega$, $(1-\lambda)/(2(1-\lambda^2)^{3/2})=\frac12(1+\lambda)^{-3/2}(1-\lambda)^{-1/2}$
is smallest at $\lambda=\frac12$, where it is $\frac2{3\sqrt3}>\frac5{13}$, as $26>15\sqrt3$.

Now $y=s(ws-1)\le ws(s-1)$, and $y\mapsto y^2/q-y$ is convex, so on $[0,ws(s-1)]$ it is at most
the larger of its values at the ends; as $6c'>0$, \Cref{lem:caps-est} gives
$6c'\le s(s-1)\bigl(\frac{s-1}{1+\beta\omega}\sqrt w-w\bigr)$.  As $s=u+2+\omega\ge3+2\omega$,
$\frac{s-1}{1+\beta\omega}\ge2$, so the bracket is increasing in $w\in(0,1]$, strictly on
$(0,1)$, and
\begin{equation}
  6c'\le R(s,\omega)\defeq s(s-1)\Bigl(\frac{s-1}{1+\beta\omega}-1\Bigr).
  \label{eq:caps-12}
\end{equation}
At fixed $\omega$, $u\mapsto R(u+2+\omega,\omega)/u$ is strictly increasing: its three linear
factors $s$, $s-1$, $s-2-\beta\omega$ have logarithmic derivatives summing to more than
$3/s\ge1/u$, as $2u\ge2+\omega$.  Since $u\le t\le L$,
$6c'\le\frac uLR(L+2+\omega,\omega)$, with $0\le\omega\le u-1\le L-1$.  Let
\[
  D_L(\omega)=(1+\beta\omega)\bigl(6F_3(L)-R(L+2+\omega,\omega)\bigr)
  =c_1\omega-\bigl(\tfrac8{13}(2L+3)+L\bigr)\omega^2-\tfrac8{13}\omega^3,
\]
with $c_1=(5L^3-19L^2-53L-16)/13$.  As its quadratic and cubic coefficients are negative,
$D_L(\omega)/\omega$ decreases on $(0,\infty)$, and $D_L(L-1)=L(L-1)(5L^2-56L-32)/13>0$ for
$L>t_{\rm h}$.  So $D_L>0$ on $(0,L-1]$, and $6c'\le u(L+1)(L+2)$.  Restoring units,
$6c=6c'\area I\le\area{H_1\cup H_2\cup H_3}(L+1)(L+2)\le f(L+1)(L+2)$, which is the claim, and
$L=t$ gives the cubic inequality.
\end{proof}

\begin{proof}[Proof of \Cref{thm:three-groups}(2)]
Suppose equality and $t>t_{\rm h}$ (for $\frac92\le t\le t_{\rm h}$ see after the finite
comparison below).  Every step of the last proof with $L=t$ is then an equality:
$\area{H_1\cup H_2\cup H_3}=f$, so $F=H_1\cup H_2\cup H_3$ by reduction (b); $u=t$, so $\area I=k$
and $I=K$; $\omega=0$, so $L_i=K$, that is $H_i\cap H_j=K$; and $w=1$.  With $\omega=0$ and $w=1$,
$y=s(s-1)$ and $6c'\le y(y/q-1)\le y(y/s-1)=s(s-1)(s-2)$, so $q=s$ and $\area S=T^2/s=s^3=
V(K,K,S)^3$ in units with $\area K=1$.  By the equality case of Minkowski's first
inequality~\cite[\S7.2]{Schneider}, $S$ is homothetic to $K$, so a translate of $sK$, and
$s=u+2+\omega=t+2$.  Conversely, if $F=\bigcup H_i$, $H_i\cap H_j=K$ and $S=(t+2)K+z$, then
$I=K$, $\omega=0$, $u=t$, $s=t+2$, $T=V(K,S,S)=s^2$, $y=T-s$ and $6c'=\area S-s-3y=s^3-3s^2+2s=
t(t+1)(t+2)$, for every $t\ge1$.
\end{proof}

\emph{The finite comparison.}  For $\frac92\le L\le12$ suppose $6c'\ge u(L+1)(L+2)$, with
$u\le L$ and $0\le\omega\le L-1$; we derive a contradiction unless $\omega=\lambda=0$.  Put
$a=3\omega+4$, $\varrho=T-a-u$ and $d_i=v_i-h_i/T=(T-s-2x_i)/(2T)$.  From $x_i\ge1+\omega$ and
$h_i\le u$: $E_i\ge a/T$ and $0<d_i\le\varrho/(2T)$; and $g_i=d_i^2-(h_i/T)E_i$.  Hence, as
$\sum d_i=1-s/T$,
\[
  \sum_i\frac{g_i}{E_i}\le J\defeq\Bigl(1-\frac sT\Bigr)\frac{\varrho}{2a}-\frac sT,\qquad\text{and let}\quad
  \mathsf H=\frac{\varrho^2}{4aT}.
\]
\emph{Claim:} for every $0\le z\le1$,
\begin{equation}
  w\omega\le2(1-z)m+3\lambda^2+\mathsf H(\lambda^2+2z\lambda)+z^2J .
  \label{eq:caps-16}
\end{equation}
By \eqref{eq:caps-9}, $w(1+b_i)\le1+2(1-z)m_i-2z\Delta_i+X_i$ with
$X_i=m_i^2-\frac{((1-v_i)m_i+\Delta_i)^2}{g_i}+2z(m_i+\Delta_i)$.  If $\Delta_i\ge0$, then
$((1-v_i)m_i+\Delta_i)^2-g_im_i^2-E_i(m_i+\Delta_i)^2=2d_im_i\Delta_i+(2d_i+h_i/T)\Delta_i^2\ge0$,
using $1-v_i=E_i+d_i$; so $X_i\le-\frac{E_i}{g_i}(m_i+\Delta_i)^2+2z(m_i+\Delta_i)\le
z^2g_i/E_i$.  If $\Delta_i<0$, maximizing the quadratic $X_i$ over real $m_i$ (its leading
coefficient is $-E_i/g_i$) gives $X_i\le\frac{z^2g_i}{E_i}+\frac{\Delta_i^2+2zd_i\lvert\Delta_i
\rvert}{E_i}$.  For three reals of sum zero, the sum of the absolute values of the negative
ones is their largest absolute value, which by \Cref{lem:caps-est} is at most
$\lambda\max\sqrt{g_i}\le\lambda\max d_i\le\lambda\varrho/(2T)$; with $1/E_i\le T/a$ the
negative $\Delta_i$ contribute at most $\mathsf H(\lambda^2+2z\lambda)$.  Summing over $i$, the
terms $-2z\Delta_i$ cancel; the cases $g_i=0$ contribute nothing.  This proves the claim.

From \Cref{lem:caps-est} and the assumption, $q\le y^2/(6c'+y)$; with $y=s(sw-1)$,
\begin{equation}
  \sqrt{w(1+\omega)}\le\frac qs\le1+M_0\defeq\frac{s(sw-1)^2}{s(sw-1)+u(L+1)(L+2)},\qquad m\le M_0 .
  \label{eq:caps-17}
\end{equation}
At fixed $\omega,w,L$, the fraction increases in $u$: the logarithmic derivative of its
numerator, $\frac1s+\frac{2w}{sw-1}$, exceeds that of either summand of the denominator,
$\frac1s+\frac w{sw-1}$ and $\frac1u\le\frac3s$.  Also $\varrho'=2T/s-1>0$,
$(\varrho/T)'=(u+5\omega+6)/(sT)>0$, and $s/T$ decreases, so $J$ and $\mathsf H$ increase in
$u$.  So \eqref{eq:caps-16} and \eqref{eq:caps-17} remain true with $u$ replaced by $L$ on their
right sides; from now on $u=L$, $s=L+2+\omega$.  At fixed $s$ the fraction in
\eqref{eq:caps-17} is at most $w$ times its value at $w=1$, because $sw-1\le w(s-1)$ and
$Y\mapsto Y/(Y+6F_3(L))$ increases.  With $\mathsf D=6F_3(L)+s(sw-1)$ and $\mathsf
D_0=6F_3(L)+s(s-1)$, the contradiction follows if either
\[
  \mathcal F=(1+\omega)\mathsf D_0^2-ws^2(s-1)^4>0
\]
(which contradicts \eqref{eq:caps-17}), or, for some $z\in\{0,\frac1{16},\ldots,1\}$,
\[
  \mathcal G_z=4aT\mathsf D\bigl[w\omega-2(1-z)M_0-3\lambda^2-\mathsf H(\lambda^2+2z\lambda)-z^2J\bigr]>0
\]
(which contradicts \eqref{eq:caps-16} with $m\le M_0$).  Substitute $L=(9+15X)/2$,
$\omega=(L-1)Y$, $\lambda=Z$ with $(X,Y,Z)\in[0,1]^3$; $\mathcal F$ and the coefficients of
$1,z,z^2$ in $\mathcal G_z$ are polynomials with rational coefficients, of degrees at most
$(7,6,8)$ in $(X,Y,Z)$.  Their tensor Bernstein coefficients on $[0,1]^3$, scaled to integers,
and the subdivision of the cube by exact integer de~Casteljau bisection, give $80$
subcubes, of depth at most $11$: on $36$ of them every Bernstein coefficient of $\mathcal F$ is
positive, except zero coefficients with $Y$-index $0$ and $Z$-index at most $1$, which occur
only on subcubes whose lower $Y$ and $Z$ bounds are both $0$; on the other $44$ every
coefficient of $\mathcal G_z$ is positive for some $z=k/16$.  So $\mathcal F>0$ or some
$\mathcal G_z>0$ at every point of the box with $(\omega,\lambda)\ne(0,0)$.  This computation
is done in exact integer arithmetic by the ancillary script \texttt{vd3\_certificate.py}, which
also records the $80$ subcubes in \texttt{vd3\_certificate\_leaves.json}; the companion script
\texttt{vd3\_certificate\_check.py} compares the Bernstein forms with the polynomials at
random rational points and computes $\mathcal F$ and $\mathcal G_z$ on the edge
$\omega=\lambda=0$.  A second
subdivision, with the split coordinate chosen by the spread of the coefficients and
$z\in\{k/32\}$, closes with $58$ subcubes.  On the edge $\omega=\lambda=0$, \eqref{eq:caps-12}
gives $6c'\le s(s-1)(s-2)=u(u+1)(u+2)\le u(L+1)(L+2)$, with equality only if $u=L$.

So $6c'\le u(L+1)(L+2)$ for $\frac92\le L\le12$, which proves (1) there; and if equality holds
in the cubic inequality with $\frac92\le t\le12$, then $\omega=\lambda=0$, $u=t$, and the
proof of (2) applies verbatim.

\subsection{Three single tips: equality and stability}

For $b>0$ let
\[
  K_b=\{x\in\R^3_{\ge0}:\ \sigma(x)+b\max_ix_i\le1\},\qquad
  F_b=\{x\in\R^3_{\ge0}:\ \sigma(x)+b\operatorname{med}(x_1,x_2,x_3)\le1\};
\]
$K_b=K_b(\max)$ in the notation of \Cref{sec:higher}, and by \Cref{lem:chart},
$F_b=U(K_b,\{0,e_1,e_2,e_3\})$ and $K(F_b)=K_b$.  With $c=\frac16$,
$6\area{K_b}=\E e^{-bX_{(1)}}=\frac6{(1+b)(2+b)(3+b)}$ and
$6\area{F_b}=\E e^{-bX_{(2)}}=\frac6{(2+b)(3+b)}$, so $f/k=1+b$ and the pair attains
equality in the cubic inequality.  The map $x\mapsto y=x/(1-\sigma(x))$ sends $K_b$ onto the
cube $[0,1/b]^3$ and $F_b$ onto $\{y:\text{at most one }y_i>1/b\}$; segments to $e_i$ become
rays in which only $y_i$ grows.

\begin{theorem}[Three single tips]
\label{thm:three-tips}
In \Cref{thm:three-groups} let each $X_i$ be a single point $p_i$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item If $t\ge\frac92$ and equality holds, then $(K,F)$ is an affine image of
        $(K_b,F_b)$ with $b=t-1$, and $K=K(F)$.
  \item There are absolute constants $C_0,\delta_0>0$ such that, with
        $\delta=1-c/(kF_3(t))$, if $t\ge12$ and $0\le\delta\le\delta_0$, then for some affine
        image $(B,U)$ of some pair $(K_{b'},F_{b'})$, $b'>0$,
        \[
          \frac{\area{K\triangle B}}k+\frac{\area{F\triangle U}}f\le C_0\sqrt\delta .
        \]
  \item Let $\mathcal E_3$ be the set of compact sets $E$ for which there are a convex body
        $K_E$ and three points of $E$ such that $(K_E,E)$ satisfies the hypotheses of
        \Cref{thm:three-groups} with single tips and attains equality in the cubic
        inequality.  For every $t_0>12$ there are $c_1,\delta_1>0$ such that for every
        $0<\delta\le\delta_1$ there is a pair $(K,F)$ as in \textup{(2)} with $f/k=t_0$ and
        deficit $\delta$, and with $\area{F\triangle E}\ge c_1f\sqrt\delta$ for every
        $E\in\mathcal E_3$.
\end{enumerate}
\end{theorem}

So the exponent $\frac12$ in (2) cannot be improved on any fibre $f/k=t_0>12$, even
against all equality regions with three single tips, in any affine frame and at any ratio.

\begin{proof}
(1) By \Cref{thm:three-groups}(2), $S=sK+z$ with $s=t+2>3$.  Translating $K$ and the $p_i$ by
$z/(s-3)$ we may take $S=sK$.  As $h_{H_i}=\max(h_K,\,n\cdot p_i)$, $\sum_ih_{H_i}=sh_K$
reads $(s-3)h_K(n)=\sum_i(n\cdot p_i-h_K(n))_+$.  For each $n$ the function
$x\mapsto\sum_i(n\cdot p_i-x)_+-(s-3)x$ is strictly decreasing, and at its zero $x_*$, with
$J_*=\{i:n\cdot p_i>x_*\}$, $x_*=\sum_{J_*}n\cdot p_i/(s-3+\lvert J_*\rvert)$, while for every
$J$, $\sum_J(n\cdot p_i-x_*)\le(s-3)x_*$; so
\[
  h_K(n)=\max_{J\subseteq\{1,2,3\}}\frac{\sum_{i\in J}n\cdot p_i}{s-3+\lvert J\rvert},
\]
and $K=\conv\{0,\ \sum_{i\in J}p_i/(s-3+\lvert J\rvert):J\ne\emptyset\}$.  As $K$ has interior,
the $p_i$ are linearly independent; the linear map $p_i\mapsto e_i$ sends $K$ to the convex
hull of $0$ and the points $\mathbf 1_J/(b+\lvert J\rvert)$, $b=s-3=t-1$, which are the images of
the vertices of $[0,1/b]^3$, that is, to $K_b$; and $F=H_1\cup H_2\cup H_3$ goes to $F_b$.
Finally $K(F_b)=K_b$.

(2) Constants $C,c$ below are absolute.  Work in units $\area I=1$ and let
$\vartheta=\area I/k\ge1$, so $\vartheta u\le t$.  By the proof of \Cref{thm:three-groups}(1),
$6c'\le\frac ut\,(6F_3(t)-D_t(\omega)/(1+\beta\omega))$ and
$D_t(\omega)\ge\frac{\omega}{t-1}D_t(t-1)$; the function $D_t(t-1)/((t-1)6F_3(t))=
(5t^2-56t-32)/(13(t+1)(t+2))$ is positive on $[12,\infty)$ with positive limit, so it is at
least some $\gamma_0>0$.  Since $1-\delta=\vartheta\,6c'/(6F_3(t))$,
\[
  1-\delta\le\frac{\vartheta u}t\Bigl(1-\frac{\gamma_0\omega}{1+\beta\omega}\Bigr),
\]
so $\omega\le C\delta$ and $\vartheta u/t\ge1-\delta$ for $\delta$ small.  Dropping the
denominator in \eqref{eq:caps-12}, $6c'\le s(s-1)(s-2)$ with $s=u+2+\omega$, while
$6c'\ge(1-\delta)6F_3(t)u/t$; hence $u/t=1+O(\delta)$, $\vartheta=1+O(\delta)$, $s=t+2+O(t\delta)$
and $6c'\ge(1-C\delta)s(s-1)(s-2)$.  As $6c'\le y(y/q-1)\le y(y/s-1)\le y(s-2)$, also
$y\ge(1-C\delta)s(s-1)$, and so $(1-C\delta)s^3\le\area S=s+3y+6c'\le s^3$, the upper bound by
Minkowski's first inequality~\cite[\S7.2]{Schneider}, $V(I,I,S)^3\ge\area S$.

Translate $S/s$ so that it contains $0$ in its interior and let $W$ be its interior, an open
bounded convex set with $\area W=\area S/s^3$.  The $W$-perimeter of $I$ is
$\int_{\partial I}h_W(\nu_I)\,d\mathcal H^2=3V(I,I,W)=3$, so the anisotropic isoperimetric
deficit of $I$ is $\area W^{-1/3}-1\le C\delta$.  By the quantitative Wulff inequality of
Figalli, Maggi and Pratelli~\cite[Theorem~1.1]{FMP}, whose constant depends only on the
dimension, there are $x_0$ and $r$ with $r^3\area W=1$ and
$\area{I\triangle(x_0+rW)}\le C\sqrt\delta$; as $r=1+O(\delta)$, the closed set $A_*=x_0+S/s$
satisfies $\eta\defeq\area{A_*\triangle I}\le C\sqrt\delta$.

Translate $I$ and the tips so that $A_*=\Phi(I)$, where
$\Phi(X)=\frac1s\sum_i\conv(X\cup\{p_i\})$ (possible since $s\ne3$).  As
$h_{\Phi(X)}(n)=\frac1s\sum_i\max(h_X(n),n\cdot p_i)$ and the scalar map
$x\mapsto\frac1s\sum_i\max(x,n\cdot p_i)$ is nondecreasing and piecewise linear with slopes in
$[0,q_0]$, $q_0=3/s\le\frac14$ for $\delta$ small, $\Phi$ is a $q_0$-contraction in the Hausdorff metric.  Its
fixed point $B_*$ satisfies $(s-3)h_{B_*}=\sum_i(n\cdot p_i-h_{B_*})_+$, so it is given by
the formula in (1), and for every $n$
\begin{equation}
  h_{A_*}(n)=(1-\theta)h_{B_*}(n)+\theta h_I(n)\qquad\text{for some }\theta=\theta(n)\in[0,q_0].
  \label{eq:stab-22}
\end{equation}
By John's theorem~\cite{John}, in the form of~\cite[Theorem~1, p.~1]{Howard}, we may apply
a volume-preserving linear map after which $\mathbb B(o,\varrho_1)\subseteq
I\subseteq\mathbb B(o,3\varrho_1)$ for some point $o$, with
$(36\pi)^{-1/3}\le\varrho_1\le(3/(4\pi))^{1/3}$ since $\area I=1$.  If $h_{A_*}\le h_I-\epsilon$ in some direction, the homothetic image of
$\mathbb B(o,\varrho_1)$ toward an extreme point of $I$ in that direction contains a ball of
radius $c\epsilon$ inside $I\setminus A_*$, so $\epsilon\le C\eta^{1/3}$; in particular
$A_*\supseteq\mathbb B(o,\varrho_1/2)$, and then $A_*$ is bounded and the same cone argument
bounds outward gaps.  So $\dH(A_*,I)\le C\eta^{1/3}$, and $\dH(B_*,I)\le\dH(A_*,I)/(1-q_0)$.
For small $\delta$, therefore, $B_*$ lies between two fixed balls; in particular the tips are
linearly independent with respect to the chosen origin, and the linear map $\Lambda$ with
$\Lambda p_i=(s-3)e_i$ sends $B_*$ to $(s-3)K_{s-3}=\{x\ge0:\max_ix_i+\sigma(x)/(s-3)\le1\}$,
which lies in $[0,1]^3$ and contains the simplex $\frac12\mathbf\Delta_3$; so $\Lambda$ and
$\Lambda^{-1}$ are bounded by absolute constants, and volumes and distances change by bounded
factors.  We work in these coordinates and write $B_*$ for $(s-3)K_{s-3}$.

By \eqref{eq:stab-22}, in both cases $h_I\ge h_{B_*}$ and $h_I<h_{B_*}$,
$A_*\supseteq(1-q_0)B_*+q_0(I\cap B_*)\subseteq B_*$; by the Brunn--Minkowski
inequality~\cite[Theorem~7.1.1]{Schneider}, with
$v=\area{I\cap B_*}/\area{B_*}$, $\area{B_*\setminus A_*}\le\area{B_*}(1-(1-q_0+q_0v^{1/3})^3)\le
3q_0\area{B_*\setminus I}$.  So $\area{B_*\setminus I}\le3q_0\area{B_*\setminus I}+\eta$ and
\begin{equation}
  \area{B_*\setminus I}\le4\eta .
  \label{eq:stab-23}
\end{equation}
$B_*$ is cut out by the six inequalities $x_i\ge0$ and $x_i+\sigma(x)/(s-3)\le1$.  Let $e\ge0$
be the largest excess over them of a point of $I$; by \eqref{eq:stab-22}, $A_*$ has excess at
most $q_0e$.  The layer of $B_*$ of thickness $\tau=\min(e,\frac1{10})$ along any of the six
facets has volume at least $c_2\tau$: for $x_1\ge0$ it contains
$[0,\tau]\times[0,\frac14]^2$, and for $x_1+\sigma/(s-3)\le1$ it contains, over
$(x_2,x_3)\in[0,\frac14]^2$, an interval of $x_1$ of length at least $\frac9{10}\tau$, as
$1+\frac1{s-3}\le\frac{10}9$.  Let $z\in I$ have excess $e$ at a facet, and $\Pi$ the part of the
corresponding layer inside $I$.  The set $\frac14\Pi+\frac34z\subseteq I$ has volume
$\area\Pi/64$ and excess at least $\frac{3e-\tau}4\ge\frac e2>q_0e$, so it lies in $I\setminus
A_*$; with \eqref{eq:stab-23}, $64\eta\ge c_2\min(e,\frac1{10})-4\eta$, and $e\le C\eta$ for small
$\eta$.  The six inequalities have slack at least $\frac14$ at $o'=\frac14(1,1,1)$, so
$I\subseteq o'+(1+Ce)(B_*-o')$, and with \eqref{eq:stab-23}
\begin{equation}
  \area{I\triangle B_*}\le C\eta .
  \label{eq:stab-24}
\end{equation}
Let $U=\bigcup_i\conv(B_*\cup\{p_i\})$ (in the original frame).  Each $\conv(I\cup\{p_i\})$
lies in the dilate about $o'$ by $1+Ce$ of $\conv(B_*\cup\{p_i\})$, so the cap union of $I$
exceeds $U$ by at most $C\eta\area U$.  The pair $(B_*,U)$ is an affine image of
$(K_{s-3},F_{s-3})$, so $\area U=(s-2)\area{B_*}$, which is $(1+O(\sqrt\delta))\area F$ by
\eqref{eq:stab-24} and $u/t,\vartheta=1+O(\delta)$; and $F$ exceeds the cap union of $I$ by
$\area F-u\le\delta\area F$.  Together these give $\area{F\triangle U}\le C\sqrt\delta\,\area F$.
Finally $\area{I\setminus K}=(\vartheta-1)k\le C\delta k$, so $\area{K\triangle B_*}\le
C\sqrt\delta\,k$.

(3) Let $b_0=t_0-1$.  For $b=(b_1,b_2,b_3)$ near $(b_0,b_0,b_0)$ let
$K^b=\{x\ge0:\sigma(x)+b_ix_i\le1\ \forall i\}$ and $F^b=\{x\ge0:$ at most one of these
inequalities fails$\}$, which in the coordinates $y$ are the box $\prod_i[0,1/b_i]$ and the set
where at most one $y_i$ exceeds $1/b_i$; as for $K_b$, $F^b$ is the cap union of $K^b$ from the
vertices of $\mathbf\Delta_3$.  Moreover $K(F^b)=K^b$: a point of $K(F^b)$ sees $e_i$, and near
$e_i$ the set $F^b$ is the cap from $e_i$, along whose rays only $y_i$ grows, so the point
satisfies $\sigma(x)+b_jx_j\le1$ for $j\ne i$; varying $i$ gives all three inequalities.  With
$\alpha_i=1/b_i$, the normalized density $6(1+\sum y)^{-4}dy$ and the masses
$(1+\sum_i\beta_i)^{-1}$ of $\{y\ge\beta\}$ give, by inclusion--exclusion,
\[
  \frac kc=1-\sum_i\frac1{1+\alpha_i}+\sum_{i<j}\frac1{1+\alpha_i+\alpha_j}-\frac1{1+\sum\alpha},
  \qquad\frac fc=1-\sum_{i<j}\frac1{1+\alpha_i+\alpha_j}+\frac2{1+\sum\alpha} .
\]
Take $b=\bar b(\epsilon)(1,1,1)+\epsilon(1,-1,0)$; on the diagonal $f/k=1+\bar b$, so by the
implicit function theorem there is a smooth $\bar b(\epsilon)$ with $\bar b(0)=b_0$ and
$f/k=t_0$, and $\bar b$ is even, by the symmetry exchanging the first two coordinates.  The
deficit $\delta(\epsilon)\ge0$ (by \Cref{thm:three-groups}) is smooth and even with
$\delta(0)=0$, so $\delta\le C\epsilon^2$.  Suppose that along a sequence $\epsilon\to0$ there are
$E\in\mathcal E_3$ with $\area{F^{b}\triangle E}=o(\lvert\epsilon\rvert)$.  Then $E\to F_0$ in
measure, where $F_0=F^{(b_0,b_0,b_0)}$; so $\conv E$ eventually contains points near the four
vertices of $\mathbf\Delta_3$ (where $F_0$ has positive measure), $\liminf\area{\conv
E}\ge\frac16$, $\area E\to\area{F_0}$, and the equality relation $c/f=(t+1)(t+2)/6$ gives
$\liminf f_E/k_E\ge t_0>12$.  So eventually, by (1), $E=\mathsf A(F_{b'})$ for affine maps
$\mathsf A$ and $b'>0$.  Inside $F_{b'}$ the copy $hF_{b'}$ and the copies $e_i+h(C_i-e_i)$ of
its caps $C_i$, for a fixed small $h$, have volumes at least $h^3\area{F_{b'}}/3$ (the three caps
have equal volume and cover $F_{b'}$ with $K_{b'}$); their images must meet a fixed bounded set
on which $F_0$ lives, and points of the four pieces form a uniformly nondegenerate simplex, so
the maps $\mathsf A$ are bounded; as $\area E$ is bounded below, they are uniformly nonsingular
and $b'$ is bounded.  Along a subsequence $\mathsf A\to\mathsf A_\infty$ and $b'\to b'_\infty$,
and $\mathsf A_\infty(F_{b'_\infty})=F_0$, both sets being the closures of their interiors.  So
$\mathsf A_\infty$ maps $\mathbf\Delta_3$ onto itself fixing its only vertex in the guard, $0$;
after a permutation of coordinates it is the identity, and $b'_\infty=b_0$.  Near points of
the six planes $x_i=0$ and $\sigma(x)+b_ix_i=1$ in relatively open patches of the boundary of
$F_0$ (for an upper plane choose a patch where one other upper inequality fails strictly and
the third holds strictly), the boundaries of $F^b$ and of $E$ are graphs of affine functions,
whose $L^1$ distance over a fixed disk is $o(\lvert\epsilon\rvert)$; so their coefficients differ by
$o(\lvert\epsilon\rvert)$.  The three lower planes force the translation part and the off-diagonal
entries of $\mathsf A$ to be $o(\lvert\epsilon\rvert)$; on the upper planes, normalized to right side
$1$, the two coefficients other than the $i$-th are $1$ for $F^b$ and, up to $o(\lvert\epsilon\rvert)$,
the reciprocal diagonal entries of $\mathsf A$ for $E$, so all diagonal entries are
$1+o(\lvert\epsilon\rvert)$; then the $i$-th coefficients give $b_i=b'+o(\lvert\epsilon\rvert)$ for
all $i$, contradicting $b_1-b_2=2\epsilon$.  Hence $\area{F^b\triangle E}\ge c\lvert\epsilon\rvert f$
for all $E\in\mathcal E_3$ and small $\epsilon$.  With (2), $c\lvert\epsilon\rvert\le C_0\sqrt{\delta}$, so
$\delta(\epsilon)\ge c'\epsilon^2>0$; as $\delta$ is continuous, every small $\delta>0$ is attained,
and $\area{F^b\triangle E}\ge c\lvert\epsilon\rvert f\ge c\sqrt{\delta/C}\,f$.
\end{proof}

\subsection{Tetrahedral hulls}

Let $\mathbf T=\conv\{e_1,e_2,e_3,e_4\}\subset\R^4$, with barycentric coordinates $x$,
$\sum_ix_i=1$, and Lebesgue measure on its affine hull.  For $p\in\mathbf T$ and $i$ with
$p_i>0$ let $\mathbf T_i=\conv(\{p\}\cup\{e_j:j\ne i\})$, which is the set where $x_i/p_i\le
x_j/p_j$ for all $j$ with $p_j>0$, and has volume $p_i\area{\mathbf T}$; these cells cover
$\mathbf T$ up to null sets.  On $\mathbf T$ put $\mu(x)=\min_{p_i>0}x_i/p_i$ and $y=x-\mu(x)p$.
For $b>0$ let
\begin{equation}
  K^{p,b}=\{x\in\mathbf T:\ \mu\ge b\max_iy_i\},\qquad
  F^{p,b}=\{x\in\mathbf T:\ \mu\ge b\,\operatorname{second}_iy_i\},
  \label{eq:tet-equality}
\end{equation}
where $\operatorname{second}$ is the second largest of the four numbers.

\begin{proposition}[A family of equality pairs]
\label{prop:tet-family}
For every $p\in\mathbf T$ and $b>0$, $K^{p,b}$ is a convex polytope with nonempty interior,
$F^{p,b}$ is the union of $K^{p,b}$ and its caps from the four vertices, $\conv F^{p,b}=\mathbf
T$, $K(F^{p,b})=K^{p,b}$, and the pair attains equality in the cubic inequality with
$f/k=1+b$.  If $p$ is a vertex, it is an affine image of $(K_b,F_b)$.
\end{proposition}

\begin{proof}
$\mu\ge b\,y_j$ is $\mu(1+bp_j)\ge bx_j$, that is, $x_i\ge p_ibx_j/(1+bp_j)$ for all $i$ with
$p_i>0$; so $K^{p,b}$ is a polytope, and it contains a neighbourhood of $p$ in $\mathbf T$.  On
the cell $\mathbf T_i$, in the affine coordinates sending $p$ to $0$ and $e_j$ ($j\ne i$) to the
unit vectors, the coordinates are $y_j$, $j\ne i$, with $y_i=0$ and $\sum_{j\ne i}y_j=1-\mu$; so
$K^{p,b}\cap\mathbf T_i$ and $F^{p,b}\cap\mathbf T_i$ are the images of $K_b$ and $F_b$, and the
volumes add up cell by cell to the ratios of $(K_b,F_b)$.  Hence $F^{p,b}\cap\mathbf T_i$ is the
union of the caps of $K^{p,b}\cap\mathbf T_i$ from the $e_j$, so $F^{p,b}$ lies in the cap union
of $K^{p,b}$.  Conversely, for $x\in K^{p,b}$ and $x'=(1-\lambda)x+\lambda e_l$, $\mu(x')\ge
(1-\lambda)\mu(x)$, and for $j\ne l$, $y_j(x')\le(1-\lambda)y_j(x)\le\mu(x')/b$; so at most one
residual of $x'$ exceeds $\mu(x')/b$ and $x'\in F^{p,b}$.  A union of caps of $K^{p,b}$ is a
$K^{p,b}$-ideal, with hull $\mathbf T$.  Each inequality $x_i\ge p_ibx_j/(1+bp_j)$ with $i\ne j$
is linear in $x$ and does not involve $x_l$ for $l\notin\{i,j\}$, and $e_l\notin K^{p,b}$ unless
$p=e_l$.  Near such an $e_l$ the set $F^{p,b}$ is the cap $\conv(K^{p,b}\cup\{e_l\})$, since the
other caps stay away from $e_l$; so a point $g$ of $K(F^{p,b})$, which sees $e_l$, lies on a
ray from $e_l$ through $K^{p,b}$, along which $x_i/x_j$ is constant, and satisfies the
inequality.  So $K(F^{p,b})\subseteq K^{p,b}$, and equality holds as $F^{p,b}$ is a
$K^{p,b}$-ideal.
\end{proof}

\begin{theorem}[Tetrahedral hulls]
\label{thm:tet}
Let $K\subset\mathbf T$ be a convex body and $F$ a compact $K$-ideal with $\conv F=\mathbf T$,
and $t=f/k\ge\frac92$.  Suppose either
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item there is $p\in K$ with $\area{K\cap\mathbf T_i}=p_i\area K$ for every $i$ with $p_i>0$; or
  \item $K$ meets an edge of $\mathbf T$.
\end{enumerate}
Then $6k^2c\le f(f+k)(f+2k)$, and equality holds if and only if $(K,F)=(K^{p,b},F^{p,b})$ with
$b=t-1$, for a point $p\in\mathbf T$, which in case \textup{(a)} is the given point and in case
\textup{(b)} lies on an edge met by $K$.
\end{theorem}

\begin{proof}
(a) For $p_i>0$, $F\cap\mathbf T_i$ is a compact $(K\cap\mathbf T_i)$-ideal, and its hull is
$\mathbf T_i=\conv((K\cap\mathbf T_i)\cup\{e_j:j\ne i\})$, as $p\in K$ and the vertices of $\mathbf
T$ lie in $F$; so \Cref{thm:three-groups} applies with three single tips.  Let $L\ge1$ solve
$F_3(L)=\area{\mathbf T}/\area K$.  Every positive cell has $\area{\mathbf T_i}/\area{K\cap\mathbf
T_i}=\area{\mathbf T}/\area K$.  If $L<\frac92\le t$, the inequality $F_3(L)\le F_3(t)$ is strict.
Otherwise, for a cell with $t_i=\area{F\cap\mathbf T_i}/\area{K\cap\mathbf T_i}<L$,
\Cref{thm:three-groups}(1) with the parameter $L$ would give $L(L+1)(L+2)=6F_3(L)\le
t_i(L+1)(L+2)$, that is $L\le t_i$; so every $t_i\ge L$, and summing over the cells, $t\ge L$, which is the cubic inequality.  In
the equality case $L=t$ and every $t_i=t$, so each cell attains equality, and by
\Cref{thm:three-tips}(1) $(K\cap\mathbf T_i,F\cap\mathbf T_i)$ is an affine image of $(K_b,F_b)$
whose guarded vertex is the vertex $p$ of $\mathbf T_i$; in the cell coordinates of the proof of
\Cref{prop:tet-family} this is \eqref{eq:tet-equality}.

(b) Let $K$ meet the edge $\overline{AB}$, and write the points of $\mathbf T=\conv\{A,B,C,D\}$
as $(U-x)A+xB+\xi_1C+\xi_2D$ with $\xi=(\xi_1,\xi_2)$, $U=1-\xi_1-\xi_2$ and $0\le x\le U$; put
$m_\xi=\max(\xi_1,\xi_2)$.  Replace every nonempty fibre $\{\xi\text{ fixed}\}$ of $K$ and of $F$
by the interval $[0,\text{length}]$.  By the one-dimensional Brunn--Minkowski inequality for compact
sets~\cite[Theorem~5.2]{Ball} the fibre length of $K$ is concave, so the compressed $K^\sharp$ is convex; since $F(\xi_\lambda)
\supseteq(1-\lambda)K(\xi_0)+\lambda F(\xi_1)$ for $\xi_\lambda=(1-\lambda)\xi_0+\lambda\xi_1$, the
compressed $F^\sharp$ is a $K^\sharp$-ideal; it is compact, the fibre length of $F$ being upper
semicontinuous; and volumes are kept.  As $K$ meets $\overline{AB}$ and $A,B\in F$, the whole
edge lies in $F$, so $A\in K^\sharp$, $B,C,D\in F^\sharp$, and $\conv F^\sharp=\mathbf T$.
\Cref{thm:three-groups} with the single tips $B,C,D$ gives the inequality.

If equality holds, $(K^\sharp,F^\sharp)$ is, by \Cref{thm:three-tips}(1), the image of
$(K_b,F_b)$ with $A\mapsto0$, so the fibres of $K$ are $[c(\xi),c(\xi)+\ell(\xi)]$ with
$\ell(\xi)=\min(U/(1+b),U-bm_\xi)$ on $\{U\ge bm_\xi\}$.  Here $c$ is convex and $c+\ell$ concave,
so $c$ is affine on each cell where $\ell$ is affine; and $c$ and $-(c+\ell)$ are convex on the
polygon, hence upper semicontinuous~\cite[Theorem~2]{GKR}, while $\ell$ is continuous, so $c$ is
continuous.
For $\xi_0$ in an outer cell ($\ell=U-bm_\xi$), joining the fibre of $K$ at $\xi_0$ to the edge
gives at $r\xi_0$ the interval $[rc(\xi_0),\,rc(\xi_0)+1-r+r\ell(\xi_0)]$; for small $r$ its length
$1-r+r\ell(\xi_0)$ is the fibre length $U-bm$ of $F^\sharp$ at $r\xi_0$, so it is the fibre of $F$.
Two points of the same ray then give $c$ positively homogeneous, hence linear, on each outer
cell.  At the points of the two axes where $m_\xi=U/(1+b)$, the cap of the opposite tip over the
fibre at $\xi=0$ gives the interval $[Uc(0),Uc(0)+U/(1+b)]$, of the full fibre length, so
$c=Uc(0)$ there; with $\xi=0$ this gives $c=Uc(0)$ on the inner cell.  Put
$\theta=(1+b)c(0)/b\in[0,1]$; on each outer cell the linear $c$ agrees with $\theta bm_\xi$ on the
segment $m_\xi=U/(1+b)$, so $c(\xi)=\theta(U-\ell(\xi))$ throughout.  For $p=(1-\theta)A+\theta B$, a
direct computation of the fibres of \eqref{eq:tet-equality} gives exactly
$[\theta(U-\ell),\theta(U-\ell)+\ell]$ (the cases $x\le\theta U$ and $x\ge\theta U$ give the two
endpoints), so $K=K^{p,b}$; its cap union $F^{p,b}$ lies in $F$ and has the same volume, so
$F=F^{p,b}$.  Conversely the pairs of \Cref{prop:tet-family} attain equality.
\end{proof}

\Cref{thm:tet-all} below proves the inequality of \Cref{thm:tet} for every convex body $K\subset\mathbf T$ and every
compact $K$-ideal $F$ with $\conv F=\mathbf T$, without the hypotheses (a), (b) and $t\ge\frac92$; the equality
statement of \Cref{thm:tet} is not extended.

\begin{proposition}[Balanced points]
\label{prop:balanced}
\textup{(1)} If the cone $\{\lambda x:\lambda\ge0,\ x\in K\}\subseteq\R^4_{\ge0}$ is closed under
coordinatewise minima, then condition \textup{(a)} of \Cref{thm:tet} holds for some $p\in K$.

\textup{(2)} In the coordinates $u=x_1/x_4$, $v=x_2/x_4$, $w=x_3/x_4$, let
\[
  K=\Bigl\{u,v\ge\tfrac1{10},\ 1\le u+v\le\tfrac{101}{100},\ 1\le w\le2\Bigr\},
\]
and let $F$ be the union of its caps from the four vertices.  Then $K(F)=K$, $F$ meets no edge
of $\mathbf T$ outside the vertices, and no $p\in K$ satisfies condition \textup{(a)}.
\end{proposition}

\begin{proof}
(1) Let $G(p)=\E\log\min_{p_i>0}(x_i/p_i)$, $x$ uniform on $K$.  The integrand lies between
$\log\min_ix_i$, which is integrable, and $0$ (some $x_i\le p_i$), so $G$ is continuous on the
closed simplex and has a maximizer $p$, with support $I$.  On the relatively open face of $I$,
in the variables $\varsigma_i=\log p_i$, the map $\varsigma\mapsto\min_{i\in I}(\log x_i-\varsigma_i)$
is $1$-Lipschitz and differentiable off the null set of ties, with partial derivatives
$-\mathbf 1[i\text{ is the minimizer}]$; by dominated convergence and the Lagrange condition for
$\sum e^{\varsigma_i}=1$, $\Pr(x\in\mathbf T_i)=p_i$ for $i\in I$.  For $i\in I$ pick $z\in K$ in the
cell $\mathbf T_i$ and rescale it to $z'=(p_i/z_i)z$, so $z'_i=p_i$ and $z'\ge p$.  Let $j\notin I$.
If no point of $K$ had $x_j=0$ and $x_i>0$ for all $i\in I$, the slice $K\cap\{x_j=0\}$ would
lie in finitely many lines and have zero area; by upper semicontinuity of the slice areas,
$\Pr(x_j<r)=o(r)$, and for $p_\epsilon=(1-\epsilon)p+\epsilon e_j$,
$G(p_\epsilon)\ge G(p)-\log(1-\epsilon)-\E[\log(\epsilon/((1-\epsilon)x_j))]_+=G(p)+\epsilon-o(\epsilon)$,
as $\E[\log(\epsilon'/x_j)]_+=\int_0^{\epsilon'}\Pr(x_j<\rho)\,d\rho/\rho$.  This contradicts
maximality; so such a point exists, and a multiple $z'$ of it has $z'_j=0=p_j$ and $z'\ge p$.  The
coordinatewise minimum of these points is $p$; by hypothesis it lies in the cone over $K$, and as
$\sum_ip_i=1$, $p\in K$.

(2) $K$ is a polytope in the interior of $\mathbf T$.  Each of its defining inequalities is
linear in $x$ and passes through a vertex of $\mathbf T$ not in $K$ ($u=\frac1{10}$ and
$u+v=1$, $u+v=\frac{101}{100}$ through $e_3$; $w=1,2$ through $e_1$), so $K(F)=K$ as in the
proof of \Cref{prop:tet-family}.  The points of the caps other than the vertices have all
coordinates positive, so $F$ meets the edges only at vertices.  For $p\in K$,
$p_4=1/(1+u+v+w)\ge\frac{100}{401}$.  The uniform measure on $\mathbf T$ has density proportional to
$(1+u+v+w)^{-4}$ in these coordinates; given $u+v$ and $w$, $u$ is uniform on an interval of
length at least $\frac45$, and $x\in\mathbf T_4$ forces $u\ge u_p$ and $v\ge v_p$, an interval of
length at most $\frac1{100}$.  So $\Pr(x\in\mathbf T_4)\le\frac1{80}<\frac{100}{401}\le p_4$.
\end{proof}

Part (2) shows that condition (a) of \Cref{thm:tet} can fail for the actual kernel of a
union of vertex caps that meets no edge of the hull outside the vertices.

\begin{theorem}[Transverse cuts]
\label{thm:transverse}
In the coordinates of \Cref{prop:balanced}(2) fix $A>0$ and a closed convex
$P\subsetneq[0,A]^2$ containing the two sides $\{A\}\times[0,A]$ and $[0,A]\times\{A\}$; let $K$
be the closure of the image of $P\times[0,A]$ and $F$ the union of its caps from the four
vertices.  Then $K(F)=K$, $\conv F=\mathbf T$, and $6k^2c<f(f+k)(f+2k)$; the same holds for every
compact $K$-ideal containing $F$ with hull $\mathbf T$.
\end{theorem}

\begin{proof}
$K(F)=K$ as before: the inequalities of $P$ involve only $x_1,x_2,x_4$ and pass through $e_3$,
and $u\le A$, $v\le A$, $w\le A$ pass through vertices outside $K$.  $P$ is upward closed in the
square and contains $\{u+v\ge A\}$.  Write the removed set $[0,A]^2\setminus P$ as
$\{\tau d(r)(1-r,r):0\le\tau<1,\ 0\le r\le1\}$ with $0\le d\le A$; the Jacobian is $\tau d^2$.
Compared with the cube $[0,A]^3$, whose cap union is $\{$at most one of $u,v,w$ exceeds
$A\}$, over the removed set the guard loses $0\le w\le A$ and the cap union loses exactly
$w>\tau A$: the caps of $e_1,e_2,e_3$ raise single coordinates and, $P$ being upward closed,
cannot reach the removed set, while the cap of $e_4$ is the radial contraction of $K$, which
reaches $w\le\tau A$; outside the removed set nothing is lost.  With the normalized density
$6(1+u+v+w)^{-4}$ and $\int_0^12\tau(L+\tau M)^{-3}d\tau=1/(L(L+M)^2)$, the losses per $dr$ are
\[
  \Delta k_r=d^2\Bigl(\frac1{(1+d)^2}-\frac1{(1+A)(1+A+d)^2}\Bigr),\qquad
  \Delta f_r=\frac{d^2}{(1+A+d)^2},
\]
and $\Delta f_r/\Delta k_r$ increases in $d$, so $\Delta f/\Delta k\le(1+A)^2/(A(3+4A))$.  With
$c$ normalized to $1$, the equality curve $f=\varphi(k)=kt$, $k=1/F_3(t)$, has
$\varphi'(k)=t^2(2t+3)/(3t^2+6t+2)$, increasing in $t$ and so decreasing in $k$; $\varphi$ is concave.
At the cube, $t=1+1/A$ and $\varphi'=(1+A)^2(2+5A)/(A(3+12A+11A^2))$, which exceeds the bound on
$\Delta f/\Delta k$ because $(2+5A)(3+4A)-(3+12A+11A^2)=3+11A+9A^2>0$.  As the cube's pair lies on
the curve and $\Delta k>0$, $f>\varphi(k)$, which is the strict cubic inequality; enlarging $F$
only raises $f$.
\end{proof}

\subsection{Charts with a common level}

For $s\ge1$ let $\mathsf k_s=\frac6{s(s+1)(s+2)}$ and $\mathsf f_s=\frac6{(s+1)(s+2)}$, the
normalized volumes of $(K_{s-1},F_{s-1})$, and
$\tau_{s-1}=\frac{3s^2+6s+2}{s^2(2s+3)}=\frac{d\mathsf k_s/ds}{d\mathsf f_s/ds}$; in the
notation of \Cref{sec:dm} with $d=3$, $\mathsf k_{1+b}=U_1(b)$, $\mathsf f_{1+b}=U_2(b)$ and
$\tau_b=A_1(1,b)/A_2(1,b)$.

\begin{lemma}[The tangent test]
\label{lem:tangent}
$\tau_{s-1}$ is strictly decreasing in $s$.  If $0<\mathsf f\le1$, $\mathsf k>0$ and
$\mathsf k\le\mathsf k_s+\tau_{s-1}(\mathsf f-\mathsf f_s)$ for some $s\ge1$, then $6\mathsf
k^2\le\mathsf f(\mathsf f+\mathsf k)(\mathsf f+2\mathsf k)$.
\end{lemma}

\begin{proof}
The derivative of $(3s^2+6s+2)/(2s^3+3s^2)$ has numerator $-6s(s+1)(s^2+3s+2)<0$.  The box
pairs attain equality, so $\mathsf k_s=\Psi(\mathsf f_s)$ with $\Psi$ as in
\Cref{lem:cubic-norm}; as $s\mapsto\mathsf f_s$ decreases from $1$ to $0$, the slope
$\Psi'(\mathsf f_s)=\tau_{s-1}$ increases with $\mathsf f$, so $\Psi$ is convex on $(0,1]$
and lies above its tangent lines.  Hence $\mathsf k\le\Psi(\mathsf f)$, which is the claim
by \Cref{lem:cubic-norm}.
\end{proof}

We say that $(K,F)$ is \emph{charted} if there are $o\in K$ and nonsingular $3\times3$
matrices $V_1,\ldots,V_N$ such that $C=\conv F$ is the union of the simplices $o+V_j\mathbf
\Delta_3$, with disjoint interiors, the points $o+V_je_i$ lie in $F$, and
$K\cap(o+V_j\mathbf\Delta_3)=o+V_j\{x\in\R^3_{\ge0}:\sigma(x)+h_j(x)\le1\}$ for continuous,
positively homogeneous $h_j\ge0$ on $\R^3_{\ge0}$.  For an order $(i,j,l)$ of $\{1,2,3\}$ and
$0\le u\le1$ put $\phi^{(\nu)}_{ijl}(u)=\min_{0\le w\le1}h_\nu(e_i+ue_j+we_l)$.  We write
$\mathsf k=k/c$, $\mathsf f=f/c$, and average over the charts with the weights
$\area{\det V_\nu}/(6c)$.  The simplex model of \Cref{sec:higher} is the case $o=0$, $N=1$,
$V_1=I$.  Since $K$ is convex, $\sigma+h_\nu$ is the gauge of $V_\nu^{-1}(K-o)$ on the
orthant, so every $h_\nu$ is convex.

\begin{theorem}[A common level]
\label{thm:common-level}
Let $(K,F)$ be charted, and suppose that for some $a\ge0$
\[
  a\max_ix_i\le h_\nu(x)\le a\,\sigma(x)\qquad(x\in\R^3_{\ge0},\ \nu=1,\ldots,N).
\]
Then $\mathsf k\le\mathsf k_{1+a}+\tau_a(\mathsf f-\mathsf f_{1+a})$, and so $6k^2c\le
f(f+k)(f+2k)$.  In the simplex model with $F=U(K,\{e_0,\ldots,e_3\})$ the cubic inequality also
holds with $k=\area{K(F)}$.
\end{theorem}

The functions $h_\nu$ need not be symmetric or monotone, and may differ between charts; for
instance $\max\{a\max_ix_i,\,ax_1+\frac a2x_2-ax_3\}$, or the eight orthant charts of an
octahedron with the concentric guard scaled by $1/(1+a)$, where $h_\nu=a\sigma$.

\begin{proof}
If $a=0$ then $K=C$ and there is equality; let $a>0$ and $s=1+a$.  In one chart, by
convexity $\phi=\phi^{(\nu)}_{ijl}$ is convex and continuous, and the bounds give
$\phi(0)=a\le\phi(u)\le a(1+u)$, so $b(u)=(\phi(u)-a)/(au)\in[0,1]$ is nondecreasing.  On
$\{x_i\ge x_j\ge x_l\}$ write $x=\varrho(e_i+ue_j+ve_l)$, $0\le v\le u\le1$, with Jacobian
$\varrho^2$; as $h\ge\varrho\phi(u)$ there, integrating $\varrho$ and then $v$ gives
\[
  \int_{\R^3_{\ge0}}e^{-(\sigma+h)}\le\sum_{(i,j,l)}\int_0^1\beta(u,\phi(u))\,du,\qquad
  \beta(u,y)=(1+u+y)^{-2}-(1+2u+y)^{-2}.
\]
On $\{x_l\ge x_i\ge x_j\}$ write $x=\varrho(e_l+ve_i+uve_j)$, $0\le u,v\le1$, with Jacobian
$\varrho^2v$; lowering $x_l$ to $\varrho vw$ gives $\Dop h(x)\le\varrho v\phi(u)$, the cap of the
chart vertex $o+V_\nu e_l$ lies in $F$, and $\int_0^12v(1+cv)^{-3}dv=(1+c)^{-2}$ gives
\[
  \frac{6\area{F\cap(o+V_\nu\mathbf\Delta_3)}}{\area{\det V_\nu}}\ge\sum_{(i,j,l)}\int_0^1\alpha(u,\phi(u))\,du,
  \qquad\alpha(u,y)=(2+u+y)^{-2}.
\]
Both sums run over the six orders, and at $\phi\equiv a$ they equal $\mathsf k_s$ and $\mathsf f_s$.
So it suffices to prove, for each $\phi$,
\begin{equation}
  \int_0^1\bigl[\beta(u,a)-\beta(u,\phi(u))\bigr]du\ge\tau_a\int_0^1\bigl[\alpha(u,a)-\alpha(u,\phi(u))\bigr]du,
  \label{eq:common-1d}
\end{equation}
and then to add over the orders and average over the charts.  The ratio
$R(u,y)=\partial_y\beta/\partial_y\alpha=(2+u+y)^3[(1+u+y)^{-3}-(1+2u+y)^{-3}]$ decreases in $y$
for $u>0$: with $p=1+u+y$ and $q=p+u$, $\partial_yR=3(p+1)^2[(1-u)q^{-4}-p^{-4}]<0$.  So, with
$C(u)=a(1+u)$, the secant ratio of $\beta$ to $\alpha$ over $[a,\phi(u)]$ is at least that over
$[a,C(u)]$, and the left minus the right side of \eqref{eq:common-1d} is at least
$\int_0^1\mathsf p(u)W(u)\,du$, with
\[
  \mathsf p(u)=\frac{\alpha(u,a)-\alpha(u,\phi(u))}{\alpha(u,a)-\alpha(u,C(u))},\qquad
  W(u)=\beta(u,a)-\beta(u,C)-\tau_a\bigl(\alpha(u,a)-\alpha(u,C)\bigr).
\]
With $D(x)=1-(1+x)^{-2}$ and $x=au/(2+a+u)$, $\mathsf p=D(b(u)x)/D(x)$; it increases in $b$, and in
$x$ because $xD'(x)/D(x)=2/((1+x)(2+x))$ decreases; as $b$ and $x$ are nondecreasing in $u$, so is
$\mathsf p\in[0,1]$.  By the layer-cake formula it therefore suffices that $\int_q^1W>0$ for
$0\le q<1$.  Each term of $W$ is $(\mathsf b+\mathsf cu)^{-2}$, with
$(\mathsf b,\mathsf c)\in\{(s,1),(s,2),(s,s),(s,s+1),(s+1,1),(s+1,s)\}$ and signs
$+,-,-,+,-\tau_a,+\tau_a$, and $\int_q^1(\mathsf b+\mathsf cu)^{-2}du=1/D(\mathsf b,\mathsf c)$ with
$D(\mathsf b,\mathsf c)=(\mathsf b+\mathsf c)(\mathsf b+(\mathsf b+\mathsf c)z)$, $z=q/(1-q)$.  With
$\tau_a=G/H$, $G=3s^2+6s+2$, $H=s^2(2s+3)$, multiplying out,
\begin{equation}
  H\prod_mD_m\int_q^1W=as^2(s+2)(2s+1)\sum_{j=0}^5\sum_{l=0}^7c_{jl}z^ja^l,
  \label{eq:common-cert}
\end{equation}
where the $D_m$ are the six denominators; the integers $c_{jl}$ are all nonnegative, with
$c_{00}=12$.  The identity and the table of the $c_{jl}$ are checked by computer algebra in the
ancillary script \texttt{struct\_identities.py}.  As $a>0$ and $z\ge0$, $\int_q^1W>0$.

In the simplex model, $F\subseteq\{\sigma+a\,x_{(2)}\le1\}$, as $\Dop h\ge\Dop(a\max)=ax_{(2)}$.
A point $x$ of $K(F)$ sees $e_i$, and on the segment near $e_i$ the $i$-th coordinate is the
largest; so $\sigma(x)+a\max_{j\ne i}x_j\le1$, and, varying $i$, $K(F)\subseteq K_a$.  So the
gauge of the convex set $K(F)$ is $\sigma+h'$ with $a\max\le h'\le h\le a\sigma$, and $h'$ is
convex and positively homogeneous; it is continuous on the closed orthant: lower
semicontinuous since $K(F)$ is closed, and upper semicontinuous because for $x_n\to x\ne0$,
$x_n=\lambda_nx+z_n$ with $\lambda_n=\min_{x_i>0}x_{n,i}/x_i\to1$ and $0\le z_n\to0$, and
$\sigma+h'\le(1+a)\sigma$.  The caps of $K(F)$ from the vertices contain those of $K$ and lie in $F$,
so $F=U(K(F),\{e_0,\ldots,e_3\})$, and the first part applies to $(K(F),F)$.
\end{proof}

In the rest of this subsection $(K,F)$ is charted, with no bound on the $h_\nu$.
For $t\ge0$ let $\bP^t_1=\bP_{1,2+t,2}$, the law on $[0,1]$ with density proportional to
$(2+t+u)^{-3}$, and let
\[
  q^{(\nu)}_{ijl}(t)=\bP^t_1\bigl(\{u:\phi^{(\nu)}_{ijl}(u)\le t\}\bigr),
\]
and $\bar q(t)$, $\overline{q(1-q)}(t)$ the averages of $q$ and $q(1-q)$ over the six orders and
the charts.  Let $\mathsf A(t)=A_1(1,t)$ and $\mathsf B(t)=A_2(1,t)$ for $d=3$, so that
$\int_t^\infty\mathsf A=\mathsf k_{1+t}$, $\int_t^\infty\mathsf B=\mathsf f_{1+t}$ and $\mathsf A/\mathsf
B=\tau_t$.

\begin{theorem}[A projection inequality in dimension three]
\label{thm:seven88}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item The normalized volumes satisfy
        \[
          \mathsf k\le\int_0^\infty\mathsf A(t)\Bigl(\bar q(t)-\frac7{88}\overline{q(1-q)}(t)\Bigr)dt,
          \qquad\mathsf f\ge\int_0^\infty\mathsf B(t)\bar q(t)\,dt .
        \]
  \item For $s\ge1$ and $0\le e\le1$ let $q=\bP_{1,s+1,2}([0,e])$ and $p=\bP_{2,s,2}([0,e]^2)$.
        Then $88p\le81q+7q^2$, and $\frac7{88}$ is the largest $\kappa$ with
        $p\le q-\kappa q(1-q)$ for all such $s,e$.
  \item If for some $b\ge0$
        \[
          \int_0^\infty\lvert\mathsf A-\tau_b\mathsf B\rvert\,\lvert\bar q-\mathbf 1_{t\ge b}\rvert\,dt
          \le\frac7{88}\int_0^\infty\mathsf A\,\overline{q(1-q)}\,dt,
        \]
        then $6k^2c\le f(f+k)(f+2k)$.
  \item If all $\phi^{(\nu)}_{ijl}$ take values in $[m_0,M_0]$, $w_0=M_0-m_0$, and $\mathfrak D$ is the
        average over the orders and charts of $\int_0^1\!\int_0^1\lvert\phi(u)-\phi(v)\rvert\,du\,dv$,
        and if $3\mathsf A(m_0)w_0^2/(1+m_0)\le\frac7{176}(\frac23)^6\mathsf A(M_0)\mathfrak D$, then
        $6k^2c\le f(f+k)(f+2k)$.
  \item In the simplex model let $0<\eta\le\frac1{12000}$, $h(x)=\max_i(x_i-\eta x_{i+1})$ with
        indices mod $3$, and $F=U(K,\{e_0,\ldots,e_3\})$.  Then $K(F)=K$, and the cubic inequality
        holds.
\end{enumerate}
\end{theorem}

In (5), $h$ is convex and nonnegative, but $h(e_i)=1$ for every $i$ while
$h(1,1,1)=1-\eta<1$, so no $a\ge0$ satisfies $a\max_ix_i\le h\le a\sigma$, and
\Cref{thm:common-level} does not apply.

\begin{proof}
(2) Integrating the densities, $q=\frac{e(2s+2+e)(s+2)^2}{(s+1+e)^2(2s+3)}$ and
$p=\frac{e^2(3s^2+6se+2e^2)(s+1)^2(s+2)^2}{(s+e)^2(s+2e)^2(3s^2+6s+2)}$.  With $e=z/(1+z)$ and
$s=1+t$, write $q=Q/D$ and $p=P/E$ with polynomials $Q,D,P,E$ positive for $z,t>0$; the
polynomial $(81D+7Q)QE-88PD^2$ has $90$ nonzero coefficients in $z^jt^l$, all positive
(\texttt{struct\_identities.py}).  At $s=1$, $q'(1)=\frac8{15}$ and $p'(1)=\frac{19}{33}$, so
$(q-p)/(q(1-q))\to p'(1)/q'(1)-1=\frac7{88}$ as $e\uparrow1$.

(1) In a chart, by the layer-cake formula $\int e^{-(\sigma+h)}=\E e^{-h(X)}=
\int_0^\infty\mathsf A(t)\Pr^t_1(h(X)\le tX_{(1)})\,dt$, where $\Pr^t_1$ has density
$X_{(1)}e^{-tX_{(1)}}/\mathsf A(t)$.  As in the proof of \Cref{thm:box-all}, now with the tilt
$e^{-tX_{(1)}}$, under $\Pr^t_1$ the label $i$ of the largest coordinate is uniform and the two
ratios $(u_j,u_l)$ to it have law $\bP_{2,1+t,2}$.  The event lies in $D_{ijl}\times D_{ilj}$,
$D_{ijl}=\{\phi_{ijl}\le t\}$.  The likelihood ratio of $\bP_{2,1+t,2}$ in $u_j$ given $u_l$ to
$\bP^t_1$ is decreasing (the computation in the proof of \Cref{lem:projection} with $m=2$,
$n=1$), so replacing $D_{ijl}$ and then $D_{ilj}$ by initial intervals of the same
$\bP^t_1$-measure does not lower the $\bP_{2,1+t,2}$-measure of the product; and by
\Cref{lem:cube-law}(a) the measure of a product of intervals is $\E[\pi_e\pi_{e'}]\le
\frac12\E[\pi_e^2+\pi_{e'}^2]$, $\pi_e$ the conditional probability of $[0,e]$.  By (2),
$\Pr^t_1(h\le tX_{(1)}\mid i)\le\frac12\sum(q-\frac7{88}q(1-q))$ over the orders $(i,j,l)$,
$(i,l,j)$.  For the ideal, $\int e^{-(\sigma+\Dop h)}=\int_0^\infty\mathsf
B(t)\Pr^t_2(\Dop h\le tX_{(2)})\,dt$; under $\Pr^t_2$ (density $X_{(2)}e^{-tX_{(2)}}/\mathsf B(t)$)
the labels $(j,l,i)$ of the pivot, the smaller and the larger coordinate form a uniform order,
and the smaller ratio has law $\bP^t_1$; lowering the larger coordinate gives
$\Dop h(X)\le X_{(2)}\phi_{jli}(X_l/X_{(2)})$.  As the caps of the chart vertices lie in $F$,
summing over the charts gives both claims.

(3) By (1), $\mathsf k-\tau_b\mathsf f\le\int(\mathsf A-\tau_b\mathsf B)\bar q-\frac7{88}\int\mathsf
A\overline{q(1-q)}$, while $\mathsf k_{1+b}-\tau_b\mathsf f_{1+b}=\int(\mathsf A-\tau_b\mathsf
B)\mathbf 1_{t\ge b}$.  As $\mathsf A/\mathsf B$ decreases, $(\mathsf A-\tau_b\mathsf B)(\bar q-\mathbf
1_{t\ge b})\ge0$ everywhere.  So the hypothesis gives $\mathsf k\le\mathsf k_{1+b}+\tau_b(\mathsf
f-\mathsf f_{1+b})$, and \Cref{lem:tangent} applies.

(4) Take $b=M_0$ in (3).  For $t<m_0$, $\bar q=0$; for $t\ge M_0$, $\bar q=1$; so the left side is
at most $\int_{m_0}^{M_0}\mathsf A(t)(1-\tau_{M_0}/\tau_t)\,dt$.  Since
$0<-(\log\tau_t)'\le\frac3{1+t}$ (because $\frac2{2s+3}<\frac1s$) and $\mathsf A$ decreases, this is
at most $\frac32\mathsf A(m_0)w_0^2/(1+m_0)$, a fortiori at most $3\mathsf A(m_0)w_0^2/(1+m_0)$.
The density of $\bP^t_1$ is at least
$((s+1)/(s+2))^3\ge(\frac23)^3$, so $q(1-q)\ge(\frac23)^6\area{D}\area{[0,1]\setminus D}$, and
$\int_{m_0}^{M_0}\area{\{\phi\le t\}}\area{\{\phi>t\}}\,dt=\iint(\phi(v)-\phi(u))_+\,du\,dv=
\frac12\iint\lvert\phi(u)-\phi(v)\rvert$; with $\mathsf A(t)\ge\mathsf A(M_0)$ on $[m_0,M_0]$ the right
side of (3) is at least $\frac7{176}(\frac23)^6\mathsf A(M_0)\mathfrak D$.

(5) $h\ge(1-\eta)\max_ix_i\ge0$, and every $\phi_{ijl}$ lies in $[1-\eta,1]$; for the orders
$(i,i+1,i+2)$, taking $w=1$ shows $\phi(u)=1-\eta u$, so $\mathfrak D\ge\frac12\cdot\frac\eta3=
\frac\eta6$.  As $\mathsf A(t)=18\iint_{[0,1]^2}(1+t+u+v)^{-4}du\,dv$, $\mathsf A(m_0)/\mathsf
A(M_0)\le(1+\eta)^4<2$.  So (4) holds, since $6\eta\le\frac6{12000}<\frac7{1056}(\frac23)^6$.
For $K(F)=K$: if $x\in\mathbf\Delta_3\setminus K$, then $\sigma(x)+x_i-\eta x_{i+1}>1$ for some $i$;
let $l=i+2$ and $x^\lambda=(1-\lambda)x+\lambda e_l$.  Lowering the coordinate $l$ leaves
$x^\lambda_i-\eta x^\lambda_{i+1}=(1-\lambda)(x_i-\eta x_{i+1})$, so $\sigma(x^\lambda)+$ that $>1$;
lowering another coordinate leaves $h\ge x^\lambda_l-\eta(1-\lambda)\ge\lambda-\eta(1-\lambda)$, and
$\sigma(x^\lambda)+\lambda-\eta(1-\lambda)>1$ for $\lambda$ near $1$.  So $x^\lambda\notin F$, $x$ does not
see $e_l$, and $K(F)\subseteq K$.
\end{proof}

\section{The second mixed volume of a visibility ideal}
\label{sec:mixjoin}

In this section $d\ge2$, $K\subset\R^d$ is a convex body, $F$ is a compact $K$-ideal in the
sense of \Cref{sec:mixed}, $C=\conv F$, and
\[
  k=\area K,\quad f=\area F,\quad V_j=V(K[d-j],C[j]),\qquad t=\frac fk,\quad a=\frac{V_1}k,\quad
  z=\frac{V_2}k,
\]
\[
  w=t-a,\qquad \Delta=t(t+1)-2z .
\]
Here $k>0$ wherever $t$, $a$ or $z$ appears; for $k=0$ the inequality of \Cref{thm:mixjoin} reads $0\le f^2$.
By monotonicity of mixed volumes $a\ge1$; by \Cref{thm:mixed-one} $w\ge0$; and by the
Aleksandrov--Fenchel inequality $z\le a^2$.  For $d=2$, $V_2=c$, and the first theorem below is
\eqref{eq:C1} for a prescribed convex guard.  The volume of the Minkowski averages $\frac1n(A+\cdots+A)$ of $n$ copies of a compact star-shaped set $A$, which
converge to $\conv A$, is shown in~\cite{FLZ} to be nondecreasing in $n$ when $d\le3$, and from $n\ge(d-1)(d-2)$ on in general; bounds for the volume of a Minkowski sum in terms of mixed volumes are
given in~\cite{ABS}; and the Bézout inequality between mixed volumes is proved for simplices
in~\cite{SZ} and shown to characterize them in~\cite{LW}.  None of these concerns the second mixed volume of a guard
and a hull.

\begin{theorem}[The second mixed volume]
\label{thm:mixjoin}
For every $d\ge2$, every convex body $K\subset\R^d$ and every compact $K$-ideal $F$,
\[
  2k\,V(K[d-2],C[2])\le f(f+k).
\]
The same holds with $K$ replaced by the kernel $K(F)$ and $k$ by $\area{K(F)}$, for every compact
$F\subset\R^d$ with nonempty kernel.  Consequently $M_{d,2}(t)\le\frac12t(t+1)$ for every
$t\ge1$, with $M_{d,2}$ as in \Cref{sec:mixed}.
\end{theorem}

\begin{theorem}[The quadratic defect]
\label{thm:mixjoin-defect}
Under the hypotheses of \Cref{thm:mixjoin},
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $tw\le\Delta+\sqrt{a^2-z}\,\sqrt\Delta$, equivalently
        $2z\le(a+1)t+\sqrt{(a^2-z)\Delta}$;
  \item $\Delta\ge w^2$;
  \item if $t>1$ and $w\le\frac12(t-1)$, then $\Delta\ge2tw^2/(t-1)$.
\end{enumerate}
\end{theorem}

The identity $tw-\Delta=2z-(a+1)t$ shows that the two forms of (1) agree.

\begin{theorem}[The quadratic diagram]
\label{thm:mixjoin-diagram}
Let $d\ge2$.  The set of triples $(t,a,z)=(f/k,V_1/k,V_2/k)$, over all convex bodies
$K\subset\R^d$ and all compact $K$-ideals $F$, is the set of $(t,a,z)\in\R^3$ with
\[
  1\le a\le t,\quad a\Bigl(\frac ta\Bigr)^{1/(d-1)}\le z\le a^2,\quad t(t+1)\ge2z,\quad
  (a+1)t+\sqrt{(a^2-z)(t(t+1)-2z)}\ge2z .
\]
In particular $M_{d,2}(t)=\frac12t(t+1)$ for every $t\ge1$.
\end{theorem}

Its first coordinate $t=f/k$ involves the volume of a set that is in general not convex, and it is not a
mixed volume; so this region is not a region of mixed volumes of convex bodies.

\begin{theorem}[Equality]
\label{thm:mixjoin-equality}
Suppose that equality holds in \Cref{thm:mixjoin} and $t>1$.  Then
$f=V(K[d-1],C)$, and $K$ is the kernel of $F$.  More precisely, for $t>1$ let $E$ be a countable
set of exposed points of $C$ outside $K$ with $C=\overline{\conv}(K\cup E)$, and put
$A_p=\conv(K\cup\{p\})$ and $e_p=(\inner p\cdot-h_K)_+$.  Then equality holds if and only if
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $F$ is the closure of $K\cup\bigcup_{p\in E}A_p$, and for $S_{d-1}(K,\cdot)$-almost
        every $u$ at most one $p\in E$ has $e_p(u)>0$; and
  \item the convex body
        $D=\overline{\conv}\bigl((K+C)\cup\bigcup_{p\ne q\in E}(A_p+A_q)\bigr)$ has the same
        support function as one translate of $(1+t)K$ at every $1$-extreme normal of $K$, that
        is, at every unit vector $u$ that is not the sum of three linearly independent outer
        normal vectors of $K$ at one boundary point.
\end{enumerate}
\end{theorem}

The part $f=V(K[d-1],C)$ is (2) of \Cref{thm:mixjoin-defect} at $\Delta=0$.  We prove
\Cref{thm:mixjoin,thm:mixjoin-defect} in \Cref{sec:mj-toric,sec:mj-program,sec:mj-paths,sec:mj-limit},
\Cref{thm:mixjoin-diagram} in \Cref{sec:mj-diagram} and \Cref{thm:mixjoin-equality} in
\Cref{sec:mj-equality}.  The proof of \Cref{thm:mixjoin} uses the Hodge index theorem on a
surface cut out of a toric variety by $d-2$ sections of the divisor of $K$, a finite linear
program on the intersection matrix of the boundary curves of that surface, and a count of
sections along two paths of divisors selected by the dual program.

\subsection{The cut surface}
\label{sec:mj-toric}

We use the following standard facts on toric varieties over $\mathbb C$, for which we refer to~\cite[Chapters~2--4, 6, 9, 11 and~13]{CLS} and~\cite[Chapters~3 and~5]{Fulton}.
Let $\Sigma$ be a smooth projective fan in $\R^d$ with rays $\rho$, primitive generators
$u_\rho\in\mathbb Z^d$ and torus-invariant prime divisors $D_\rho$ on $X=X_\Sigma$, and write
$n_\rho=-u_\rho$.  If $P$ is a lattice polytope whose inner normal fan is refined by $\Sigma$,
then $D_P=\sum_\rho h_P(n_\rho)D_\rho$ is a base-point-free Cartier divisor whose global sections
are spanned by the characters $\chi^m$, $m\in P\cap\mathbb Z^d$, viewed as rational functions;
for $P\subseteq P'$ the inclusion $H^0(X,D_P)\subseteq H^0(X,D_{P'})$ is the inclusion of these
spans.  For such $P_1,\ldots,P_d$, the intersection number $D_{P_1}\cdots D_{P_d}$ is
$d!\,V(P_1,\ldots,P_d)$.  For a ray $\rho$, the restriction of $D_P$ to the toric variety
$D_\rho$ is the divisor of the face $F(P,n_\rho)$, so that $D_\rho\cdot D_{P_2}\cdots D_{P_d}=0$
when $F(P_2,n_\rho)$ is a point.  Moreover, if $D_P$ defines a morphism $\phi_P$ to projective
space, the image of an orbit closure $V(\sigma)$ is the projective toric variety of the face of
$P$ exposed by the relative interior of $\sigma$, of the same dimension as that face; and $\phi_P$
is injective on the torus when the differences of the lattice points of $P$ generate $\mathbb Z^d$.
We also use Bertini's theorem in the form: for a morphism $\phi:Z\to\mathbb P^m$ from a smooth irreducible
variety $Z$ over $\mathbb C$, the preimage of a general hyperplane is smooth, and it is irreducible when
$\dim\phi(Z)\ge2$~\cite[Th\'eor\`eme~6.3]{Jouanolou}.

Let $K$ be a very ample lattice polytope~\cite[\S2.2]{CLS} with $0\in\intr K$ such that the
differences of the lattice points of $K$ generate $\mathbb Z^d$ (every full-dimensional lattice polytope $P$ has such a dilate: $jP$ is very ample for all integers $j\ge d-1$~\cite[\S2.2]{CLS}, see also~\cite[Theorem~1.1]{CHHH}; for a full-dimensional very ample $P$ the
differences of the lattice points generate $\mathbb Z^d$, and a lattice translation puts an interior lattice
point of a large dilate at $0$), and let
$p_1,\ldots,p_N\in\mathbb Z^d\setminus K$ be lattice points
with $A_i=\conv(K\cup\{p_i\})$, $A_0=K$, $F=\bigcup_{i=0}^NA_i$ and $C=\conv F$.  Let $\Sigma$
be a smooth projective fan refining the inner normal fans of $K$, of every $A_i$ and of $C$; it
exists by refining the normal fan of the Minkowski sum of these polytopes and
resolving~\cite{CLS}.  Put $\kappa=d!\,k$.  For a ray $\rho$ let $F_\rho(K)=F(K,n_\rho)$.  The
\emph{retained} rays are those with $\dim F_\rho(K)\ge d-2$; they are of two kinds:
\emph{facet rays}, spanned by an outer facet normal of $K$, and \emph{ridge rays}, lying in the
relative interior of the two-dimensional outer normal cone $N(G)$ of a face $G$ of $K$ of
dimension $d-2$.  For such a $G$, the rays of $\Sigma$ in $N(G)$ form a chain
$\rho_0,\rho_1,\ldots,\rho_{m+1}$ in angular order, with $\rho_0,\rho_{m+1}$ the two facet rays
bounding $N(G)$; consecutive members span two-dimensional cones of $\Sigma$, and we call them
\emph{neighbours}.

\begin{lemma}[The cut surface]
\label{lem:cut-surface}
For $d\ge3$ let $Y\subset X$ be the intersection of $d-2$ general members of the linear system
$\lvert D_K\rvert$, and for $d=2$ let $Y=X$.  Then $Y$ is a smooth irreducible projective surface,
and for every ray $\rho$, $E_\rho=D_\rho\cap Y$ is a reduced curve, empty unless $\rho$ is retained.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For a facet ray, $E_\rho$ is a smooth irreducible curve.
  \item For a face $G$ of dimension $d-2$ there is $N_G\ge1$ such that for each ridge ray
        $\rho_l$ of $N(G)$, $E_{\rho_l}$ is the disjoint union of $N_G$ smooth rational curves
        $E^{(\nu)}_{\rho_l}$; $E^{(\nu)}_{\rho_l}$ meets $E_{\rho'}$ only for $\rho'$ a neighbour
        of $\rho_l$, in one point each, the two points are distinct, and the restriction of
        $D_{\rho'}$ to $E^{(\nu)}_{\rho_l}$ is that point with multiplicity one.  For every
        divisor $D=\sum x_\rho D_\rho$ the degree $D\cdot E^{(\nu)}_{\rho_l}$ does not depend on
        $\nu$.
  \item Distinct curves $E_\rho,E_{\rho'}$ have no common component.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\pi:X\to X_K$ be the toric morphism to the toric variety of $K$.  The system
$\lvert D_K\rvert$ is the pull-back of the very ample system of $K$ on $X_K$, which is injective
on the torus; so $\phi_K$ is birational onto its image, and general members of $\lvert D_K\rvert$
are pull-backs of general hyperplane sections of $X_K$.  Cutting $X$ successively, before each cut
the image has dimension at least $3>2$, so by Bertini each intersection is smooth and
irreducible; the last one is $Y=\pi^{-1}(Y_K)$ with $Y_K$ the corresponding section of $X_K$.  For
an orbit closure $V(\sigma)$ the image under $\phi_K$ has the dimension of the face of $K$
exposed by $\sigma$, and general hyperplanes meet a variety in the expected dimension or miss it;
this gives the emptiness statement, and (a) by Bertini applied to $D_\rho$, whose image has
dimension $d-1$; a general complete intersection in the smooth variety $D_\rho$ is smooth, so
$E_\rho$ is reduced.  For (b), $Y_K$ meets the orbit $O_G$ of $X_K$ corresponding to $N(G)$, of
dimension $d-2$, transversally in finitely many points $\tau_1,\ldots,\tau_{N_G}$, all in the
orbit, as its boundary has smaller dimension.  Over the affine open set of $X_K$ of $N(G)$, $X$ is
the toric variety of the cones of $\Sigma$ inside $N(G)$, which, after splitting $\mathbb Z^d$ as
the saturated span of $N(G)$ plus a complement, is $S_G\times(\mathbb C^*)^{d-2}$, with $S_G$ the
smooth toric surface of the subdivided cone $N(G)$, and $\pi$ is the contraction of the chain of
curves $C_1,\ldots,C_m$ of $S_G$ times the identity.  Points of $D_{\rho_l}$ outside this open set lie over orbits of $X_K$ of cones strictly containing
$N(G)$, of dimension less than $d-2$, which $Y_K$ misses.  So $E_{\rho_l}=\bigcup_\nu
C_l\times\{\tau_\nu\}$, reduced because it is the pull-back of a reduced finite scheme by a
projection.  The curve $C_l\times\{\tau_\nu\}$ lies in this open set, where $D_{\rho'}$ is
$C_{\rho'}\times(\mathbb C^*)^{d-2}$ for $\rho'\subset N(G)$ and is empty otherwise; so the degree of
$D_{\rho'}$ on it is the intersection number $C_{\rho'}\cdot C_l$ on $S_G$, which is $1$ for
neighbours, at the torus-fixed point of their common cone, and $0$ for other $\rho'\ne\rho_l$, and
the degree of every $D$ is independent of $\nu$.  (c) holds because the components of one $E_\rho$ are distinct, while for $\rho\ne\rho'$ the set
$D_\rho\cap D_{\rho'}\cap Y$ is finite: it is empty unless $\rho,\rho'$ span a cone $\sigma$ of $\Sigma$, and then
$D_\rho\cap D_{\rho'}=V(\sigma)$ has dimension $d-2$ and its image under $\phi_K$ has dimension at most $d-2$, so
that $d-2$ general members of $\lvert D_K\rvert$ meet it in finitely many points (the map being generically finite
when the image has dimension $d-2$).
\end{proof}

We index vectors by the retained rays.  For a polytope $P$ whose normal fan is refined by
$\Sigma$ we write $\mathbf h_P=(h_P(n_\rho))_\rho$, and for a vector $x$ we write $D(x)=\sum_\rho
x_\rho E_\rho$, an $\R$-divisor on $Y$, so that $D(\mathbf h_P)=D_P|_Y$.  Let $M$ be the symmetric
matrix
\[
  M_{\rho\rho'}=\frac{E_\rho\cdot E_{\rho'}}\kappa=\frac{D_\rho\cdot D_{\rho'}\cdot D_K^{d-2}}\kappa,
  \qquad B(x,y)=x^{\mathsf T}My=\frac{D(x)\cdot D(y)}\kappa .
\]
Then $B(\mathbf h_P,\mathbf h_Q)=V(K[d-2],P,Q)/k$, and with
\[
  \mathbf m=M\mathbf h_K,\qquad \mathbf r=M\mathbf h_C,\qquad \mathbf e_i=\mathbf h_{A_i}-\mathbf h_K,
  \qquad \mathbf g=\mathbf h_C-\mathbf h_K=\max_i\mathbf e_i
\]
(the maximum coordinatewise) we have:

\begin{lemma}[The intersection matrix]
\label{lem:mj-matrix}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $\mathbf m,\mathbf r,\mathbf e_i,\mathbf g\ge0$, $\mathbf h_K>0$, $\mathbf m^{\mathsf T}\mathbf
        h_K=1$, $\mathbf m^{\mathsf T}\mathbf h_C=a$, $\mathbf r^{\mathsf T}\mathbf h_C=z$ and
        $\mathbf r^{\mathsf T}\mathbf g=z-a$.
  \item $M_{\rho\rho'}\ge0$ for $\rho\ne\rho'$; for a ridge ray $\rho$, $M_{\rho\rho'}\ne0$ with
        $\rho'\ne\rho$ only for the two neighbours of $\rho$, and $\mathbf m_\rho=0$.
  \item If $\mathbf e_i(\rho)>0$, then $(M\mathbf h_{A_i})(\rho)=0$; if $F(C,n_\rho)$ is a point, then
        $\mathbf r_\rho=0$.
  \item \textup{(Hodge index.)} If $B(\mathbf h_K,x)=0$, then $B(x,x)\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $D_K$ and $D_C$ are nef and the $E_\rho$ effective, so $\mathbf m,\mathbf r\ge0$; $\mathbf
h_K>0$ since $0\in\intr K$; the identities are the mixed-volume formula, with $\mathbf
r^{\mathsf T}\mathbf h_K=\mathbf m^{\mathsf T}\mathbf h_C$.  (2) The first part is (c) of
\Cref{lem:cut-surface}.  For a ridge ray $\rho$ and $\rho'$ not a neighbour, either
$\rho,\rho'$ span no cone of $\Sigma$ and $D_\rho\cap D_{\rho'}=\emptyset$, or their cone lies in a
cone of the normal fan of $K$ of dimension at least three, which exposes a face of $K$ of
dimension at most $d-3$, so $D_\rho\cdot D_{\rho'}\cdot D_K^{d-2}=0$; and $\mathbf m_\rho=D_\rho\cdot
D_K^{d-1}/\kappa=(d-1)!\,{\rm vol}_{d-1}(F_\rho(K))/\kappa=0$.  (3) If $\mathbf e_i(\rho)>0$, the
face $F(A_i,n_\rho)$ is $\{p_i\}$, and the restriction of $D_{A_i}$ to $D_\rho$ is the divisor of
a point, which is numerically trivial; likewise for $C$.  (4) $(D_K|_Y)^2=\kappa>0$, and by the
Hodge index theorem~\cite[Theorem~V.1.9]{Hartshorne} the intersection form on
$Y$ has exactly one positive eigenvalue; so it is negative semidefinite on the orthogonal
complement of $D_K|_Y$.
\end{proof}

\begin{lemma}[Restriction]
\label{lem:mj-restriction}
Put $W_Y(n)=\sum_{i=0}^NH^0(Y,nD_{A_i}|_Y)\subseteq H^0(Y,nD_C|_Y)$, the inclusions given by the
canonical sections of the effective divisors $n(D_C-D_{A_i})|_Y$.  Then
\[
  \liminf_{n\to\infty}\frac{2\dim W_Y(n)}{\kappa n^2}\le t .
\]
\end{lemma}

\begin{proof}
For $d=2$, $W_Y(n)$ is spanned by the $\chi^m$ with $m\in\bigcup_i nA_i$, so $\dim
W_Y(n)=\#(\bigcup_inA_i\cap\mathbb Z^2)=fn^2+O(n)$, by inclusion--exclusion over the rational
polytopes $\bigcap_{i\in S}A_i$, and $2fn^2/(\kappa n^2)=t$.  Let $d\ge3$ and let
$Y_0=X\supset Y_1\supset\cdots\supset Y_{d-2}=Y$ be the successive cuts, $Y_{j+1}=Y_j\cap\{s_{j+1}=0\}$
with $s_{j+1}\in H^0(X,D_K)$.  Let $V_0(n)\subseteq H^0(X,nD_C)$ be the span of the $\chi^m$ with
$m\in\bigcup_inA_i$, of dimension $fn^d+O(n^{d-1})$ by the same count, and $V_j(n)$ its image in
$H^0(Y_j,nD_C|_{Y_j})$, of dimension $b_j(n)$.  Since $K+(n-1)A_i\subseteq nA_i$,
$s_{j+1}V_0(n-1)\subseteq V_0(n)$ (as rational functions, using $D_K+(n-1)D_C\le nD_C$), so $s_{j+1}|_{Y_j}V_j(n-1)\subseteq V_j(n)$; these sections vanish on
$Y_{j+1}$, and multiplication by $s_{j+1}|_{Y_j}\ne0$ is injective because $Y_j$ is integral.
Hence $b_j(n)\ge b_j(n-1)+b_{j+1}(n)$, and iterating, $b_0(n)\ge\sum_{n_1\le n}\cdots\sum_{n_{d-2}\le
n_{d-3}}b_{d-2}(n_{d-2})$.  If $b_{d-2}(n)\ge\frac12(t+\delta)\kappa n^2$ for all large $n$ and some
$\delta>0$, the iterated sums give $b_0(n)\ge(t+\delta)\kappa n^d/d!-O(n^{d-1})=(t+\delta)kn^d-O(n^{d-1})$,
contradicting $b_0(n)=tkn^d+O(n^{d-1})$.  So $\liminf2b_{d-2}(n)/(\kappa n^2)\le t$.  Finally
$W_Y(n)$ is spanned by $V_{d-2}(n)$ and the images in $H^0(Y,nD_{A_i}|_Y)$ of $H^0(X,nD_{A_i})$, and
each of these images has codimension $O(n)$: it contains the image of ${\rm Sym}^nH^0(X,D_{A_i})$,
the degree-$n$ part of the homogeneous coordinate ring of $\phi_{A_i}(Y)$, whose dimension is
$\frac12\deg\phi_{A_i}(Y)n^2+O(n)$ with $\deg\phi_{A_i}(Y)=(D_{A_i}|_Y)^2$ because $\phi_{A_i}$ is
injective on the torus and $Y$ meets the torus densely; while $h^0(Y,nD_{A_i}|_Y)=
\frac12(D_{A_i}|_Y)^2n^2+O(n)$ by asymptotic Riemann--Roch for the nef divisor
$D_{A_i}|_Y$~\cite[Corollary~1.4.41]{Lazarsfeld}.  As $N$ is fixed, $\dim W_Y(n)\le
b_{d-2}(n)+O(n)$.
\end{proof}

The proof of \Cref{lem:mj-restriction} is in the spirit of the theory of graded linear series
and Newton--Okounkov bodies~\cite{KK}.

\subsection{The program}
\label{sec:mj-program}

From now on in \Cref{sec:mj-program,sec:mj-paths} the tips are \emph{generic}: at every facet ray
$\rho$ with $\mathbf g(\rho)>0$ exactly one $i$ has $\mathbf e_i(\rho)=\mathbf g(\rho)$; and for every
face $G$ of dimension $d-2$, with $y_G\in G$ and the linear functions
$\ell_i=\inner{p_i-y_G}\cdot$ on the plane spanned by $N(G)$, no two $\ell_i$ coincide and no three of $\ell_1,\ldots,\ell_N$ take a common positive value at any nonzero vector of $N(G)$.  On $N(G)$,
$h_K=\inner{y_G}\cdot$ is linear, $\mathbf e_i=(\ell_i)_+$ and $\mathbf g=\max(0,\ell_1,\ldots,\ell_N)$.
The kinks of $h_C$ and of the $h_{A_i}$ on $N(G)$ are rays of $\Sigma$, which refines their normal
fans; so between neighbours no $\ell_i$ changes sign and the leading index does not change.  A
retained ray $\rho$ with $\mathbf g(\rho)>0$ is therefore of one of two types:
\begin{itemize}[leftmargin=2em]
  \item a \emph{unique winner}: one $i$ has $\mathbf e_i(\rho)=\mathbf g(\rho)$, and then $\mathbf e_i=\mathbf g$
        at $\rho$ and at all its neighbours;
  \item a \emph{change}: a ridge ray $\rho$ at which exactly two indices $i,j$ have $\mathbf e_i(\rho)=\mathbf
        e_j(\rho)=\mathbf g(\rho)$, with $\mathbf e_i=\mathbf g$ at the neighbour $\rho_-$ on one side and
        $\mathbf e_j=\mathbf g$ at the neighbour $\rho_+$ on the other.
\end{itemize}
At a unique winner $\mathbf r_\rho=0$, by (3) of \Cref{lem:mj-matrix}, since $F(C,n_\rho)=\{p_i\}$.

Consider the linear program
\begin{equation}
  \mathsf W=\min\bigl\{\mathbf m^{\mathsf T}S:\ S\ge0,\ -MS\le\mathbf r,\ (\mathbf m+\mathbf
  r)^{\mathsf T}S\ge\mathbf r^{\mathsf T}\mathbf g\bigr\}.
  \label{eq:mj-lp}
\end{equation}
It is feasible, since $S=\mu\mathbf h_K$ with $\mu\ge(z-a)/(1+a)$ satisfies the constraints
($-M\mathbf h_K=-\mathbf m\le0$), and $\mathbf m^{\mathsf T}S\ge0$; so a minimizer exists.

\begin{lemma}[The identity]
\label{lem:mj-identity}
For every vector $S$, with $H=\mathbf h_C+S$ and $b=\mathbf m^{\mathsf T}H=a+\mathbf m^{\mathsf T}S$,
\[
  t(t+1)-2z=(t-b)(t+b+1)-B(H-b\mathbf h_K,H-b\mathbf h_K)+\bigl[(\mathbf m+\mathbf r)^{\mathsf T}S-\mathbf
  r^{\mathsf T}\mathbf g\bigr]+S^{\mathsf T}(\mathbf r+MS).
\]
\end{lemma}

\begin{proof}
$B(H-b\mathbf h_K,H-b\mathbf h_K)=H^{\mathsf T}MH-2b\,\mathbf m^{\mathsf T}H+b^2=H^{\mathsf
T}MH-b^2$ and $H^{\mathsf T}MH=z+2S^{\mathsf T}\mathbf r+S^{\mathsf T}MS$.  So the right side is
$t^2+t-b-z+\mathbf m^{\mathsf T}S-\mathbf r^{\mathsf T}\mathbf g=t^2+t-a-z-(z-a)$.
\end{proof}

For a minimizer $S$ of \eqref{eq:mj-lp}, $B(\mathbf h_K,H-b\mathbf h_K)=0$, so the second term on the
right is nonnegative by \Cref{lem:mj-matrix}(4), and the last two are nonnegative by the
constraints.  Hence \Cref{thm:mixjoin} for these data follows from
\begin{equation}
  a+\mathsf W\le t .
  \label{eq:mj-key}
\end{equation}

\subsection{Two paths and the proof of \texorpdfstring{\eqref{eq:mj-key}}{the key inequality}}
\label{sec:mj-paths}

By linear programming duality~\cite[\S5.2]{BoydV},
\[
  \mathsf W=\max\bigl\{\mathbf r^{\mathsf T}(\lambda\mathbf g-Z):\ \lambda\ge0,\ Z\ge0,\
  -MZ\ge\lambda\mathbf r-(1-\lambda)\mathbf m\bigr\},
\]
attained; the dual is obtained by adding $Z^{\mathsf T}(-MS-\mathbf r)+\lambda(\mathbf r^{\mathsf T}\mathbf
g-(\mathbf m+\mathbf r)^{\mathsf T}S)$ to the objective and minimizing over $S\ge0$.  Fix an optimal
$(\lambda,Z)$.  Pairing the constraint with $\mathbf h_K>0$ gives $0\ge-\mathbf m^{\mathsf T}Z\ge
\lambda(1+a)-1$, so $\lambda\le1/(1+a)\le\frac12$, as $a\ge1$.  Put $U=\lambda\mathbf g-Z$.  Since
$M\mathbf g=\mathbf r-\mathbf m$,
\begin{equation}
  U\le\lambda\mathbf g,\qquad -MU\le\mathbf m-2\lambda\mathbf r .
  \label{eq:mj-U}
\end{equation}
Define
\[
  T=U_+,\qquad T_i=\bigl(U-\lambda(\mathbf g-\mathbf e_i)\bigr)_+,\qquad \mathbf r_T=\mathbf m+MT,\qquad
  \mathbf r'_i=\mathbf m+MT_i .
\]
Then $0\le T_i\le T\le\lambda\mathbf g\le\mathbf g$, $T_i\le\lambda\mathbf e_i\le\mathbf e_i$, $T-T_i\le\lambda(\mathbf
g-\mathbf e_i)$, and $T_i(\rho)=T(\rho)$ whenever $\mathbf e_i(\rho)=\mathbf g(\rho)$.  The vectors $\mathbf r_T,\mathbf
r'_i$ are the rows of the divisors $D(\mathbf h_K+T)$, $D(\mathbf h_K+T_i)$: $(D(\mathbf
h_K+x)\cdot E_\rho)/\kappa=(\mathbf m+Mx)_\rho$.

\begin{lemma}[Nefness and two leaders]
\label{lem:mj-nef}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $\mathbf r_T\ge0$, with $\mathbf r_T\ge2\lambda\mathbf r$ where $T>0$; $\mathbf r'_i\ge0$, with $\mathbf
        r'_i\ge\lambda\mathbf r$ where $T_i>0$.  Hence $D(\mathbf h_K+T)$ and $D(\mathbf h_K+T_i)$ are nef on $Y$.
  \item At a unique winner $\rho$ with index $i$, $\mathbf r'_i(\rho)=\mathbf r_T(\rho)$.
  \item At a change $\rho$ between $i$ and $j$, $\mathbf r'_i(\rho)+\mathbf r'_j(\rho)\ge\mathbf r_T(\rho)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $T(\rho)>0$, so $T(\rho)=U(\rho)$.  As $M_{\rho\rho'}\ge0$ for $\rho'\ne\rho$ and $T\ge U$,
$(MT)(\rho)\ge(MU)(\rho)\ge2\lambda\mathbf r_\rho-\mathbf m_\rho$ by \eqref{eq:mj-U}, so $\mathbf r_T(\rho)\ge2\lambda\mathbf
r_\rho$.  If $T_i(\rho)>0$, then $\mathbf e_i(\rho)>0$, since $U\le\lambda\mathbf g$; by (3) of
\Cref{lem:mj-matrix}, $(M\mathbf e_i)(\rho)=-\mathbf m_\rho$, and as before $(MT_i)(\rho)\ge
(MU)(\rho)-\lambda(M\mathbf g)(\rho)+\lambda(M\mathbf e_i)(\rho)\ge2\lambda\mathbf r_\rho-\mathbf m_\rho-\lambda(\mathbf r_\rho-\mathbf
m_\rho)-\lambda\mathbf m_\rho=\lambda\mathbf r_\rho-\mathbf m_\rho$.  At zero entries the rows are $\mathbf m_\rho+\sum_{\rho'\ne
\rho}M_{\rho\rho'}T(\rho')\ge0$, and likewise for $T_i$.  For nefness, a curve on $Y$ other than a
boundary curve meets $D(\mathbf h_K)$ and the effective $D(T)$ nonnegatively; a facet ray gives one
curve, of degree $\kappa\mathbf r_T(\rho)$; and the $N_G$ curves of a ridge ray have equal degrees by
\Cref{lem:cut-surface}(b).

(2) $T_i=T$ at $\rho$ and at its neighbours, the only rays $\rho'\ne\rho$ with $M_{\rho\rho'}\ne0$ when
$\rho$ is a ridge ray; for a facet ray the neighbours in the cones $N(G)$ adjacent to it are again
the only such rays.

(3) Here $\mathbf m_\rho=0$, and $\rho_\pm$ are the neighbours with $\mathbf e_i=\mathbf g$ at $\rho_-$ and $\mathbf
e_j=\mathbf g$ at $\rho_+$.  If $T(\rho)>0$, then $T_i(\rho)=T(\rho)$ and $T_i(\rho_-)=T(\rho_-)$, so
\[
  \mathbf r'_i(\rho)-\mathbf r_T(\rho)=M_{\rho\rho_+}(T_i-T)(\rho_+)\ge-\lambda M_{\rho\rho_+}(\mathbf g-\mathbf e_i)(\rho_+).
\]
Since $(M\mathbf h_{A_i})(\rho)=0$ and $(\mathbf g-\mathbf e_i)(\rho)=(\mathbf g-\mathbf e_i)(\rho_-)=0$,
$\mathbf r_\rho=(M(\mathbf g-\mathbf e_i))(\rho)=M_{\rho\rho_+}(\mathbf g-\mathbf e_i)(\rho_+)$, so $\mathbf r'_i(\rho)\ge\mathbf
r_T(\rho)-\lambda\mathbf r_\rho$; likewise for $j$, and by (1), $\mathbf r'_i+\mathbf r'_j\ge2\mathbf r_T-2\lambda\mathbf
r\ge\mathbf r_T$ at $\rho$.  If $T(\rho)=0$, then $T_i(\rho)=T_j(\rho)=0$, $\mathbf
r_T(\rho)=M_{\rho\rho_-}T(\rho_-)+M_{\rho\rho_+}T(\rho_+)$, $\mathbf r'_i(\rho)\ge M_{\rho\rho_-}T(\rho_-)$ and
$\mathbf r'_j(\rho)\ge M_{\rho\rho_+}T(\rho_+)$.
\end{proof}

\begin{lemma}[Counting along two paths]
\label{lem:mj-count}
$t\ge a+\mathbf r^{\mathsf T}T$.  In particular \eqref{eq:mj-key} holds.
\end{lemma}

\begin{proof}
For $0\le s\le2$ define vectors $P(s)$ and $B_i(s)$ by
\[
  P(s)=\mathbf h_K+sT,\quad B_i(s)=\mathbf h_K+sT_i\qquad(0\le s\le1),
\]
\[
  P(s)=\mathbf h_K+(2-s)T+(s-1)\mathbf g,\quad B_i(s)=\mathbf h_K+(2-s)T_i+(s-1)\mathbf e_i\qquad(1\le s\le2),
\]
and $B_0(s)=\mathbf h_K$.  They are continuous, piecewise affine and coordinatewise nondecreasing,
from $\mathbf h_K$ to $\mathbf h_C$ and to $\mathbf h_{A_i}$, with $B_i\le P$, and every $D(B_i(s))$ is nef, as a
convex combination of $D(\mathbf h_K)$, $D(\mathbf h_K+T_i)$ and $D(\mathbf h_{A_i})$.  For $n\ge1$ let
$P[n](s)=\lfloor nP(s)\rfloor$ and $B_i[n](s)=\lfloor nB_i(s)\rfloor$, coordinatewise.  As $s$
increases these integer vectors increase by unit steps at finitely many times; we order the steps
by time and, at equal times, by a fixed order of the rays, and perform a step of $P[n]$ at a ray
$\rho$ together with the steps of those $B_i[n]$ that step at the same time at $\rho$.  Then
$B_i[n]\le P[n]$ after every step, since this holds at every time.

\emph{One index.}  Along its own steps, $B_i[n]$ goes from $n\mathbf h_K$ to $n\mathbf h_{A_i}$.  At a step
adding $E_\rho$, the exact sequence $0\to\mathcal O_Y(D-E_\rho)\to\mathcal O_Y(D)\to\mathcal
O_{E_\rho}(D)\to0$, $D=D(B_i[n])$ after the step, shows that $h^0(Y,D)$ grows by the dimension
$\iota$ of the image of $H^0(Y,D)$ in $H^0(E_\rho,D|_{E_\rho})$, whose dimension we call $\theta$.  On
each component $E$ of $E_\rho$, of genus $\gamma_E$, the degree of $D$ is $nB_i(s)\cdot E+O(1)$,
which is $\ge-O(1)$ as $D(B_i(s))$ is nef; so $\theta\le\sum_E(nB_i(s)\cdot E+O(1))$ and, by the
Riemann--Roch theorem on $E$~\cite[Theorem~IV.1.3]{Hartshorne}, $\theta\ge\sum_E(nB_i(s)\cdot
E+1-\gamma_E)-O(1)$, the constants independent of $n$.  Summing over the $O(n)$ steps, the upper
bounds add up, by a Riemann sum, to $n^2\int_0^2D(B_i)\cdot D(\dot B_i)\,ds+O(n)=\frac12n^2(
(D_{A_i}|_Y)^2-(D_K|_Y)^2)+O(n)$, while the increments $\iota$ add up to
$h^0(Y,nD_{A_i}|_Y)-h^0(Y,nD_K|_Y)$, which by asymptotic Riemann--Roch for these nef divisors is
the same quantity up to $O(n)$.  As $\theta\ge\iota$ at every step, $\sum(\theta-\iota)=O(n)$ over the
steps of index $i$.

\emph{The common filtration.}  Let $\mathcal F=W_Y(n)\cap H^0(Y,D(P[n]))$, which grows from
$H^0(Y,nD_K|_Y)$ (as $A_0=K$) to $W_Y(n)$.  At a step adding $E_\rho$ the kernel of restriction of
$\mathcal F_{\rm after}$ to $E_\rho$ is $\mathcal F_{\rm before}$, so $\dim\mathcal F$ grows by the dimension
of the image $\mathcal I$ of $\mathcal F_{\rm after}$ in $H^0(E_\rho,D(P[n])|_{E_\rho})$.  If an index $i$ steps together with $P[n]$ at $\rho$ and $B_i[n](\rho)=P[n](\rho)$ (as at every step used below, where $B_i(s)$ and $P(s)$ agree at $\rho$ for all $s$), then $H^0(Y,D(B_i[n]))\subseteq H^0(Y,nD_{A_i}|_Y)\cap
H^0(Y,D(P[n]))\subseteq\mathcal F_{\rm after}$, and its image in $H^0(E_\rho,D(P[n])|_{E_\rho})$ is
$\sigma_i$ times its image in $H^0(E_\rho,D(B_i[n])|_{E_\rho})$, with $\sigma_i$ the restriction of the
canonical section of $D(P[n]-B_i[n])$, which does not vanish on any component of $E_\rho$ since
that divisor does not contain $E_\rho$.  Replacing these images by
$\sigma_iH^0(E_\rho,D(B_i[n])|_{E_\rho})$ costs $\theta-\iota$ for that step of index $i$, and by the
first part the total cost is $O(n)$ for each of the finitely many indices.

\emph{Lower bounds.}  Only rays with $\mathbf g(\rho)>0$ step, since $\dot P(s)$ is $T$ or $\mathbf g-T$.  At a
unique winner $\rho$ with index $i$, $T_i(\rho)=T(\rho)$ and $\mathbf e_i(\rho)=\mathbf g(\rho)$, so $B_i$ and $P$
agree at $\rho$ on both pieces and step together; by \Cref{lem:mj-nef}(2), the normalized degree of
$D(B_i(s))$ on $E_\rho$ is $(1-s)\mathbf m_\rho+s\mathbf r_T(\rho)$ for $0\le s\le1$ and, using
$(M\mathbf h_{A_i})(\rho)=0$, $(2-s)\mathbf r_T(\rho)$ for $1\le s\le2$.  At a change $\rho$ between $i$ and $j$,
both step together with $P$; on a component $E\cong\mathbb P^1$ of $E_\rho$ the divisors
$D(P[n]-B_i[n])$ and $D(P[n]-B_j[n])$ restrict, by \Cref{lem:cut-surface}(b), to multiples
$c_+q_+$ and $c_-q_-$ of the two distinct points $q_\pm=E\cap E_{\rho_\pm}$, because $B_i[n]$ and
$P[n]$ agree at $\rho_-$, and $B_j[n]$ and $P[n]$ at $\rho_+$.  With $\delta$ the degree of $D(P[n])$
on $E$, the two placed targets are the sections of $\mathcal O(\delta)$ vanishing to order $\ge c_+$ at
$q_+$, respectively $\ge c_-$ at $q_-$; their span has dimension $\min(\delta+1,\delta_i+\delta_j+2)$,
$\delta_i=\delta-c_+$, $\delta_j=\delta-c_-$, when $\delta_i,\delta_j\ge0$, and in any case at least
$\min(\delta,\delta_i+\delta_j)-O(1)$.  The degrees are equal on the $N_G$ components.  In normalized
units the common degree is $s\mathbf r_T(\rho)$ on the first piece ($\mathbf m_\rho=0$), and the sum of the
two individual degrees is at least that, by \Cref{lem:mj-nef}(3); on the second piece the common
degree is $(2-s)\mathbf r_T(\rho)+(s-1)\mathbf r_\rho\ge(2-s)\mathbf r_T(\rho)$ and the individual ones are
$(2-s)\mathbf r'_i(\rho)$, $(2-s)\mathbf r'_j(\rho)$, with sum at least $(2-s)\mathbf r_T(\rho)$.  So at every
stepping ray the increment of $\dim\mathcal F$ is at least $\kappa n\pi_\rho(s)-O(1)$ minus the cost
above, where $\pi_\rho(s)=(1-s)\mathbf m_\rho+s\mathbf r_T(\rho)$ on the first piece and $(2-s)\mathbf r_T(\rho)$ on
the second.

Summing over the steps, with Riemann sums for the piecewise affine $P$ and bounded $\pi_\rho$,
\[
  \dim W_Y(n)\ge\tfrac12\kappa n^2+\kappa n^2\sum_\rho\Bigl(\int_0^1T(\rho)\pi_\rho(s)\,ds+\int_1^2(\mathbf
  g-T)(\rho)\pi_\rho(s)\,ds\Bigr)-o(n^2)
\]
for all large $n$, using $h^0(Y,nD_K|_Y)=\frac12\kappa n^2+O(n)$.  With
\Cref{lem:mj-restriction},
\[
  t\ge1+2\int_0^1T^{\mathsf T}\bigl((1-s)\mathbf m+s\mathbf r_T\bigr)ds+2\int_1^2(\mathbf g-T)^{\mathsf
  T}(2-s)\mathbf r_T\,ds=1+\mathbf m^{\mathsf T}T+\mathbf g^{\mathsf T}\mathbf r_T .
\]
As $\mathbf g^{\mathsf T}\mathbf r_T=\mathbf m^{\mathsf T}\mathbf g+(M\mathbf g)^{\mathsf T}T=\mathbf m^{\mathsf T}\mathbf g+(\mathbf
r-\mathbf m)^{\mathsf T}T$ and $\mathbf m^{\mathsf T}\mathbf g=a-1$, this is $t\ge a+\mathbf r^{\mathsf T}T$.
Finally $T\ge U$ and $\mathbf r\ge0$ give $\mathbf r^{\mathsf T}T\ge\mathbf r^{\mathsf T}U=\mathsf W$.
\end{proof}

\subsection{Proofs of \texorpdfstring{\Cref{thm:mixjoin,thm:mixjoin-defect}}{the two theorems}}
\label{sec:mj-limit}

\begin{proof}[Proof of \Cref{thm:mixjoin-defect} for generic lattice data]
Let $S$ be a minimizer of \eqref{eq:mj-lp}, $H=\mathbf h_C+S$ and $b=a+\mathsf W\le t$.  The last
constraint gives $\mathbf r^{\mathsf T}S\ge z-a-\mathbf m^{\mathsf T}S=z-b$, so $B(\mathbf h_C,H)=z+\mathbf r^{\mathsf
T}S\ge2z-b$.  The vectors $\mathbf h_C-a\mathbf h_K$ and $H-b\mathbf h_K$ are $B$-orthogonal to $\mathbf h_K$, so by
\Cref{lem:mj-matrix}(4) and the Cauchy--Schwarz inequality for the positive semidefinite form $-B$
on the orthogonal complement of $\mathbf h_K$,
\[
  2z-(a+1)b\le B(\mathbf h_C,H)-ab\le\sqrt{a^2-z}\,\sqrt{b^2-B(H,H)} .
\]
\Cref{lem:mj-identity} with $t$ replaced by $b$ gives $b^2-B(H,H)=-B(H-b\mathbf h_K,H-b\mathbf h_K)\le
b(b+1)-2z\le\Delta$.  As $a+1>0$ and $b\le t$, $2z-(a+1)t\le\sqrt{a^2-z}\sqrt\Delta$, which is (1).
For (2), if $\Delta<w^2$, then, as $w\ge0$ and $\sqrt{a^2-z}\le a$,
$\Delta+\sqrt{a^2-z}\sqrt\Delta<w^2+aw=tw$, contradicting (1).  For (3), let $t>1$ and $w\le\frac12(t-1)$; if
$w=0$ there is nothing to prove, so let $w>0$ and $\beta=2tw^2/(t-1)$; if $\Delta\ge tw$, then $\Delta\ge\beta$ since $tw\ge\beta$.  Otherwise $tw-\Delta>0$,
and squaring (1), with $a^2-z=\frac12(t^2-4tw+2w^2-t+\Delta)$, gives
\[
  q(\Delta)=\Delta^2-\Delta\bigl(t(t-1)+2w^2\bigr)+2t^2w^2\le0 .
\]
Now $q(\beta)=\beta^2-2\beta w^2=2\beta w^2/(t-1)>0$, and $\beta$ is smaller than the vertex
$\frac12(t(t-1)+2w^2)$ of $q$, since this is equivalent to $2(t+1)w^2<t(t-1)^2$, which holds because
$w^2\le\frac14(t-1)^2$ and $t>1$.  So $\beta$ is smaller than both roots of $q$, and $\Delta\ge\beta$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:mixjoin,thm:mixjoin-defect}]
Both statements are invariant under translation and under dilation of $(K,F)$.  For generic tips
and a lattice polytope $K$ as above, \Cref{thm:mixjoin} follows from \Cref{lem:mj-identity} and
\eqref{eq:mj-key}, and \Cref{thm:mixjoin-defect} was proved above.

\emph{Finitely many tips.}  Let $K$ be a convex body and $X\subset\R^d$ finite, $F=K\cup\bigcup_{p\in
X}\conv(K\cup\{p\})$.  Translate so that $0\in\intr K$.  Choose rational polytopes $K_n\to K$ in the
Hausdorff metric with $0\in\intr K_n$, and for each $n$ rational generic tips $X_n\to X$ (the
genericity conditions exclude, for fixed $K_n$, finitely many proper algebraic subsets of the tip
configurations).  Dilating by an integer makes the data lattice polytopes and the differences of
the lattice points of $K_n$ generate $\mathbb Z^d$.  Mixed volumes are continuous, and so is $f$:
the caps converge in the Hausdorff metric, and $\bigl\lvert\area{\bigcup_iA_i}-\area{\bigcup_iA'_i}\bigr\rvert\le\sum_i
\area{A_i\triangle A'_i}$, while $\area{A\triangle A'}\to0$ for convex bodies $A'\to A$.  So \Cref{thm:mixjoin} and (1) of \Cref{thm:mixjoin-defect}, which are closed conditions, hold for $(K,F)$; and (2) and (3) follow from (1) as in the generic case, whose argument uses only (1), $\Delta\ge0$, $w\ge0$ and $a\ge0$.

\emph{General $F$.}  Let $0\in\intr K$ with $\varrho B\subseteq K$, $B$ the unit ball, and let $X_N\subset F$ be
finite $\eta_N$-nets of $F$ with $\eta_N\to0$; put $F_N=K\cup\bigcup_{p\in X_N}\conv(K\cup\{p\})$.  As $F$ is
a $K$-ideal, $F_N\subseteq F$, and $\conv F_N\to C$.  If $x\in F$ and $p\in X_N$ with
$\lvert p-x\rvert\le\eta_N\le\epsilon\varrho/(1-\epsilon)$, then $(1-\epsilon)x=(1-\epsilon)p+\epsilon y$ with
$y=(1-\epsilon)(x-p)/\epsilon\in K$, so $(1-\epsilon)F\subseteq F_N$ for large $N$.  Hence $f_N\to f$, and both theorems pass to the limit in the same way.  (For \Cref{thm:mixjoin} alone, $f_N\le f$ and the monotonicity of
$f\mapsto f(f+k)$ suffice.)

\emph{The kernel.}  For compact $F$, $K(F)$ is closed, and it is convex: if $p,p'\in K(F)$ and $x\in
F$, the triangle $\conv\{p,p',x\}$ is the union of the segments $[p,y]$, $y\in[p',x]\subseteq F$, so it lies
in $F$, and every point of $[p,p']$ sees $x$.  $F$ is a $K(F)$-ideal.  If $K(F)$ has interior
points, apply the theorem to it; otherwise both sides with $k=0$ read $0\le f^2$.  The bound on
$M_{d,2}$ is the theorem divided by $k^2$.
\end{proof}

For $F$ convex, $F=C$ and \Cref{thm:mixjoin} also follows from the monotonicity $V(K[d-2],C[2])\le
\area C$, as in \Cref{sec:mixed}.  In general, $2z\le t(t+1)$ is stronger than the bound
$z\le t^2$ of \Cref{cor:mixed-hierarchy}.

\subsection{The diagram}
\label{sec:mj-diagram}

\begin{lemma}[Two coordinate simplices]
\label{lem:two-simplices}
Let $b_1\ge\cdots\ge b_d>0$, $\mathsf D=\conv\{0,e_1,\ldots,e_d\}$ and $\mathsf E=\conv\{0,b_1e_1,\ldots,b_de_d\}$.
Then $V(\mathsf D[d-j],\mathsf E[j])=b_1\cdots b_j/d!$ for $0\le j\le d$.
\end{lemma}

\Cref{lem:two-simplices} is Lemma~1.2 of~\cite{Sadovsky}; Corollary~4.3 there gives the mixed volumes of any
two coordinate simplices, and~\cite[Lemma~3.4]{LuNO}, in its normalization of mixed volumes ($d!$ times
ours), the mixed volume of any tuple of them.  We include the short proof for completeness.

\begin{proof}
For $u,w\ge0$, $x\ge0$ lies in $u\mathsf D+w\mathsf E$ if and only if $x=y+y'$ with $y,y'\ge0$,
$\sigma(y)\le u$ and $\sum_iy'_i/b_i\le w$, that is, if and only if $\sigma(x)-\max\sum_iy'_i\le u$, the
maximum over $0\le y'\le x$ with $\sum y'_i/b_i\le w$.  The maximum is attained by spending the budget $w$
on the coordinates in the order $1,2,\ldots,d$ of decreasing $b_i$.  Let $R_j$ be the set of $x$ for
which this covers $x_1,\ldots,x_j$ fully and $x_{j+1}$ only partly ($R_d$: all fully).  On $R_j$, with
$\omega=w-\sum_{i\le j}x_i/b_i\ge0$ and $\xi=x_{j+1}-b_{j+1}\omega>0$, the condition reads
$\xi+\sum_{i>j+1}x_i\le u$; so $\area{R_j\cap(u\mathsf D+w\mathsf E)}=\frac{w^jb_1\cdots b_j}{j!}\cdot
\frac{u^{d-j}}{(d-j)!}$.  Summing over $j$ and comparing with $\area{u\mathsf D+w\mathsf E}=\sum_j\binom
dju^{d-j}w^jV(\mathsf D[d-j],\mathsf E[j])$ gives the claim.
\end{proof}

\begin{proof}[Proof of \Cref{thm:mixjoin-diagram}]
\emph{Necessity.}  $1\le a\le t$ was noted at the start of the section; $z\le a^2$ is the
Aleksandrov--Fenchel inequality; $t(t+1)\ge2z$ is \Cref{thm:mixjoin}; and the last condition is
(1) of \Cref{thm:mixjoin-defect}.  By the Aleksandrov--Fenchel inequality the ratios
$V_j/V_{j-1}$ are nonincreasing, as in the proof of \Cref{cor:mixed-hierarchy}, so
$c/k=V_d/V_0\le a(z/a)^{d-1}$, and $t\le c/k$ as $F\subseteq C$; this gives $z\ge a(t/a)^{1/(d-1)}$.

\emph{Sufficiency.}  Let $(t,a,z)$ satisfy the conditions.  Write $\mathsf B(x)=\frac12x(x+1)$.

\emph{Case $z\le t$.}  Then $z\ge a(t/a)^{1/(d-1)}\ge a$, and there are $b_1=a$, $b_2=z/a$ and, for
$d\ge3$, $z/a\ge b_3\ge\cdots\ge b_d\ge1$ with $b_1\cdots b_d=t$, because $1\le t/z\le(z/a)^{d-2}$; for
$d=2$, $z=t$.  With $\mathsf D,\mathsf E$ as in \Cref{lem:two-simplices}, $K=\mathsf D$ and $F=C=\mathsf E$ give
$(t,a,z)$.

\emph{Case $z>t$, $d=2$.}  We use three planar constructions and then two operations.
(A) For $r,s>0$ let $C$ be the triangle $\conv\{0,e_1,e_2\}$ and
$K_{r,s}=\{x\in\R^2_{\ge0}:(1+s)x_1+x_2\le1,\ x_1+(1+r)x_2\le1\}$.  The point $e_1$ violates only the
first inequality and lies on the line of the second, and symmetrically for $e_2$; so the two caps
meet only in $K_{r,s}$, $F=K_{r,s}\cup\conv(K_{r,s}\cup\{e_1\})\cup\conv(K_{r,s}\cup\{e_2\})$ is the
quadrilateral with vertices $0,e_1,P,e_2$, $P=(r,s)/(r+s+rs)$, and every edge of $K_{r,s}$ is violated
by at most one tip, so $f=V_1$ by \Cref{thm:mixed-one}.  In units of $c=\frac12$, $f=(r+s)/(r+s+rs)$ and
$k=(\frac r{1+r}+\frac s{1+s})/(r+s+rs)$.  For $s=\vartheta r$ with $0<\vartheta\le1$ fixed, $t=f/k$
increases continuously from $1$ to $\infty$ with $r$, and $a=t$; for fixed $t$, $z=c/k$ is $\mathsf B(t)$
at $\vartheta=1$ and tends to $t$ as $\vartheta\to0$.  So every $(a,a,z)$ with $a<z\le\mathsf B(a)$ is
attained.
(B) For the box $K_0=K_{y-1,y-1}$, $y>1$, scaled so that $c=z$, one has $k_0=2z/(y(y+1))$ and, with $t_0=2z/(y+1)$, $f_0=V(K_0,C)=t_0$ (once the guard has unit volume, $t_0$ is the ratio $f/k$).  For $\epsilon\in[0,1]$ let $K_\epsilon=(1-\epsilon)K_0+\epsilon C/y\subseteq K_0$,
which keeps $F_0$ a $K_\epsilon$-ideal; by bilinearity $\area{K_\epsilon}=k_0-\epsilon^2(z-t_0)/y^2$ and
$V(K_\epsilon,C)=t_0-\epsilon(z-t_0)/y$.  If $\sqrt z\le y\le\mathsf B^{-1}(z)$, then $z/y^2\le1\le k_0$ and
there is $\epsilon$ with $\area{K_\epsilon}=1$; then $t=t_0$, $a=t_0-\epsilon(z-t_0)/y$, and $(t_0-a)^2=(k_0-1)(z-t_0)$.
As $y$ runs over $[\sqrt z,\mathsf B^{-1}(z)]$, $a$ runs continuously over $[\sqrt z,\mathsf B^{-1}(z)]$
(the endpoints $y=\mathsf B^{-1}(z)$, $\epsilon=0$, $a=y$, and $y=\sqrt z$, $\epsilon=1$, $a=\sqrt z$).  The last condition of
the theorem holds with equality at $(t_0,a,z)$: put $\delta=t_0-a$ and $\delta'=t_0-y\ge0$; then
$2z=t_0(y+1)$, $z-t_0=\frac12t_0(y-1)$, $k_0-1=\delta'/y$, so
$\delta^2=\delta't_0(y-1)/(2y)$, and $2z-(a+1)t_0=t_0(y-a)$, $t_0(t_0+1)-2z=t_0\delta'$; the
identity $t_0(\delta-\delta')^2-\bigl((t_0-\delta)^2-\frac12t_0(y+1)\bigr)\delta'=\delta^2y-\frac12t_0\delta'(y-1)=0$
is $(2z-(a+1)t_0)^2=(a^2-z)(t_0(t_0+1)-2z)$, and $y-a=\delta-\delta'\ge0$ because
$\delta^2\ge\delta'^2$ is equivalent to $y^2\ge z$.
(C) \emph{Interpolation.}  For a $K$-ideal $F$ with hull $C$ and $0\le\mu\le1$,
$F_\mu=(1-\mu)F+\mu C$ is a $K$-ideal with hull $C$: if $x=(1-\mu)y+\mu y'$ with $y\in F$, $y'\in C$ and
$p\in K$, then $(1-\nu)p+\nu x=(1-\mu)((1-\nu)p+\nu y)+\mu((1-\nu)p+\nu y')$.  Its volume runs continuously from $f$ to $c$ (in the uses below $F$ is a finite union of convex polygons $T_i$, so $F_\mu=\bigcup_i((1-\mu)T_i+\mu C)$, and continuity follows from the bound $\bigl\lvert\area{\bigcup_iA_i}-\area{\bigcup_iA'_i}\bigr\rvert\le\sum_i\area{A_i\triangle A'_i}$ of \Cref{sec:mj-limit}), with $k,V_1,V_2$ unchanged.

Now let $z>t$.  If $a\ge\mathsf B^{-1}(z)$, then $z\le\mathsf B(a)$, (A) gives $(a,a,z)$ and (C) gives
$(t',a,z)$ for all $a\le t'\le z$, in particular $t$.  If $a<\mathsf B^{-1}(z)$, then $\sqrt z\le a$, (B)
gives $(t_0,a,z)$ on the boundary of the last condition, and since the left side of that condition
increases with $t$ where $t(t+1)\ge2z$, the given $t$ satisfies $t_0\le t<z$, and (C) gives $(t,a,z)$.

\emph{Case $z>t$, $d\ge3$.}  The conditions for $d$ imply those for $d=2$, as $z>t$; take a planar
example and lift it by pyramids: for $X\subset\R^n\times\{0\}$ let $\Pi(X)=\bigcup_{x\in X}[x,o']$ with
$o'=e_{n+1}$.  $\Pi(F)$ is a $\Pi(K)$-ideal with hull $\Pi(C)$ (a point of a segment from
$(1-\mu')y+\mu'o'$, $y\in K$, to $(1-\mu)x+\mu o'$, $x\in F$, is a point of $[y,x]\subseteq F$ joined to $o'$),
volumes are divided by $n+1$, and the section of $\Pi(K)+\sigma\Pi(C)$ at distance $\varsigma\in[0,1+\sigma]$
below the top is $(\varsigma-\min(\varsigma,\sigma))K+\min(\varsigma,\sigma)C$, as $K\subseteq C$; integrating,
$\area{\Pi(K)+\sigma\Pi(C)}=\sigma^{n+1}\area C/(n+1)+\int_0^1\area{uK+\sigma C}du$, which gives
$V(\Pi(K)[n+1-j],\Pi(C)[j])=V(K[n-j],C[j])/(n+1)$ for $j\le n$.  So $(t,a,z)$ is preserved.

Finally $(t,t,\mathsf B(t))$ satisfies the conditions for every $t\ge1$, which with
\Cref{thm:mixjoin} gives $M_{d,2}(t)=\mathsf B(t)$.
\end{proof}

\subsection{Equality}
\label{sec:mj-equality}

\begin{proof}[Proof of \Cref{thm:mixjoin-equality}]
If equality holds, then $\Delta=0$ and (2) of \Cref{thm:mixjoin-defect} gives $w=0$, that is,
$f=V(K[d-1],C)$.  If $K\subsetneq K(F)$, then $k'=\area{K(F)}>k$ (a convex body strictly containing $K$ has
larger volume), $V(K(F)[d-2],C[2])\ge V(K[d-2],C[2])$, and \Cref{thm:mixjoin} for the guard $K(F)$
gives $2V(K[d-2],C[2])\le f^2/k'+f<f^2/k+f$, a contradiction; so $K=K(F)$.  (For $t=1$, $F=K$
since a $K$-ideal strictly containing $K$ has larger volume.)

\emph{The first test.}  The extreme points of $C=\conv F$ lie in $F$, and the exposed points are
dense in them~\cite[Theorem~1.4.7]{Schneider}, so a countable $E$ as in the statement exists.  Let
$F_E=\overline{K\cup\bigcup_{p\in E}A_p}\subseteq F$, a $K$-ideal with hull $C$.  The argument with
$(1-\epsilon)F$ in \Cref{sec:mj-limit} shows $\area{F_E}=\area{K\cup\bigcup_pA_p}$, and $\area{A_p}-k=
\frac1d\int e_p\,dS_{d-1}(K,\cdot)$, by \Cref{thm:mixed-one} for the convex $A_p$ and the identity in the
proof of \Cref{cor:mixed-hierarchy}, and by continuity for general $K$.
If (i) holds, then $\sum_pe_p=\sup_pe_p=h_C-h_K$ almost everywhere for $S_{d-1}(K,\cdot)$, so
$f=\area{F_E}\le k+\sum_p(\area{A_p}-k)=V(K[d-1],C)$, and with \Cref{thm:mixed-one}, $f=V(K[d-1],C)$.
Conversely let $f=V(K[d-1],C)$.  Then $\area{F_E}\ge V(K[d-1],C)=f\ge\area{F_E}$, so $F=F_E$, because a
compact $K$-ideal strictly containing another contains a cone from an extra point over an inner ball of
$K$.  It remains to show that at most one $p\in E$ has $e_p>0$ almost everywhere.  Write
$\mu=S_{d-1}(K,\cdot)$, choose convex polytopes $K_m\subseteq K$ with nonempty interior converging to $K$,
and note that $F$ is a $K_m$-ideal with hull $C$.  For each facet $G$ of $K_m$, with outer unit normal
$u_G$, choose $p_G\in F$ with $\inner{p_G}{u_G}=h_C(u_G)$, put $P_G=\conv(G\cup\{p_G\})$, and let
\[
  \lambda_m=\sum_G\mathcal H^{d-1}|_G\otimes\delta_{u_G}\otimes\delta_{p_G},
\]
a measure on $K\times S^{d-1}\times C$ whose mass is the surface area of $K_m$, at most that of $K$.  With
$\Phi(y,n,p,s)=(1-s)y+sp$, the map $(y,s)\mapsto\Phi(y,u_G,p_G,s)$ carries $G\times(0,1)$ onto $P_G$ up to
a null set, with Jacobian $(1-s)^{d-1}(h_C(u_G)-h_{K_m}(u_G))$, and the $P_G$ have pairwise disjoint
interiors, which miss $K_m$ (the claim in the proof of \Cref{thm:mixed-one}).  So the image $\nu_m$ under
$\Phi$ of $\lambda_m\otimes(h_C(n)-h_{K_m}(n))(1-s)^{d-1}\,ds$, $0<s<1$, is Lebesgue measure on
$\bigcup_GP_G\subseteq F$; thus $\nu_m\le\mathcal L|_F$, $\nu_m(\intr K)\le\area{K\setminus K_m}$, and
$\nu_m$ has mass $V(K_m[d-1],C)-\area{K_m}$.  Pass to a subsequence with $\lambda_m\to\lambda$ weakly.
Since $h_{K_m}\to h_K$ uniformly, $\nu_m$ converges weakly to the image $\nu$ under $\Phi$ of
$\lambda\otimes(h_C(n)-h_K(n))(1-s)^{d-1}\,ds$.  Hence $\nu(U)\le\area{F\cap U}$ for every open $U$, so
$\nu\le\mathcal L|_F$; $\nu(\intr K)=0$; and $\nu$ has mass $V(K[d-1],C)-k=f-k=\area{F\setminus K}$.  As
$\area{\partial K}=0$, $\nu$ is Lebesgue measure on $F\setminus K$.  Moreover, as $h_{K_m}\to h_K$
uniformly, $\lambda$ is carried by the
closed set of triples with $y\in K$, $\inner yn=h_K(n)$, $p\in F$ and $\inner pn=h_C(n)$, and its image
under $(y,n,p)\mapsto n$ is $\mu$, the weak limit of the measures
$S_{d-1}(K_m,\cdot)$: these are the marginals $S_{d-1}(K_m,\omega)=2\Lambda_{d-1}(K_m,\R^d\times\omega)$ of the
support measures $\Lambda_{d-1}(K_m,\cdot)$, which are weakly continuous in $K_m$~\cite[Theorem~4.2.1 and
\S4.2]{Schneider}, and weak convergence passes to the marginals, the projection to $S^{d-1}$ being
continuous.  Let $\lambda'$ be the image of $\lambda$ under
$(y,n,p)\mapsto(y,n)$, disintegrate $\lambda=\int\lambda_{(y,n)}\,d\lambda'(y,n)$ with probability
measures $\lambda_{(y,n)}$ on $C$, and put $N_p(y,n)=\lambda_{(y,n)}(\{p\})$, so that $\sum_{p\in E}N_p\le1$.

Fix $q\in E$, a unit vector $u$ exposing $q$ in $C$, $g=\inner qu-h_K(u)>0$ and $R=\operatorname{diam}C$,
and for $0<\epsilon<1$ let $T_\epsilon$ be the image of $A_q\setminus K$ under the homothety with centre
$q$ and ratio $\epsilon$.  Every ray from $q$ that meets $K$ meets $A_q\setminus K$ in the half-open
segment from $q$ to its first point $y$ in $K$.  So $T_\epsilon\subseteq A_q\setminus K\subseteq F\setminus K$,
$T_\epsilon$ meets that ray in the points $q+\tau(y-q)$ with $0\le\tau<\epsilon$, and
$\area{T_\epsilon}=\epsilon^d(\area{A_q}-k)=\frac{\epsilon^d}d\int e_q\,d\mu$.  We compute $\nu(T_\epsilon)$
from the triples.  If $\Phi(y,n,p,s)\in T_\epsilon$ for a triple carrying $\lambda$, then
$\inner\Phi u\ge\inner qu-\epsilon R$, while $\inner\Phi u\le\inner qu-(1-s)g-s\inner{q-p}u$; so
$1-s\le\epsilon R/g$ and, once $\epsilon R/g\le\frac12$, $\inner pu\ge\inner qu-2\epsilon R$.  The sets
$C\cap\{x:\inner xu\ge\inner qu-2\epsilon R\}$ shrink to $\{q\}$, as $u$ exposes $q$, so the triples
with $p\ne q$ contribute to $\nu(T_\epsilon)$ at most
\[
  \frac1d\Bigl(\frac{\epsilon R}g\Bigr)^d\max(h_C-h_K)\,
  \lambda\bigl(\{(y,n,p):p\ne q,\ \inner pu\ge\inner qu-2\epsilon R\}\bigr)=o(\epsilon^d).
\]
For a triple with $p=q$ and $h_C(n)>h_K(n)$ we have $\inner yn=h_K(n)<\inner qn$, so the segment from $q$ to
$y$ meets $K$ only at $y$.  Thus $y$ is the first point in $K$ of its ray from $q$,
$\Phi(y,n,q,s)=q+(1-s)(y-q)$ lies in $T_\epsilon$ exactly when $1-s<\epsilon$, and
$h_C(n)-h_K(n)=e_q(n)$ there; triples with $p=q$ and $h_C(n)=h_K(n)$ have weight zero.  So the triples with
$p=q$ contribute $\frac{\epsilon^d}d\int e_q(n)N_q(y,n)\,d\lambda'(y,n)$.  As $\nu(T_\epsilon)=\area{T_\epsilon}$,
dividing by $\epsilon^d/d$ and letting $\epsilon\to0$ gives $\int e_q\,d\mu\le\int e_q(n)N_q\,d\lambda'$.
Since $N_q\le1$ and the image of $\lambda'$ under $(y,n)\mapsto n$ is $\mu$, $N_q=1$ $\lambda'$-almost
everywhere on $\{e_q(n)>0\}$.  For distinct $p,q\in E$ we have $N_p+N_q\le1$, so
$\{(y,n):e_p(n)>0,\ e_q(n)>0\}$ is $\lambda'$-null, that is, $\{e_p>0,\ e_q>0\}$ is $\mu$-null.  As $E$ is
countable, this is (i).

\emph{The second test.}  Let (i) hold, so $w=0$ and $t=a$.  Normalize $k=1$, and let $J=h_D-h_K-h_C$.  As
$h_{A_p}+h_{A_q}=2h_K+e_p+e_q$ and $h_K+h_C=2h_K+\sup_pe_p$, $J$ is the second largest of the excesses
$e_p$ (with suprema), so $0\le J\le h_C-h_K$ and, by (i), $\int J\,dS_{d-1}(K,\cdot)=0$.  Write
$B(X,Y)=V(K[d-2],X,Y)$ for differences of support functions.  For a polytope $K$ and finitely many points,
at every normal where the mixed area measure $S(K[d-2],C,\cdot)$ has mass and $h_C>h_K$, the face of $C$
has dimension at least one, so at least two points of $E$ attain the maximum and $J=h_C-h_K$ there; so
$B(C,J)=B(C,C-K)=z-a$; in general, approximate $K$ by polytopes $K_n$ and $E$ by finite subsets $E_n\uparrow E$: the support functions of $\conv(K_n\cup E_n)$ and of the corresponding bodies $D_n$ converge uniformly to $h_C$ and $h_D$, the identity holds for each $n$, and both sides are continuous.  With $H=h_D-h_K=h_C+J$,
\[
  2z-a=B(C,H)\le B(H,H)\le B(K,H)^2=a^2,
\]
the first step because $B(J,H)=B(J,D)-B(J,K)=B(J,D)\ge0$, the second by the Aleksandrov--Fenchel
inequality $B(K,D)^2\ge B(D,D)$ with $B(K,D)=1+a$.  As $t=a$, equality in \Cref{thm:mixjoin} is
$2z-a=a^2$, that is, equality in both steps.  Equality in the second step, $B(D,D)=B(K,D)^2$, implies
that $D-(1+a)K$ is in the radical of $B$ on the orthogonal complement of $K$ (the Aleksandrov--Fenchel inequality for positive combinations of $K$, $C$ and $D$ shows that $B$ has exactly one positive direction on the span of $h_K,h_C,h_D$, so it is negative semidefinite on the $B$-orthogonal complement of $h_K$ there, and a null vector of a semidefinite form lies in its radical), hence $B(J,D)=(1+a)B(J,K)=0$,
which is equality in the first step.  So equality holds if and only if $V(K[d-2],D,K)^2=V(K[d-1],K)\,
V(K[d-2],D,D)$, which for $d\ge3$, by the theorem of Shenfeld and van Handel on the equality cases of Minkowski's quadratic
inequality~\cite[Theorem~2.2]{SvH}, applied with reference body $K$, holds if and only if $D$ and a translate of
$(1+a)K$ have the same supporting hyperplanes at all $1$-extreme normals of $K$, which is (ii) since $a=t$.  For
$d=2$ every normal is $1$-extreme, and the equality is the equality case of Minkowski's
inequality~\cite[Theorem~7.2.1]{Schneider}: $D$ is homothetic to $K$, with factor $B(K,D)=1+a$, so $D$ is a translate of $(1+t)K$, which is (ii).
\end{proof}

\subsection{Three false neighbours}

\begin{remark}[Neighbouring inequalities]
\label{rem:mj-false}
(1) The second-slot analogue $V(K[d-2],C[2])\le\area F$ of \Cref{thm:mixed-one} is false: for
$K=[-1,1]^3$ and $F=\conv(K\cup\{3e_1\})\cup\conv(K\cup\{3e_2\})$ one has $k=8$, $f=\frac{40}3$ and
$V(K,C,C)=\frac{43}3$, while $f(f+k)-2kV(K,C,C)=\frac{496}9>0$.  Here $V(K,C,C)=\frac23\sum_i\area{C\vert
e_i^\perp}$, as $K$ is the sum of the segments $[-e_i,e_i]$, and the three projections of $C$ have areas
$6,6,\frac{19}2$.

(2) The hull form $2kc\le f(f+k)$ of \eqref{eq:C1} fails in $\R^3$: for $K=[-1,1]^3$ and the six caps from
$\pm4e_i$, the caps beyond $K$ are disjoint pyramids of volume $4$, so $f=32$, $t=4$, and $C$ is the
octahedron of radius $4$, $c/k=\frac{32}3>10=\frac12t(t+1)$.

(3) The strengthening $2kV_2\le f(V_1+k)$ of \Cref{thm:mixjoin}, with $V_1\le f$ in place of $f$ in one factor, is
false: in the plane, with the box core
$K_0=\{x\in\R^2_{\ge0}:x_1+x_2+\frac12\max(x_1,x_2)\le1\}$, $F=K_0\cup\conv(K_0\cup\{e_1\})\cup\conv(K_0\cup\{e_2\})$,
$C=\conv\{0,e_1,e_2\}$ and the guard $K=\frac{19}{20}K_0+\frac1{30}C\subseteq K_0$, one has
$k=\frac{2399}{9000}$, $f=\frac25$, $c=\frac12$ and $V(K,C)=\frac{119}{300}$, so
$2kc-f(V(K,C)+k)=\frac{19}{15000}>0$, while $f(f+k)-2kc=\frac1{15000}$.
\end{remark}

The numbers in \Cref{rem:mj-false} are checked in exact rational arithmetic by the ancillary script
\texttt{mixjoin\_witnesses.py}.  In (1), $f$ is $8$ plus the volumes $\frac83$ of two pyramids with disjoint interiors.

\section{The cubic inequality near a box and at a minimizing guard}
\label{sec:near-box}

In this section the setting is that of \Cref{sec:higher2} in $\R^3$: $K$ is a convex body, $F$ a
compact $K$-ideal, $C=\conv F$, $k=\area K$, $f=\area F$, $c=\area C$, and mixed volumes and mixed
area measures are those of \Cref{sec:higher2}, with the face rule.  With $\Psi$ as in
\Cref{lem:cubic-norm}, which is increasing and, by the proof of \Cref{lem:tangent}, convex on
$(0,1]$, let $Q=\Psi^{-1}:(0,1]\to(0,1]$ and $Q(0)=0$.  Then $Q$ is continuous, increasing and
concave, $Q(\mathsf k_T)=\mathsf f_T$ for $T\ge1$, and
\[
  \mathcal R(T)=Q'(\mathsf k_T)=\frac1{\tau_{T-1}}=\frac{T^2(2T+3)}{3T^2+6T+2},
\]
with $\mathsf k_T,\mathsf f_T,\tau_{T-1}$ as in \Cref{sec:higher2}.  By \Cref{lem:cubic-norm}, for
$0<k\le c$ and $f\le c$ the cubic inequality $6k^2c\le f(f+k)(f+2k)$ is equivalent to
$f/c\ge Q(k/c)$.  For a compact convex $L\subseteq C$ we write $U(L)=\bigcup_{v}\conv(L\cup\{v\})$, the
union over the vertices $v$ of the polytope $C$; when $F$ has hull $C$, $F\supseteq U(K)$, since the
vertices of $C$ lie in $F$.

\subsection{Sparse polytopes}

A plane $\{\inner xu=h_L(u)\}$ supporting $L$ is \emph{strictly violated} by $v$ if $\inner
vu>h_L(u)$.  A polytope $L\subset\intr C$ is \emph{sparse} if each of its facet planes is strictly
violated by at most one vertex of $C$.

\begin{lemma}[The outer comparison]
\label{lem:outer}
Let $C\subset\R^3$ be a convex polytope and $L\subset\intr C$ a sparse convex polytope with nonempty interior, $l=\area L$.  Then
\[
  6l^2c\le\area{U(L)}\bigl(\area{U(L)}+l\bigr)\bigl(\area{U(L)}+2l\bigr),
\]
with equality if and only if the function
$h_B=2h_L+\sum_v(\inner v\cdot-h_L)_+$, the sum over the vertices of $C$, is the support function of a
translate of $(1+\area{U(L)}/l)L$.
\end{lemma}

\begin{proof}
\emph{Shrinking.}  Fix $o\in\intr L$, and for small $\eta>0$ replace each vertex $v$ of $C$ by
$v^\eta=o+(1-\eta)(v-o)$; then $L\subset\intr\conv\{v^\eta\}$.  As $\inner{v^\eta}u-h_L(u)=
(1-\eta)(\inner vu-h_L(u))-\eta(h_L(u)-\inner ou)$ and $h_L(u)>\inner ou$ for $u\ne0$, a nonnegative excess
of $v^\eta$ at $u$ implies a positive excess of $v$.  Let $u\ne0$ expose a face of $L$ of dimension
$j$.  Then $u$ is a nonnegative combination of at most $3-j$ facet normals of that face (conic
Carath\'eodory), on whose cone $h_L$ is linear, so each $v$ with positive excess at $u$ strictly violates
one of these facets.  Hence, for the shrunk points, \emph{at most $3-j$ of them have nonnegative excess
at $u$}, and $L$ is sparse for them.  The identities $L^2B=l+\area{U(L)}$ and $B^3=6c+l+\area{U(L)}$
proved below for the shrunk points pass to the limit $\eta\to0$, since $h_B$, the mixed volumes and
$\area{U(L)}$ are continuous in $\eta$; Minkowski's inequality and its equality case are then applied at
$\eta=0$.

Write $e_v=(\inner v\cdot-h_L)_+=h_{A_v}-h_L$ with $A_v=\conv(L\cup\{v\})$, $E=\sum_ve_v$,
$G=h_C-h_L=\max_ve_v$, and $B=2h_L+E$.  We use juxtaposition for mixed volumes, trilinear in
differences of support functions, $XYZ=V(X,Y,Z)=\frac13\int Z\,dS(X,Y,\cdot)$, and put
$E_2X=\sum_{v<w}V(e_v,e_w,X)$, $E_3=\sum_{u<v<w}V(e_u,e_v,e_w)$,
\[
  l=L^3,\qquad A=L^2C-l,\qquad\beta=LC^2-L^2C,\qquad\gamma=C^3-LC^2,
\]
so that $c=l+A+\beta+\gamma$.

\emph{$B$ is a support function.}  Along a line in $\R^3$, on intervals where $h_L$ is affine each
$e_v$ is the positive part of an affine function, so $B$ is convex there.  At a point $u$ where $h_L$ is
not affine, $u$ exposes an edge or a facet of $L$, so at most two $e_v$ are nonnegative at $u$; the
others vanish near $u$, and near $u$, $B$ is the sum of the convex functions $h_L+e_v=h_{A_v}$ over
these $v$ and of the remaining copies of $h_L$.  Along lines through $0$, $B(x)+B(-x)\ge0$ since
$B\ge2h_L$ and $h_L(x)+h_L(-x)\ge0$.  So $B$ is sublinear, hence a support function~\cite[Theorem~1.7.1]{Schneider},
of a body also denoted $B$, with $2L\subseteq B$.

\emph{Identities.}  (a) $L^2E=A=\area{U(L)}-l$: a point $x\in A_v\setminus L$ strictly violates a
facet plane of $L$, which $v$ then strictly violates; so $x$ lies in no other $A_w$, the sets
$A_v\setminus L$ are disjoint, and $\area{A_v\setminus L}=\frac13\sum_F\area Fe_v(u_F)=L^2e_v$, the sum over the
facets of $L$; and at facet normals at most one $e_v$ is positive, so $E=G$ there and $L^2E=L^2G=A$.
(b) $e_vA_vX=0$ for every $X$, by the face rule, since $F(A_v,u)=\{v\}$ where $e_v(u)>0$.  Hence
$E^2X=-LEX+2E_2X$ and $EE_2=-2LE_2+3E_3$.  (c) $LCE=2\beta$: at an atom $u$ of $S(L,C,\cdot)$ with
$G(u)>0$, $F(C,u)$ is spanned by the vertices attaining $h_C(u)>h_L(u)$ and has dimension at least one,
so at least two vertices have excess $G(u)$, and $F(L,u)$ has dimension at least one, so at most two have
nonnegative excess; so $E=2G$ there, and where $G=0$ also $E=0$; thus $LCE=2LCG=2\beta$.
(d) $C^2E=3\gamma$: at an atom of $S(C,C,\cdot)$ with $G>0$ the face of $C$ is two-dimensional, three
vertices attain the maximum, and at most three have nonnegative excess; so $E=3G$ there.
(e) $LB(E-G)=0$: where $E\ne G$ at least two excesses are positive, so $F(L,u)$ is a point or an edge;
at an atom of $S(L,B,\cdot)$ it is an edge, exactly two excesses, at $v,w$, are nonnegative, and near
$u$, $B=h_{A_v}+h_{A_w}$, so $F(B,u)=\{v+w\}$ is a point.
(f) $CB(E-2G)=0$: where $E\ne2G$ and $G(u)>0$, either one vertex attains $G(u)$ and $F(C,u)$ is a point,
or three excesses are positive, $F(L,u)$ is a vertex, $B$ is linear near $u$ and $F(B,u)$ is a point.
(g) $(E-G)E_2=0$: where $E\ne G$, either $F(L,u)$ is an edge $\sigma$ and exactly two excesses are
nonnegative, both positive, so the faces of $A_v,A_w$ at $u$ are points or $\sigma$ and every term of
$S(e_v,e_w,\{u\})=v(F(A_v),F(A_w))-v(F(A_v),\sigma)-v(\sigma,F(A_w))+v(\sigma,\sigma)$ cancels or vanishes;
or $F(L,u)$ is a point, at most one excess is zero, the faces of the $A_v$ at $u$ are points except
possibly one segment, and all mixed areas vanish.

From (c), (e) and $B=2L+E$: $LE^2=LEG=LCE-L^2E=2\beta-A$, while $LE^2=-A+2LE_2$; so $LE_2=\beta$.  From
(f): $2CLE+CE^2=2(2CLG+CEG)$, with $CLE=2\beta$, $CLG=\beta$, $CEG=C^2E-CLE=3\gamma-2\beta$ and
$CE^2=-CLE+2CE_2$; so $CE_2=3\gamma-\beta$.  From (g): $EE_2=GE_2=CE_2-LE_2=3\gamma-2\beta$, and then
$E_3=\gamma$.  Therefore
\[
  L^2B=2l+A=l+\area{U(L)},\qquad B^3=8l+12A+6LE^2+E^3=8l+7A+6\beta+6\gamma=6c+l+\area{U(L)} .
\]
Minkowski's first inequality $V(L,L,B)^3\ge\area L^2\area B$~\cite[Theorem~7.2.1]{Schneider}, with
equality if and only if $B$ is homothetic to $L$, gives $(l+\area U)^3\ge l^2(6c+l+\area U)$, which is
the claim since $(l+u)^3-l^2(l+u)=u(u+l)(u+2l)$; at equality $V(L,L,B)=l+\area U$ fixes the factor.
\end{proof}

\subsection{A neighbourhood of a strictly compatible box}

Let $C\subset\R^3$ be a simplicial convex polytope with $0\in\intr C$ and vertices $v_1,\ldots,v_n$, and
let $a>0$, $T=1+a$.  A \emph{mark} $\alpha=(i\mid j,m)$ is a facet $\{v_i,v_j,v_m\}$ of $C$ with a
chosen vertex $v_i$, the \emph{pivot}; let $n_\alpha$ be the linear functional with $n_\alpha(v_i)=T$ and
$n_\alpha(v_j)=n_\alpha(v_m)=1$.  The \emph{box} is $L_*=\bigcap_\alpha\{n_\alpha\le1\}$.  It is
\emph{strictly compatible} if $n_\alpha(v_l)<1$ for every mark $\alpha$ and every vertex $v_l$ not in the
facet of $\alpha$.  For a mark $\alpha$ we use the chart $\chi_\alpha(r,s)=v_i+rv_j+sv_m$,
$(r,s)\in\R^2$, and $D^0_\alpha=\lvert\det(v_i,v_j,v_m)\rvert$.  For a convex body $K$ with $0\in\intr K$,
$g_K$ is its gauge.

\begin{theorem}[The cubic inequality near a box]
\label{thm:near-box}
Let $C$ and $a>0$ be as above, with the box $L_*$ strictly compatible.  For a convex body $K$ with
$0\in\intr K$ and a mark $\alpha=(i\mid j,m)$, let $T_\alpha$ be a median, for Lebesgue measure on
$J=[\frac14,\frac34]^2$, of $(r,s)\mapsto g_K(\chi_\alpha(r,s))-r-s$; let $N_\alpha$ be the linear
functional with $N_\alpha(v_i)=T_\alpha$, $N_\alpha(v_j)=N_\alpha(v_m)=1$, and $L=L(K)=\bigcap_\alpha\{N_\alpha\le1\}$.
There are $\epsilon>0$ and $b>0$, depending on $C$ and $a$ and not explicit, such that for every convex
body $K$ with $\dH(K,L_*)<\epsilon$ (for $\epsilon$ small such $K$ contain a fixed ball about $0$ and lie in $\intr C$): $L$ is a sparse polytope in $\intr C$, and for every compact $K$-ideal $F$
with $\conv F=C$,
\[
  f-c\,Q(k/c)\ge\area{U(L)}-c\,Q(\area L/c)+b\,\area{K\triangle L}\ge b\,\area{K\triangle L}.
\]
In particular $6k^2c\le f(f+k)(f+2k)$, with equality if and only if $K=L$, $F=U(L)$ and equality holds
in \Cref{lem:outer} for $L$.  Moreover there is $\epsilon'>0$ such that for $\dH(K,L_*)<\epsilon'$ the cubic
inequality also holds for $F=U(K)$ with $k=\area{K(U(K))}$.
\end{theorem}

For the box itself $T_\alpha=T$, $L=L_*$, and in each facet cone $(L_*,U(L_*))$ is, in the coordinates
of the facet, the pair $(K_a(\max),F_a(\max))$ of \Cref{sec:higher}; equality holds for $(L_*,U(L_*))$.
The guard $K$ may have any number of facets, any symmetry or none, and no monotonicity is assumed.

\begin{remark}[Strict compatibility]
\label{rem:strict-compat}
For a tetrahedron with $0$ in its interior, the vertex $v_l$ outside a facet is $-(\mu_iv_i+\mu_jv_j+\mu_m
v_m)/\mu_l$ with all $\mu>0$, so $n_\alpha(v_l)<0$ for every $a$.  For the regular octahedron
$\conv\{\pm e_1,\pm e_2,\pm e_3\}$ the values at the outside vertices are $-T$ and $-1$.  So the box is
strictly compatible at every $a>0$ for these hulls.  For the regular icosahedron centred at $0$ the
values $n_\alpha(v_l)$ at the vertices outside a facet are $-1$, $-1-a$, $\sqrt5-2-a$, $2-\sqrt5+a$ and
$\frac12(\sqrt5-1)a+\sqrt5-2$; so strict compatibility holds exactly for $0<a<\sqrt5-1$, in particular at
$a=1$, and fails at $a=2$.  When it fails, a vertex of $C$ outside a facet lies on or beyond the corresponding facet plane of $L_*$, and
both the description of the caps used below and \Cref{lem:outer} lose their hypothesis.  These values
are computed exactly by the ancillary script \texttt{structure\_checks.py}.
\end{remark}

We prove \Cref{thm:near-box} in steps.  Write $W(r,s)=(T+r+s)^{-4}$, $Z(s)=\frac13(T+1+s)^{-3}$ and
$\mathcal R=\mathcal R(T)$.

\begin{lemma}[The unit square]
\label{lem:unit-square}
Let $T\ge1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $\mathcal R\int_{[0,1]^2}W=2\int_0^1Z$.
  \item $\mathcal R\int_0^1W(r,s)\,dr-Z(s)\ge\frac13(T+s+1)^{-3}\,\frac{\mathsf P(T)}{(3T^2+6T+2)(T+1)^3}$
        for $0\le s\le1$, where $\mathsf P(T)=3T^5+12T^4+12T^3-6T^2-12T-2\ge7$.
  \item For $0<\delta<1$, $\mathcal R\int_{[0,\delta]^2}W<2\int_0^\delta Z$.
  \item $W=\int_0^\infty\frac{x^3}6e^{-Tx}e^{-rx}e^{-sx}\,dx$ is a positive semidefinite kernel, and
        $W(r,s)/(Z(r)Z(s))$ is strictly decreasing in each variable on $[0,1]^2$.
  \item For measurable $A,B\subseteq[0,1]$ with $m_A=\int_AZ$, $m_B=\int_BZ$,
        \[
          \int_AZ+\int_BZ-\mathcal R\int_{A\times B}W\ge\gamma(m_A,m_B)=m_A+m_B-\sqrt{\phi(m_A)\phi(m_B)},
        \]
        where $\phi(m)=\mathcal R\int_{[0,\delta_m]^2}W$ with $\int_0^{\delta_m}Z=m$.  The function $\gamma$ is
        continuous and nonnegative on $[0,\mathfrak M]^2$, $\mathfrak M=\int_0^1Z$, and vanishes only at
        $(0,0)$ and $(\mathfrak M,\mathfrak M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\int_{[0,1]^2}W=\frac16(T^{-2}-2(T+1)^{-2}+(T+2)^{-2})=\frac{3T^2+6T+2}{3T^2(T+1)^2(T+2)^2}$ and
$2\int_0^1Z=\frac{2T+3}{3(T+1)^2(T+2)^2}$; their ratio is $\mathcal R$.
(2) $\int_0^1W\,dr=\frac13((T+s)^{-3}-(T+s+1)^{-3})$, so the left side is
$\frac13(T+s+1)^{-3}[\mathcal R((1+\frac1{T+s})^3-1)-1]$, which decreases in $s$; at $s=1$ the bracket is
$\mathsf P(T)/((3T^2+6T+2)(T+1)^3)$, and $\mathsf P(1)=7$, $\mathsf P'>0$ on $[1,\infty)$.
(3) By symmetry $\int_{[0,1]^2\setminus[0,\delta]^2}W=2\int_\delta^1\int_0^rW\,ds\,dr=\frac23\int_\delta^1
((T+r)^{-3}-(T+2r)^{-3})dr$, so by (1) the claim is $\Phi(\delta)>0$, where
$\Phi(\delta)=\mathcal R\int_\delta^1((T+r)^{-3}-(T+2r)^{-3})dr-\int_\delta^1(T+1+r)^{-3}dr$.  Now
$\Phi(0)=\Phi(1)=0$ and $\Phi'(\delta)=(T+1+\delta)^{-3}(1-\psi(\delta))$ with
$\psi(r)=\mathcal R[(\frac{T+1+r}{T+r})^3-(\frac{T+1+r}{T+2r})^3]$.  We have $\psi(0)=0$, $\psi(1)>1$ by (2),
and $\psi'(r)=3\mathcal R(T+1+r)^2[(T+2)(T+2r)^{-4}-(T+r)^{-4}]$ has the sign of the affine function
$(T+2)^{1/4}(T+r)-(T+2r)$, positive at $r=0$; so $\psi$ increases and then possibly decreases on
$[0,1]$, $\psi-1$ has exactly one zero in $(0,1)$, $\Phi$ increases and then decreases, and $\Phi>0$ on
$(0,1)$.
(4) $\int_0^\infty x^3e^{-\lambda x}dx=6\lambda^{-4}$, and a positive mixture of the kernels
$e^{-rx}e^{-sx}$ is positive semidefinite.  $\partial_r\log(W/(Z(r)Z(s)))=-4/(T+r+s)+3/(T+1+r)<0$ because
$3s<T+4+r$.
(5) By (4) and the Cauchy--Schwarz inequality, $\int_{A\times B}W\le(\int_{A\times A}W\int_{B\times
B}W)^{1/2}$.  Writing $W=Z\otimes Z\cdot\omega$ with $\omega$ decreasing in each variable, replacing $A$ by
the initial interval $[0,\delta_{m_A}]$ of the same $Z$-mass, first in one variable and then in the other,
does not decrease $\int_{A\times A}W$ (bathtub principle), so $\mathcal R\int_{A\times A}W\le\phi(m_A)$.
By (3), $\phi(m)<2m$ for $0<m<\mathfrak M$, and $\phi(\mathfrak M)=2\mathfrak M$ by (1).  If $\gamma=0$, then
$m_A+m_B=\sqrt{\phi_A\phi_B}\le\frac12(\phi_A+\phi_B)\le m_A+m_B$, so $\phi_A=2m_A$, $\phi_B=2m_B$ and
$\phi_A=\phi_B$, that is, $m_A=m_B\in\{0,\mathfrak M\}$.
\end{proof}

At $T=1$ the bracket in (2) equals $\frac7{88}$.

\begin{proof}[Proof of \Cref{thm:near-box}]
\emph{Step 1: the box.}  Let $x\ne0$ lie in the cone over the facet $t$ of $C$, $x=\sum_{k\in t}y_kv_k$,
$y\ge0$, $\sigma=\sum y_k$.  For a mark $\beta$, $n_\beta(v_k)$ is $T$ at its pivot, $1$ at its other two
vertices and less than $1$ elsewhere, so $n_\beta(x)\le\sigma+a\max_ky_k$, with equality if and only if all
$k$ with $y_k>0$ lie in the facet of $\beta$ and the pivot of $\beta$ has the largest $y_k$.  Hence
$g_{L_*}=\max_\beta n_\beta$ is $\sigma+a\max y$ on each cone, $L_*$ is convex, and on the chart of
$\alpha$ the set where $n_\alpha=g_{L_*}$ is exactly $[0,1]^2$, where $g_{L_*}(\chi_\alpha(r,s))=T+r+s$.  For
$0<r<1$: if $0<s<1$ only $\alpha$ attains $g_{L_*}$ at $\chi_\alpha(r,s)$; if $s=0$, only $\alpha$ and the mark
$(i\mid j,m')$ of the other facet through $v_iv_j$; if $s=1$, only $\alpha$ and $(m\mid i,j)$.  Moreover
$g_{L_*}>\sigma=g_C$ off $0$, so $L_*\subset\intr C$.

\emph{Step 2: the moving planes.}  If $K\to L_*$ in the Hausdorff metric, then $g_K\to g_{L_*}$ uniformly
on bounded sets, as $L_*$ contains a ball about $0$, and $T_\alpha\to T$, because $g_{L_*}(\chi_\alpha(r,s))-r-s=T$
on $J$.  So for $K$ close to $L_*$: $N_\beta(v)>1$ exactly for the pivot of $\beta$, $N_\beta(v)=1$ exactly
for its other two vertices, and $N_\beta(v)<1$ otherwise; $g_L\ge\max_\beta N_\beta>\sigma$ on the cone of the facet of $\alpha$ off $0$, the maximum over the three marks of the facet, since $N_\beta(x)=\sigma+(T_\beta-1)y_{\mathrm{piv}(\beta)}$ there; so $L\subset\intr C$; $L$ is sparse.  Let $D_\alpha=\{(r,s):N_\alpha(\chi_\alpha(r,s))\ge
N_\beta(\chi_\alpha(r,s))\ \forall\beta\}$, a convex polygon whose points correspond to the rays through the
facet $F_\alpha(L)$ of $L$ on $\{N_\alpha=1\}$, where $g_L(\chi_\alpha(r,s))=T_\alpha+r+s$.  By Step 1 and
compactness, $D_\alpha$ lies in any given neighbourhood of $[0,1]^2$ and contains any given compact subset
of $(0,1)^2$ once $K$ is close enough; in particular $F_\alpha(L)$ is a facet and $J\subset D_\alpha$.

\emph{Step 3: the fibre property.}  For every $\delta\in(0,\frac12)$, if $K$ is close enough to $L_*$, every
nonempty horizontal fibre $\{r:(r,s)\in D_\alpha\}$ contains $[\delta,1-\delta]$, and likewise every nonempty
vertical fibre.  Otherwise there are $K_n\to L_*$, a fixed $\alpha$ and $\beta$, heights $s_n$ and
$r_n\in[\delta,1-\delta]$ with $N_\beta>N_\alpha$ at $\chi_\alpha(r_n,s_n)$, and $(r'_n,s_n)\in D_\alpha$.  In the limit
$(r^*,s^*)$, $r^*\in[\delta,1-\delta]$, $s^*\in[0,1]$, and $n_\beta\ge n_\alpha=g_{L_*}$ there, so $\beta$ ties with $\alpha$
at $\chi_\alpha(r^*,s^*)$.  By Step 1, $s^*\in\{0,1\}$ and $\beta$ is $(i\mid j,m')$ or $(m\mid i,j)$.  In both cases
$v_j$ is a non-pivot vertex of $\beta$ and of $\alpha$, so $N_\alpha-N_\beta$ at $\chi_\alpha(r,s)$ is
$(T_\alpha-T_\beta)+s(1-N_\beta(v_m))$, respectively $(T_\alpha-1)+s(1-T_\beta)$, independent of $r$; it is
negative at $(r_n,s_n)$ and nonnegative at $(r'_n,s_n)$, a contradiction.  (The fibres are not claimed to
contain $[0,1]$: other planes with pivot $v_i$ or $v_j$ cut the corners of $D_\alpha$ by amounts that tend
to zero.)

\emph{Step 4: the caps.}  (a) If $K$ is close to $L_*$, no point of $\partial L$ lies on two facet planes
$N_\beta=1$, $N_\gamma=1$ with $N_\beta(v)>1>N_\gamma(v)$ for a vertex $v$ of $C$.  For $L_*$: a point $x$ on the
facets of $\beta$ and $\gamma$ has, by Step 1, its support in both facets; $v$ is the pivot of $\beta$ and has the
largest coordinate, so $v$ lies in the facet of $\gamma$ and $n_\gamma(v)\ge1$.  So the corresponding facets of
$L_*$ are disjoint, and by Step 2 (the classes of $N_\beta(v)$ are those of $n_\beta(v)$, and limits of
points of $F_\beta(L)$ lie in $F_\beta(L_*)$) so are those of $L$ for the finitely many such pairs.
(b) For a vertex $v$, $\conv(L\cup\{v\})=\bigcap\{N_\beta\le1:N_\beta(v)\le1\}$.  Indeed a facet of
$\conv(L\cup\{v\})$ not through $v$ is a facet of $L$ not violated by $v$; a facet through $v$ has an
outer normal $w=\sum\lambda_\beta N_\beta$, $\lambda_\beta\ge0$, over facets of $L$ containing a face $F(L,w)$, with
$\sum\lambda_\beta(N_\beta(v)-1)=\inner wv-h_L(w)=0$, so by (a) every $\lambda_\beta>0$ has $N_\beta(v)=1$.  Two such
planes, or three, would force $v$ onto a line through an edge or onto a vertex of $L$, and the face
would not be two-dimensional; so the facet is $\conv(F_\beta(L)\cup\{v\})$ for one $\beta$ with
$N_\beta(v)=1$.
(c) Let $U=U(L)$; it is star-shaped about $0\in\intr L$.  A point of $U\setminus L$ strictly violates a
facet plane of $L$ and lies only in the cap of the unique violator.  A point of $\partial U\cap\partial L$ is
not in the relative interior of a facet of $L$, which the cap of its violator covers from outside; so
up to a null set of directions $\partial U$ is the union of the sets $\conv(F_\beta(L)\cup\{v\})\setminus
F_\beta(L)$ over the marks $\beta$ and the two non-pivot vertices $v$ of $\beta$; and each such point is on
$\partial U$, since it lies in only one cap, on a supporting plane of it.  In the chart of $\beta=(i\mid j,m)$
these sets are the \emph{tails} $H_\beta=\{(r,s):s\in\pi_s(D_\beta),\ r>r_{\max}(s)\}$ (towards $v_j$, along
which $s$ is constant) and $V_\beta=\{(r,s):r\in\pi_r(D_\beta),\ s>s_{\max}(r)\}$ (towards $v_m$), where
$r_{\max}(s)=\max\{r:(r,s)\in D_\beta\}$; there $g_U=T_\beta+r+s$.  Up to null sets, the tails of all marks
partition the directions, and so do the domains $D_\beta$.
(d) In the radial volume formula, the cone of directions $\chi_\beta(\Omega)$ of a set $\Omega\subseteq\R^2$ carries
the volume $\frac13D^0_\beta\int_\Omega g(\chi_\beta)^{-3}$ of a star body with gauge $g$.

\emph{Step 5: comparison.}  On $D_\alpha$ put $e=g_K(\chi_\alpha)-N_\alpha(\chi_\alpha)$, a convex function, and
$u(s)=\min_re(r,s)$, $v(r)=\min_se(r,s)$ over the fibres; by the choice of $T_\alpha$, $\area{\{e<0\}\cap J}
\le\frac12\area J\le\area{\{e\le0\}\cap J}$.  On the tail $H_\alpha$ at height $s$, let $r_0$ attain $u(s)$; the
segment from the boundary point $x_0=\chi_\alpha(r_0,s)/g_K(\chi_\alpha(r_0,s))$ of $K$ to $v_j\in F$ runs in the
directions $\chi_\alpha(r,s)$, $r\ge r_0$, and gives $g_{U(K)}(\chi_\alpha(r,s))\le g_K(\chi_\alpha(r_0,s))+r-r_0=
T_\alpha+r+s+u(s)$, also when $u(s)<0$; similarly on $V_\alpha$.  Since $\varphi(x)=g^{-3}-(g+x)^{-3}$ is concave
in $x$ with $\varphi'(0)=3g^{-4}$, Step 4 gives
\[
  \area U-\area{U(K)}\le\sum_\alpha D^0_\alpha\Bigl(\int Z_{\alpha,1}u+\int Z_{\alpha,2}v\Bigr),\qquad
  Z_{\alpha,1}(s)=\tfrac13(T_\alpha+r_{\max}(s)+s)^{-3},
\]
and similarly $Z_{\alpha,2}$; and, with $W_\alpha=(T_\alpha+r+s)^{-4}$ and a Taylor expansion,
$\area L-k\ge\sum_\alpha D^0_\alpha(\int_{D_\alpha}W_\alpha e-C_1\lVert e\rVert_\infty\int_{D_\alpha}\lvert e\rvert)$ and
$\area{K\triangle L}\le C_2\sum_\alpha D^0_\alpha\int_{D_\alpha}\lvert e\rvert$, with $C_1,C_2$ depending on $C,a$.  As
$f\ge\area{U(K)}$, with $\mathcal R_L=Q'(\area L/c)$,
\begin{equation}
  \mathcal R_L(\area L-k)-(\area U-f)\ge\sum_\alpha D^0_\alpha\Bigl(\mathcal R_L\int_{D_\alpha}W_\alpha e-\int
  Z_{\alpha,1}u-\int Z_{\alpha,2}v-\mathcal R_LC_1\lVert e\rVert_\infty\int_{D_\alpha}\lvert e\rvert\Bigr).
  \label{eq:nb-conv}
\end{equation}

\emph{Step 6: the projection inequality.}  We claim that there are $\xi>0$ and $\epsilon_1>0$ such that for
$\dH(K,L_*)<\epsilon_1$ and every mark,
\begin{equation}
  \mathcal R_L\int_{D_\alpha}W_\alpha e-\int Z_{\alpha,1}u-\int Z_{\alpha,2}v\ge\xi\int_{D_\alpha}\lvert e\rvert .
  \label{eq:nb-proj}
\end{equation}
For a convex $S\subseteq D_\alpha$ with projections $\pi_s(S)$, $\pi_r(S)$ (intervals) let
$\mathcal H(S)=\int_{\pi_s(S)}Z_{\alpha,1}+\int_{\pi_r(S)}Z_{\alpha,2}-\mathcal R_L\int_SW_\alpha$.  The sublevel sets of $e$
are convex, their projections are the sublevel sets of $u$ and $v$, and the layer-cake formula gives
\[
  \mathcal R_L\int W_\alpha e-\int Z_{\alpha,1}u-\int Z_{\alpha,2}v=\int_{-\infty}^0\mathcal H(\{e<z\})\,dz+\int_0^\infty
  \bigl(\mathcal H(\{e\le z\})-\mathcal H(D_\alpha)\bigr)dz,
\]
\[
  \int\lvert e\rvert=\int_{-\infty}^0\area{\{e<z\}}\,dz+\int_0^\infty\area{D_\alpha\setminus\{e\le z\}}\,dz .
\]
For $z<0$, $\area{D_\alpha\setminus\{e<z\}}\ge\frac12\area J$, and for $z>0$, $\area{\{e\le z\}}\ge\frac12\area J$.  So
\eqref{eq:nb-proj} follows from: for convex $S\subseteq D_\alpha$,
\begin{equation}
  \mathcal H(S)\ge\xi\area S\ \text{ if }\area{D_\alpha\setminus S}\ge\tfrac12\area J,\qquad
  \mathcal H(S)-\mathcal H(D_\alpha)\ge\xi\area{D_\alpha\setminus S}\ \text{ if }\area S\ge\tfrac12\area J.
  \label{eq:nb-H}
\end{equation}
Suppose \eqref{eq:nb-H} fails along $K_n\to L_*$ with $\xi_n\to0$, a fixed mark, and convex sets $S_n$.  By
Steps 2--3 the densities are bounded above and below uniformly, $W_\alpha\to W$ and $Z_{\alpha,i}\to Z$
uniformly on the relevant sets (as $r_{\max}\to1$ uniformly), $\mathcal R_L\to\mathcal R$, the projections of
$D_\alpha$ converge to $[0,1]$, and $\mathcal H(D_\alpha)\to\mathcal H([0,1]^2)=0$ by \Cref{lem:unit-square}(1).  Write
$\ell_1,\ell_2$ for the lengths of $\pi_s(D_\alpha)\setminus\pi_s(S_n)$ and $\pi_r(D_\alpha)\setminus\pi_r(S_n)$.
\begin{itemize}[leftmargin=2em]
  \item If $\area{S_n}\to0$ in the first case: $S_n\subseteq\pi_r(S_n)\times\pi_s(S_n)$, so the projection
        lengths add up to at least $2\area{S_n}^{1/2}$, and $\mathcal H(S_n)\ge c_0\area{S_n}^{1/2}-C\area{S_n}$,
        which exceeds $\xi_n\area{S_n}$ for large $n$.
  \item If $\area{D_\alpha\setminus S_n}\to0$ in the second case: each omitted height carries a whole fibre of
        length at least $\frac12$ inside $D_\alpha\setminus S_n$, by Step 3, so $\ell_1,\ell_2\to0$.  By
        \Cref{lem:unit-square}(2) and the uniform convergence of the fibres to $[0,1]$, $\mathcal
        R_L\int_{\rm fibre}W_\alpha\ge Z_{\alpha,i}+\kappa$ on these strips for a fixed $\kappa>0$; the two strips
        overlap in area at most $\ell_1\ell_2$; so $\mathcal H(S_n)-\mathcal H(D_\alpha)=\mathcal R_L\int_{D_\alpha\setminus
        S_n}W_\alpha-\int Z_{\alpha,1}-\int Z_{\alpha,2}$ (the last two over the omitted projections) is at least
        $\kappa(\ell_1+\ell_2)-C\ell_1\ell_2+c_0\area{\rm rest}$, which exceeds $\xi_n\area{D_\alpha\setminus S_n}$ for large $n$.
  \item Otherwise $\area{S_n}$ and $\area{D_\alpha\setminus S_n}$ stay bounded below.  Let $A_n,B_n$ be the
        projections intersected with $[0,1]$, and pass to a subsequence with $\int_{A_n}Z\to m_A$,
        $\int_{B_n}Z\to m_B$.  Since $S_n\subseteq\pi_r(S_n)\times\pi_s(S_n)$ and the parts outside $[0,1]$ have
        length $o(1)$, $\mathcal H(S_n)\ge\int_{A_n}Z+\int_{B_n}Z-\mathcal R\int_{B_n\times A_n}W-o(1)\ge
        \gamma(m_A,m_B)-o(1)$ by \Cref{lem:unit-square}(5).  If $(m_A,m_B)\ne(0,0),(\mathfrak M,\mathfrak M)$, this is
        bounded below, and so is $\mathcal H(S_n)-\mathcal H(D_\alpha)$.  The limit $(0,0)$ is impossible, as it
        would force $\area{S_n}\to0$.  At $(\mathfrak M,\mathfrak M)$, $\ell_1,\ell_2\to0$, and $\mathcal H(S_n)-\mathcal
        H(D_\alpha)\ge\mathcal R_L\int_{D_\alpha\setminus S_n}W_\alpha-o(1)$ is bounded below, and so is $\mathcal H(S_n)$.
\end{itemize}
In each case \eqref{eq:nb-H} holds for large $n$, a contradiction.

\emph{Step 7: conclusion.}  By \eqref{eq:nb-conv}, \eqref{eq:nb-proj} and $\lVert e\rVert_\infty\to0$, for $K$ close
to $L_*$, $\mathcal R_L(\area L-k)-(\area U-f)\ge\frac\xi2\min_\alpha D^0_\alpha\sum_\alpha\int\lvert e\rvert\ge
b\,\area{K\triangle L}$.  As $Q$ is concave, $cQ(k/c)\le cQ(\area L/c)-\mathcal R_L(\area L-k)$, which gives the
displayed inequality; its middle term is nonnegative by \Cref{lem:outer}, as $\area U\le c$.  At equality
in the cubic inequality, $\area{K\triangle L}=0$, so $K=L$; $f=\area{U(L)}$, so $F=U(L)$, a $K$-ideal containing
a compact set of the same volume being equal to it; and equality holds in \Cref{lem:outer}.  The converse
is clear.

For the kernel: let $K_n\to L_*$ and $K'_n=K(U(K_n))\supseteq K_n$.  Any Hausdorff limit $K'$ of the $K'_n$
contains $L_*$ and sees every point of $U(L_*)$, the limit of the $U(K_n)$, by passing to limits of
segments.  A point $p$ seeing $U(L_*)$ satisfies every $n_\alpha\le1$: near the non-pivot vertex $v_j$ of $\alpha$
only the cap of $v_j$ occurs, as $v_j$ is a vertex of $C$ not in any other cap, and that cap lies in
$\{n_\alpha\le1\}$, while $n_\alpha(v_j)=1$; so $[p,v_j]\subseteq\{n_\alpha\le1\}$ near $v_j$, which forces $n_\alpha(p)\le1$.  So
$K'=L_*$, $K'_n\to L_*$, and for large $n$ the first part applies to the guard $K'_n$ and the
$K'_n$-ideal $U(K_n)=U(K'_n)$, whose hull is $C$.
\end{proof}

\begin{remark}[Where the dimension is used]
\label{rem:dim-three}
The dimension three enters the proof at one place, the second case of Step 6.  In a two-dimensional
chart a thin strip of $D_\alpha$ omitted by one projection is a union of fibres in one direction only, so
only one of the two terms $\int Z_{\alpha,1}$, $\int Z_{\alpha,2}$ is charged against it, and
\Cref{lem:unit-square}(2) pays for it.  For the analogous construction in $\R^4$ the charts have three
coordinates, $W_4=(T+r+s+w)^{-5}$, the tails carry $Z_4=\frac14(T+1+s+w)^{-4}$, and $\mathcal R_4$ is the slope
of the four-dimensional box curve $T\mapsto(24/(T(T+1)(T+2)(T+3)),24/((T+1)(T+2)(T+3)))$; a slab
$\{r>1-\eta\}$ is a union of fibres in two directions and two terms are charged.  The corresponding quantity
$\mathcal R_4\int_{[0,1]^2}W_4(1,s,w)\,ds\,dw-2\int_0^1Z_4(1,w)\,dw$ is negative for $T$ near $1$, for instance at
$T=\frac54$ (exact value in the ancillary script \texttt{structure\_checks.py}), so this step does not
extend.  This agrees with the failure of the rising factorial in $\R^4$ (\Cref{thm:RF}).
\end{remark}

\subsection{A minimizing guard}

For a convex polytope $C\subset\R^3$ let $\mathcal K_C$ be the set of compact convex subsets of $C$, with the
Hausdorff metric, lower-dimensional sets included, and for $K\in\mathcal K_C$
\[
  \mathcal D_C(K)=\area{U(K)}-c\,Q(\area K/c) .
\]

\begin{theorem}[The contact theorem]
\label{thm:contact}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $\mathcal D_C$ is continuous on the compact space $\mathcal K_C$.  A full-dimensional local minimizer $K$ of
        $\mathcal D_C$ is the kernel of $U(K)$.  If $6k^2c'>f(f+k)(f+2k)$ for some convex body $K_0\subset\R^3$
        and compact $K_0$-ideal $F$ with hull of volume $c'$, then there is a convex polytope $C$, the
        convex hull of finitely many points of $F$, with $\min\mathcal D_C<0$, and every minimizer is
        full-dimensional.
  \item Let $K\in\mathcal K_C$ be full-dimensional and a local minimizer of $\mathcal D_C$, and let $v$ be a vertex
        of $C$ not in $K$.  There is $\rho_v>1$ such that for every plane $H$ through $v$ supporting $K$,
        with $E=H\cap K$,
        \[
          (E-v)\cap\rho_v(E-v)\ne\emptyset .
        \]
  \item In the situation of \textup{(2)}, $K=\lambda_v\conv(K\cup\{v\})+L_v$ for some $\lambda_v\in(0,1)$ and a
        compact convex set $L_v$; and $K=L_0+\sum_v\lambda'_v\conv(K\cup\{v\})$ with all $\lambda'_v>0$ and a
        compact convex $L_0$, the sum over the vertices of $C$ not in $K$.
  \item For a polytope $K$ and a point $v\notin K$, the conclusion of \textup{(2)} holds at $v$ for some
        $\rho_v>1$ if and only if no vertex of $K$ lies on two facets of $K$ whose planes have $v$ strictly
        beyond one and strictly inside the other.
\end{enumerate}
\end{theorem}

At a minimizer with $\mathcal D_C<0$ the cubic inequality fails for $(K,U(K))$, and by (2) and (4) a polyhedral minimizer has no vertex with an incident pair of facet planes of opposite strict signs at an
exterior vertex of $C$.

\begin{proof}
(1) $\mathcal K_C$ is compact by the Blaschke selection theorem~\cite[Theorem~1.8.7]{Schneider}, and
$K\mapsto\area K$ is continuous on it~\cite[Theorem~1.8.20]{Schneider}; $Q$ is continuous on $[0,1]$ with
$Q(0)=0$, as $\mathsf f_T\to0$ for $T\to\infty$.  For the union, let $K_n\to K$, $A^n_v=\conv(K_n\cup\{v\})\to
A_v=\conv(K\cup\{v\})$ ($K\mapsto\conv(K\cup\{v\})$ is $1$-Lipschitz in the Hausdorff metric), and $\varepsilon>0$; for large $n$,
$A^n_v\subseteq A_v+\varepsilon\mathbb B$ and $A_v\subseteq A^n_v+\varepsilon\mathbb B$, $\mathbb B$ the unit ball.  So
$\bigcup_vA^n_v\subseteq(\bigcup_vA_v)+\varepsilon\mathbb B$, whose volume tends to $\area{\bigcup_vA_v}$ as $\varepsilon\to0$
by compactness; and $\area{\bigcup_vA_v}\le\area{\bigcup_v(A^n_v+\varepsilon\mathbb B)}\le\area{\bigcup_vA^n_v}+\sum_v(\area{A^n_v+
\varepsilon\mathbb B}-\area{A^n_v})$, where by the Steiner formula~\cite[(4.1)]{Schneider} each difference is at most
$\varepsilon S(C)+\varepsilon^2M(C)+\frac43\pi\varepsilon^3$, with $S$ and $M$ the surface area and the integral of mean
curvature, monotone under inclusion.  So $\area{U(K_n)}\to\area{U(K)}$.
If $K$ is a full-dimensional local minimizer and $K'=K(U(K))\supseteq K$, then $K'$ is compact and convex
(the proof in \Cref{sec:mj-limit}), $\conv(K'\cup\{v\})\subseteq U(K)$ as $K'$ sees $v$, so $U(K_\mu)=U(K)$ for
$K_\mu=(1-\mu)K+\mu K'$, $0\le\mu\le1$, which lies between $K$ and $K'$; if $K'\ne K$, $\area{K_\mu}>\area K$ for
$\mu>0$, $\mathcal D_C(K_\mu)<\mathcal D_C(K)$ and $K_\mu\to K$, a contradiction.
For the last part, let $X_n\subset F$ be finite with $C_n=\conv X_n\to\conv F$, and $p\in\intr K_0$.  For
$\lambda<1$, $p+\lambda(K_0-p)$ is a compact subset of $\intr\conv F$, hence of $C_n$ for large $n$; choose
$\lambda_n\to1$ accordingly and $K_n=p+\lambda_n(K_0-p)\subseteq K_0$.  Then $U_{C_n}(K_n)\subseteq F$, so, with
$c_n=\area{C_n}$, $\area{U_{C_n}(K_n)}/c_n\le f/c_n\to f/c'<Q(k/c')=\lim Q(\area{K_n}/c_n)$, and $\mathcal
D_{C_n}(K_n)<0$ for large $n$.  A minimizer exists by continuity, and a lower-dimensional $K$ has $\mathcal
D_C(K)=\area{U(K)}\ge0$.

(2) Let $m=\operatorname{dist}(v,K)>0$ and $M=\max_{x\in K}\lvert x-v\rvert$.  Since $v$ is an extreme point of $C$
not in $K$, $v$ lies in no cap $\conv(K\cup\{w\})$, $w\ne v$; choose $0<t_0<\frac12$ such that $v+t(K-v)$ misses
all these caps for $0\le t\le2t_0$.  Let $M_0$ bound $Q'$ near $\area K/c$, let $\theta=m/(4M)$, let $N$ be an
integer with $N>M_0/(t_0^3\theta^3)+1$, and $\rho_v=2^{1/(N-1)}$; none of these depends on $H$.  Let $H$ be a
plane through $v$ supporting $K$, $d$ the signed distance to $H$, nonnegative on $K$, $K_\varepsilon=\{x\in
K:d(x)\ge\varepsilon\}$ and $V_\varepsilon=\area{\{x\in K:d(x)\le\varepsilon\}}>0$.  As $K_\varepsilon\to K$, local minimality and the mean
value theorem give, for small $\varepsilon$,
\[
  \area{U(K)\setminus U(K_\varepsilon)}\le M_0V_\varepsilon .
\]
For $t_0\le t\le2t_0$ let $W_t=v+t(\{x\in K:d(x)\le\theta\varepsilon\}-v)\subseteq\conv(K\cup\{v\})$.  It misses the caps of
$K_\varepsilon$ from the other vertices by the choice of $t_0$.  It misses $\conv(K_\varepsilon\cup\{v\})$: a point
$v+\tau(y-v)$ with $y\in K_\varepsilon$ at distance at least $t_0m$ from $v$ has $\tau\ge t_0m/M$, hence $d\ge t_0m\varepsilon/M$,
while points of $W_t$ have $d\le2t_0\theta\varepsilon=t_0m\varepsilon/(2M)$.  So $W_t\subseteq U(K)\setminus U(K_\varepsilon)$.  Contracting
$\{d\le\varepsilon\}\cap K$ by the factor $\theta$ about a point of $E$ maps it into $\{d\le\theta\varepsilon\}\cap K$, so $\area{W_t}\ge
t_0^3\theta^3V_\varepsilon$.  Suppose $(E-v)\cap\rho_v(E-v)=\emptyset$.  Strict separation of these compact convex sets
gives a linear $\ell$ with, after a change of sign, $\max_{E-v}\ell<\rho_v\min_{E-v}\ell$; this forces
$\min_{E-v}\ell>0$.  As the layers $\{d\le\theta\varepsilon\}\cap K$ converge to $E$, for small $\varepsilon$ the values of $\ell$ on
them minus $v$ lie in an interval $[\alpha',\beta']$ with $0<\alpha'$, $\beta'<\rho_v\alpha'$.  Then the values of $\ell$ on
$W_t-v$ lie in $[t\alpha',t\beta']$, so the $N$ sets $W_{t_0\rho_v^j}$, $0\le j<N$, are pairwise disjoint, and their
total volume exceeds $M_0V_\varepsilon$, a contradiction.

(3) Translate $v$ to $0$ and let $h=h_K$; the cap has support $h_+$.  Let $\lambda=1-\rho_v^{-1}$; we show that
$\varphi=h-\lambda h_+$ is convex on every line $x+\R y$.  Where $h\ne0$, $\varphi$ is $h$ or $(1-\lambda)h$.  At a zero
$x\ne0$ of $h$, the plane $\{\inner\cdot x=0\}$ passes through $v$ and supports $K$ with face $E$, and the
one-sided derivatives of $h$ along $y$ are $b_-=\min_E\inner\cdot y\le b_+=\max_E\inner\cdot y$.  By (2) there are
$p,q\in E$ with $p=\rho_vq$.  If $b_->0$, convexity across $x$ requires $b_-\le(1-\lambda)b_+$, and
$b_+\ge\inner py=\rho_v\inner qy\ge\rho_vb_-$; if $b_+<0$ it requires $(1-\lambda)b_-\le b_+$, and $b_-\le\inner py=\rho_v
\inner qy\le\rho_vb_+$; if $b_-\le0\le b_+$, $h\ge0$ near $x$ on the line and $\varphi=(1-\lambda)h$ there.  On lines
through $0$ the same argument applies at $0$, whose face is all of $K$, containing $E$ for any supporting
plane through $v$.  So $\varphi$ is sublinear, hence the support function of a compact convex set $L'$, and
$K=\lambda\conv(K\cup\{v\})+L'$ after translating back, with $L_v=L'+(1-\lambda)v$.  Averaging these identities over the
$N$ vertices $v$ of $C$ not in $K$ gives the simultaneous form with $\lambda'_v=\lambda_v/N$.

(4) For a facet $F$ of $K$ containing a vertex $w$, the excess of $v$ is $\inner{n_F}{v-w}$.  If $w$ has
incident facets with excesses of both strict signs, the linear function $\inner\cdot{v-w}$ vanishes at some
$x$ in the interior of the normal cone of $w$; the plane through $v$ with normal $x$ supports $K$ with $E=\{w\}$,
and $(E-v)\cap\rho(E-v)=\emptyset$ for every $\rho>1$.  Conversely, if there is no such vertex, let $H$ support $K$ at
$E$ and pass through $v$, with normal $x$ in the relative interior of the normal cone of $E$, so that
$x=\sum\mu_Fn_F$ with all $\mu_F>0$ over the facets $F\supseteq E$.  These excesses are excesses at a vertex of $E$,
so they have one weak sign, and their weighted sum is $\inner xv-h_K(x)=0$; so all vanish, and $v\in\aff
E$.  As $v\notin K$, $E$ is not a vertex; the line through $v$ and a relative interior point of $E$ meets $E$ in
a segment $[q,p]$ not containing $v$, with $p-v=\rho_E(q-v)$, $\rho_E>1$.  The finitely many faces give
$\rho_v=\min\rho_E>1$, and every $1<\rho\le\rho_E$ works for $E$.
\end{proof}

\section{Cuts on \texorpdfstring{$q$}{q} coordinates}
\label{sec:qset}

We return to the deleted moments of \Cref{sec:dm} with one deletion: $X=(X_1,\ldots,X_d)$ has independent
standard exponential coordinates with order statistics $X_{(1)}\ge\cdots\ge X_{(d)}$, and for a nonzero
continuous, nonnegative, positively homogeneous $h$ on $\R^d_{\ge0}$, $\Dop h(x)=\min_i\inf_{0\le\tau\le
x_i}h(x-\tau e_i)$ and $\mathsf R_r(h)=\E(\Dop h(X))^r/\E h(X)^r$.  For the maximum coordinate
$M(x)=\max_ix_i$, $\Dop M(X)=X_{(2)}$.  For $1\le q\le d-1$ and $r>0$ put
\[
  U^{(q)}_l=\int_0^\infty x^{r+q-1}e^{-lx}(1-e^{-x})^{d-l}\,dx,\qquad
  e_q=e_q(d,r)=(d-q)\frac{U^{(q)}_{q+1}}{U^{(q)}_q};
\]
the density of $X_{(j)}$ is $\frac{d!}{(j-1)!(d-j)!}e^{-jx}(1-e^{-x})^{d-j}$, so
$e_1=\E X_{(2)}^r/\E X_{(1)}^r=\mathsf R_r(M)$.  For a set $E$ of $q$ coordinates and $0<\varepsilon<1$ let
\[
  h_\varepsilon(x)=\max\Bigl(M(x),\frac1{q-\varepsilon}\sum_{i\in E}x_i\Bigr),
\]
a continuous, convex, positively homogeneous function with $h_\varepsilon\ge M$, equal to $M$ outside a thin
cone around the diagonal of the coordinates in $E$.

\begin{theorem}[Cuts on $q$ coordinates]
\label{thm:qset}
Let $d\ge3$, $2\le q\le d-1$ and $r>0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item As $\varepsilon\downarrow0$,
        \[
          \E h_\varepsilon(X)^r-\E X_{(1)}^r=\frac{r\varepsilon^q}{q!}U^{(q)}_q(1+O(\varepsilon)),\qquad
          \E(\Dop h_\varepsilon(X))^r-\E X_{(2)}^r=\frac{r\varepsilon^q}{q!}(d-q)U^{(q)}_{q+1}(1+O(\varepsilon)).
        \]
        Hence, if $e_q\ne e_1$, then for all small $\varepsilon>0$ the difference $\mathsf R_r(h_\varepsilon)-\mathsf R_r(M)$ has
        the sign of $e_q-e_1$.
  \item At the first moment $r=1$: if $d=q+1$, then $e_q<e_1$; if $d=q+2$, then $e_q>e_1$.
  \item For $d=q+1$, $e_q<e_1$ for every $0<r\le1$; for $d=q+2$, $e_q>e_1$ for every $r>0$.
\end{enumerate}
\end{theorem}

So at the moments $0<r\le1$ a narrow cut on $q$ coordinates loses to the maximum coordinate in dimension
$q+1$, and at every moment $r>0$ it beats it in dimension $q+2$.  For $q=2$ the cut is a narrow pair cut, and in dimension $q+2=4$
the conclusion $e_2>e_1$ agrees with \Cref{thm:box-all}, by which the maximum coordinate is not optimal
for one deletion in dimension four at $r=1$.

\begin{proof}
(1) By Fubini, $\E h_\varepsilon(X)^r-\E X_{(1)}^r=\int_0^\infty rx^{r-1}\Pr(X_{(1)}\le x<h_\varepsilon(X))\,dx$.  The
event is $\{X_i\le x\ \forall i,\ \sum_{i\in E}X_i>(q-\varepsilon)x\}$.  Writing $X_i=x(1-\varepsilon y_i)$ for $i\in E$, the
second condition is $\sum_Ey_i<1$, $y\ge0$, and the probability is
\[
  (\varepsilon x)^qe^{-qx}(1-e^{-x})^{d-q}\int_{\{y\ge0,\sum y_i<1\}}e^{\varepsilon x\sum y_i}dy,
\]
where the last integral lies between $1/q!$ and $e^{\varepsilon x}/q!$; integrating gives the first expansion,
since $\int x^{r+q-1}(e^{\varepsilon x}-1)e^{-qx}dx=O(\varepsilon)$.  For the second, $\Dop h_\varepsilon\ge\Dop M=X_{(2)}$, and
$X_{(2)}\le x<\Dop h_\varepsilon(X)$ holds if and only if exactly one coordinate $X_k$ exceeds $x$, with $k\notin E$,
and $\sum_EX_i>(q-\varepsilon)x$.  Indeed, if no coordinate exceeds $x$, or the one that does is in $E$, lowering a
coordinate of $E$ to $0$ leaves $M\le x$ and $\sum_E\le(q-1)x$, so $h_\varepsilon\le x$; if $k\notin E$, lowering $X_k$
leaves the cut active and lowering any other coordinate leaves $X_k$, so $\Dop h_\varepsilon(X)>x$ exactly when the
cut condition holds.  The probability is $(d-q)e^{-x}(1-e^{-x})^{d-q-1}$ times the same factor for $E$, which
gives the second expansion.  With $A=\E X_{(1)}^r$, $\delta_A,\delta_B$ the two differences and $e_1=\E X_{(2)}^r/A$,
\[
  \mathsf R_r(h_\varepsilon)-\mathsf R_r(M)=\frac{\delta_A}{A+\delta_A}\Bigl(\frac{\delta_B}{\delta_A}-e_1\Bigr),\qquad
  \frac{\delta_B}{\delta_A}\to e_q .
\]

(2) At $r=1$, expanding $(1-e^{-x})^{d-l}$, $U^{(q)}_l=q!\sum_m(-1)^m\binom{d-l}m(l+m)^{-q-1}$.  For $d=q+1$
this gives $e_q=1/((1+\frac1q)^{q+1}-1)$, and $e_1=\E X_{(2)}/\E X_{(1)}=1-1/\Hn_{q+1}$, as $\E
X_{(1)}=\Hn_d$ and $\E X_{(2)}=\Hn_d-1$~\cite{Renyi}.  So $e_q<e_1$ is
$(1+\frac1q)^{q+1}-1>1+1/(\Hn_{q+1}-1)$.  As $(1+\frac1q)^{q+1}$ decreases to $e$, the left side exceeds $e-1>1.7$, while the right side is at most $1+1/(\Hn_6-1)=\frac{49}{29}<1.7$ for $q\ge5$; for $q=2,3,4$
the two sides are $\frac{19}8>\frac{11}5$, $\frac{175}{81}>\frac{25}{13}$ and
$\frac{2101}{1024}>\frac{137}{77}$.  For $d=q+2$, with $A_q=(\frac{q+1}q)^{q+1}$ and
$c_q=(\frac{q+1}{q+2})^{q+1}$, $e_q=2(1-c_q)/(A_q-2+c_q)$, and $e_q\ge1$ when $A_q+3c_q\le4$.  As
$\log(1+x)\le x-\frac12x^2+\frac13x^3$ and $\log(1-x)\le-x$, $A_q\le\exp(1+\frac1{2q})$ and
$c_q\le\exp(-1+\frac1{q+2})$; at $q=20$ the sum of the bounds is $3.9421\ldots<4$, and both bounds decrease
in $q$.  So $e_q\ge1>e_1$ for $q\ge20$.  For $2\le q\le19$ the rational numbers $e_q$ and $e_1$ are
compared exactly by the ancillary script \texttt{qset\_cuts.py}, which finds $e_q>e_1$ (for instance
$e_2=\frac{74}{115}>\frac{13}{25}=e_1$ at $d=4$).

(3) For each $j$ the ratio $e_{j+1}/e_j$ is nondecreasing in $r$ (proved at the end of this proof); hence $e_q/e_1$ is nondecreasing in $r$.  At
$d=q+1$, $e_q/e_1<1$ at $r=1$ by (2), so $e_q<e_1$ for $0<r\le1$.  At $d=q+2$ and $r\to0$, $e_1\to1$ and
$e_q\to2(1-c'_q)/(A'_q-2+c'_q)$ with $A'_q=(1+\frac1q)^q$, $c'_q=(1-\frac1{q+2})^q$, and $e_q>1$ there
because $A'_q+3c'_q<4$: with $x=1/(q+1)\le\frac13$, $A'_q\le e(1-\frac x2)$ (compare the series of
$-((1-x)/x)\log(1-x)$ and $\log(1-\frac x2)$ term by term, using $2^m\ge m+1$) and $c'_q=(1+x)^{1-1/x}\le
e^{-1}(1+x)^{3/2}$ (as $\log(1+x)\ge2x/(2+x)$), and $e(1-\frac x2)+3e^{-1}(1+x)^{3/2}$ increases in $x$ to
$\frac56e+8/(\sqrt3e)<4$ at $x=\frac13$.  So $e_q/e_1>1$ for small $r$ and hence for all $r>0$.
It remains to prove that $e_{j+1}/e_j$ is nondecreasing in $r$ for $1\le j\le d-2$, which is all
that is used above.  Let $f_j$ be the probability density on $(0,\infty)$ proportional to
$x^{r+j-1}e^{-jx}(1-e^{-x})^{d-j}$ and $\varphi(x)=1/(e^x-1)=e^{-x}/(1-e^{-x})$; then
$U^{(j)}_{j+1}=\int_0^\infty x^{r+j-1}e^{-jx}(1-e^{-x})^{d-j}\varphi(x)\,dx$, so $e_j=(d-j)\E_{f_j}\varphi$.
Let $X_j$ have density $f_j$, $V_j=\log X_j$, $\eta(v)=\varphi(e^v)$, and for a random variable $V$
write $\E^\eta V=\E[V\eta(V)]/\E\eta(V)$.  As $f_j$ depends on $r$ only through the factor
$x^r=e^{rv}$, differentiation under the integral sign (justified by the exponential tails and the
power $x^{r+j-1}$ at $0$) gives $-\partial_r\log e_j=\E V_j-\E^\eta V_j$.  So it suffices to show
\begin{equation*}
  \E V_j-\E^\eta V_j\ge\E V_{j+1}-\E^\eta V_{j+1}.
\end{equation*}

\emph{The quantile gap.}  Let $V^*_j,V^*_{j+1}$ be the quantile functions on $(0,1)$ (continuous and
strictly increasing, as the densities are positive and continuous) and $\Delta=V^*_j-V^*_{j+1}$.  As
$f_{j+1}/f_j\propto x/(e^x-1)$ decreases, $X_j$ is stochastically larger than $X_{j+1}$, so
$\Delta\ge0$.  For $c>1$ the density of $X_j/c$ is $cf_j(cx)$, and
\[
  \frac d{dx}\log\frac{cf_j(cx)}{f_{j+1}(x)}=1-j(c-1)-\frac1x+b_c+(d-j-1)(b_c-b_1),\qquad
  b_c(x)=\frac c{e^{cx}-1}.
\]
Since $b_c'(x)=-\bigl(c/(2\sinh(cx/2))\bigr)^2$ and $\sinh(y)/y$ increases on $(0,\infty)$,
$-1/x^2<b_1'<b_c'$; so this derivative is strictly increasing in $x$, the ratio
$cf_j(cx)/f_{j+1}(x)$ is decreasing and then increasing (or monotone), and the difference
$F_{X_j/c}-F_{X_{j+1}}$ of the distribution functions, which vanishes at $0$ and at $\infty$,
changes sign at most once, and then from positive to negative.  In the logarithmic variable this
says that $\Delta-\log c$ changes sign at most once on $(0,1)$, and then from negative to positive;
for $0<c\le1$, $\Delta-\log c\ge0$.  A continuous function $\Delta$ such that $\Delta-\kappa$ never
changes sign from positive to negative, for any constant $\kappa$, is nondecreasing.

\emph{The comparison.}  Let $W$ be uniform on $(0,1)$, so that $V_j=V^*_j(W)$ and
$V_{j+1}=V^*_{j+1}(W)$ in law, and let $\alpha=\eta(V^*_j)/\E\eta(V_j)$ and
$\beta=\eta(V^*_{j+1})/\E\eta(V_{j+1})$, probability densities on $(0,1)$.  The function
$\log\eta(v)=-\log(e^{e^v}-1)$ is decreasing and concave, its second derivative being
$-ye^y(e^y-1-y)/(e^y-1)^2<0$ with $y=e^v$.  Hence $\alpha$ is nonincreasing, and
$\alpha/\beta\propto\eta(V^*_{j+1}+\Delta)/\eta(V^*_{j+1})$ is nonincreasing, because
$\log\eta(v+\delta)-\log\eta(v)$ decreases in $v$ (concavity) and in $\delta\ge0$ (monotonicity),
while $V^*_{j+1}$ and $\Delta$ are nondecreasing.  Therefore
\[
  \E^\eta V_j-\E^\eta V_{j+1}=\int_0^1\Delta\,\alpha+\int_0^1V^*_{j+1}(\alpha-\beta)
  \le\int_0^1\Delta=\E V_j-\E V_{j+1}:
\]
the first integral is at most $\int_0^1\Delta$ by Chebyshev's integral inequality ($\alpha$
nonincreasing with $\int\alpha=1$, $\Delta$ nondecreasing), and the second is nonpositive because
$\alpha/\beta$ is nonincreasing, so that the law $\alpha\,dw$ is stochastically smaller than
$\beta\,dw$, and $V^*_{j+1}$ is nondecreasing.  This is the claim.
\end{proof}

\begin{remark}[The ranges]
\label{rem:qset-ranges}
The comparison of \Cref{thm:qset} depends on the moment.  For $d=q+1$, $e_q>e_1$ for $r>r_0(q)$ (by the monotonicity in the proof of \Cref{thm:qset} and $e_j\sim(d-j)(\frac j{j+1})^{r+j}$ as $r\to\infty$), where for
$q=2$, $d=3$, $e_2=1/((\frac32)^{r+2}-1)$ and $e_1=2(2^{-r-1}-3^{-r-1})/(1-2^{-r}+3^{-r-1})$, and $e_2=e_1$ is
exactly the equation $3(\frac34)^{r+1}-3(\frac12)^{r+1}+(\frac13)^{r+1}=1$ of Theorem~\ref{thm:C}, so $r_0(2)=r^*$;
numerically $r_0(3)=1.5192\ldots$, $r_0(5)=1.6074\ldots$, $r_0(10)=1.7565\ldots$ and $r_0(40)=2.1533\ldots$.
It also depends on a tilt: with $e^{-lx}$ replaced by $e^{-(s+l)x}$ in $U^{(q)}_l$,
at $d=q+2$ and $r=1$ the inequality $e_q>e_1$ reverses for $1+s$ larger
than $1.529261\ldots$ ($q=2$), $1.510841\ldots$ ($q=3$), $1.486974\ldots$ ($q=5$) and $1.454656\ldots$
($q=10$).  These values are computed numerically by the ancillary script \texttt{qset\_cuts.py}.
\end{remark}

\section{The cubic inequality on every tetrahedral hull}
\label{sec:tet-all}

\begin{theorem}[Tetrahedral hulls]
\label{thm:tet-all}
Let $C\subset\R^3$ be a tetrahedron, $K\subseteq C$ a convex body and $F$ a compact $K$-ideal with $\conv
F=C$.  Then $6k^2c\le f(f+k)(f+2k)$.  The same holds with $k=\area{K(F)}$.  The proof is computer-assisted:
one step (\Cref{lem:tet-interval}) uses a finite comparison done by computer in exact integer arithmetic.
\end{theorem}

This removes the hypotheses of \Cref{thm:tet} (that $K$ meets an edge of the hull or contains a point
dividing it in the proportions of $K$) and the bound $f/k\ge\frac92$; by \Cref{prop:tet-family} the inequality
is attained for every $f/k>1$.  The kernel form follows by applying the first form to the guard $K(F)$.

\emph{Normalization.}  The inequality is invariant under affine maps.  Let $U(K)=\bigcup_v\conv(K\cup\{v\})$
over the four vertices of $C$; as $F\supseteq U(K)$ and $f\mapsto f(f+k)(f+2k)$ increases, it suffices to treat
$F=U(K)$.  Put $\mathcal A=k/c$ and $\mathcal B=\area{U(K)}/c$, and let $\Psi$ be as in \Cref{lem:cubic-norm}, so
that the cubic inequality is $\mathcal A\le\Psi(\mathcal B)$; $\Psi$ is increasing and $C^1$ on $(0,1]$ with
$\Psi(1)=1$, and on the equality curve, with $a=1/(t+2)\in(0,\frac13]$,
\[
  \mathcal B=\frac{6a^2}{1-a},\qquad \Psi(\mathcal B)=\frac{6a^3}{(1-2a)(1-a)},\qquad
  G(a)=\frac1{\Psi'(\mathcal B)}=\frac{(2-a)(1-2a)^2}{a(3-6a+2a^2)}=\mathcal R\Bigl(\frac{1-2a}a\Bigr),
\]
with $\mathcal R$ as in \Cref{sec:near-box}.  We also write $\mathsf H(v)=(1-v)^{-2}$ and $f_0(v)=v/(1-v)$.

\emph{Reduction.}  Suppose the inequality fails for some $K$.  Replacing $K$ by $(1-\delta)K+\delta p_0$ with
$p_0\in\intr K$ and $\delta>0$ small keeps the failure, by continuity, and puts $K$ in $\intr C$; choose $b>1$
with $E_b(K)=\mathcal A-b\Psi(\mathcal B)>0$ and a compact convex $T_0\subset\intr C$ containing $K$.  On the
compact convex subsets of $T_0$, in the Hausdorff metric, $\mathcal A$ and $\mathcal B$ are continuous (the
volume of a finite intersection of compact convex sets is continuous, being upper semicontinuous and
convergent when the limit has interior; inclusion--exclusion gives the union), and $\Psi$ extends
continuously by $\Psi(0)=0$.  So $E_b$ has a maximizer $K$ with $E_b(K)>0$; then $\mathcal A>b\Psi(\mathcal
B)>0$, $K$ is a convex body, and $\mathcal B<1$, since $\Psi(1)=1\ge\mathcal A$ would give $E_b\le1-b<0$.  Every
convex subset of $K$ is admissible.  Define $a\in(0,\frac13)$ by $\mathcal B=6a^2/(1-a)$.  We derive a
contradiction.

\subsection{Facet coordinates}

Fix $p\in\intr K$ (chosen in \Cref{lem:tet-centre}).  For a facet $D=\{i,k,l\}$ of $C$ write the affine
barycentric coordinates of the simplex $[p,D]$ as $x=l_D(x)p+\sum_{j\in D}\lambda_{Dj}(x)v_j$; $l_D>0$ on
$\intr C$.  Put
\[
  w_D=\frac{\area{[p,D]}}{\area C},\quad \alpha_{Dj}=\max_K\frac{\lambda_{Dj}}{l_D},\quad
  H_{Dj}=\alpha_{Dj}l_D-\lambda_{Dj},\quad r_D=\Bigl(1+\sum_j\alpha_{Dj}\Bigr)^{-1},\quad A_{Dj}=r_D\alpha_{Dj},
\]
and $P_D=r_Dp+\sum_jA_{Dj}v_j$.  Then $\sum_Dw_D=1$, $\alpha_{Dj}>0$, $H_{Dj}\ge0$ on $K$ with equality on the
\emph{$j$-contact} $K\cap\{H_{Dj}=0\}$, $H_{Dj}$ vanishes at the two other vertices of $D$ and is $-1$ at
$v_j$, and the three planes $H_{Dj}=0$ meet at $P_D$; these planes and $P_D$ do not depend on $p$.  In the
projective chart $y_j=r_D\lambda_{Dj}/l_D$ ($j\in D$) of the cone from $p$ over $D$, the point $v_j$ is at
infinity in the direction $e_j$, the cap $\conv(K\cup\{v_j\})$ is $K+\R_{\ge0}e_j$, $K\subseteq\{y_j\le A_{Dj}\}$,
and with the \emph{deficits} $\delta_j=A_{Dj}-y_j$ the volume element is $6\,w_Dr_D\area C(1-\sum_j\delta_j)^{-4}d\delta$
(the integral of $(r_D+\sum y)^{-4}$ over the orthant is $1/(6r_D)$, and $r_D+\sum_jA_{Dj}=1$).  On the
$i$-contact, $\delta_i=0$, and for $k\ne i$ the deficit $\delta_k$ ranges over an interval
$[x^D_{ik},X^D_{ik}]$.  Put $s=\sum_Dw_Dr_D$, $c_*=1-s$, $\omega_{Di}=w_DA_{Di}$ (so
$\sum_{D,i}\omega_{Di}=c_*$) and $u^D_i=\frac12\sum_{k\ne i}X^D_{ik}$.

The vertex $v_j$ outside $D$ satisfies the \emph{separation condition}
\begin{equation}
  H_{Di}(v_j)>0\qquad(i\in D).
  \label{eq:tet-sep}
\end{equation}
Indeed $p=\sum_m\mu_mv_m$ with all $\mu_m>0$, so $l_D(v_j)=1/\mu_j>0$, $\lambda_{Di}(v_j)=-\mu_i/\mu_j<0$ and
$\alpha_{Di}>0$.  This is the only place where the hull is a tetrahedron.

\begin{lemma}[A support identity]
\label{lem:tet-hessian}
$\sum_{D,i}\omega_{Di}u^D_i\le\frac13c_*^2$.
\end{lemma}

\begin{proof}
For adjacent facets $D,E$ with $D\setminus E=\{k\}$, $E\setminus D=\{h\}$, put $\Delta=w_El_E(v_k)=w_Dl_D(v_h)$,
$W=w_Dw_E/\Delta$, $d=r_D-r_E$ and $t_i=\lambda_{Ei}(v_k)/l_E(v_k)=\lambda_{Di}(v_h)/l_D(v_h)$ for $i\in D\cap E$; these
relations follow from the change of basis between $[p,D]$ and $[p,E]$, and give $\sum_{i\in D\cap E}t_i=
(w_D+w_E)/\Delta-1$, as $\lambda_{Eh}(v_k)=-w_D/w_E$.  With $\alpha=\alpha_{Di}$, $\rho=\alpha_{Ei}$, $t=t_i$, the separation
condition gives $\alpha,\rho>t$.  Testing $H_{Ei}\ge0$ at the $i$-contact of $D$ gives
\[
  X^D_{ik}\le A_{Dk}+\frac{r_D(\rho-\alpha)}{H_{Ei}(v_k)} .
\]
Insert this bound, in both orientations, into the quantity $2(\frac13c_*^2-\sum\omega u)$.  The terms with $A_{Dk}$ give
$\sum_Dw_D\sum_j(A_{Dj}-b_0)^2-\sum_Dw_D(r_D-s)^2$, $b_0=c_*/3$; for a shared label the remaining edge term is
$W$ times
\[
  (\alpha-\rho)\Bigl(\frac{r_D^2\alpha}{\rho-t}-\frac{r_E^2\rho}{\alpha-t}\Bigr)=\frac{\alpha+\rho-t}{(\alpha-t)(\rho-t)}
  (A_{Di}-A_{Ei}-td)^2-2d(A_{Di}-A_{Ei})+td^2,
\]
and the last two terms, summed over the shared labels, give $2d(A_{Dk}-A_{Eh})+(1+(w_D+w_E)/\Delta)d^2$.
Completing squares, $2(\frac13c_*^2-\sum\omega u)$ is at least the sum of the edge squares, with positive
coefficients, and of
\[
  \sum_{D,k}w_D\Bigl(A_{Dk}-b_0+\frac{w_E}\Delta(r_D-r_E)\Bigr)^2+\sum_{\{D,E\}}W(r_D-r_E)^2-\sum_Dw_D(r_D-s)^2 .
\]
On a tetrahedron, with $p=\sum_m\mu_mv_m$, $w_D=\mu_h$ for the facet $D$ opposite $v_h$, $l_E(v_k)=1/\mu_k$,
so $\Delta=1$ and $W=w_Dw_E$; every two facets are adjacent, and as $\sum_Dw_D=1$,
$\sum_{\{D,E\}}w_Dw_E(r_D-r_E)^2=\sum_Dw_D(r_D-s)^2$ (Lagrange's identity).
\end{proof}

\begin{lemma}[No improving trim]
\label{lem:tet-trim}
At the $i$-contact of a facet $D=\{i,k,l\}$ write $x\le X$ and $y\le Y$ for the deficit intervals of $k$ and
$l$.  Then the contact has positive area, $0\le x<X<1$ and $0\le y<Y<1$, and if $X+Y<1$,
\[
  \mathsf R=\frac{\mathsf H(X)-\mathsf H(x)+\mathsf H(Y)-\mathsf H(y)}{\mathsf H(X+Y)-\mathsf H(x+Y)-\mathsf H(X+y)+\mathsf
  H(x+y)}<G(a) .
\]
\end{lemma}

\begin{proof}
Let $K'=K\cap\{\delta_i\ge\varepsilon\}$.  The guard loses at most $\varepsilon$ times the integral of the density over the
rectangle $[x,X]\times[y,Y]$, up to $1+o(1)$, since the contact lies in its projected rectangle; this integral
is $w_Dr_D\area C$ times the denominator of $\mathsf R$, as $\partial_s\partial_t(1-s-t)^{-2}=6(1-s-t)^{-4}$.  The
union loses the $l$-tail above the slice, $\{\delta_l<0\}$ over the $k$-projection of the slice, and the disjoint
$k$-tail: after the trim no set covers them, since $K'$, its $l$- and $k$-caps and its $i$-cap have $y_i\le
A_{Di}-\varepsilon$ or stay below the guard maxima in the other coordinates, and every exterior vertex of $C$ has
all its chart coordinates strictly below the guard maxima, by \eqref{eq:tet-sep} (along a segment the chart
coordinates are weighted means).  The slices converge to the contact (interpolate towards an interior point),
so the union loses at least $\varepsilon w_Dr_D\area C(\mathsf H(X)-\mathsf H(x)+\mathsf H(Y)-\mathsf H(y))(1+o(1))$, using
$\int_x^X\int_{-\infty}^06(1-s-t)^{-4}dt\,ds=\mathsf H(X)-\mathsf H(x)$.  As $K$ maximizes $E_b$,
$0\ge E_b(K')-E_b(K)=-\Delta\mathcal A+b\Psi'(\mathcal B)\Delta\mathcal B+O(\Delta\mathcal B^2)$, so
$\Delta\mathcal B/\Delta\mathcal A\le G(a)/b+o(1)$, which gives $\mathsf R\le G(a)/b<G(a)$.  A contact of zero area is
impossible: the tails over a fixed cutoff dominate the sum of the two projection lengths, the guard slice is
bounded by their product, and the ratio tends to infinity as the area tends to zero, whether or not the
lengths do.  Finally $X,Y<1$ because $r_D+\sum y>0$ at the endpoint witnesses.
\end{proof}

\begin{lemma}[A common centre]
\label{lem:tet-centre}
There is $p\in\intr K$ such that $S(p)\ge-\theta S(v)$ for every affine $S\ge0$ on $K$ and every $v\in C$, where
$\theta=2a/(6-17a)$.
\end{lemma}

\begin{proof}
By \Cref{thm:mixed-one}, $m=V(K,K,C)/c\le\mathcal B$.  Let $\varrho$ be the largest factor such that a translate of
$\varrho C$ lies in $K$.  Diskant's inequality~\cite[Theorem~1]{Diskant72}, \cite[(2)]{Diskant}, \cite[\S7.2]{Schneider}, valid for convex
bodies $K,C\subset\R^3$ with interior points, with $\varrho$ the largest factor such that a translate of $\varrho C$
lies in $K$, in the form
$V(K[2],C)^{3/2}-\area K\area C^{1/2}\ge(V(K[2],C)^{1/2}-\varrho\area C^{1/2})^3$, gives
$\varrho\ge\sqrt m-(m^{3/2}-\mathcal A)^{1/3}$; the radicand is nonnegative by Minkowski's first inequality.
The right side decreases in $m$ and increases in $\mathcal A$, and $\mathcal A>\Psi(\mathcal B)$, so
$\varrho>\sqrt{\mathcal B}-(\mathcal B^{3/2}-\Psi(\mathcal B))^{1/3}$.  With $\mathsf D=\sqrt{(1-a)/6}$ and $\mathsf U=3-\frac{15}2a$,
$\sqrt{\mathcal B}=a/\mathsf D$ and $\Psi(\mathcal B)/\mathcal B^{3/2}=\mathsf D/(1-2a)$, and $\sqrt{\mathcal B}-(\mathcal B^{3/2}-\Psi(\mathcal B))^{1/3}>a/\mathsf U$, which gives $\varrho>a/\mathsf U$, is
equivalent to $\mathsf U^3>(1-2a)(3\mathsf U^2-3\mathsf D\mathsf U+\mathsf D^2)$, as $\mathsf U>\mathsf D$.  Since $\mathsf D^2-((2-a)/5)^2=(1-3a)(1+2a)/150\ge0$,
replacing $\mathsf D$ by $(2-a)/5$ in the linear term only enlarges the right side; with $a=x/(1+3x)$ the remaining
difference, multiplied by $120(1+3x)^3$, is $412-12x-4x^2+15x^3$, which is at least $372$ on $[0,2]$ and
exceeds $412$ for $x\ge2$.  So $K$ contains $p_0+\varrho(C-p_0)$ for the fixed point $p_0$ of the homothety, and
moving $p_0$ slightly into $\intr K$ keeps a factor $\varrho'>a/\mathsf U$.  For affine $S\ge0$ on $K$ and $v\in C$,
$(1-\varrho')S(p)+\varrho'S(v)\ge0$, so $S(p)\ge\frac{\varrho'}{1-\varrho'}(-S(v))\ge\theta(-S(v))$ when $S(v)<0$,
as $\theta/(1+\theta)=a/\mathsf U$.
\end{proof}

\begin{lemma}[Paying the projected intervals]
\label{lem:tet-pay}
With $p$ as in \Cref{lem:tet-centre},
\[
  \mathcal B\ge\sum_{D,i}\omega_{Di}\sum_{k\in D\setminus\{i\}}\Bigl[f_0(X^D_{ik})-\frac{x^D_{ik}f_0(x^D_{ik})}{x^D_{ik}+\theta}\Bigr].
\]
\end{lemma}

\begin{proof}
For the ordered flag $(i,k,l)$ of $D$ let $P=P_D$, $q(v)=(P-vv_k)/(1-v)$ and $m=(p+\eta P)/(1+\eta)$ with
$\eta=\theta/x$ ($m=P$ if $x=0$), and consider the tetrahedra $T_1=[p,v_l,q(X),q(x)]$ and $T_2=[p,v_l,q(x),m]$.  In
the basis $(p,v_i,v_k,v_l)$ their volumes are $\area{[p,D]}A_{Di}(f_0(X)-f_0(x))$ and $\area{[p,D]}A_{Di}\theta
f_0(x)/(x+\theta)$, since the parameter of $q(v)$ on the line from $P$ is $f_0(v)$ and the coefficient of $P$ in
$m$ is $\theta/(x+\theta)$; their normalized sum is $\omega_{Di}$ times the summand for $k$.  It remains to show
that all these tetrahedra lie in $U(K)$ and have disjoint interiors.

\emph{Containment.}  In the chart of $D$ the $(i,k)$-projection of $m$ lies in that of $K$: otherwise there is a separating line $\alpha'y_i+\gamma y_k\le h$ with excess at $m$, and its homogeneous slack
$S=hl_D/r_D-\alpha'\lambda_{Di}-\gamma\lambda_{Dk}$, which is
$\ge0$ on $K$, satisfies $S(p)\ge\theta\gamma$ by \Cref{lem:tet-centre} with $v=v_k$ and $S(P)\ge-\gamma x$ by the
$i$-contact witness with $k$-deficit $x$, so $S(m)=(S(p)+\eta S(P))/(1+\eta)\ge0$, a contradiction.  If the
$(i,k)$-witness of $m$ lies at or below $m$ in the $l$-coordinate, the upward ray from $m$ lies in the $l$-cap;
otherwise $m$ lies in all three inverse pair projections (the lower endpoints of the $(i,l)$- and
$(k,l)$-projections are not above $m$, by interpolation from $p$ to the contacts), and a nonnegative point $w$ in
all three, with guard witnesses $w+c_je_j$, lies in a cap if some $c_j\le0$ and in $K$ otherwise (weights
proportional to $w_j/c_j$ give a larger radial multiple of $w$ in $K$, and $0\in K$ in the chart).  The same applies to every point $m+te_l$, $t\ge0$, below the $(i,k)$-fibre of $K$ over $m$, which lies in all
three inverse pair projections (the set of points whose projection along $e_j$ lies in that of $K$, $j=i,k,l$);
above that fibre the ray lies in $K$ or in the $l$-cap.  So the ray from $m$ towards $v_l$ lies in $U(K)$; as the
caps are convex and contain the contact point $c$ below $q(x)$, every point $(1-\tau)(m+te_l)+\tau c$ lies in
$U(K)$, and these points, with the $l$-cap above $c$, fill the triangle $[v_l,q(x),m]$; lifting the contact interval covers $[v_l,q(X),q(x)]$; and coning towards $p\in K$ keeps
the tetrahedra in $U(K)$, which is star-shaped from every point of $K$.

\emph{Disjointness.}  Both tetrahedra of the flag lie in $S=[p,v_l,q(X),P_D]$, as $q(x)\in[P_D,q(X)]$ and
$m\in[p,P_D]$.  Let $Q=\bigcap\{H_{Ej}\ge0\}$.  Every inequality holds at $P_D$ (for $j\in D\cap E$, $H_{Ej}(P_D)=r_D(\alpha_{Ej}-\alpha_{Dj})+A_{Dk}H_{Ej}(v_k)\ge H_{Ej}(v_k)X^D_{jk}\ge0$ by the bound in the proof of \Cref{lem:tet-hessian}, $k$ being the label of $D\setminus E$; for the label $h\notin D$, $H_{Eh}(P_D)=r_D\alpha_{Eh}+A_{Dk}H_{Eh}(v_k)>0$; and $H_{Dj}(P_D)=0$) and every one except those of type
$l$ holds at $q(X)$ (lift the contact along $v_l$), while the face $[v_l,q(X),P_D]$ of $S$ opposite $p$ lies in the
plane $H_{Di}=0$ and on its relative interior $H_{Dl}<0$.  So a ray from $p$ through the interior of $S$ leaves
$Q$ at a point where only inequalities of type $l$ vanish, which separates flags with different $l$.  For a
fixed $l$, the six planes $H_{Ej}=0$ through $v_l$ are distinct (two through different edges at $v_l$ would be a
facet plane, excluded by \eqref{eq:tet-sep}, and two through one edge would put $K$ in a plane), so the central
projection from $v_l$ places the six segments $[P_D,q(X)]$ on distinct sides of a convex polygon containing the
projection of $p$, and the sets $S$ have disjoint interiors.  The two tetrahedra of one flag meet only in the
triangle $[p,v_l,q(x)]$.
\end{proof}

\begin{lemma}[The interval lemma]
\label{lem:tet-interval}
Let $a\in(0,\frac13)$ and $\theta=2a/(6-17a)$.  Under the conclusions of \Cref{lem:tet-trim}, with $u=\frac12(X+Y)$: $u>a$, and
\[
  \frac12\Bigl[f_0(X)+f_0(Y)-\frac{xf_0(x)}{x+\theta}-\frac{yf_0(y)}{y+\theta}\Bigr]\ge f_0(a)\bigl(1-3(u-a)\bigr) .
\]
If $X+Y\ge1$ the inequality also holds.
\end{lemma}

\begin{proof}
Put $g(v)=\theta f_0(v)/(v+\theta)$ and $\mathsf m=f_0-g$, which is convex as the product of the increasing
nonnegative convex functions $v^2/(v+\theta)$ and $1/(1-v)$, and the left side is
$\frac12[f_0(X)-\mathsf m(x)+f_0(Y)-\mathsf m(y)]$; as $\mathsf m$ is increasing, it is at least $\frac12(g(X)+g(Y))$.

\emph{Case $u\ge\frac12$} (including $X+Y\ge1$).  For $v\ge\frac2{11}$, $g(v)/f_0(a)=2(1-a)v/((1-v)(2a+(6-17a)v))\ge
1/(3(1-v))$.  The larger of $X,Y$ is at least $\frac12$; if it is at least $\frac23$ then $g\ge f_0(a)$ there,
and otherwise the other exceeds $\frac13>\frac2{11}$, and $g(X)+g(Y)\ge f_0(a)(\frac23+\frac12)\ge f_0(a)$; so
$g(X)+g(Y)\ge f_0(a)$.  In both cases
the left side is at least $\frac12f_0(a)\ge f_0(a)(3a-\frac12)\ge f_0(a)(1-3(u-a))$, as $a<\frac13$ and $u\ge\frac12$.

\emph{Case $u<\frac12$.}  Put $v=\frac12(x+y)$, $\delta=u-v$, $w=\delta/(1-u-v)$ and, after exchanging $k,l$ if needed,
$X-x=\delta(1+\varrho_0)$, $Y-y=\delta(1-\varrho_0)$, $0\le\varrho_0<1$; let $z=\frac{(1+\varrho_0)^{1/3}-(1-\varrho_0)^{1/3}}{(1+\varrho_0)^{1/3}+(1-\varrho_0)^{1/3}}$,
$\kappa=1/(1+3z^2)=(\frac{(1+\varrho_0)^{1/3}+(1-\varrho_0)^{1/3}}2)^3$, and let $\mathsf R_0$ be $\mathsf R$ with both upper endpoints $u$
and both lower endpoints $v$.  Then
\begin{equation}
  f_0(X)-f_0(x)+f_0(Y)-f_0(y)\ge2\kappa\bigl(f_0(u)-f_0(v)\bigr),\qquad
  \mathsf R\ge\Bigl(1+\bigl(\tfrac{45}8-15w^2\bigr)z^2\Bigr)\mathsf R_0\quad(w^2\le\tfrac38).
  \label{eq:tet-twopath}
\end{equation}
For both, follow the two linear paths from lower to upper endpoints; at each parameter the complements
$P,Q$ have a fixed sum, and $\alpha P^{-\beta}+\alpha'Q^{-\beta}\ge(\alpha^{1/(\beta+1)}+\alpha'^{1/(\beta+1)})^{\beta+1}(P+Q)^{-\beta}$ (H\"older)
with $\beta=2$, $\alpha,\alpha'=1\pm\varrho_0$ gives the first; with $\beta=3$ the numerator of $\mathsf R$ is at least its
symmetric value times $(\sqrt{2(1+h)}+2\sqrt h)^2/16\ge(1+8h-h^2)/8$, $h=\sqrt{1-\varrho_0^2}$ (the difference is
$h(1-h)^2(8-h)$ after squaring), the denominator has ratio $1-\mathsf D_2(w\varrho_0)/\mathsf D_2(w)$ to its symmetric value with
$\mathsf D_2(w)=2w^2(3-w^2)/(1-w^2)^2$, and with $h=(1-z^2)^{3/2}/(1+3z^2)\ge(1-z^2)^2(2+z^2)/(2(1+3z^2))$ the second
inequality becomes the nonnegativity of an explicit polynomial $\mathsf V(z^2,w^2)$ on $[0,1]\times[0,\frac38]$, which
is checked by its coefficients after the substitutions $z^2=\varsigma/(1+\varsigma)$, $w^2=3\varsigma'/(1+8\varsigma')$,
$\varsigma,\varsigma'\ge0$.

For $u\le\frac13$, $w\le\frac12$ and $\mathsf R_0=\frac{(2-u-v)(1-2u)^2(1-2v)^2(1-u-v)^2}{(u-v)(3(1-u-v)^2-(u-v)^2)(1-u)^2(1-v)^2}\ge
G(u)$, with equality at $v=0$: the logarithmic derivative in $v$ is
$\frac1{u-v}-\frac2{(1-2v)(1-v)}-\frac1{2-u-v}-\frac{2w(1-w)}{e(3-w^2)}$, $e=1-u-v$; the first term is at least
$3/((1-2v)(1-v))$, and the last two, multiplied by $(1-2v)(1-v)$, are at most $\frac35+\frac32\cdot\frac2{11}<1$.  As $G$
decreases on $(0,\frac13]$ and $\mathsf R<G(a)$, $u>a$; for $u>\frac13>a$ this is immediate.

If $v=0$ the inequality follows from the convexity of $f_0$ and $f_0(u)>f_0(a)$.  Otherwise the left side is at least
each of
\[
  f_0(u)-\tfrac12\mathsf m(2v),\qquad \kappa(f_0(u)-f_0(v))+\min\{g(v),\tfrac12g(2v)\},
\]
the first by convexity of $\mathsf m$ and $f_0$ (with $\mathsf m(0)=0$), the second by \eqref{eq:tet-twopath} and because, at a
fixed mean $v$, $g(x)+g(y)$ is smallest at the centre or at an endpoint ($x=0$).  (Indeed
$g(t)=\frac\theta{1+\theta}\bigl(\frac1{1-t}-\frac\theta{t+\theta}\bigr)$, so with $x+y=2v$ and
$\nu=xy\in[0,v^2]$, $g(x)+g(y)=\frac\theta{1+\theta}\bigl(\frac{2-2v}{1-2v+\nu}
-\frac{2\theta(v+\theta)}{(\theta+v)^2-v^2+\nu}\bigr)$, whose derivative in $\nu$ has the sign of the
affine function $\lambda(\nu)=\sqrt{2\theta(v+\theta)}\,(1-2v+\nu)-\sqrt{2-2v}\,(\theta^2+2v\theta+\nu)$.  If
$\lambda$ is nonincreasing, the minimum over $[0,v^2]$ is at an endpoint.  If it is increasing, then
$\theta(v+\theta)>1-v$, and $\lambda(v^2)\le0$, that is $\theta(1-v)^3\le(\theta+v)^3$: otherwise
$(\theta+v)^3<\theta(1-v)^3<\theta^2(1-v)^2(\theta+v)$ would give $\theta+v<\theta(1-v)$, which is false; so
$\lambda\le0$ on $[0,v^2]$ and the minimum is at $\nu=v^2$.  The endpoints $\nu=0$ and $\nu=v^2$ are $x=0$ and
$x=v$.)  For $v\ge\frac{15}{32}$,
$\min\{g(v),\frac12g(2v)\}/f_0(a)\ge\min\{\frac1{3(1-v)},\frac1{6(1-2v)}\}\ge\frac{32}{51}>\frac{19}{32}\ge1-3(u-a)$.  For the
remaining range, with $q=v/u$ and $\rho=(u/a-1)(1-q)/q$, the region $0<u<\frac12$, $0<q<1$, $\rho>0$ is covered by
finitely many boxes, on each of which one of the two bounds is shown to exceed $f_0(a)(1-3(u-a))$, or a necessary
condition ($a<\frac13$, or, where $45(1-u-v)^2\ge120(u(1-q))^2$, the consequences of \Cref{lem:tet-trim} and
\eqref{eq:tet-twopath}) is shown to fail, by the nonnegativity of all coefficients of explicit integer polynomials in
the coordinates of the box given by the substitutions below.  Write $l=1-q$, $j=l+\rho q$, $\delta=u-v=ul$
and $e=1-u-v$, so that $a=\delta/j$ and $w=\delta/e$, and put $\mathfrak C=45e^2-120\delta^2$,
$\mathfrak A=(2j-\delta)(j-2\delta)^2(3e^2-\delta^2)(1-u)^2(1-v)^2$ and
$\mathfrak W=(3j^2-6\delta j+2\delta^2)(1+e)(1-2u)^2(1-2v)^2e^2$, so that $G(a)/\mathsf R_0=\mathfrak A/\mathfrak W$.  The
second bound contains $\kappa$, which is not a function of $(u,q,\rho)$; it is used with $\kappa\ge\frac14$ (as
$0\le\varrho_0<1$) or, where $\mathfrak C\ge0$ (that is, $w^2\le\frac38$), with
\[
  \kappa=\frac1{1+3z^2}>\frac{\mathfrak C\mathfrak W}{\mathfrak C\mathfrak W+24e^2(\mathfrak A-\mathfrak W)},
\]
which follows from $(1+(\frac{45}8-15w^2)z^2)\mathsf R_0\le\mathsf R<G(a)$, by \Cref{lem:tet-trim} and
\eqref{eq:tet-twopath}.  Each leaf is closed by the nonnegativity of one or more of nine integer polynomials, all
positive factors cleared: $a\ge\frac13$ ($46$ leaves); the first bound ($147$); the second bound with
$\kappa\ge\frac14$, both for $g(v)$ and for $\frac12g(2v)$ ($25$); $\mathfrak C\ge0$ together with
$\mathfrak A\le\mathfrak W$, which contradicts $\mathsf R_0\le\mathsf R<G(a)$ ($382$); $\mathfrak C\ge0$ together with
the second bound, both for $g(v)$ and for $\frac12g(2v)$, each with one of the two lower bounds for $\kappa$ ($514$);
and $v\ge\frac{15}{32}$, treated above ($1$).

\emph{The computation.}  The nine polynomials and the subdivision are those of the ancillary file
\texttt{tet\_certificate.js}.  Starting from $u=\varsigma_1/(2+2\varsigma_1)$, $q=\varsigma_2/(1+\varsigma_2)$, $\rho=\varsigma_3$, $\varsigma\in[0,\infty)^3$, which
parametrizes $[0,\frac12)\times[0,1)\times[0,\infty)$, each split, applied to $\varsigma_1,\varsigma_2,\varsigma_3$ in turn (cyclically by depth), replaces a parameter range $[0,\infty)$ by its images under $t\mapsto t/(2+t)$ and $t\mapsto1+2t$, which tile $[0,\infty)$; the tree has
$2229$ nodes and $1115$ leaves, of maximal depth $24$, which tile the root region, and at every leaf all coefficients
of the deciding polynomials are nonnegative integers.  The same file checks $\mathsf V$ (all coefficients nonnegative,
eight of them zero).  The independent exact replay \texttt{tet\_certificate\_replay.py} rebuilds the polynomials
symbolically, confirms their degrees, and reproduces the tree, the leaf counts by type ($46,147,25,382,514,1$) and the
test of $\mathsf V$, in integer arithmetic throughout.
\end{proof}

\begin{proof}[Proof of \Cref{thm:tet-all}]
Apply \Cref{lem:tet-interval} to the three pairs $(i,\{k,l\})$ of each facet (for $X+Y<1$ via
\Cref{lem:tet-trim}).  Summing over $k\in D\setminus\{i\}$, \Cref{lem:tet-pay} gives
$\mathcal B\ge2\sum_{D,i}\omega_{Di}f_0(a)(1-3(u^D_i-a))$.  As $\sum\omega_{Di}=c_*$, \Cref{lem:tet-hessian} and $u^D_i>a$ give
$c_*>3a$, and
\[
  \mathcal B\ge2f_0(a)\bigl[c_*(1+3a)-c_*^2\bigr]=2f_0(a)\bigl[3a+s(c_*-3a)\bigr]>6af_0(a)=\frac{6a^2}{1-a}=\mathcal B,
\]
using $c_*+s=1$ and $s>0$.  This contradiction proves the theorem.
\end{proof}

On a polytope $C$ with more than four vertices, \eqref{eq:tet-sep} need not hold, and the proof does not apply.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic), ChatGPT/Codex (OpenAI) and Gemini (Google) as
research and software-assistance tools for exploratory mathematics, manuscript organization,
citation checking and language editing.  The author reviewed and approved the final
manuscript and accepts full responsibility for its contents.

\end{document}